\documentclass[11pt,a4paper]{article}
\def\pharelang{en}

\providecommand{\pharelang}{en}
\newif\ifphareFR
\makeatletter
\def\phare@fr{fr}
\ifx\pharelang\phare@fr\phareFRtrue\else\phareFRfalse\fi
\makeatother

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\ifphareFR
  \usepackage[english,main=french]{babel}
\else
  \usepackage[english]{babel}
\fi

\usepackage[a4paper,margin=2.55cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{needspace}
\usepackage{xcolor}
\usepackage[autostyle=true]{csquotes}

\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.pathreplacing,calc,positioning,fit}
\usepackage{rotating}
\usepackage{pdflscape}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepgfplotslibrary{groupplots}
\definecolor{figbleu}{HTML}{2171B5}
\definecolor{figbleuclair}{HTML}{9ECAE1}
\definecolor{figorange}{HTML}{E6550D}
\definecolor{figvert}{HTML}{31A354}
\definecolor{figgris}{HTML}{969696}
\newcounter{figlettre}
\newcommand{\figurelettree}{\stepcounter{figlettre}\addtocounter{figure}{-1}%
  \renewcommand{\thefigure}{\Alph{figlettre}}%
  \renewcommand{\theHfigure}{lettre.\arabic{figlettre}}}

\usepackage[most]{tcolorbox}
\newtcolorbox{cadre}{enhanced,colback=white,colframe=black!80,boxrule=0.6pt,
  arc=0pt,left=8pt,right=8pt,top=4pt,bottom=4pt}
\usepackage{xr-hyper}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdfauthor={Jean-Bernard Dit Adam}}
\makeatletter
\let\phare@MakeRemoteAction\Hy@MakeRemoteAction
\def\phare@zero{0}
\def\Hy@MakeRemoteAction{\ifx\Hy@href@page\phare@zero\let\Hy@href@page\@empty\fi\phare@MakeRemoteAction}
\makeatother

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\theoremstyle{plain}
\newenvironment{idea}{\begin{proof}[Idea of the proof]}{\end{proof}}

\newcommand{\thmw}{Theorem}
\newcommand{\propw}{Proposition}
\newcommand{\lemw}{Lemma}
\newcommand{\corw}{Corollary}
\newcommand{\defw}{Definition}

\newcommand{\figw}{Figure}
\newcommand{\tabw}{Table}

\newcommand{\FF}{\mathbb F}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\NN}{\mathbb N}

\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\Ploc}{\PP_{\loc}}
\newcommand{\Eloc}{\EE_{\loc}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\dist}{dist}

\newcommand{\fp}{\mathfrak p}
\newcommand{\fX}{\mathfrak X}
\newcommand{\fA}{\mathfrak A}
\newcommand{\sM}{\mathsf M}
\newcommand{\sP}{\mathsf P}
\newcommand{\sB}{\mathsf B}
\newcommand{\sS}{\mathsf S}
\newcommand{\sZ}{\mathsf Z}
\newcommand{\sv}{\mathsf v}
\newcommand{\sd}{\mathsf d}
\newcommand{\sbr}{\mathsf b}
\newcommand{\cA}{\mathcal A}
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}
\newcommand{\cF}{\mathcal F}
\newcommand{\cG}{\mathcal G}
\newcommand{\cH}{\mathcal H}
\newcommand{\cK}{\mathcal K}
\newcommand{\cP}{\mathcal P}

\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}

\newcommand{\Imac}{I_{\mathrm{mac}}}
\newcommand{\ymac}{y_{\mathrm{mac}}}

\newcommand{\xinf}{x_{\mathrm{inf}}}
\newcommand{\cpp}{c_{\mathrm{pp}}}
\newcommand{\Csgn}{C_{\mathrm{sgn}}}
\newcommand{\sw}{\mathsf w}
\newcommand{\sW}{\mathsf W}

\newcommand{\cB}{\mathcal B}
\newcommand{\cL}{\mathcal L}

\newcommand{\etr}{\varepsilon^{\mathrm{tr}}_n}

\usepackage{afterpage}
\newcommand{\phareStretch}[1]{\renewcommand{\arraystretch}{#1}}
\newcommand{\phareET}[1]{\parbox[t]{4.3cm}{\raggedright #1\strut}}
\newcommand{\phareOBS}[1]{\parbox[t]{6.3cm}{\raggedright #1\strut}}
\newcommand{\phareRefnameIA}{\renewcommand{\refname}{AI use: methodological reference and AI-graphy}}
\newcommand{\chapeau}[1]{{\normalsize\scshape FHK programme over $\FF_q[t]$ --- #1}\\[4mm]}

\newcommand{\RLpre}[2]{J.-B.~Dit Adam, \enquote{#1}, preprint, Zenodo, 2026, \href{https://doi.org/10.5281/zenodo.#2}{\nolinkurl{doi:10.5281/zenodo.#2}}.}

\begin{document}


\hypersetup{pdftitle={The Fyodorov-Hiary-Keating conjecture for quadratic L-functions over function fields. II. Lower bounds and the central-point anomaly}}
\title{\chapeau{synthesis, paper~II/II}The Fyodorov--Hiary--Keating conjecture for quadratic $L$-functions over function fields.\\ II.~Lower bounds and the central-point anomaly}
\author{
  Jean-Bernard Dit Adam \\
  \small\href{mailto:role14@proton.me}{\texttt{role14@proton.me}}
}
\date{December 2026}
\maketitle

\begin{abstract}
Let $q$ be a power of an odd prime and let $D$ be a uniformly random monic squarefree polynomial of degree $n$ in $\FF_q[t]$. Let $\sM_n=\max_{t\in\RR}\log\lvert L(\frac12+it,\chi_D)\rvert$ and $m_n=\log n-\frac34\log\log n$. We prove that $\sM_n-m_n$ is tight. On the macroscopic window, away from the symmetry points, the probability that the maximum exceeds $m_n+y$ is at least $c(q)(1+y)e^{-2y}$ for $0\le y\le\ymac(n)$, with $\ymac(n)\asymp(\log n)^{1/4}$. Over the whole period, $\PP(\sM_n>m_n+y)\ge c(q)e^{-y}$ for $1\le y\le\frac1{10}\log n$; with the upper bounds of Paper~I, the upper tail has exponent $1$ on the period and exponent $2$ on the macroscopic window. Together with the upper bound without the factor $1+y$ of Paper~I, established in a separately published proof, the upper tail over the period is of exact order $e^{-y}$ for $1\le y\le\frac1{100}\log n$. Let $s^*$ be the smallest distance to the symmetry points of a point where the maximum is attained; as shown in a separately published paper, the lower and upper limits in $n$ of $\PP(s^*\le\sigma)$ lie between $c(q)\sigma^{1/8}(\log\frac1\sigma)^{-3/2}$ and $C(q)\sigma^{1/976}$ for $\sigma$ small enough, much larger than for a uniform location. The lower tail $\PP(\sM_n\le m_n-x)$ is at most $C(q)e^{-x/242}$ for $x\ge x_0(q)$ and $n\ge n_2(x,q)$. In a local model, the normalised Euler product at the central point is a positive martingale that tends to $0$ almost surely; its supremum has a tail of order $e^{-y}$, and, for odd $n$, the law tilted by this martingale is the limit of the first-moment measure. The proofs combine the Fejér inequality, a positive polynomial weight on a tube with a weighted Paley--Zygmund inequality, a transfer to a local model, and the first passage of the central walk. As a conditional analogue, we gather the corresponding results over $\QQ$: under the generalized Riemann hypothesis, the upper tail of the maximum of $\log\lvert L(\frac12+it,\chi_{8d})\rvert$ over $[-1,1]$ is also of exact order $e^{-y}$.
\end{abstract}

\begin{quote}\footnotesize\raggedright
\textbf{Keywords:} Fyodorov--Hiary--Keating conjecture; quadratic $L$-functions over $\FF_q[t]$; maximum on the critical line; tightness; upper tail; lower tail; symmetry points; location of the maximum; Paley--Zygmund inequality; Euler product; first passage.

\textbf{Mathematics Subject Classification (MSC 2020):} 11M38, 11M50, 60G70, 60F10, 60G42, 11K65.
\end{quote}

\tableofcontents


\section{Introduction}\label{II:sec:intro}

We bound from below the maximum of quadratic Dirichlet $L$-functions over $\FF_q[t]$ on the critical line, at precision $O(1)$ at the scale of the conjecture of Fyodorov, Hiary and Keating, and its upper tail, on a window away from the symmetry points and on the whole period. With the upper bounds of Paper~I \cite{PI}, this proves the tightness of the maximum and gives the exponent of its upper tail on the period. We also bound the lower tail, and we describe, in a local model, the mechanism of the change of exponent at the central point.

\subsection{Notation and results}\label{II:ss:results}

\textbf{Notation.} Throughout, $q$ is a power of an odd prime and $n\ge2$ is an integer. Let $\cH_n$ be the set of monic squarefree polynomials of degree $n$ in $\FF_q[t]$, let $D$ be uniform in $\cH_n$, with probability $\PP_D$, and let $L(s,\chi_D)$ be the $L$-function of the quadratic character $\chi_D$ (\S\ref{II:ss:fromI}). The function $t\mapsto\lvert L(\frac12+it,\chi_D)\rvert$ is even and periodic of period $2\fp$, with $\fp=\pi/\log q$; it is symmetric about every point of $\fp\ZZ$, the \emph{symmetry points}. Put $s(t)=\dist(t,\fp\ZZ)$, $\Imac=[\frac14\fp,\frac34\fp]$ (the \emph{macroscopic window}) and
\[\sM_n=\max_{t\in\RR}\log\bigl\lvert L(\tfrac12+it,\chi_D)\bigr\rvert,\qquad N=\log n,\qquad m_n=N-\tfrac34\log N .\]
Constants written $C(q)$, $c(q)$ depend only on $q$; $C(q)$ may change from one assertion to the next. Table~\ref{II:tab:constants} lists the constants that appear in the statements.

\begin{cadre}
\begin{theorem}\label{II:t:main}
Let $q$ be a power of an odd prime.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item \emph{(Tightness.)} For every $\varepsilon\in\,]0,1[$, there are $x,y\ge0$, depending only on $\varepsilon$ and $q$, such that
\[\liminf_{n\to\infty}\PP_D\bigl(-x\le\sM_n-m_n\le y\bigr)\ge1-\varepsilon,\]
the lower limit being taken over all integers $n$.
\item \emph{(The macroscopic window.)} There are $c(q)>0$, an integer $n_b(q)$ and a function $\ymac$ with $\ymac(n)\sim2^{-17/4}(\log_2n)^{1/4}$ as $n\to\infty$ such that, for every integer $n\ge n_b(q)$ and every $0\le y\le\ymac(n)$,
\[\PP_D\Bigl(\max_{t\in\Imac}\log\bigl\lvert L(\tfrac12+it,\chi_D)\bigr\rvert>m_n+y\Bigr)\ge c(q)\,(1+y)\,e^{-2y},\]
and this probability is at most $C(q)(1+y)e^{-2y}$ for $1\le y\le\ymac(n)$.
\item \emph{(The period.)} There are $c_\sharp(q)>0$ and an integer $n_c(q)$ such that:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em]
\item for every integer $n\ge n_c(q)$, even or odd, and every $1\le y\le\frac N{10}$, $\PP_D(\sM_n>m_n+y)\ge c_\sharp(q)\,e^{-y}$;
\item for every integer $n\ge n_c(q)$ and every $1\le y\le\frac N{100}$, $c_\sharp(q)\,e^{-y}\le\PP_D(\sM_n>m_n+y)\le C(q)\,(1+y)\,e^{-y}$;
\item $\displaystyle\lim_{y\to\infty}\frac1y\log\liminf_{n\to\infty}\PP_D(\sM_n>m_n+y)=\lim_{y\to\infty}\frac1y\log\limsup_{n\to\infty}\PP_D(\sM_n>m_n+y)=-1$.
\end{enumerate}
\item \emph{(The lower tail.)} There are $C(q)$, $x_0(q)$ and, for every $x\ge x_0(q)$, an integer $n_2(x,q)$ such that, for every integer $n\ge n_2(x,q)$, even or odd,
\[\PP_D\bigl(\sM_n\le m_n-x\bigr)\le C(q)\,e^{-x/242}.\]
\end{enumerate}
\end{theorem}
\end{cadre}

Theorem~\ref{II:t:main} is proved in \S\ref{II:ss:proofmain}. Assertion~(i) rests on the lower bound at precision $O(1)$ of \S\ref{II:sec:O1} and on the upper bound of Paper~I; (ii) is proved in \S\ref{II:sec:mac}, (iii) in \S\ref{II:sec:central} and (iv) in \S\ref{II:sec:lower}. Figure~\ref{II:f:F1} shows the ranges of $y$ and the slopes of the tails.

The mechanism of assertion~(iii) is described by a martingale of the local model of \S\ref{II:ss:fromI}, indexed by all primes. The primes are ordered by degree and, within each degree, in a fixed order $\preceq$; an element $\varnothing$ precedes every prime. For a prime $P$, let $u_P=\lvert P\rvert^{-1/2}$, $e_P=\Eloc[(1-\xi_Pu_P)^{-1}]$ and
\[\mathcal M_P=\prod_{P'\preceq P}\frac{(1-\xi_{P'}u_{P'})^{-1}}{e_{P'}},\qquad\mathcal M_\varnothing=1,\]
a normalised Euler product at $t=0$. For $k\ge0$, $\mathcal M^{(k)}$ is the value of $\mathcal M$ at the last prime of degree at most $2^k$, and $\sZ_k(\xi)$ is the central walk of~\eqref{II:e:Z}. The \emph{Cramér law} $\QQ_\infty$ is the product over $P$ of the laws of density $e^{u_Px-f_P(u_P)}$ with respect to that of $\xi_P$, with $f_P$ of \S\ref{II:ss:walk}.

\begin{cadre}
\begin{proposition}\label{II:p:mech}
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item The family $(\mathcal M_P)$ is a positive martingale of mean $1$ for the filtration generated by the $\xi_{P'}$, $P'\preceq P$; it converges almost surely to $0$.
\item For every $y\ge0$, $(1-q^{-1/2})\,e^{-y}\le\Ploc\bigl(\sup_P\log\mathcal M_P\ge y\bigr)\le e^{-y}$.
\item For every $k\ge0$, $\log\mathcal M^{(k)}-\sZ_k(\xi)=\frac12\sum_{\deg P\le2^k}u_P^2(\xi_P^2-\Eloc\xi_P^2)+R_k$, with $\lvert R_k\rvert\le2a_q$ ($a_q$ of \S\ref{II:ss:fromI}); as $k\to\infty$, the right-hand side converges almost surely and in $L^2(\Ploc)$.
\item There is a unique probability $\QQ_{\mathrm E}$ on the $\sigma$-field generated by the $\xi_P$ whose density with respect to $\Ploc$ on the $\sigma$-field generated by the $\xi_{P'}$, $P'\preceq P$, is $\mathcal M_P$, for every $P$. Under $\QQ_{\mathrm E}$ the $\xi_P$ are independent. The law $\QQ_{\mathrm E}$ is singular with respect to $\Ploc$; it is equivalent to the Cramér law $\QQ_\infty$, and different from it.
\item For $n$ odd, $L(\frac12,\chi_D)\ge0$ for every $D\in\cH_n$, and $\EE_DL(\frac12,\chi_D)>0$ for $n$ large enough. Under the probability of density $L(\frac12,\chi_D)/\EE_DL(\frac12,\chi_D)$ with respect to $\PP_D$, the finite-dimensional laws of $(\chi_D(P))_P$ converge to those of $(\xi_P)_P$ under $\QQ_{\mathrm E}$, as $n\to\infty$ through odd integers.
\end{enumerate}
\end{proposition}
\end{cadre}

Proposition~\ref{II:p:mech} is Proposition~\ref{II:p:euler}, which also gives the laws of the $\xi_P$ under $\QQ_{\mathrm E}$; assertion~(v) rests on the twisted first moment of Bui and Florea \cite[\thmw~2.4]{BF18}.

On the period, the upper bound of exact order of Paper~I removes the factor $1+y$ from the bracketing~(iii)(b).

\begin{cadre}
\begin{corollary}[Exact order on the period]\label{II:c:exact}
Let $c_\sharp(q)$ and $n_c(q)$ be those of Theorem~\ref{II:t:main}(iii), and $C_{\mathrm{ex}}(q)$ the constant of \cite[\thmw~1.3]{PI}. For every integer $n\ge n_c(q)$ and every $1\le y\le\frac N{100}$,
\[c_\sharp(q)\,e^{-y}\le\PP_D\bigl(\sM_n>m_n+y\bigr)\le C_{\mathrm{ex}}(q)\,e^{-y}.\]
\end{corollary}
\end{cadre}

\begin{proof}
The lower bound is Theorem~\ref{II:t:main}(iii)(a), as $\frac N{100}\le\frac N{10}$. The upper bound is \cite[\thmw~1.3]{PI}, which holds for every integer $n\ge2$ and every $0\le y\le\frac N{100}$; and $n_c(q)\ge3$ by~\eqref{II:e:nc}.
\end{proof}

For every real $y\ge0$, one also has \cite[\corw~1.2(ii)]{P16}
\[c_\sharp(q)\,e^{-\max\{y,1\}}\le\liminf_{n\to\infty}\PP_D\bigl(\sM_n>m_n+y\bigr)\le\limsup_{n\to\infty}\PP_D\bigl(\sM_n>m_n+y\bigr)\le C_{\mathrm{ex}}(q)\,e^{-y}.\]
The constants of this statement are those of Corollary~\ref{II:c:exact}: the lower one is the constant of \cite[\thmw~1.1]{P10bis}, which is $c_\sharp(q)$ (Theorem~\ref{II:t:period}), and the upper one is that of \cite[\thmw~1.1]{P16}, which is $C_{\mathrm{ex}}(q)$.

The maximum $\sM_n$ is attained, since $t\mapsto\lvert L(\frac12+it,\chi_D)\rvert$ is continuous and periodic. Let $s^*(D)$ be the smallest value of $s(t)$ at a point $t$ where the maximum is attained; it exists, since these points form a nonempty closed $2\fp$-periodic set \cite[\lemw~2.7(a)]{P17}. For a uniform location of the maximum over the period, the probability of $\{s^*\le\sigma\}$ would be of order $\sigma$.

\begin{cadre}
\begin{theorem}[Location of the maximum, after {\cite[\thmw~1.1(i) and \corw~1.2]{P17}}]\label{II:t:position}
Let $q$ be a power of an odd prime. The limits are taken over all integers $n$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item There are constants $c_{\mathrm{pos}}(q)>0$ and $\tau_0(q)\in\,]0,1[$, depending only on $q$, such that, for every $0<\sigma\le\tau_0(q)$,
\[\liminf_{n\to\infty}\PP_D\bigl(s^*\le\sigma\bigr)\ge c_{\mathrm{pos}}(q)\,\sigma^{1/8}\Bigl(\log\frac1\sigma\Bigr)^{-3/2}.\]
\item Let $C_{\mathrm{pos}}(q)$ and $\sigma_1(q)$ be the constants of \cite[\S2.1]{P17}, denoted there $C_\star(q)$ and $\sigma_1(q)$, which depend only on $q$. For every $0<\sigma\le\min\{\tau_0(q),\sigma_1(q)\}$,
\[c_{\mathrm{pos}}(q)\,\sigma^{1/8}\Bigl(\log\frac1\sigma\Bigr)^{-3/2}\le\liminf_{n\to\infty}\PP_D\bigl(s^*\le\sigma\bigr)\le\limsup_{n\to\infty}\PP_D\bigl(s^*\le\sigma\bigr)\le C_{\mathrm{pos}}(q)\,\sigma^{1/976}.\]
\end{enumerate}
\end{theorem}
\end{cadre}

Theorem~\ref{II:t:position} is proved in \cite{P17}, and \S\ref{II:ss:position} describes its proof. By~(i), the maximum is much more often close to the symmetry points than for a uniform location: $\sigma^{1/8}(\log\frac1\sigma)^{-3/2}$ instead of $\sigma$. The constants $c_{\mathrm{pos}}(q)$, $\tau_0(q)$, $C_{\mathrm{pos}}(q)$ and $\sigma_1(q)$ are not given numerically, and the thresholds are very small: $\tau_0(q)\le e^{-2^{17}}$ and, for $q=3$, $\log\frac1{\tau_0(3)}$ and $\log\frac1{c_{\mathrm{pos}}(3)}$ exceed $10^{29}$ \cite[\S1.1]{P17}.

The upper bound~(ii) comes from a reduction to the lower tail of the maximum over $\Imac$ \cite[\thmw~1.1(ii)]{P17}. If this tail decays faster than exponentially, that is, if
\[\limsup_{n\to\infty}\PP_D\Bigl(\max_{t\in\Imac}\log\bigl\lvert L(\tfrac12+it,\chi_D)\bigr\rvert\le m_n-x\Bigr)\le e^{-\psi(x)}\]
for every large enough $x$, with $\psi(x)/x\to\infty$ as $x\to\infty$, then, for every $\eta\in\,]0,\frac1{16}]$, there is $\sigma_\eta>0$ such that $\limsup_n\PP_D(s^*\le\sigma)\le\sigma^{1/8-\eta}$ for $0<\sigma\le\sigma_\eta$ \cite[\corw~2.4(c)]{P17}. For a Haar-distributed matrix of $\mathrm{USp}(2N)$, the location of the maximum has a bracketing of the same form, with absolute constants and the same exponents $\frac18$ and $\frac1{976}$: the lower bound is \cite[\thmw~1.3(i)]{ORD}, the upper bound \cite[\corw~1.3]{EXP}.

Theorem~\ref{II:t:main}(iii) also bounds from below the first moment of the maximum of $\lvert L\rvert$.

\begin{cadre}
\begin{corollary}[First moment of the maximum]\label{II:c:moment}
Let $c_\sharp(q)$ and $n_c(q)$ be those of Theorem~\ref{II:t:main}(iii). For every integer $n\ge\max\{n_c(q),\lceil e^{20}\rceil\}$,
\[\EE_D\max_{t\in\RR}\bigl\lvert L(\tfrac12+it,\chi_D)\bigr\rvert\ \ge\ \frac{c_\sharp(q)}{20}\,n\,(\log n)^{1/4}.\]
\end{corollary}
\end{cadre}

\begin{proof}
By Weil's theorem (\S\ref{II:ss:fromI}), the polynomial $\cL(u,\chi_D)$ has constant term $1$; hence the function $t\mapsto L(\frac12+it,\chi_D)$ is not identically zero, $\sM_n$ is a real number, and $\max_t\lvert L(\frac12+it,\chi_D)\rvert=e^{\sM_n}$. For every real random variable $Z$, $e^Z=\int_\RR e^y\,\ind_{\{y<Z\}}\,dy$, and the Fubini--Tonelli theorem, applied to a nonnegative function, gives
\[\EE e^Z=\int_\RR e^y\,\PP(Z>y)\,dy .\]
We apply it to $Z=\sM_n-m_n$. The integrand is nonnegative, and Theorem~\ref{II:t:main}(iii)(a) bounds $\PP_D(\sM_n>m_n+y)$ from below by $c_\sharp(q)e^{-y}$ for $1\le y\le\frac N{10}$, as $n\ge n_c(q)$; hence
\[\EE_De^{\sM_n}=e^{m_n}\int_\RR e^y\,\PP_D\bigl(\sM_n>m_n+y\bigr)\,dy\ge e^{m_n}\int_1^{N/10}e^y\,c_\sharp(q)\,e^{-y}\,dy=c_\sharp(q)\,n\,N^{-3/4}\Bigl(\frac N{10}-1\Bigr),\]
since $e^{m_n}=e^NN^{-3/4}=nN^{-3/4}$. As $n\ge\lceil e^{20}\rceil$, $N\ge20$, so $\frac N{10}\ge2$ and $\frac N{10}-1\ge\frac N{20}$; thus $\EE_De^{\sM_n}\ge\frac{c_\sharp(q)}{20}\,n\,N^{1/4}$.
\end{proof}

An upper bound of the same order would require bounding the same integral by $O(N)$ over $y>\frac N{100}$, which the upper bounds of Paper~I do not give: the range $\frac N{100}<y\le\frac N2$ is not covered there.

\subsection{The central-point anomaly}\label{II:ss:anomaly}

By Theorem~\ref{II:t:main}(ii) and (iii), the upper tail of the maximum over $\Imac$ is of order $(1+y)e^{-2y}$, the order expected for logarithmically correlated fields, while the upper tail of $\sM_n$ is of order $e^{-y}$, up to the factor $1+y$: at the central point, the exponent of the tail is $1$ instead of $2$.

\textbf{Heuristics.} Let $k\ge1$ and let $t$ be at distance $s(t)\approx2^{-k}/\log q$ from a symmetry point, with $1\ll k\ll J_n$. The primes of degree at most about $2^k$ do not distinguish $t$ from the symmetry point: their contribution to $\log\lvert L(\frac12+it,\chi_D)\rvert$ is close to $\sS_k(\chi_D)=\Psi_{2^k}(D;0)$, of variance about $kv$, twice the variance at a generic point. The squares term adds about $\frac12kv$ (Proposition~\ref{II:p:squares}). The primes of larger degree carry a field of variance $\frac12$ per unit of $\log$-degree, whose maximum over the points with $s(t)\approx2^{-k}/\log q$, about $n2^{-k}$ decorrelated points, is about $(N-kv)-\frac34\log(N-kv)$. Altogether,
\[\sup_{s(t)\approx2^{-k}/\log q}\log\bigl\lvert L(\tfrac12+it,\chi_D)\bigr\rvert\approx m_n+\Bigl(\sS_k(\chi_D)-\frac{kv}2\Bigr)+O_{\PP}(1).\]
The walk $k\mapsto\sS_k-\frac{kv}2$ has variance $v$ and drift $-\frac v2$ per step; the exponent $\theta$ of Cramér, root of $\frac12\theta^2-\frac12\theta=0$, is $\theta=1$, and the probability that the walk exceeds $y$ at some $k$ is of order $e^{-y}$. On $\Imac$, where $s(t)\ge\frac\fp4$, this mechanism is absent.

\textbf{The Euler martingale.} Proposition~\ref{II:p:mech} gives an exact form of this picture in the local model at $t=0$. The normalised Euler product is a positive martingale, whose supremum exceeds $e^y$ with probability between $(1-q^{-1/2})e^{-y}$ and $e^{-y}$; up to a bounded error and a divisor term, its logarithm is the central walk $\sZ_k$; it tends to $0$ almost surely, so that the tilted law $\QQ_{\mathrm E}$ is singular with respect to the local model; and $\QQ_{\mathrm E}$ is the limit of the first-moment measure. The proof of Theorem~\ref{II:t:main}(iii) does not use Proposition~\ref{II:p:mech}: it decomposes the event according to the first passage of the walk $\sZ_k$ above a level close to $y$, of probability between $\cpp e^{-\alpha}$ and $e^{-\alpha}$ (Proposition~\ref{II:p:passage}), following the method of \cite{MIN} for $\mathrm{USp}(2N)$.

\textbf{Second signature: the location of the maximum.} This paragraph is heuristic; no proof uses it. In the picture of the paragraph \enquote{Heuristics}, for the maximum to be attained at distance $\sigma\approx2^{-k}/\log q$ from a symmetry point, the walk $\sS_k-\frac{kv}2$, of mean about $-\frac{kv}2$ and variance about $kv$, must reach a level $O(1)$: it must exceed its mean by about $\frac12kv$. For a Gaussian of variance $kv$, the probability of this is of order $e^{-(kv/2)^2/(2kv)}=e^{-kv/8}$; as $e^{-kv}=2^{-k}\approx\sigma\log q$, this is the order $\sigma^{1/8}$, up to a power of $kv$, instead of the order $\sigma$ of a uniform location. The factor $(\log\frac1\sigma)^{-3/2}$ of Theorem~\ref{II:t:position}(i) is that of a late first passage of this walk below a barrier \cite[\S1.1]{P17}.

The exponent $\frac18$ and the exponent $\theta=1$ of the tail thus come from the same walk, whose drift per step, $-\frac v2$, is minus half its variance per step, $v$, as for a positive martingale of mean $1$ whose logarithm has Gaussian increments. By Proposition~\ref{II:p:mech}(iii), the central walk is, up to a bounded error and the divisor term, the logarithm of the Euler martingale. The central-point anomaly therefore has two signatures, the exact order $e^{-y}$ of the upper tail (Corollary~\ref{II:c:exact}) and the attraction of the maximum towards the symmetry points (Theorem~\ref{II:t:position}): it is a new phenomenon, and its mechanism is identified, the Euler martingale. Both signatures are proved for the unitary symplectic matrix \cite{ORD,EXP} and over $\FF_q[t]$; the first one is also proved, under the generalized Riemann hypothesis, for the characters $\chi_{8d}$ (\S\ref{II:ss:Q}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\begin{axis}[width=12.5cm,height=6.2cm,xmin=0,xmax=7.4,ymin=-14.5,ymax=1.2,
  xlabel={$y$},ylabel={$\log\PP_D$},xtick={0,1,3.5},xticklabels={$0$,$1$,$\ymac(n)$},
  x label style={at={(axis description cs:1.0,0)},anchor=west},
  ytick=\empty,axis lines=left,clip=false,
  tick label style={font=\footnotesize},label style={font=\normalsize}]
\addplot[figbleu,very thick,domain=1:7,samples=60]{0.5+ln(1+x)-x}
  node[pos=0.12,sloped,above,font=\footnotesize]{$C(q)(1+y)e^{-y}$};
\addplot[figbleu!60!black,thick,domain=0:7,samples=2]{0.3-x}
  node[pos=0.88,sloped,above,font=\footnotesize]{$C_{\mathrm{ex}}(q)e^{-y}$};
\addplot[figvert!80!black,very thick,domain=1:7,samples=2]{-1.5-x}
  node[pos=0.72,sloped,above,font=\footnotesize]{$c_\sharp(q)e^{-y}$};
\addplot[figbleu,very thick,densely dashed,domain=1:7,samples=60]{0.5+ln(1+x)-2*x}
  node[pos=0.78,sloped,below,font=\footnotesize]{$C(q)(1+y)e^{-2y}$};
\addplot[figvert!80!black,very thick,densely dashed,domain=0:3.5,samples=40]{-1.5+ln(1+x)-2*x}
  node[pos=0.42,sloped,below,font=\footnotesize]{$c(q)(1+y)e^{-2y}$};
\addplot[figvert!80!black,thick,densely dotted,domain=3.5:7,samples=40]{-1.5+ln(1+x)-2*x};
\draw[black!50,densely dashed] (axis cs:3.5,-14.5) -- (axis cs:3.5,1.2);
\node[anchor=west,font=\footnotesize,align=left] at (axis cs:7.05,-5.0) {the period:\\ slope $-1$};
\node[anchor=west,font=\footnotesize,align=left] at (axis cs:7.05,-12.3) {$\Imac$:\\ slope $-2$};
\node at (axis description cs:0.5,-0.2) {(a)};
\end{axis}
\end{tikzpicture}

\medskip
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\foreach \yy/\lab in {3.0/{the period, upper bound},2.25/{the period, lower bound},1.5/{$\Imac$, upper bound},0.75/{$\Imac$, lower bound},0/{lower tail, in $x$}}
  {\node[anchor=east] at (4.2,\yy) {\lab};}
\draw[-{Latex[length=2mm]},black!60] (4.4,3.65) -- (15.6,3.65) node[right] {$y$};
\draw[densely dotted,black!55] (4.4,3.5) -- (4.4,0.5) (5.1,3.5) -- (5.1,0.5);
\fill[figbleuclair!45] (4.4,2.8) rectangle (11.0,3.2);
\draw[black!70] (4.4,2.8) rectangle (11.0,3.2);
\node at (7.7,3.0) {\cite[\thmw~1.3]{PI}: $C_{\mathrm{ex}}(q)\,e^{-y}$};
\fill[figvert!25] (5.1,2.05) rectangle (14.2,2.45);
\draw[black!70] (5.1,2.05) rectangle (14.2,2.45);
\node at (9.65,2.25) {(iii): $c_\sharp(q)\,e^{-y}$, $n\ge n_c(q)$};
\fill[figbleuclair!45] (5.1,1.3) rectangle (15.4,1.7);
\draw[black!70] (15.4,1.3) -- (5.1,1.3) -- (5.1,1.7) -- (15.4,1.7);
\draw[-{Latex[length=1.6mm]},black!70] (15.4,1.5) -- (15.85,1.5);
\node at (10.25,1.5) {\cite[\thmw~1.1(c)]{PI}: $C(q)(1+y)e^{-2y}$};
\fill[figvert!25] (4.4,0.55) rectangle (7.2,0.95);
\draw[black!70] (4.4,0.55) rectangle (7.2,0.95);
\node[anchor=west] at (7.4,0.75) {(ii): $c(q)(1+y)e^{-2y}$, $n\ge n_b(q)$};
\fill[figvert!25] (6.4,-0.2) rectangle (15.4,0.2);
\draw[black!70] (15.4,-0.2) -- (6.4,-0.2) -- (6.4,0.2) -- (15.4,0.2);
\draw[-{Latex[length=1.6mm]},black!70] (15.4,0) -- (15.85,0);
\node at (10.9,0) {(iv): $\PP_D(\sM_n\le m_n-x)\le C(q)\,e^{-x/242}$, $n\ge n_2(x,q)$};
\node[anchor=north,font=\footnotesize] at (6.4,-0.25) {$x_0(q)$};
\foreach \xx/\lab in {4.4/{$0$},5.1/{$1$},7.2/{$\ymac(n)$},11.0/{$\frac N{100}$},14.2/{$\frac N{10}$}}
  {\draw[black!60] (\xx,3.58) -- (\xx,3.72); \node[anchor=south,inner sep=1.5pt] at (\xx,3.72) {\lab};}
\node at (9.9,-1.0) {(b)};
\end{tikzpicture}
\caption{(a) The logarithm of the probability that the maximum exceeds $m_n+y$, schematically (constants arbitrary): over the whole period (solid lines) and over $\Imac$ (dashed lines); upper bounds of Paper~I in blue, among them the upper bound of exact order $C_{\mathrm{ex}}(q)e^{-y}$ of \cite[\thmw~1.3]{PI} (thin line), lower bounds of Theorem~\ref{II:t:main} in green. On $\Imac$, the lower bound holds for $y\le\ymac(n)\asymp(\log n)^{1/4}$ (dotted beyond). (b) The ranges, to a schematic scale ($N=\log n$): on the period, the lower bound~(iii) holds for $1\le y\le\frac N{10}$ and the upper bound of \cite[\thmw~1.3]{PI}, without the factor $1+y$, for $0\le y\le\frac N{100}$; on $\Imac$, the upper bound holds for every $y\ge1$ and the lower bound~(ii) for $0\le y\le\ymac(n)$. The last bar is in the variable $x$ of the lower tail~(iv).}\label{II:f:F1}
\end{figure}

\subsection{Context}\label{II:ss:context}

Fyodorov, Hiary and Keating \cite{FHK12,FK14} conjectured that, for $\tau$ uniform in $[T,2T]$,
\[\max_{\lvert h\rvert\le1}\log\bigl\lvert\zeta(\tfrac12+i\tau+ih)\bigr\rvert=\log\log T-\tfrac34\log\log\log T+O_\PP(1),\]
with an upper tail of order $y\,e^{-2y}$ at level $y$, as for logarithmically correlated fields. The leading order was proved by Najnudel \cite{Naj18} under the Riemann hypothesis, and unconditionally by Arguin, Belius, Bourgade, Radziwiłł and Soundararajan \cite{ABBRS19}; Harper \cite{Har19} proved the upper bound with the second-order term. Arguin, Bourgade and Radziwiłł proved the upper bound $C\,y\,e^{-2y}$ \cite[\thmw~1]{ABR1}, then the lower bound that gives the tightness \cite[\thmw~1]{ABR2}, with the lower bound $c\,y\,e^{-2y}e^{-y^2/\log\log T}$ for the upper tail \cite[\thmw~2]{ABR2}.

For fixed $q$ and $n\to\infty$, the $L(s,\chi_D)$, $D\in\cH_n$, are, up to the factor $1-q^{-s}$ when $n$ is even, the $L$-functions of the hyperelliptic curves defined by the polynomials $D$; the family has symplectic symmetry \cite{KS99}. Its moments at the central point were studied by Andrade and Keating \cite{AK12} and Florea \cite{F17}, twisted moments by Bui and Florea \cite{BF18}, shifted moments by Gao and Zhao \cite{GZs}, traces of Frobenius by Rudnick \cite{Rud10}, and linear combinations of $\log\lvert L(\frac12+it_j,\chi_D)\rvert$ at shifted points by Çiçek, Darbar and Lumley \cite{CDL25}. In \cite[\S1.3.3]{CDL25}, these authors propose, as a formulation of the conjecture of Fyodorov, Hiary and Keating for the maximum over the period, the asymptotics $\sqrt{2/\beta}\,(\log n-\frac34\log\log n+o(1))$, with $\beta=4$ for this family. This form does not hold for this family: by Theorem~\ref{II:t:main}(i), $\sM_n-m_n$ is tight.

For the characteristic polynomial of a Haar-distributed matrix of $\mathrm{USp}(2N)$, the tightness of the maximum is proved in \cite{USp}, the lower bound of order $e^{-y}$ for the upper tail in \cite{MIN}, its exact order and the location of the maximum in \cite{ORD}, and the exponential lower tail in \cite{EXP}, which also gives the upper bound $C'\sigma^{1/976}$ for the location \cite[\corw~1.3]{EXP}.

The following table places these results and those of the present paper; each cell gives the form of the result and its source.

\begin{center}\footnotesize
\setlength{\extrarowheight}{2.5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.4cm}>{\raggedright\arraybackslash}p{3.9cm}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{3.8cm}@{}}
\toprule
& matrix of $\mathrm{USp}(2N)$ & $\chi_D$ over $\FF_q[t]$ & $\chi_{8d}$ on $[-1,1]$, under \textup{(GRH$_X$)} (\S\ref{II:ss:Q})\\
\midrule
tightness & \cite{USp} & Theorem~\ref{II:t:main}(i), with Paper~I & \cite[\thmw~B(i)]{P12}\\
upper tail, exact order & $e^{-y}$: \cite{MIN}, \cite{ORD} & $e^{-y}$: \cite[\thmw~1.3]{PI} and Corollary~\ref{II:c:exact} & $e^{-y}$: \cite[\thmw~1.1]{P18}\\
lower tail & $e^{-x/242}$: \cite{EXP} & $e^{-x/242}$: Theorem~\ref{II:t:main}(iv) & $e^{-x/242}$: \cite[\thmw~1.6]{EXP}\\
location of the maximum & $\sigma^{1/8}(\log\frac1\sigma)^{-3/2}$ and $\sigma^{1/976}$: \cite[\thmw~1.3(i)]{ORD}, \cite[\corw~1.3]{EXP} & $\sigma^{1/8}(\log\frac1\sigma)^{-3/2}$ and $\sigma^{1/976}$: Theorem~\ref{II:t:position} & not treated\\
\bottomrule
\end{tabular}
\end{center}

\textbf{What was known.} For the characteristic polynomial of a Haar-distributed unitary matrix, Arguin, Belius and Bourgade obtained the leading order of the maximum \cite{ABB17}, Paquette and Zeitouni the second order \cite{PZe18}, Chhaibi, Madaule and Najnudel tightness for the circular $\beta$ ensembles \cite{CMN18}, and Paquette and Zeitouni convergence in law \cite{PZe25}.

For orthogonal and symplectic matrices, Forkel and Keating prove that small powers of the characteristic polynomial, suitably normalised, converge to a Gaussian multiplicative chaos, first away from neighbourhoods of the points $\pm1$, then on the whole circle \cite{FK21}. Claeys, Forkel and Keating give the asymptotics of the moments of moments of these characteristic polynomials, whose phase transitions depend on the symmetry group \cite{CFK23}. Bailey and Keating survey the work on maxima of log-correlated fields \cite{BK22}.

Rhodes and Vargas give the tail expansion of the mass of the Gaussian multiplicative chaos of the Gaussian free field on the unit disc: to first order, an explicit constant times an inverse power \cite{RV19}. Atherfold, Gerspach and Hamdan determine the order of magnitude of the moments of order $2q$, $0\le q\le1$, of the normalised sums of the extended Rademacher random multiplicative function, whose values at the primes are independent signs, with a transition at $q=\frac12$; they compare these sums with integrals of random Euler products \cite{AGH26}. Keating and Snaith compute the moments of the characteristic polynomial of the orthogonal and symplectic groups at the point $1$, and derive from them conjectures for the moments of families of $L$-functions at the central point \cite{KeS00}.

Table~\ref{II:tab:ABR} compares the results of \cite{ABR1,ABR2} with Theorem~\ref{II:t:main}, Corollary~\ref{II:c:exact} and Theorem~\ref{II:t:position}.

\begin{table}[htbp]
\centering\footnotesize
\setlength{\extrarowheight}{2.5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.1cm}>{\raggedright\arraybackslash}p{5.4cm}>{\raggedright\arraybackslash}p{6.2cm}@{}}
\toprule
& \cite{ABR1,ABR2} ($\zeta$) & Theorems~\ref{II:t:main} and~\ref{II:t:position}, Corollary~\ref{II:c:exact} ($\chi_D$, $\FF_q[t]$)\\
\midrule
random variable & height $\tau\in[T,2T]$ & polynomial $D\in\cH_n$\\
set of $t$ & interval of length $2$, no symmetry point & whole period; symmetry points $\fp\ZZ$\\
centring & $\log\log T-\frac34\log\log\log T$ & $m_n=\log n-\frac34\log\log n$\\
tightness & \cite{ABR1}, \cite{ABR2} & (i), with Paper~I\\
lower bound of the upper tail, window without symmetry point & $c\,y\,e^{-2y}e^{-y^2/\log\log T}$, $10\le y\le C\frac{\log\log T}{\log\log\log T}$ & $c(q)(1+y)e^{-2y}$ on $\Imac$, $0\le y\le\ymac(n)\asymp(\log n)^{1/4}$\\
upper tail on the period & --- & $c_\sharp(q)e^{-y}\le\PP_D(\sM_n>m_n+y)\le C_{\mathrm{ex}}(q)e^{-y}$, $1\le y\le\frac N{100}$ (Corollary~\ref{II:c:exact})\\
location of the maximum & --- & limits in $n$ of $\PP_D(s^*\le\sigma)$ between $c_{\mathrm{pos}}(q)\sigma^{1/8}(\log\frac1\sigma)^{-3/2}$ and $C_{\mathrm{pos}}(q)\sigma^{1/976}$ (Theorem~\ref{II:t:position})\\
lower tail at level $x$ & $c^{-1}x^{-c}$, $0\le x\le(\log\log T)^{1/10}$ & $C(q)e^{-x/242}$, $x\ge x_0(q)$, $n\ge n_2(x,q)$\\
hypothesis & none & none (Weil)\\
\bottomrule
\end{tabular}
\caption{The results of \cite[\thmw s~1 and~2]{ABR2}, with the upper bound of \cite{ABR1}, Theorems~\ref{II:t:main} and~\ref{II:t:position}, and Corollary~\ref{II:c:exact}.}\label{II:tab:ABR}
\end{table}

\textbf{Limits.} The lower bound~(ii) holds for $y\le\ymac(n)\asymp(\log n)^{1/4}$, and the lower bound~(iii) for $y\le\frac N{10}$. The bracketing~(iii)(b) carries the factor $1+y$, which Corollary~\ref{II:c:exact} removes. The lower tail~(iv) holds for $n\ge n_2(x,q)$, a threshold that depends on $x$. The constants depend on $q$ and are not explicit. Assertion~(v) of Proposition~\ref{II:p:mech} concerns odd $n$. For the location of the maximum, the proved upper bound is in $\sigma^{1/976}$; by the method of \cite{P17}, the exponent $\frac18$ in the upper bound would require a lower tail of the maximum over $\Imac$ that decays faster than exponentially, which is not established, and would give $\sigma^{1/8-\eta}$ \cite[\corw~2.4(c)]{P17}. The lower bound and the main term of the upper bound of \cite[\thmw~1.1(ii)]{P17} differ by the power of the logarithm, $-\frac32$ against $-\frac12$, and by the factor $e^{x/2}$, where $x$ is the level of the lower tail over $\Imac$. The constants of the location are not given numerically. Over $\QQ$, the statements of Proposition~\ref{II:p:Q} are under the generalized Riemann hypothesis, and the location of the maximum is not treated there.

\subsection{Method and plan}\label{II:ss:plan}

The lower bounds rest on the Fejér inequality: since the zeros of $\cL(u,\chi_D)$ lie on the circle $\lvert u\rvert=q^{-1/2}$ (Weil), a Fejér mean of $\log\lvert L\rvert$ is a sum over primes, bounded above by $\sM_n$ (Theorem~\ref{II:t:fejer}); near a symmetry point, its squares term adds $\frac12\log\frac1{2t\log q}$ (Proposition~\ref{II:p:squares}). The lower bound at precision $O(1)$ follows \cite{P09}, by a second-moment method: the good points of a grid are those whose path of block sums stays in a tube; they are counted with a positive polynomial weight, whose moments are computed in a local model by a transfer lemma, and a weighted Paley--Zygmund inequality turns two moments into a probability (\S\ref{II:sec:O1}). On $\Imac$, the tube is raised by $y$ (\S\ref{II:sec:mac}, after \cite[\S\S6--8]{P10}). At the central point, the event is decomposed according to the first passage of the central walk; the field of the high primes is read in a dyadic window, with thresholds that do not depend on the window (\S\ref{II:sec:central}, after \cite{P10bis}). The lower tail follows \cite{EXP}: finer windows, a longer margin and a Fejér defect of order $2r$ make the threshold logarithmic in the error level (\S\ref{II:sec:lower}). The location of the maximum (Theorem~\ref{II:t:position}) is proved in \cite{P17}: the lower bound couples the local model, degree by degree, with a Gaussian model by Tusnády's inequality and follows the method of \cite{ORD}; the upper bound reduces to the lower tail of the maximum over $\Imac$ (\S\ref{II:ss:position}).

\textbf{Plan.} Figure~\ref{II:f:FA} represents the proof. Section~\ref{II:sec:setting} recalls the setting of Paper~I and introduces the grid, the dyadic windows and the central walk; \S\ref{II:sec:tools} gives the deterministic tools. Section~\ref{II:sec:O1} proves the lower bound at precision $O(1)$ and states the forms of its statements used later (the families F0 to F3, \S\ref{II:ss:families}). Section~\ref{II:sec:mac} treats the macroscopic window, \S\ref{II:sec:central} the central point and Proposition~\ref{II:p:mech}, with, in \S\ref{II:ss:position}, the description of the proof of Theorem~\ref{II:t:position} given in \cite{P17}, and \S\ref{II:sec:lower} the lower tail. Section~\ref{II:sec:proof} proves Theorem~\ref{II:t:main} and gives a numerical illustration. Corollaries~\ref{II:c:exact} and~\ref{II:c:moment} are proved in \S\ref{II:ss:results}, and \S\ref{II:ss:Q} presents the conditional analogue over $\QQ$, under the generalized Riemann hypothesis.

\afterpage{%
\begin{landscape}
\begin{figure}[p]
\figurelettree
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,
  bx/.style={draw=black!70,rounded corners=2pt,fill=figbleuclair!25,align=flush center,
             text width=7.72cm,minimum height=0.95cm,inner sep=2.2pt},
  lg/.style={bx,fill=black!6,text width=24.0cm,minimum height=0.86cm},
  lgm/.style={bx,fill=black!6,text width=15.9cm,minimum height=0.86cm},
  ext/.style={bx,fill=white,draw=black!70,densely dashed},
  th/.style={bx,fill=figbleu!22,draw=figbleu,line width=0.8pt,text width=24.0cm,
             minimum height=0.9cm},
  tete/.style={font=\footnotesize\scshape,align=flush center,text width=7.6cm,inner sep=0pt},
  fl/.style={-{Latex[length=1.8mm]},black!75,line width=0.5pt}]
\node[lg] (cad) at (12.3,0) {%
  \S\ref{II:sec:setting} Setting and transfer of Paper~I (Lemma~\ref{II:l:transfer}); dyadic windows $W_j$; central walk $\sZ_k$ (\S\ref{II:ss:walk})\\
  local model $\xi_P$; transfer error $O\bigl(\sw\,q^{-(n-\sw)/2}\nrm{\sP}\bigr)$ for $\deg\sP\le\sw<n$};
\node[lgm] (s3) at (16.39,-1.3) {%
  \S\ref{II:sec:tools} Fejér inequality, no zeros (Thm~\ref{II:t:fejer}); squares term (Prop.~\ref{II:p:squares}); localised Fejér (Cor.~\ref{II:c:fejerloc})\\
  $\sM_n\ge\Phi^{(1)}_M(t)+\frac12\log\frac1{2t\log q}-O(1)-\frac12\sum_{P\mid D}\lvert P\rvert^{-1}$};
\node[tete] at (4.12,-2.4) {The central point (\S\ref{II:sec:central})};
\node[tete] at (12.30,-2.4) {Precision $O(1)$ (\S\ref{II:sec:O1})};
\node[tete] at (20.48,-2.4) {The macroscopic window (\S\ref{II:sec:mac})};
\node[bx] (a6) at (4.12,-3.45) {%
  \S\ref{II:ss:passage} Central walk at $t=0$; first passage (Prop.~\ref{II:p:passage})\\
  $\to\cpp\,e^{-\alpha}\le\Ploc(\tau_\alpha\le k_\star)\le e^{-\alpha}$};
\node[bx] (b6) at (4.12,-5.35) {%
  \S\S\ref{II:ss:coarse}--\ref{II:ss:fine} Weights $\mathfrak w_k$; \S\ref{II:sec:O1} in the window $W_{k+3}$\\
  $\to$ weighted PZ, uniform in $k$ (Prop.~\ref{II:p:PZ6})};
\node[bx] (c6) at (4.12,-7.25) {%
  \S\ref{II:ss:inclusion} Inclusion: coarse, squares, fine (Lem.~\ref{II:l:inclusion})\\
  $\to c_\sharp(q)\,e^{-y}$ for $1\le y\le\frac N{10}$ (Thm~\ref{II:t:period})};
\node[bx] (a4) at (12.30,-3.45) {%
  \S\S\ref{II:ss:tube}--\ref{II:ss:weight} Positive weight; weighted PZ (Prop.~\ref{II:p:PZ})\\
  $\to$ transferable lower bound, error $q^{-n/3}$ (Lem.~\ref{II:l:transZ})};
\node[bx] (b4) at (12.30,-5.35) {%
  \S\S\ref{II:ss:local}--\ref{II:ss:thmA} Local laws, Fejér defect, weight moments\\
  $\to\PP_D(\sM_n\le m_n-\xinf(\varepsilon,q))\le\varepsilon$ (Thm~\ref{II:t:O1})};
\node[ext] (s7) at (12.30,-7.25) {%
  \S\ref{II:sec:lower} Finenesses $\lceil\lambda\sd_j^{\,4}\rceil$, margin $\delta^\lambda_\star$, defect of order $2r$\\
  $\to\PP_D(\sM_n\le m_n-x)\le C(q)\,e^{-x/242}$ (Thm~\ref{II:t:lower})};
\node[bx] (m5) at (20.48,-5.35) {%
  \S\ref{II:sec:mac} Localised Fejér; raised tubes (Thm~\ref{II:t:red})\\
  $\to c(q)(1+y)e^{-2y}$ on $\Imac$, $y\le\ymac(n)$ (Thm~\ref{II:t:mac})};
\node[bx,fill=white] (p1) at (20.48,-7.25) {%
  Paper~I \cite{PI}: Theorems~1.1, 1.3 and Corollary~1.2\\
  $C(q)(1+y)e^{-y}$, $C_{\mathrm{ex}}(q)e^{-y}$ (period); $C(q)(1+y)e^{-2y}$ ($\Imac$)};
\node[th] (th) at (12.3,-9.1) {%
  Theorem~\ref{II:t:main} (\S\ref{II:ss:proofmain}): tightness; lower bounds on $\Imac$ and on the period; exponent $1$; lower tail\\
  Proposition~\ref{II:p:mech} (= \ref{II:p:euler}): the Euler martingale; its tilt is the limit of the first-moment measure\\
  Corollary~\ref{II:c:exact} (with Paper~I); Theorem~\ref{II:t:position} (\S\ref{II:ss:position}, after \cite{P17}); Corollary~\ref{II:c:moment} (first moment)};
\draw[fl] (cad.south-|s3.north) -- (s3.north);
\draw[fl] (0.82,0|-cad.south) -- (0.82,0|-a6.north);
\draw[fl] (9.0,0|-s3.south) -- (9.0,0|-a4.north);
\draw[fl] (17.18,0|-s3.south) -- (17.18,0|-m5.north);
\draw[fl] (s3.west) -- (8.21,0|-s3.west) -- (8.21,0|-c6.east) -- (c6.east);
\draw[fl] (a4) -- (b4);
\draw[fl] (a6) -- (b6);
\draw[fl] (b6) -- (c6);
\draw[fl] (b4.east) -- (m5.west);
\draw[fl] (b4.west) -- (b6.east);
\draw[fl] (b4) -- (s7);
\draw[fl] ([yshift=-0.3cm]b4.east) -| (16.28,0|-th.north);
\draw[fl] ([yshift=-0.3cm]m5.west) -| (16.50,0|-th.north);
\draw[fl] (c6.south) -- (c6.south|-th.north);
\draw[fl] (s7.south) -- (s7.south|-th.north);
\draw[fl] (p1.south) -- (p1.south|-th.north);
\end{tikzpicture}
\caption{Plan of the proof. Each box gives the method (first line) and what it yields (second line), with the sections and statements concerned (Prop.: Proposition, Thm: Theorem, Lem.: Lemma, Cor.: Corollary); an arrow $A\to B$ means that $B$ uses $A$. The box of \S\ref{II:sec:lower} has a dashed frame: it reads the statements of \S\S\ref{II:ss:tube}--\ref{II:ss:thmA} in family F3; the white box is Paper~I. In \S\ref{II:sec:tools}, $x=2t\log q\in\,]0,1]$ and $Mx\ge4\pi(\lvert\log\frac{3x}2\rvert+\log2)$. In \S\S\ref{II:ss:local}--\ref{II:ss:thmA}, $n\ge n_{\mathrm{inf}}(\varepsilon,q)$. In \S\ref{II:sec:mac}, $n\ge n_b(q)$ and $\ymac(n)\sim2^{-17/4}(\log_2n)^{1/4}$. In \S\ref{II:ss:passage}, $\alpha>0$, $2^{k_\star}\le n$ and $\sv_{k_\star}\ge4\alpha+9$. In \S\ref{II:ss:inclusion}, $n\ge n_c(q)$. In \S\ref{II:sec:lower}, $\delta^\lambda_\star$ is the margin of Definition~\ref{II:d:param7}, $x\ge x_0(q)$ and $n\ge n_2(x,q)$. PZ: Paley--Zygmund. The exponent $1$ combines \S\ref{II:ss:inclusion} and Paper~I; the tightness combines \S\S\ref{II:ss:local}--\ref{II:ss:thmA} and Paper~I. The third line of the bottom box gives the other statements of \S\ref{II:ss:results}: Corollary~\ref{II:c:exact} uses \cite[\thmw~1.3]{PI}, Theorem~\ref{II:t:position} is proved in \cite{P17}, and Corollary~\ref{II:c:moment} uses Theorem~\ref{II:t:main}(iii).}\label{II:f:FA}
\end{figure}
\end{landscape}}
\subsection{A conditional analogue over \texorpdfstring{$\QQ$}{Q}}\label{II:ss:Q}

This subsection gathers statements of \cite{P12}, \cite{EXP} and \cite{P18}, proved under the generalized Riemann hypothesis. They are not main results of the present paper, whose statements concern $\FF_q[t]$ and are proved without any hypothesis: they are conditional analogues, over $\QQ$, of Theorem~\ref{II:t:main}(i) and~(iv) and of Corollary~\ref{II:c:exact}.

\textbf{Family and hypotheses.} Let $X\ge X_0=\exp(e^{10})$ be a real number, let $d$ be uniform among the odd squarefree integers of $]X,2X]$, with probability $\PP_d$, and let $\chi_{8d}(n)=(\frac{8d}n)$ be the Kronecker symbol. Put \cite[(1.1)--(1.3)]{P12}
\[\sM^{\mathrm B}(d)=\max_{t\in[-1,1]}\log\bigl\lvert L(\tfrac12+it,\chi_{8d})\bigr\rvert,\qquad m_X=\log\log X-\tfrac34\log\log\log X,\]
and, for $y\in\RR$, $p_X(y)=\PP_d(\sM^{\mathrm B}(d)>m_X+y)$. The function $t\mapsto\lvert L(\frac12+it,\chi_{8d})\rvert$ is even: on $[-1,1]$, the point $t=0$ plays the role of a symmetry point. We say that \textup{(GRH$_X$)} holds if, for every $d$ in the family, the zeros of $L(s,\chi_{8d})$ in the strip $0<\mathrm{Re}\,s<1$ have real part $\frac12$; \textup{(GRH$_{\mathrm{Dir}}$)} is the generalized Riemann hypothesis for Dirichlet $L$-functions \cite[\S1.1]{P12}.

\begin{cadre}
\begin{proposition}[Conditional analogue over $\QQ$]\label{II:p:Q}
Let $C^{\QQ}_{\mathrm{ex}}$ and $c^{\QQ}_\sharp>0$ be the absolute constants denoted $C$ and $c$ in \cite[(1.2)]{P18}, and $X_1\ge X_0$ the absolute integer of \cite[(15.3)]{P18}.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item \emph{(Tightness, \cite[\thmw~B(i)]{P12}.)} For every $\varepsilon\in\,]0,1[$, there are real numbers $x_\varepsilon\ge0$, $y_\varepsilon\ge0$ and $X_\varepsilon\ge X_0$, depending only on $\varepsilon$, such that, for every real $X\ge X_\varepsilon$ for which \textup{(GRH$_X$)} holds,
\[\PP_d\bigl(-x_\varepsilon\le\sM^{\mathrm B}(d)-m_X\le y_\varepsilon\bigr)\ge1-\varepsilon .\]
\item \emph{(Exact order, \cite[\thmw~1.1]{P18}.)} Let $X\ge X_0$ be a real number for which \textup{(GRH$_X$)} holds. For every real $y$ with $0\le y\le\frac1{100}\log\log X$, $p_X(y)\le C^{\QQ}_{\mathrm{ex}}\,e^{-y}$. If $X\ge X_1$, then, for every real $y$ with $0\le y\le\frac1{10}\log\log X$, $p_X(y)\ge c^{\QQ}_\sharp\,e^{-\max\{y,1\}}$.
\item \emph{(Limits in $X$ and recentring, \cite[\corw~1.2(ii), (iii) and~(iv)]{P18}.)} If \textup{(GRH$_X$)} holds for every large enough $X$, then, for every real $y\ge0$,
\[c^{\QQ}_\sharp\,e^{-\max\{y,1\}}\le\liminf_{X\to\infty}p_X(y)\le\limsup_{X\to\infty}p_X(y)\le C^{\QQ}_{\mathrm{ex}}\,e^{-y},\]
and $\lim_{y\to\infty}\frac1y\log\liminf_{X\to\infty}p_X(y)=\lim_{y\to\infty}\frac1y\log\limsup_{X\to\infty}p_X(y)=-1$; these assertions still hold when $p_X(y)$ is replaced by $\PP_d(\sM^{\mathrm B}(d)>m_{8d}+y)$, where $m_{8d}=\log\log(8d)-\frac34\log\log\log(8d)$ is the centring at the conductor $8d$.
\item \emph{(Lower tail, \cite[\thmw~1.6]{EXP}.)} There are absolute constants $C_{\QQ}$, $x_{\QQ}$ and, for every $x\ge x_{\QQ}$, a real number $X_2(x)\ge X_0$ such that, for every $X\ge X_2(x)$ for which \textup{(GRH$_X$)} holds,
\[\PP_d\bigl(\sM^{\mathrm B}(d)\le m_X-x\bigr)\le C_{\QQ}\,e^{-x/242}.\]
\item \emph{(Under \textup{(GRH$_{\mathrm{Dir}}$)}, \cite[\corw~1.3]{P18} and \cite[\corw~1.7]{EXP}.)} If \textup{(GRH$_{\mathrm{Dir}}$)} holds, assertions~(ii) and~(iv) hold for every $X$ at least equal to the threshold given in each of them, without the condition \enquote{for which \textup{(GRH$_X$)} holds}, and those of~(iii) hold without any hypothesis.
\end{enumerate}
\end{proposition}
\end{cadre}

The proofs of \cite{P18} transpose to $\QQ$ those of \cite{P16} for the upper bound and of \cite{P10bis} for the lower bound. Under these hypotheses, the upper tail of the maximum over $[-1,1]$ is of exact order $e^{-y}$, as over the period of $\FF_q[t]$, while over $[1,2]$, far from $t=0$, it is at most of order $(1+y)e^{-2y}$ \cite[\thmw~A(i)]{P12}. The statements of Proposition~\ref{II:p:Q} are under the generalized Riemann hypothesis, and the location of the maximum is not treated over $\QQ$.


\section{Setting (from Paper I); dyadic windows; the central walk}\label{II:sec:setting}

This section fixes the setting. Subsection~\ref{II:ss:fromI} recalls the objects of Paper~I \cite{PI} used here; \S\ref{II:ss:trig} bounds the trigonometric sums carried by the blocks; \S\S\ref{II:ss:grid}--\ref{II:ss:windows} introduce the grid of \cite{P09} and the dyadic windows of \cite{P10}; \S\ref{II:ss:profiles} states the profiles of \cite{P06} under a tilted law; \S\ref{II:ss:walk} defines the central walk of \cite{P10bis}; \S\ref{II:ss:sign} gives polynomials approximating the sign function.

\subsection{From Paper I}\label{II:ss:fromI}

Throughout, $q$ is a power of an odd prime and $n\ge2$ is an integer. We use the notation of \cite[\S2]{PI}: a \emph{prime} is a monic irreducible polynomial $P$ of $\FF_q[t]$, $\lvert P\rvert=q^{\deg P}$, $N_q(d)$ is the number of primes of degree $d$, $\cH_m$ is the set of monic squarefree polynomials of degree $m$, $D$ is uniform in $\cH_n$, with probability $\PP_D$ and expectation $\EE_D$, $\chi_D$ is the quadratic character attached to $D$, extended multiplicatively to monic polynomials, and $L(s,\chi_D)=\cL(q^{-s},\chi_D)$, where $\cL(\cdot,\chi_D)$ is a polynomial of degree at most $n-1$ with real coefficients \cite[\lemw~2.1, \S2.1]{PI}. We put
\begin{equation}\label{II:e:basic}
v=\log2,\quad\fp=\frac\pi{\log q},\quad N=\log n,\quad J_n=\lfloor\log_2n\rfloor,\quad m_n=N-\tfrac34\log N,\quad n'=n-1-\ind_{2\mid n},
\end{equation}
and $\sM_n(D)=\max_{t\in\RR}\log\lvert L(\frac12+it,\chi_D)\rvert$. By Weil's theorem \cite[\thmw~2.2]{PI}, $\cL(u,\chi_D)=(1-u)^{\ind_{2\mid n}}\prod_{j\le n'}(1-\alpha_ju)$ with $\lvert\alpha_j\rvert=\sqrt q$. The function $t\mapsto\log\lvert L(\frac12+it,\chi_D)\rvert$ is even and $2\fp$-periodic, hence symmetric about every point of $\fp\ZZ$, the \emph{symmetry points}; $s(t)=\dist(t,\fp\ZZ)$, and $\Imac=[\frac14\fp,\frac34\fp]$ is the macroscopic window. By \cite[(2.2)]{PI}, for $d\ge1$ and $m\ge2$,
\begin{equation}\label{II:e:Nq}
N_q(d)\le\frac{q^d}d,\qquad\Bigl\lvert N_q(d)\,q^{-d}-\frac1d\Bigr\rvert\le\frac{2q^{-d/2}}d,\qquad\lvert\cH_m\rvert=q^m-q^{m-1}\ge\tfrac23q^m,
\end{equation}
and $a_q=\sum_{d\ge1}q^{-d/2}/d=-\log(1-q^{-1/2})\le a_3<0.862$. Constants written $C(q)$, $c(q)$, $n_0(q)$ depend only on $q$ and on the parameters indicated.

\textbf{Local model, polynomials, transfer.} The local model is the family $(\xi_P)_P$ of independent random variables of \cite[\defw~2.5]{PI}, with $\Ploc(\xi_P=0)=\frac1{\lvert P\rvert+1}$ and $\Ploc(\xi_P=\pm1)=\frac{\lvert P\rvert}{2(\lvert P\rvert+1)}$; thus $\Eloc\xi_P=0$, $\Eloc\xi_P^2=\frac{\lvert P\rvert}{\lvert P\rvert+1}$ and $\Eloc e^{x\xi_P}\le\cosh x\le e^{x^2/2}$. The algebra $\fX$ of real polynomials in indeterminates $x_P$, the monomials $x^f$ ($f$ monic), the degree, the mass $\nrm\cdot$ and the values $\sP(\chi_D)$, $\sP(\xi)$ are those of \cite[\defw~2.6]{PI}; they obey the rules \cite[(2.3)]{PI}
\begin{equation}\label{II:e:rules}
\deg(\sP\sP')\le\deg\sP+\deg\sP',\qquad\nrm{\sP\sP'}\le\nrm\sP\,\nrm{\sP'},\qquad\nrm{\sP+\sP'}\le\nrm\sP+\nrm{\sP'},
\end{equation}
and an integral $\int_\cB\sP_u\,du$ of a bounded Borel family of polynomials of degree $\le\sw$, supported on a fixed finite set of monomials, has degree $\le\sw$, values equal to the integrals of the values, and mass at most $\int_\cB\nrm{\sP_u}\,du$ \cite[\S2.3]{PI}.

\begin{lemma}[Transfer {\cite[\lemw~2.7]{PI}}]\label{II:l:transfer}
Let $\sw$ be real with $1\le\sw<n$ and $\sP\in\fX$ of degree $\le\sw$. Then
\begin{cadre}
\[\bigl\lvert\EE_D\,\sP(\chi_D)-\Eloc\,\sP(\xi)\bigr\rvert\le\tfrac{15}4\,\sw\,q^{-(n-\sw)/2}\,\nrm{\sP}.\]
\end{cadre}
\end{lemma}

\textbf{Sums over primes and blocks.} For a prime $P$ and $t\in\RR$, $a_P(t)=\cos(t\deg P\log q)\,\lvert P\rvert^{-1/2}$ and $\Psi_X(D;t)=\sum_{\deg P\le X}\chi_D(P)a_P(t)$ \cite[(2.4)]{PI}. The blocks are $\cD_0$ (primes of degree $1$) and, for $i\ge1$, $\cD_i$ (primes $P$ with $2^{i-1}<\deg P\le2^i$); for $i\ge0$, $Y_i(D;t)=\sum_{P\in\cD_i}\chi_D(P)a_P(t)$, $Y_i^\loc(t)=\sum_{P\in\cD_i}a_P(t)\xi_P$, $V_i(t)=\sum_{P\in\cD_i}a_P(t)^2$, $V_{\le k}(t)=\sum_{i\le k}V_i(t)$ and $T_k=kv$ \cite[(2.5)]{PI}. The families $(Y_i^\loc(t))_{t\in\RR}$, $i\ge0$, are independent. Two further tools of Paper~I are used in \S\ref{II:sec:tools}: the bound on the powers of order at least three \cite[\lemw~3.2]{PI} and the deterministic bound \cite[\lemw~3.5]{PI}.

\subsection{Trigonometric sums on the blocks}\label{II:ss:trig}

For $j\ge1$ and $y,t,t'\in\RR$, put $\lVert x\rVert=\dist(x,2\pi\ZZ)$ and
\begin{equation}\label{II:e:SC}
\mathfrak C_j(y)=\sum_{2^{j-1}<d\le2^j}\frac{\cos(yd\log q)}d,\qquad C_j(t,t')=\sum_{P\in\cD_j}a_P(t)\,a_P(t'),
\end{equation}
so that $V_j(t)=C_j(t,t)$.

\begin{lemma}[Block sums {\cite[\lemw s~5.1--5.3]{P01}}, {\cite[(2.12), (2.13)]{P06}}]\label{II:l:trig}
For $j\ge1$ and $y,t,t'\in\RR$:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $\lvert\mathfrak C_j(y)\rvert\le\min\bigl\{v,\ 2\pi/(2^j\lVert y\log q\rVert)\bigr\}$;
\item $\mathfrak C_j(y)\ge v-2^{1-j}-(2^{j-1}\lvert y\rvert\log q)^2$;
\item $C_j(t,t')=\frac12\mathfrak C_j(t-t')+\frac12\mathfrak C_j(t+t')+R_j(t,t')$ with $\lvert R_j(t,t')\rvert\le5.5\cdot2^{-j}q^{-2^{j-1}/2}$;
\item $V_j(t)\le\sum_{P\in\cD_j}\lvert P\rvert^{-1}\le v$ and $\lvert\mathfrak C_j(0)-v\rvert\le2^{-j}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $N'=2^{j-1}$. As $\frac1d\le\int_{d-1}^d\frac{dx}x$ and $\frac1d\ge\int_d^{d+1}\frac{dx}x$, $\log\frac{2N'+1}{N'+1}\le\sum_{N'<d\le2N'}\frac1d\le v$, and $\log\frac{2N'+1}{N'+1}=v+\log\bigl(1-\frac1{2N'+2}\bigr)\ge v-\frac1{2N'}=v-2^{-j}$. This gives (iv) for $\mathfrak C_j(0)$ and the first bound of (i).

(i) Let $x=y\log q$ with $\lVert x\rVert>0$. The sums of $\cos(xd)$ over consecutive integers are bounded by $1/\lvert\sin(x/2)\rvert\le\pi/\lVert x\rVert$, and Abel summation with the decreasing sequence $1/d$, of first term $\le2^{1-j}$, gives $\lvert\mathfrak C_j(y)\rvert\le2^{1-j}\pi/\lVert x\rVert$.

(ii) $\cos u\ge1-\frac{u^2}2$, $\sum_{N'<d\le2N'}d\le2^{2j-1}$, and $\sum_{N'<d\le2N'}\frac1d\ge v-2^{-j}\ge v-2^{1-j}$.

(iii) For $\deg P=d$, $a_P(t)a_P(t')=\frac12[\cos((t-t')d\log q)+\cos((t+t')d\log q)]\lvert P\rvert^{-1}$, and $\sum_{\deg P=d}\lvert P\rvert^{-1}=N_q(d)q^{-d}=\frac1d+r_d$ with $\lvert r_d\rvert\le2q^{-d/2}/d$ by~\eqref{II:e:Nq}. Hence $\lvert R_j\rvert\le\sum_{d>N'}2q^{-d/2}/d\le\frac{2q^{-N'/2}}{N'(\sqrt q-1)}\le5.5\cdot2^{-j}q^{-2^{j-1}/2}$, as $\sqrt q-1\ge0.73$.

(iv) $a_P(t)^2\le\lvert P\rvert^{-1}$ and $\sum_{P\in\cD_j}\lvert P\rvert^{-1}\le\sum_{N'<d\le2N'}\frac1d\le v$ by~\eqref{II:e:Nq}.
\end{proof}

\subsection{Lengths, grid and nodes}\label{II:ss:grid}

Let $i_0=i_0(q)\ge1$ be the integer of \cite[(5.1)]{P06}, also used in \cite[\S5.1]{P10} and \cite{P10bis}:
\begin{equation}\label{II:e:i0}
2^{i_0}\ge\max\Bigl\{\frac{4\pi}{v\log q},\ \frac{32}v,\ \frac{8\log q}\pi\Bigr\};\qquad\text{in particular}\quad2^{i_0}\ge64,\quad i_0\ge6.
\end{equation}
Let $g\ge1$ be an integer, the \emph{starting generation}. Following \cite[(4.2)]{P09}, put
\begin{equation}\label{II:e:lengths}
\boxed{\ \delta_\star=\max\{11841,\,g\},\quad J=J_n-\delta_\star,\quad M=2^J,\quad\theta=2^{-\delta_\star},\quad L=J-i_0,\quad L_1=L-g\ }
\end{equation}
and, for $j\ge1$, $\mathsf D_j=2^{i_0+j-1}$, so that the primes of $\cD_{i_0+j}$ are those of degree $d$ with $\mathsf D_j<d\le2\mathsf D_j$, and $\mathsf D_j\ge64$. From now on $L_1\ge2$, that is, $J_n\ge\delta_\star+i_0+g+2$.

\begin{lemma}[{\cite[\lemw~4.1]{P09}}]\label{II:l:M}
The integer $M$ is even and $\max\{4,\theta n/2\}\le M\le\theta n\le n$.
\end{lemma}

\begin{proof}
$2^{J_n}\le n<2^{J_n+1}$ and $M=\theta\,2^{J_n}$, so $\theta n/2<M\le\theta n$; and $J=i_0+g+L_1\ge2$.
\end{proof}

The \emph{grid} is the mesh of \cite[(7.1)]{P06} written for the integer $J$ \cite[(4.3)]{P09}:
\begin{equation}\label{II:e:grid}
\cG=\cG^{(J)}=\{t_b:\ 0\le b<2^L\},\qquad t_b=t_b^{(J)}=\tfrac12\fp+\bigl(b-2^{L-1}\bigr)\tfrac12\fp\,2^{-J}.
\end{equation}
A \emph{node} of generation $g$ is an integer $\mathsf u$ with $0\le\mathsf u<2^g$; it carries $\cG_{\mathsf u}=\{t_b:\ \mathsf u2^{L_1}\le b<(\mathsf u+1)2^{L_1}\}$, of cardinality $2^{L_1}$; the $\cG_{\mathsf u}$ partition $\cG$. For distinct $t=t_b$, $t'=t_{b'}$ in $\cG$, the \emph{depth} of the pair is $k'=L-1-\lfloor\log_2\lvert b-b'\rvert\rfloor\in\{0,\dots,L-1\}$.

\begin{lemma}[The grid {\cite[\lemw~4.3]{P09}}]\label{II:l:grid}\mbox{}
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item For $t\in\cG$, $\lVert2t\log q\rVert\ge\frac\pi2$ and $\lvert\sin(t\log q)\rvert\ge\frac1{\sqrt2}$.
\item For $t\ne t'$ in $\cG$ of depth $k'$, $\frac\pi4\,2^{-(i_0+k')}\le\lvert t-t'\rvert\log q<\frac\pi2\,2^{-(i_0+k')}$.
\item If $t\ne t'$ lie in the same node of generation $g$, then $k'\ge g$. For $0\le k<L_1$, the number of pairs $(t,t')\in\cG_{\mathsf u}^2$ of depth $g+k$ is at most $2^{2L_1-k}$.
\item For an integer $m\ge0$, $t^{(J)}_b=t^{(J+m)}_{2^mb}$ ($0\le b<2^L$); thus $\cG^{(J)}\subset\cG^{(J+m)}$, $\cG^{(J)}_{\mathsf u}\subset\cG^{(J+m)}_{\mathsf u}$ for every node $\mathsf u$ of generation $g$, and the depth of a pair of $\cG^{(J)}$ is the same in $\cG^{(J+m)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) As $\fp\log q=\pi$, $2t_b\log q=\pi+(b-2^{L-1})\pi2^{-J}$ and $\lvert b-2^{L-1}\rvert\le2^{L-1}$, so $\lvert2t_b\log q-\pi\rvert\le\pi2^{-i_0-1}\le\frac\pi2$; hence $2t_b\log q\in[\frac\pi2,\frac{3\pi}2]$ and $t_b\log q\in[\frac\pi4,\frac{3\pi}4]$.

(ii) Let $\varkappa=\lfloor\log_2\lvert b-b'\rvert\rfloor$. Then $\lvert t-t'\rvert\log q=\lvert b-b'\rvert\frac\pi2\,2^{-J}\in[\frac\pi2\,2^{\varkappa-J},\pi\,2^{\varkappa-J}[$, and $\varkappa-J=-(i_0+k'+1)$.

(iii) If $t_b,t_{b'}\in\cG_{\mathsf u}$, then $\lvert b-b'\rvert<2^{L_1}$, so $\varkappa\le L_1-1$ and $k'\ge g$. For fixed $b$, at most $2\cdot2^\varkappa$ integers $b'$ have $\lfloor\log_2\lvert b-b'\rvert\rfloor=\varkappa$; for $k'=g+k$, $\varkappa=L_1-1-k$, and there are $2^{L_1}$ values of $b$.

(iv) At rank $J+m$, $L$ and $L_1$ become $L+m$ and $L_1+m$, and $\frac12\fp+(2^mb-2^{L+m-1})\frac12\fp\,2^{-J-m}=t_b^{(J)}$; the condition $\mathsf u2^{L_1}\le b<(\mathsf u+1)2^{L_1}$ is equivalent to $\mathsf u2^{L_1+m}\le2^mb<(\mathsf u+1)2^{L_1+m}$, and $\lfloor\log_2\lvert2^mb-2^mb'\rvert\rfloor=\varkappa+m$.
\end{proof}

Figure~\ref{II:f:lengths} shows the lengths~\eqref{II:e:lengths} and the hierarchical structure of the grid.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize,x=1cm,y=1cm]
\fill[figgris!45] (0,-0.09) rectangle (3.4,0.09);
\fill[figbleuclair!70] (3.4,-0.09) rectangle (10.0,0.09);
\fill[figorange!40] (10.0,-0.09) rectangle (14.0,0.09);
\draw[thick,-{Latex[length=2mm]}] (0,0) -- (14.7,0) node[right] {$i$};
\foreach \x/\t in {0/$0$,1.3/$i_0$,3.4/$i_0+g$,7.0/$i_0+j$,10.0/$J=i_0+L$,14.0/$J_n=J+\delta_\star$}
  {\draw[thick] (\x,-0.16) -- (\x,0.16); \node[below] at (\x,-0.18) {\t};}
\draw[decorate,decoration={brace,amplitude=5pt}] (1.32,0.25) -- (3.38,0.25) node[midway,above=5pt] {$g$};
\draw[decorate,decoration={brace,amplitude=5pt}] (3.42,0.25) -- (9.98,0.25) node[midway,above=5pt] {$L_1=L-g$ blocks $Y_{i_0+j}$, $g<j\le L$};
\draw[decorate,decoration={brace,amplitude=5pt}] (10.02,0.25) -- (13.98,0.25) node[midway,above=5pt] {margin $\delta_\star\ge11841$};
\node[align=flush center,text width=3.3cm] at (1.7,-1.0) {prefix};
\node[align=flush center,text width=5.8cm] at (6.7,-1.0) {tube, windows, weight (\S4)};
\node[align=flush center,text width=3.9cm] at (12.1,-1.0) {degree budget};
\node at (7,-1.65) {(a)};
\end{tikzpicture}

\medskip
\begin{tikzpicture}[x=0.42cm,y=0.55cm,font=\footnotesize]
\foreach \u in {0,2} {\fill[black!8,rounded corners=3pt] ({\u*8+0.1},-5.3) rectangle ({\u*8+7.9},-1.6);}
\foreach \l in {0,...,4} {
  \pgfmathtruncatemacro{\n}{2^\l-1}
  \pgfmathtruncatemacro{\w}{2^(5-\l)}
  \foreach \c in {0,...,\n} {
    \draw[black!55] ({(\c+0.5)*\w},-\l) -- ({(2*\c+0.5)*\w/2},-\l-1);
    \draw[black!55] ({(\c+0.5)*\w},-\l) -- ({(2*\c+1.5)*\w/2},-\l-1);
  }
}
\draw[figorange!85!black,thick] (10,-3) -- (9,-4) -- (8.5,-5);
\draw[figorange!85!black,thick] (10,-3) -- (11,-4) -- (11.5,-5);
\foreach \l in {0,...,5} {
  \pgfmathtruncatemacro{\n}{2^\l-1}
  \pgfmathtruncatemacro{\w}{2^(5-\l)}
  \foreach \c in {0,...,\n} {\fill ({(\c+0.5)*\w},-\l) circle (1.4pt);}
}
\foreach \c in {0,...,3} {\fill[figbleu] ({(\c+0.5)*8},-2) circle (2.6pt);}
\fill[figorange!85!black] (10,-3) circle (2.4pt);
\fill[figorange!85!black] (8.5,-5) circle (2.4pt) node[below=1pt] {$t$};
\fill[figorange!85!black] (11.5,-5) circle (2.4pt) node[below=1pt] {$t'$};
\foreach \u in {0,...,3} {\draw[decorate,decoration={brace,amplitude=4pt,mirror}] ({\u*8+0.3},-5.75) -- ({\u*8+7.7},-5.75) node[midway,below=4pt] {$\cG_{\u}$};}
\node[anchor=west] at (32.6,0) {$0$};
\node[anchor=west] at (32.6,-2) {$g$};
\node[anchor=west,text=figorange!85!black] at (32.6,-3) {$k'$};
\node[anchor=west] at (32.6,-5) {$L$};
\node[anchor=south west] at (32.2,0.35) {depth};
\draw[black!35,dotted] (0,-2) -- (32.4,-2);
\draw[figorange!60,dotted] (10,-3) -- (32.4,-3);
\node at (16,-7.2) {(b)};
\end{tikzpicture}
\caption{(a) The block indices (not to scale). The block $\cD_i$ consists of the primes of degree in $]2^{i-1},2^i]$, and the relative index $j$ corresponds to $i=i_0+j$. The blocks of index $\le i_0+g$ form the prefix, those of index $i_0+j$, $g<j\le L$, carry the tube of \S4.1; the sums over primes stop at degree $M=2^J$, and the margin $\delta_\star=J_n-J$ makes the degree of the polynomials used negligible compared with $n$. (b) The grid $\cG$ as a binary tree, for $L=5$ and $g=2$ (values for illustration). The leaves are the $2^L$ points $t_b$; the node $\mathsf u$ of generation $g$ (blue) carries the $2^{L_1}$ points of $\cG_{\mathsf u}$; in grey, two nodes multiple of $2^{s}$ with $s=1$. The pair $(t,t')$ (orange) has depth $k'=3$: $\lvert t-t'\rvert\log q\asymp2^{-(i_0+k')}$ (Lemma~\ref{II:l:grid}(ii)), and the covariance of the blocks of index $i_0+j$, $j>k'$, is $O(2^{-(j-k')})$ (Lemma~\ref{II:l:entries}(b) below, for the windows).}\label{II:f:lengths}
\end{figure}

\subsection{Dyadic windows}\label{II:ss:windows}

\begin{definition}[Admissible points {\cite[\defw~5.1]{P06}}]\label{II:d:admissible}
Let $m\ge i_0$ be an integer. A real $t$ is \emph{admissible of root $m$} if $\lVert2t\log q\rVert\ge8\pi/(v\,2^m)$.
\end{definition}

Let $J'\ge1$ and $j\ge2$ be integers with $L_j:=J'-i_0-j\ge1$. Following \cite[(5.3), (5.4)]{P10}, put
\begin{equation}\label{II:e:window}
i_j=i_0+j,\quad c_j=\fp\,2^{-j},\quad t^{(j)}_b=c_j+\bigl(b-2^{L_j-1}\bigr)\tfrac12\fp\,2^{-J'},\quad\cG^{(j)}=\{t^{(j)}_b:\ 0\le b<2^{L_j}\},
\end{equation}
\begin{equation}\label{II:e:Wj}
W_j=\bigl[c_j-\tfrac14\fp\,2^{-i_j},\ c_j+\tfrac14\fp\,2^{-i_j}\bigr].
\end{equation}
When $J'$ is the integer $J$ of~\eqref{II:e:lengths}, we write $\cG^{(j)}$ without further mention; otherwise we write $\cG^{(j)}=\cG^{(j,J')}$. The depth of distinct points $t^{(j)}_b$, $t^{(j)}_{b'}$ of $\cG^{(j)}$ is $k'=L_j-1-\lfloor\log_2\lvert b-b'\rvert\rfloor$; for $0\le\mathsf u<2^g$, $\cG^{(j)}_{\mathsf u}=\{t^{(j)}_b:\ \mathsf u2^{L_j-g}\le b<(\mathsf u+1)2^{L_j-g}\}$, and $L^{(j)}_1=L_j-g$.

\begin{lemma}[Geometry of the window {\cite[\lemw~5.3]{P10}}]\label{II:l:geo}\mbox{}
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item For $t,t'\in W_j$, the reals $t\log q$ and $\frac12(t+t')\log q$ lie in $\pi2^{-j}[1-2^{-i_0-2},1+2^{-i_0-2}]\subset\,]0,\frac\pi2[$; hence $\lVert2t\log q\rVert=2t\log q\ge1.99\,\pi2^{-j}$ and $\lVert(t+t')\log q\rVert=(t+t')\log q\ge1.99\,\pi2^{-j}$. Moreover $\lvert t-t'\rvert\log q\le\frac\pi2\,2^{-i_j}$.
\item Every $t\in W_j$ is admissible of root $m$ (Definition~\ref{II:d:admissible}) for every integer $m\ge i_j$.
\item For $t,t'\in W_j$ and $k\ge1$, $\lvert\mathfrak C_{i_j+k}(2t)\rvert\le\dfrac1{1.99\,\mathsf D_k}$ and $\lvert\mathfrak C_{i_j+k}(t+t')\rvert\le\dfrac1{1.99\,\mathsf D_k}$.
\item $\cG^{(j)}\subset W_j$. For $t\ne t'$ in $\cG^{(j)}$ of depth $k'$, $\frac\pi4\,2^{-(i_j+k')}\le\lvert t-t'\rvert\log q<\frac\pi2\,2^{-(i_j+k')}$. Assertions~(iii) and~(iv) of Lemma~\ref{II:l:grid} hold for $\cG^{(j)}$, with $i_j$ in place of $i_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $t\in W_j$, $\lvert t-c_j\rvert\log q\le\frac14\fp\log q\,2^{-i_j}=\pi2^{-j}2^{-i_0-2}$ and $c_j\log q=\pi2^{-j}$; $W_j$ is convex, so $\frac12(t+t')\in W_j$. As $j\ge2$ and $i_0\ge6$, $\pi2^{-j}(1+2^{-i_0-2})\le\frac\pi4(1+2^{-8})<\frac\pi2$. Thus $2t\log q$ and $(t+t')\log q$ lie in $]0,\pi[$, where $\lVert\cdot\rVert$ is the identity, and are $\ge2\pi2^{-j}(1-2^{-8})\ge1.99\,\pi2^{-j}$. Finally $\lvert t-t'\rvert\log q\le\frac12\fp\log q\,2^{-i_j}$.

(ii) For $m\ge i_j$, $\frac{8\pi}{v2^m}\le\frac{8\pi2^{-j}}{v2^{i_0}}\le\frac8{64v}\pi2^{-j}\le0.19\,\pi2^{-j}$; apply (i).

(iii) By Lemma~\ref{II:l:trig}(i) and (i), $\lvert\mathfrak C_{i_j+k}(y)\rvert\le\frac{2\pi}{2^{i_0+j+k}\cdot1.99\,\pi2^{-j}}=\frac1{1.99\cdot2^{i_0+k-1}}$ for $y=2t$ and $y=t+t'$.

(iv) $\lvert t^{(j)}_b-c_j\rvert\le2^{L_j-1}\frac12\fp2^{-J'}=\frac14\fp\,2^{-i_j}$. With $\varkappa=\lfloor\log_2\lvert b-b'\rvert\rfloor$, $\lvert t-t'\rvert\log q=\lvert b-b'\rvert\frac\pi2\,2^{-J'}\in[\frac\pi2\,2^{\varkappa-J'},\pi\,2^{\varkappa-J'}[$ and $\varkappa-J'=-(i_j+k'+1)$. The proofs of Lemma~\ref{II:l:grid}(iii), (iv) only use the form ``centre $+(b-2^{L-1})\frac12\fp\,2^{-J}$'' of the points and $L=J-i_0$; they hold word for word for~\eqref{II:e:window}, where $L_j=J'-i_j$.
\end{proof}

\begin{lemma}[Variance of a block in a window {\cite[\lemw~5.4]{P10}}]\label{II:l:varwin}
For $t\in W_j$ and $k\ge1$, $\bigl\lvert\Var_\loc Y^\loc_{i_j+k}(t)-\frac v2\bigr\rvert\le\frac1{\mathsf D_k}$ and $\frac v4\le\Var_\loc Y^\loc_{i_j+k}(t)\le v$.
\end{lemma}

\begin{idea}
Let $D'=2^{i_j+k-1}$; then $D'=2^j\mathsf D_k\ge256$, and the variance equals $\sum_{D'<d\le2D'}\frac{N_q(d)}{q^d+1}\cos^2(dt\log q)$. By~\eqref{II:e:Nq}, $\frac1d(1-3q^{-d/2})\le\frac{N_q(d)}{q^d+1}\le\frac1d$, and $\cos^2=\frac12(1+\cos2\,\cdot)$ gives $\frac12H+\frac12S-R\le\Var\le\frac12H+\frac12S$, with $v-\frac1{2D'}\le H\le v$ (proof of Lemma~\ref{II:l:trig}), $0\le R\le10^{-2}/D'$, and $S=\mathfrak C_{i_j+k}(2t)$, of modulus $\le1/(1.99\,\mathsf D_k)$ by Lemma~\ref{II:l:geo}(iii). As $D'\ge4\mathsf D_k$ and $\mathsf D_k\ge64$, the bounds follow. See \cite[\lemw~5.4]{P10}, which reads \cite[\lemw~4.5(ii)]{P09} for the block $\cD_{i_j+k}$.
\end{idea}

For $i\ge1$ put $C^{(j)}_i(t,t')=C_{i_j+i}(t,t')$.

\begin{lemma}[Entries of a pair in a window {\cite[\lemw~5.5]{P10}}]\label{II:l:entries}
For $t\ne t'$ in $\cG^{(j)}$ of depth $k'$ and $i\ge1$:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $\sum_{P\in\cD_{i_j+i}}(a_P(t)-a_P(t'))^2\le\frac{\pi^2}4\,4^{i-k'}$;
\item if $i>k'$, $\lvert C^{(j)}_i(t,t')\rvert\le6\cdot2^{-(i-k')}$;
\item for $0\le r\le L_j$, $\bigl\lvert\sum_{i\le r}V_{i_j+i}(t)-\frac v2r\bigr\rvert\le10$ and $\bigl\lvert\sum_{i\le r}C^{(j)}_i(t,t')-\frac v2\min\{r,k'\}\bigr\rvert\le10$;
\item the number of ordered pairs of $\cG^{(j)}$ of depth $k'$ is at most $2\cdot2^{2L_j-k'}$;
\item let $g\ge s\ge1$ and $M'\ge2$ be integers with $(M'-1)2^s<2^g$, and $\cV(g,s,M')=\{(\mathsf i-1)2^s:\ 1\le\mathsf i\le M'\}$; for $\mathsf u\ne\mathsf u'$ in $\cV(g,s,M')$, $t\in\cG^{(j)}_{\mathsf u}$, $t'\in\cG^{(j)}_{\mathsf u'}$ and $i>g$, $\lvert C^{(j)}_i(t,t')\rvert\le6\cdot2^{-s-(i-g)}$ and $\sum_{g<i\le L_j}\lvert C^{(j)}_i(t,t')\rvert\le6\cdot2^{-s}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\mathfrak k=\lfloor\log_2\lvert b-b'\rvert\rfloor=J'-i_j-1-k'$; then $2^{\mathfrak k}\frac\fp2\,2^{-J'}\le\lvert t-t'\rvert<2^{\mathfrak k+1}\frac\fp2\,2^{-J'}$.

(a) For $P\in\cD_{i_j+i}$, $\lvert a_P(t)-a_P(t')\rvert\le\lvert P\rvert^{-1/2}2^{i_j+i}\lvert t-t'\rvert\log q$ and $2^{i_j+i}\lvert t-t'\rvert\log q<\frac\pi2\,2^{i-k'}$; and $\sum_{P\in\cD_{i_j+i}}\lvert P\rvert^{-1}\le v<1$ (Lemma~\ref{II:l:trig}(iv)).

(b) By Lemma~\ref{II:l:trig}(iii), $C^{(j)}_i=\frac12\mathfrak C_{i_j+i}(t-t')+\frac12\mathfrak C_{i_j+i}(t+t')+R$ with $\lvert R\rvert\le5.5\cdot2^{-i_j-i}\le2^{-i}$. As $\lvert t-t'\rvert\log q<\pi$ (Lemma~\ref{II:l:geo}(i)), $\lVert(t-t')\log q\rVert\ge\frac\pi2\,2^{\mathfrak k-J'}$, and Lemma~\ref{II:l:trig}(i) gives $\lvert\mathfrak C_{i_j+i}(t-t')\rvert\le8\cdot2^{-(i-k')}$. By Lemma~\ref{II:l:geo}(iii), $\lvert\mathfrak C_{i_j+i}(t+t')\rvert\le2^{-i}$. Hence $\lvert C^{(j)}_i\rvert\le(4+\frac12+1)2^{-(i-k')}$.

(c) With $t=t'$, $V_{i_j+i}(t)=\frac12\mathfrak C_{i_j+i}(0)+\frac12\mathfrak C_{i_j+i}(2t)+R$; by Lemma~\ref{II:l:trig}(iv), Lemma~\ref{II:l:geo}(iii) and $\lvert R\rvert\le5.5\cdot2^{-i_j-i}$, $\lvert V_{i_j+i}(t)-\frac v2\rvert\le2\cdot2^{-i}$, whose sum over $i\le r$ is $\le2$. For $i\le k'$, Lemma~\ref{II:l:trig}(ii) and $2^{i_j+i-1}\lvert t-t'\rvert\log q<\frac\pi4\,2^{i-k'}$ give $v\ge\mathfrak C_{i_j+i}(t-t')\ge v-2^{1-i_j-i}-(\frac\pi4)^24^{i-k'}$; with $\frac12\lvert\mathfrak C_{i_j+i}(t+t')\rvert\le2^{-i}$ and $\lvert R\rvert\le2^{-i}$, $\lvert C^{(j)}_i-\frac v2\rvert\le3\cdot2^{-i}+\frac{\pi^2}{32}4^{i-k'}$. For $i>k'$, use (b). Summing, the deviation is $\le3+\frac{\pi^2}{32}\cdot\frac43+6\le10$.

(d) For fixed $b$, at most $2\cdot2^{\mathfrak k}=2^{L_j-k'}$ integers $b'$ have $\lfloor\log_2\lvert b-b'\rvert\rfloor=\mathfrak k$, and there are $2^{L_j}$ values of $b$.

(e) $\lvert b-b'\rvert>(2^s-1)2^{L_j-g}\ge2^{s-1}2^{L_j-g}$, so $\mathfrak k\ge L_j-g+s-1$ and $k'\le g-s$; by (b), $\lvert C^{(j)}_i\rvert\le6\cdot2^{-(i-k')}\le6\cdot2^{-s-(i-g)}$ for $i>g$, and we sum over $i>g$.
\end{proof}

\subsection{Profiles under a tilted law}\label{II:ss:profiles}

\begin{lemma}[Profiles and height of the prefix {\cite[\lemw~5.3(i), (iii), \propw~5.6(a)]{P06}}]\label{II:l:profiles}
Let $J'\ge1$, $m\in[i_0,J'-2]$ an integer, $t_c$ admissible of root $m$ and $1\le L'\le J'-m+1$. Let $\QQ'$ be the law with density $\exp\bigl(2\sum_{i\le L'}Y^\loc_{m+i}(t_c)\bigr)/\Eloc\exp\bigl(2\sum_{i\le L'}Y^\loc_{m+i}(t_c)\bigr)$ with respect to $\Ploc$, and, for $1\le i\le L'$, $\sigma_i^2=\Var_{\QQ'}Y^\loc_{m+i}(t_c)$ and $\widetilde Y_i=Y^\loc_{m+i}(t_c)-\EE_{\QQ'}Y^\loc_{m+i}(t_c)$. There are constants $C_{\mathrm{pf}}$ and $C_{\mathrm{pr}}$, depending only on $q$, such that:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item under $\QQ'$ the $\xi_P$ are independent; $\lvert V_{m+i}(t_c)-\frac v2\rvert\le\frac v42^{-i}$ for $i\ge1$; and, for $1\le i\le L'$, $\frac v4\le\sigma_i^2\le v$ and $\lvert\sigma_i^2-\frac v2\rvert+\lvert\EE_{\QQ'}Y^\loc_{m+i}(t_c)-v\rvert+\ind_{i<L'}\lvert\sigma_i^{-2}-\sigma_{i+1}^{-2}\rvert\le C_{\mathrm{pf}}2^{-i}$;
\item for $1\le i\le L'$ and $\lambda\in\RR$, $\EE_{\QQ'}e^{\lambda\widetilde Y_i}\le e^{\lambda^2v/2}$;
\item for $u\ge0$, let $\tau'=\inf\{r\ge1:\ \sum_{i\le r}\widetilde Y_i>u\}$; then, for $0\le n''\le L'$, $\EE_{\QQ'}\bigl[\bigl(1+u-\sum_{i\le n''}\widetilde Y_i\bigr)\ind_{\{\tau'>n''\}}\bigr]\le C_{\mathrm{pr}}(1+u)$.
\end{enumerate}
\end{lemma}

\begin{idea}
The density is a product over primes of $e^{2a_P(t_c)\xi_P}/\Eloc e^{2a_P(t_c)\xi_P}$, whence the independence. For $P\in\cD_{m+i}$, $\deg P>64$ and $\lvert2a_P(t_c)\rvert\le1$; \cite[(2.10)]{P06}, with $U=2$, gives $1-5/\lvert P\rvert\le\Var_{\QQ'}\xi_P\le1$, and the expansion of $f(u)=\log\Eloc e^{u\xi_P}$ at $u=2a_P(t_c)$ gives $\EE_{\QQ'}Y^\loc_{m+i}(t_c)=2V_{m+i}(t_c)+O(q^{-2^{m+i-1}})$. By Lemma~\ref{II:l:trig}(iii)--(iv), $V_{m+i}(t_c)=\frac12\mathfrak C_{m+i}(0)+\frac12\mathfrak C_{m+i}(2t_c)+O(2^{-m-i})$, and admissibility gives $\lvert\mathfrak C_{m+i}(2t_c)\rvert\le\frac v42^{-i}$; this yields (i). Under $\QQ'$, $\widetilde Y_i$ is a sum of independent centred terms $a_P(t_c)(\xi_P-\EE_{\QQ'}\xi_P)$ with values in intervals of length $2\lvert a_P(t_c)\rvert$; Hoeffding's lemma \cite{Hoe63} and $V_{m+i}(t_c)\le v$ give (ii). For (iii), let $\Sigma_r=\sum_{i\le r}\widetilde Y_i$: $u-\Sigma_r$ is a $\QQ'$-martingale, and optional stopping at $\tau'\wedge n''$ gives $\EE_{\QQ'}[(u-\Sigma_{n''})\ind_{\{\tau'>n''\}}]=u+\EE_{\QQ'}[(\Sigma_{\tau'}-u)\ind_{\{\tau'\le n''\}}]$; by (ii), $\EE_{\QQ'}(\widetilde Y_i-x)_+\le2e^{-x^2/(2v)}$ for $x\ge0$, so the overshoot term is at most $2+\sum_{i<n''}\sum_{k\ge0}2e^{-k^2/(2v)}\,\QQ'(\tau'>i,\ u-\Sigma_i\in[k,k+1))$. Let $g(i)$ be the least integer $g\ge0$ with $2^{m+g}\log q\ge5\log(i+2)$; then $g(i)\le i/6$ for $i\ge i_1(q)$. Beyond the rank $g(i)$, the walk is coupled, up to $1$ in sup norm and outside an event of probability $O((i+2)^{-5})$, with a Gaussian walk of variances in $[\frac v4,v]$ (Sakhanenko \cite{Sak85}, fourth moments $\le8q^{-2^{m+g(i)}}$), the prefix being kept; the ballot estimate for the Gaussian walk gives, for $i\ge i_1(q)$, $\QQ'(\tau'>i,\ u-\Sigma_i\in[k,k+1))\le C(1+k)(i+1)^{-3/2}\,\EE_{\QQ'}[(1+u-\Sigma_{g(i)})\ind_{\{\tau'>g(i)\}}]+C(i+2)^{-5}$. As $g(i)<n''$ and $\sum_i(i+1)^{-3/2}<\infty$, a strong induction on $n''$ closes (iii). See \cite[\S\S5.1, 5.3]{P06}.
\end{idea}

\subsection{The central walk}\label{II:ss:walk}

Let $\cP_{\le n}$ be the set of primes of degree at most $n$ and $\Omega_n=\{-1,0,1\}^{\cP_{\le n}}$; under $\Ploc$, the coordinates $\xi=(\xi_P)_{P\in\cP_{\le n}}$ are the local model, and $\chi_D=(\chi_D(P))_{P\in\cP_{\le n}}\in\Omega_n$. For $\sP\in\fX$ in the variables $x_P$, $\deg P\le n$, and $\mathbf x\in\RR^{\cP_{\le n}}$, $\sP(\mathbf x)$ is the value of $\sP$ at $x_P=\mathbf x_P$. A \emph{form} is a polynomial $\sum_Pc_Px_P$ without constant term, and $\sigma^2(\sum_Pc_Px_P)=\sum_Pc_P^2$. Following \cite[(1.1), (1.2)]{P10bis}, for $i,k\ge0$ put
\begin{equation}\label{II:e:walk}
\begin{gathered}
\sB_i=\sum_{P\in\cD_i}\lvert P\rvert^{-1/2}x_P,\qquad\sS_k=\sum_{i\le k}\sB_i,\qquad\sv_k=\sum_{i\le k}s_i,\\
s_i=\sum_{P\in\cD_i}\frac1{\lvert P\rvert+1},\qquad\bar s_i=\sum_{P\in\cD_i}\frac1{\lvert P\rvert},\qquad\varrho_i=\sum_{P\in\cD_i}\frac1{\lvert P\rvert^2},
\end{gathered}
\end{equation}
and, with $f_P(s)=\log\Eloc e^{s\xi_P}$ and $u_P=\lvert P\rvert^{-1/2}$, for $2^k\le n$ and $\mathbf x\in\RR^{\cP_{\le n}}$,
\begin{equation}\label{II:e:Z}
\Lambda_i=\sum_{P\in\cD_i}f_P(u_P),\qquad\Lambda_{\le k}=\sum_{i\le k}\Lambda_i,\qquad\sZ_k(\mathbf x)=\sS_k(\mathbf x)-\Lambda_{\le k},\qquad\sZ_{-1}=0 .
\end{equation}
Let $\cF_k$ be the $\sigma$-field generated by the $\xi_P$, $\deg P\le2^k$ ($\cF_{-1}$ trivial), and, for $\alpha>0$, $\tau_\alpha(\mathbf x)=\min\{k\ge0:\ 2^k\le n,\ \sZ_k(\mathbf x)\ge\alpha\}\in\NN\cup\{\infty\}$; the event $\{\tau_\alpha=k\}$ lies in $\cF_k$.

As $a_P(0)=\lvert P\rvert^{-1/2}$, $\sS_k(\chi_D)=\Psi_{2^k}(D;0)$: the central walk is the sum over primes at the symmetry point $0$. For every $t$, $\sS_k+\sum_{\deg P\le2^k}(a_P(t)-u_P)x_P=\sum_{\deg P\le2^k}a_P(t)x_P$; moreover $\sigma^2(\sS_k)=\sum_{i\le k}\bar s_i$ and $\Var_\loc\sS_k(\xi)=\sv_k$, since $\Eloc\xi_P^2=\frac{\lvert P\rvert}{\lvert P\rvert+1}$. The factors $e^{u_P\xi_P-f_P(u_P)}$ are independent of mean $1$, so $(e^{\sZ_k(\xi)})_{k\ge0}$ is a positive $(\cF_k)$-martingale of mean $1$ under $\Ploc$. Figure~\ref{II:f:variance} compares the growth of the variance at the symmetry point, in a dyadic window and at a generic point.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\begin{axis}[width=12cm,height=6.4cm,xmin=0,xmax=16.5,ymin=0,ymax=12.5,
  xlabel={$k$},ylabel={$\sum_{m\le2^k}\cos^2(mt\log q)/m$},
  xtick={0,4,8,12,16},grid=major,grid style={figgris!30},
  legend style={at={(0.02,0.98)},anchor=north west,font=\footnotesize,draw=figgris,legend cell align=left},
  tick label style={font=\footnotesize},label style={font=\footnotesize}]
\addplot[figorange,very thick,mark=*,mark size=0.9pt] coordinates {(0,1.00) (1,1.50) (2,2.08) (3,2.72) (4,3.38) (5,4.06) (6,4.74) (7,5.43) (8,6.12) (9,6.82) (10,7.51) (11,8.20) (12,8.90) (13,9.59) (14,10.28) (15,10.97) (16,11.67)};
\addlegendentry{$t=0$ (symmetry point)}
\addplot[figvert!80!black,very thick,mark=*,mark size=0.9pt] coordinates {(0,1.00) (1,1.50) (2,2.08) (3,2.71) (4,3.36) (5,3.98) (6,4.46) (7,4.61) (8,4.91) (9,5.26) (10,5.61) (11,5.95) (12,6.30) (13,6.65) (14,6.99) (15,7.34) (16,7.69)};
\addlegendentry{$t=c_8=\fp\,2^{-8}$}
\addplot[figbleu,very thick,mark=*,mark size=0.9pt] coordinates {(0,0.96) (1,1.39) (2,1.74) (3,1.84) (4,2.17) (5,2.50) (6,2.85) (7,3.19) (8,3.53) (9,3.88) (10,4.23) (11,4.57) (12,4.92) (13,5.26) (14,5.61) (15,5.96) (16,6.30)};
\addlegendentry{$t=c_4=\fp\,2^{-4}$}
\addplot[black!70,very thick,densely dashed,mark=*,mark size=0.9pt] coordinates {(0,0.00) (1,0.50) (2,0.75) (3,1.04) (4,1.36) (5,1.69) (6,2.03) (7,2.37) (8,2.72) (9,3.06) (10,3.41) (11,3.75) (12,4.10) (13,4.45) (14,4.79) (15,5.14) (16,5.49)};
\addlegendentry{$t=\frac12\fp$ (grid point)}
\draw[densely dotted,black!60] (axis cs:8,0) -- (axis cs:8,4.91);
\node[font=\footnotesize,anchor=south west] at (axis cs:12.2,9.3) {slope $v$};
\node[font=\footnotesize,anchor=north west] at (axis cs:12.4,4.0) {slope $\frac v2$};
\end{axis}
\end{tikzpicture}
\caption{The variance profile $V_{\le k}(t)=\sum_{\deg P\le2^k}a_P(t)^2$ at four points, computed with $N_q(m)q^{-m}$ replaced by $\frac1m$ (an error $O(q^{-m/2}/m)$ by~\eqref{II:e:Nq}). By Lemma~\ref{II:l:trig}(iii), $V_i(t)=\frac12\mathfrak C_i(0)+\frac12\mathfrak C_i(2t)+O(2^{-i})$, with $\mathfrak C_i(0)\approx v$, while $\mathfrak C_i(2t)\approx v$ when $2^i\lvert t\rvert\log q\ll1$ and $\mathfrak C_i(2t)\to0$ when $2^i\lVert2t\log q\rVert\gg1$. At $t=0$ the walk $\sS_k$ has slope $v$; in the window $W_j$ the slope is $v$ up to $k\approx j$ (Lemma~\ref{II:l:trig}(ii)--(iii)) and $\frac v2$ beyond (Lemma~\ref{II:l:entries}(c)); on the grid $\cG$ it is $\frac v2$ (Lemma~\ref{II:l:grid}(i)). The excess $\frac12\sum_m\cos(2mt\log q)/m$ of the variance over $\frac12T_k$ is, up to the Fejér weights, the squares term $\Phi^{(2),+}_M(t)$ of Lemma~\ref{II:l:j2} below, which Proposition~\ref{II:p:squares} evaluates near a symmetry point.}\label{II:f:variance}
\end{figure}

\subsection{Polynomials approximating the sign}\label{II:ss:sign}

\begin{lemma}[{\cite[\lemw~7.1]{P01}}; {\cite[\lemw~25]{GSLW19}}, {\cite[\corw~6]{LC17}}]\label{II:l:sign}
There is an absolute constant $\Csgn$ such that, for every $h\in\,]0,\frac12]$ and $\epsilon\in\,]0,\frac12[$, there is an odd real polynomial $\mathrm{sg}_{h,\epsilon}$ of degree at most $\Csgn h^{-1}\log(1/\epsilon)$ with $\lvert\mathrm{sg}_{h,\epsilon}(y)\rvert\le1$ for $\lvert y\rvert\le1$ and $\lvert\mathrm{sg}_{h,\epsilon}(y)-\mathrm{sgn}(y)\rvert\le\epsilon$ for $h\le\lvert y\rvert\le1$.
\end{lemma}

This is \cite[\lemw~25]{GSLW19} (long version), due to \cite[\corw~6]{LC17}, restricted to $[-1,1]$ and taken with $\delta=h$; the implicit constant there is absolute.

\begin{lemma}[Polynomial step {\cite[\lemw~7.2]{P01}}]\label{II:l:step}
Let $\mathfrak B\ge1$, $\delta\in\,]0,\mathfrak B]$, $\epsilon\in\,]0,\frac12[$ and $z\in[-\mathfrak B,\mathfrak B]$. There is a real polynomial $p$ of degree at most $2\Csgn(\mathfrak B/\delta)\log(1/\epsilon)$ such that $0\le p\le1$ on $[-\mathfrak B,\mathfrak B]$, $p\le\epsilon$ on $[-\mathfrak B,z-\delta]$ and $p\ge1-\epsilon$ on $[z+\delta,\mathfrak B]$.
\end{lemma}

\begin{lemma}[Coefficients {\cite[\lemw~7.3]{P01}}]\label{II:l:coeffs}
Let $p(x)=\sum_{j\le d}c_jx^j$ be a real polynomial of degree $d$, $\mathfrak B\ge1$, $\nrm p_{\mathfrak B}=\max_{[-\mathfrak B,\mathfrak B]}\lvert p\rvert$ and $\rho_0=2+\sqrt5$. Then, for $0\le j\le d$ and $x\in\RR$,
\begin{gather*}\lvert c_j\rvert\le2\nrm p_{\mathfrak B}(d+1)\rho_0^d(2\mathfrak B)^{-j},\qquad\sum_j\lvert c_j\rvert\,\mathfrak B^j\le4\nrm p_{\mathfrak B}(d+1)\rho_0^d,\\ \lvert p(x)\rvert\le2\nrm p_{\mathfrak B}(d+1)^2\rho_0^d\max\Bigl\{1,\frac{\lvert x\rvert}{2\mathfrak B}\Bigr\}^d.\end{gather*}
\end{lemma}

\begin{idea}[of Lemmas~\ref{II:l:step} and~\ref{II:l:coeffs}]
Lemma~\ref{II:l:step}: take $p(x)=\frac12\bigl(1+\mathrm{sg}_{h,\epsilon}((x-z)/(2\mathfrak B))\bigr)$ with $h=\delta/(2\mathfrak B)$; for $x,z\in[-\mathfrak B,\mathfrak B]$, $(x-z)/(2\mathfrak B)\in[-1,1]$, and $(x-z)/(2\mathfrak B)\le-h$ (resp. $\ge h$) for $x\le z-\delta$ (resp. $x\ge z+\delta$). Lemma~\ref{II:l:coeffs}: write $p(\mathfrak B\cos\vartheta)=\sum_{m\le d}b_m\cos(m\vartheta)$ with $\lvert b_m\rvert\le2\nrm p_{\mathfrak B}$, so $p(z')=\sum_mb_mT_m(z'/\mathfrak B)$ with the Chebyshev polynomials $T_m$; for $\zeta=\frac12(w+w^{-1})$, $\lvert T_m(\zeta)\rvert\le\lvert w\rvert^m$, and $\lvert\zeta\rvert=2$ forces $\lvert w\rvert\le2+\sqrt5$ (as $\lvert w\rvert\ge1$); so $\lvert p\rvert\le2\nrm p_{\mathfrak B}(d+1)\rho_0^d$ on $\lvert z'\rvert=2\mathfrak B$, and Cauchy's inequalities give the bound on $\lvert c_j\rvert$; the weighted sum follows from $\sum_j2^{-j}\le2$. See \cite[\S7]{P01}.
\end{idea}

Figure~\ref{II:f:step} shows how two such steps frame an indicator.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize,x=0.9cm,y=2.6cm]
\draw[-{Latex[length=2mm]}] (-6.6,0) -- (6.9,0) node[right] {$x$};
\draw[-{Latex[length=2mm]}] (-6.2,-0.08) -- (-6.2,1.28);
\draw[black!35] (-6.2,1) -- (6.2,1);
\draw[densely dotted,black!55] (-6.2,0.05) -- (6.2,0.05);
\draw[densely dotted,black!55] (-6.2,0.95) -- (6.2,0.95);
\foreach \y/\t in {0/$0$,1/$1$} {\node[left] at (-6.25,\y) {\t};}
\node[right] at (6.25,0.07) {$\epsilon$};
\node[right] at (6.25,0.93) {$1-\epsilon$};
\foreach \x in {-1.0,0.8,2.6} {\draw[densely dashed,black!45] (\x,0) -- (\x,1);}
\draw[black,very thick] (-6.2,0) -- (0.8,0) -- (0.8,1) -- (6.2,1);
\draw[figbleu,very thick] plot[domain=-6.2:6.2,samples=160] (\x,{0.5*(1+tanh(max(-3,min(3,3.6*(\x+0.1)))))});
\draw[figorange,very thick] plot[domain=-6.2:6.2,samples=160] (\x,{0.5*(1+tanh(max(-3,min(3,3.6*(\x-1.7)))))});
\foreach \x/\t in {-6.2/$-\mathfrak B$,-1.0/$z-2\delta$,0.8/$z$,2.6/$z+2\delta$,6.2/$\mathfrak B$}
  {\draw (\x,-0.03) -- (\x,0.03); \node[below] at (\x,-0.04) {\t};}
\node[figbleu,anchor=west] at (0.02,0.55) {$p^-$};
\node[figorange,anchor=west] at (2.15,0.38) {$p^+$};
\node[anchor=south] at (4.4,1.02) {$\ind_{x\ge z}$};
\draw[latex-latex,black!70] (-1.0,1.14) -- (0.8,1.14) node[midway,above] {$2\delta$};
\draw[latex-latex,black!70] (0.8,1.14) -- (2.6,1.14) node[midway,above] {$2\delta$};
\end{tikzpicture}
\caption{Two polynomials of Lemma~\ref{II:l:step}, with centres $z-\delta$ and $z+\delta$ (schematic). On $[-\mathfrak B,\mathfrak B]$ they take values in $[0,1]$; $p^-$ is at most $\epsilon$ left of $z-2\delta$ and at least $1-\epsilon$ right of $z$, and $p^+$ is at most $\epsilon$ left of $z$ and at least $1-\epsilon$ right of $z+2\delta$. They frame the indicator of $\{x\ge z\}$ up to $\epsilon$, at the cost of a shift $2\delta$ of the threshold; their degree is bounded, so their products can be transferred (Lemma~\ref{II:l:transfer}), and Lemma~\ref{II:l:coeffs} controls their growth outside $[-\mathfrak B,\mathfrak B]$.}\label{II:f:step}
\end{figure}

\section{Deterministic tools for the lower bound}\label{II:sec:tools}

This section bounds $\sM_n(D)$ from below by a sum over primes: by Fejér's kernel at a generic point (\S\S\ref{II:ss:fejer}--\ref{II:ss:reduction}), near a symmetry point, where the squares term adds $\frac12\log\frac1{2t\log q}$ (\S\ref{II:ss:squares}), and with the maximum localised in $\Imac$ (\S\ref{II:ss:localised}). Figure~\ref{II:f:F3} and Figure~\ref{II:f:chain} sum up the section.

\subsection{The Fejér inequality}\label{II:ss:fejer}

\begin{lemma}[Average by a positive kernel {\cite[\lemw~2.1]{P09}}]\label{II:l:kernel}
Let $M\ge1$ be an integer and $K(\varphi)=\sum_{\lvert m\rvert<M}\widehat K(m)e^{im\varphi}$ a real-valued non-negative trigonometric polynomial with $\widehat K(0)=1$. Let $(c_m)_{m\ge1}$ be real with $\sum_m\lvert c_m\rvert<\infty$ and $\psi(\varphi)=\sum_{m\ge1}c_m\cos(m\varphi)$. Then, for every $\vartheta\in\RR$,
\[\min_\RR\psi\le\sum_{1\le m<M}c_m\,\Re\bigl(\widehat K(m)e^{im\vartheta}\bigr)\le\max_\RR\psi .\]
\end{lemma}

\begin{proof}
As $K$ is real, $\widehat K(-m)=\overline{\widehat K(m)}$. For $m\ge1$, orthogonality gives $\frac1{2\pi}\int_0^{2\pi}K(\vartheta-\varphi)\cos(m\varphi)\,d\varphi=\Re(\widehat K(m)e^{im\vartheta})$ if $m<M$, and $0$ otherwise. The series $\psi$ converges normally, so $\frac1{2\pi}\int_0^{2\pi}K(\vartheta-\varphi)\psi(\varphi)\,d\varphi=\sum_{1\le m<M}c_m\Re(\widehat K(m)e^{im\vartheta})$. As $K\ge0$ has mean $\widehat K(0)=1$, the left-hand side is an average of the continuous function $\psi$.
\end{proof}

The \emph{Fejér kernel} of order $M\ge1$ is
\begin{equation}\label{II:e:fejer}
F_M(\varphi)=\sum_{\lvert m\rvert<M}\Bigl(1-\frac{\lvert m\rvert}M\Bigr)e^{im\varphi}=\frac1M\Bigl\lvert\sum_{k=0}^{M-1}e^{ik\varphi}\Bigr\rvert^2\ge0
\end{equation}
(expand the square: the difference $k-l=m$ occurs $M-\lvert m\rvert$ times). For $D\in\cH_n$, $m\ge1$, $M\ge1$ and $t\in\RR$, put
\begin{equation}\label{II:e:Phi}
\mathfrak l_D(m)=\sum_{(P,j):\ j\deg P=m}\frac{\chi_D(P)^j}j,\qquad\Phi_M(D;t)=\sum_{1\le m<M}\Bigl(1-\frac mM\Bigr)q^{-m/2}\,\mathfrak l_D(m)\cos(mt\log q),
\end{equation}
the first sum running over the pairs of a prime $P$ and an integer $j\ge1$.

\begin{theorem}[Fejér inequality {\cite[\thmw~2.2]{P09}}]\label{II:t:fejer}
Let $D\in\cH_n$, $M\ge1$ an integer and $t\in\RR$. Then
\begin{cadre}
\[\max_{\tau\in\RR}\log\bigl\lvert L(\tfrac12+i\tau,\chi_D)\bigr\rvert\ge\Phi_M(D;t).\]
\end{cadre}
More generally, for every kernel $K$ as in Lemma~\ref{II:l:kernel}, $\max_\tau\log\lvert L(\frac12+i\tau,\chi_D)\rvert\ge\sum_{1\le m<M}q^{-m/2}\mathfrak l_D(m)\Re\bigl(\widehat K(m)e^{-imt\log q}\bigr)$.
\end{theorem}

\begin{proof}
\emph{Step 1: no zero in the unit disc.} By \cite[\thmw~2.2]{PI}, the zeros of the polynomial $z\mapsto\cL(q^{-1/2}z,\chi_D)$ have modulus $1$, except, for even $n$, the zero $z=q^{1/2}$. So $\cL(q^{-1/2}z,\chi_D)$ does not vanish on $\lvert z\rvert<1$, and equals $1$ at $z=0$.

\emph{Step 2: coefficients of the logarithm.} Let $\mathfrak h$ be the holomorphic function on $\lvert z\rvert<1$ with $e^{\mathfrak h(z)}=\cL(q^{-1/2}z,\chi_D)$ and $\mathfrak h(0)=0$, and $\mathfrak h(z)=\sum_{m\ge1}c_mz^m$. For $\lvert u\rvert<1/q$, $L(s,\chi_D)=\sum_f\chi_D(f)\lvert f\rvert^{-s}$ and complete multiplicativity give the absolutely convergent Euler product $\cL(u,\chi_D)=\prod_P(1-\chi_D(P)u^{\deg P})^{-1}$; by~\eqref{II:e:Nq}, $\sum_P\sum_{j\ge1}\lvert u\rvert^{j\deg P}/j\le\frac1{1-\lvert u\rvert}\sum_d\frac{(q\lvert u\rvert)^d}d<\infty$, so $\cL(u,\chi_D)=e^{\mathfrak h_0(u)}$ with $\mathfrak h_0(u)=\sum_{m\ge1}\mathfrak l_D(m)u^m$. The functions $\mathfrak h_0(u)$ and $\mathfrak h(q^{1/2}u)$ are holomorphic on $\lvert u\rvert<1/q$, vanish at $0$ and have the same exponential, so they coincide, and $c_m=q^{-m/2}\mathfrak l_D(m)\in\RR$.

\emph{Step 3: circles of radius $r<1$.} For $0<r<1$, $\log\lvert\cL(q^{-1/2}re^{i\varphi},\chi_D)\rvert=\Re\,\mathfrak h(re^{i\varphi})=\sum_mc_mr^m\cos(m\varphi)$, with $\sum_m\lvert c_m\rvert r^m<\infty$. Lemma~\ref{II:l:kernel} with $(c_mr^m)$ and $\vartheta=-t\log q$ bounds $\sum_{1\le m<M}c_mr^m\Re(\widehat K(m)e^{-imt\log q})$ by $\max_{\lvert z\rvert=r}\log\lvert\cL(q^{-1/2}z,\chi_D)\rvert$, which is at most $\max_{\lvert z\rvert=1}\log\lvert\cL(q^{-1/2}z,\chi_D)\rvert$ by the maximum principle, that is, $\max_\tau\log\lvert L(\frac12+i\tau,\chi_D)\rvert$, as $L(\frac12+i\tau,\chi_D)=\cL(q^{-1/2}q^{-i\tau},\chi_D)$.

\emph{Step 4: limit.} Let $r\to1$ in the finite sum. For $K=F_M$, $\widehat K(m)=1-m/M$ is real.
\end{proof}

\subsection{Reduction to the sum over primes}\label{II:ss:reduction}

Inserting~\eqref{II:e:Phi} and separating the terms according to $j$,
\begin{equation}\label{II:e:dec}
\Phi_M=\Phi_M^{(1)}+\Phi_M^{(2)}+\Phi_M^{(\ge3)},\quad\Phi_M^{(j)}(D;t)=\frac1j\sum_{P:\ j\deg P<M}\Bigl(1-\frac{j\deg P}M\Bigr)\chi_D(P)^j\frac{\cos(jt\deg P\log q)}{\lvert P\rvert^{j/2}},
\end{equation}
$\Phi_M^{(\ge3)}=\sum_{j\ge3}\Phi_M^{(j)}$; all these sums are finite. In particular
\begin{equation}\label{II:e:Phi1}
\Phi_M^{(1)}(D;t)=\sum_{\deg P<M}\Bigl(1-\frac{\deg P}M\Bigr)\chi_D(P)\,a_P(t).
\end{equation}

\begin{lemma}[{\cite[\lemw~3.1]{P09}}]\label{II:l:j3}
For every $D\in\cH_n$, $M\ge1$ and $t\in\RR$, $\lvert\Phi_M^{(\ge3)}(D;t)\rvert\le\Theta_q<0.471$, where $\Theta_q$ is the constant of \cite[\lemw~3.2]{PI}.
\end{lemma}

\begin{proof}
For $M=1$ the sum is empty. For $M\ge2$, $\Phi_M^{(\ge3)}=\sum_{j\ge3}\sum_{j\deg P\le M-1}w_{P,j}\,(j\lvert P\rvert^{j/2})^{-1}$ with real weights $w_{P,j}=(1-\frac{j\deg P}M)\chi_D(P)^j\cos(jt\deg P\log q)$ of modulus $\le1$. The proof of \cite[\lemw~3.2]{PI} uses on its weights only that they have modulus $\le1$: $\sum_P\lvert P\rvert^{-j/2}\le\log\frac1{1-q^{1-j/2}}$ for $j\ge3$ by~\eqref{II:e:Nq}, and $\Theta_q=\sum_{j\ge3}\frac1j\log\frac1{1-q^{1-j/2}}\le\Theta_3<0.471$.
\end{proof}

\begin{lemma}[Fejér means of the logarithm {\cite[\lemw~3.2]{P09}}]\label{II:l:logmean}
For every integer $H\ge1$ and $x\in\RR$, $\sum_{1\le d<H}(1-\frac dH)\frac{\cos(dx)}d\ge-\log2$.
\end{lemma}

\begin{proof}
For $0<r<1$, $\psi_r(\varphi)=-\log\lvert1-re^{i\varphi}\rvert=\sum_{d\ge1}r^d\cos(d\varphi)/d>-\log2$, as $\lvert1-re^{i\varphi}\rvert<2$. Lemma~\ref{II:l:kernel} with $K=F_H$, the sequence $(r^d/d)$ and $\vartheta=x$ gives $\sum_{1\le d<H}(1-\frac dH)\frac{r^d\cos(dx)}d\ge-\log2$; let $r\to1$.
\end{proof}

For $D\in\cH_n$, put $S(D)=\sum_{P\mid D}\lvert P\rvert^{-1}$, as in \cite[\lemw~3.4]{PI}.

\begin{lemma}[Squares term {\cite[\lemw~3.3]{P09}}]\label{II:l:j2}
Let $M\ge2$ be even, $H=M/2$, $D\in\cH_n$, $t\in\RR$ and $x=2t\log q$. Then $\Phi^{(2)}_M(D;t)=\Phi^{(2),+}_M(t)-\Phi^{(2),-}_M(D;t)$, where
\begin{gather*}\Phi^{(2),+}_M(t)=\frac12\sum_{1\le d<H}\Bigl(1-\frac dH\Bigr)\frac{N_q(d)}{q^d}\cos(dx),\\ \Phi^{(2),-}_M(D;t)=\frac12\sum_{P\mid D,\ \deg P<H}\Bigl(1-\frac{\deg P}H\Bigr)\frac{\cos(x\deg P)}{\lvert P\rvert},\end{gather*}
$\Phi^{(2),-}_M(D;t)\le\frac12S(D)$, $\bigl\lvert\Phi^{(2),+}_M(t)-\frac12\sum_{1\le d<H}(1-\frac dH)\frac{\cos(dx)}d\bigr\rvert\le a_q$, and
\[\Phi_M^{(2)}(D;t)\ge-\tfrac12\log2-a_q-\tfrac12S(D)\ge-1.21-\tfrac12S(D).\]
\end{lemma}

\begin{proof}
$2\deg P<M$ means $\deg P<H$, and $1-2\deg P/M=1-\deg P/H$. As $\chi_D(P)^2=1-\ind_{P\mid D}$, grouping the primes by degree gives the decomposition, and each term of $\Phi^{(2),-}_M$ has modulus $\le\lvert P\rvert^{-1}$. By~\eqref{II:e:Nq}, the difference in the statement is $\le\frac12\sum_d2q^{-d/2}/d=a_q$, and Lemma~\ref{II:l:logmean} gives $\Phi^{(2),+}_M(t)\ge-\frac12\log2-a_q$. Finally $\frac12\log2+a_3=1.20778\ldots$.
\end{proof}

\begin{proposition}[Deterministic lower bound {\cite[\propw~3.4]{P09}}]\label{II:p:det}
Let $M\ge2$ be even. For every $D\in\cH_n$ and $t\in\RR$,
\begin{cadre}
\[\sM_n(D)\ge\Phi_M^{(1)}(D;t)-1.69-\tfrac12S(D).\]
\end{cadre}
\end{proposition}

\begin{proof}
Theorem~\ref{II:t:fejer}, \eqref{II:e:dec}, Lemma~\ref{II:l:j3} and Lemma~\ref{II:l:j2}; $0.471+1.21\le1.69$.
\end{proof}

\begin{lemma}[Prime factors of $D$ {\cite[\lemw~3.5]{P09}}]\label{II:l:div}\mbox{}
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item For every prime $P$, $\PP_D(P\mid D)\le\frac q{q-1}\lvert P\rvert^{-1}\le\frac3{2\lvert P\rvert}$.
\item For every integer $\nu\ge1$, $\PP_D\bigl(S(D)\ge2+\log\nu\bigr)\le q^{-\nu}$; and, for every $D$, $\sum_{P\mid D,\ \deg P\le\nu}\lvert P\rvert^{-1}\le1+\log\nu$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $f=\deg P\le n$ (otherwise the probability vanishes). $D\mapsto D/P$ maps $\{D\in\cH_n:P\mid D\}$ injectively into $\cH_{n-f}$, so $\PP_D(P\mid D)\le q^{n-f}/\lvert\cH_n\rvert=q^{-f}\frac q{q-1}$ by~\eqref{II:e:Nq}, and $\frac q{q-1}\le\frac32$.

(ii) By~\eqref{II:e:Nq}, $\sum_{P\mid D,\deg P\le\nu}\lvert P\rvert^{-1}\le\sum_{m\le\nu}\frac1m\le1+\log\nu$ for every $D$. By (i) and~\eqref{II:e:Nq}, $\EE_D\sum_{P\mid D,\deg P>\nu}\lvert P\rvert^{-1}\le\frac32\sum_{m>\nu}\frac{q^{-m}}m\le\frac38q^{-\nu}$, as $q\ge3$ and $\nu+1\ge2$; Markov's inequality bounds the probability that this sum is $\ge1$ by $q^{-\nu}$, and outside this event $S(D)<2+\log\nu$.
\end{proof}

\begin{corollary}[Passage to probability {\cite[\corw~3.6]{P09}}]\label{II:c:proba}
Let $M\ge2$ be even, $\nu\ge1$ an integer, $\mathcal Y$ a non-empty subset of $\RR$ and $y\in\RR$. Then
\begin{equation}\label{II:e:proba}
\PP_D\Bigl(\sM_n(D)\le y-2.69-\tfrac12\log\nu\Bigr)\le\PP_D\Bigl(\sup_{t\in\mathcal Y}\Phi_M^{(1)}(D;t)\le y\Bigr)+q^{-\nu}.
\end{equation}
If moreover $0<\theta'\le1$ and $\max\{4,\theta'n/2\}\le M\le n$, then, for every $x\in\RR$,
\begin{cadre}
\begin{equation}\label{II:e:reduction}
\begin{split}&\PP_D\Bigl(\sM_n(D)\le\log n-\tfrac34\log\log n-x-\log\tfrac2{\theta'}-2.69-\tfrac12\log\nu\Bigr)\\&\qquad\le\PP_D\Bigl(\sup_{t\in\mathcal Y}\Phi_M^{(1)}(D;t)\le\log M-\tfrac34\log\log M-x\Bigr)+q^{-\nu}.\end{split}
\end{equation}
\end{cadre}
\end{corollary}

\begin{proof}
If $\sup_{t\in\mathcal Y}\Phi_M^{(1)}(D;t)>y$ and $S(D)<2+\log\nu$, Proposition~\ref{II:p:det} at a point $t\in\mathcal Y$ with $\Phi_M^{(1)}(D;t)>y$ gives $\sM_n(D)>y-1.69-\frac12(2+\log\nu)$; Lemma~\ref{II:l:div}(ii) gives~\eqref{II:e:proba}. Under the condition on $M$, $\log M\ge\log n-\log\frac2{\theta'}$ and $0<\log\log M\le\log\log n$, so $y=\log M-\frac34\log\log M-x$ is at least $\log n-\frac34\log\log n-x-\log\frac2{\theta'}$.
\end{proof}

By Lemma~\ref{II:l:M}, Corollary~\ref{II:c:proba} applies to $M$ and $\theta$ of~\eqref{II:e:lengths}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\draw[black!70] (0.8,0) -- (15.2,0);
\fill[figorange!85!black] (0.8,0) circle (2pt);
\node[anchor=north west,figorange!85!black] at (0.45,-0.2) {symmetry point $t=0$};
\node at (2.2,0.25) {$\cdots$};
\foreach \jj in {2,...,8} {\fill[figorange!45] ({13.35-1.5*(\jj-1)},-0.15) rectangle ({13.65-1.5*(\jj-1)},0.15); \draw[figorange!80!black] ({13.35-1.5*(\jj-1)},-0.15) rectangle ({13.65-1.5*(\jj-1)},0.15);}
\draw[black!70] (13.5,0.1) -- (13.5,-0.1);
\node[below] at (13.5,-0.15) {$\frac\fp2$};
\node[below] at (12.0,-0.15) {$c_2=\frac\fp4$};
\node[below] at (10.5,-0.15) {$c_3$};
\node[below] at (9.0,-0.15) {$c_4$};
\node[anchor=north east,inner sep=1.5pt] at (5.85,-0.17) {$c_j$};
\draw[|-|,black!70] (12.0,0.5) -- (14.38,0.5);
\node[above] at (13.19,0.5) {$\Imac$};
\draw[densely dashed,black!45] (1.2,1.3) -- (15.2,1.3);
\node[anchor=west] at (15.2,1.3) {$0$};
\draw[figbleu,very thick] (11.02,1.3) -- (1.6,3.476);
\foreach \jj/\gg in {3/0.121,4/0.467,5/0.814,6/1.160,7/1.507,8/1.853}
  {\draw[densely dotted,black!50] ({13.5-1.5*(\jj-1)},0.15) -- ({13.5-1.5*(\jj-1)},{1.3+\gg}); \fill[figbleu] ({13.5-1.5*(\jj-1)},{1.3+\gg}) circle (1.7pt);}
\draw[black!70] (11.02,1.38) -- (11.02,1.22);
\node[anchor=south west] at (11.1,1.36) {$2t\log q=1$};
\node[anchor=south west,figbleu!80!black] at (3.3,3.25) {term $\frac12\log\frac1{2t\log q}$ of Proposition~\ref{II:p:squares}};
\node[anchor=south west] at (6.1,2.5) {$\frac12\,(jv-\log2\pi)$ at $t=c_j$};
\draw[black!45] (5.85,-0.15) -- (2.5,-1.6) (6.15,-0.15) -- (10.5,-1.6);
\fill[figorange!18] (2.5,-2.2) rectangle (10.5,-1.6);
\draw[figorange!80!black] (2.5,-2.2) rectangle (10.5,-1.6);
\draw[black!70] (2.5,-1.9) -- (10.5,-1.9);
\foreach \i in {0,...,16} {\draw[black!70] ({2.5+0.5*\i},-1.8) -- ({2.5+0.5*\i},-2.0);}
\fill[black!70] (6.5,-1.9) circle (1.5pt);
\node[below] at (6.5,-2.25) {$c_j=\fp\,2^{-j}$};
\node[anchor=west,align=left] at (10.7,-1.9) {grid $\cG^{(j)}$ : $2^{L_j}$ points,\\ step $\frac12\fp\,2^{-J}$};
\draw[decorate,decoration={brace,mirror,amplitude=4pt},black!75] (2.5,-2.85) -- (10.5,-2.85);
\node[below] at (6.5,-3.05) {$W_j$ : $\lvert t-c_j\rvert\le\frac14\fp\,2^{-i_j}$,\quad $i_j=i_0+j$,\quad $L_j=J-i_0-j$};
\node at (7.5,-4.0) {(a)};
\end{tikzpicture}

\medskip
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\fill[figbleuclair!30] (6.625,-0.05) rectangle (8.375,5.85);
\fill[figbleu!25] (0.5,0) -- plot[domain=0.5:14.5,samples=200] (\x,{2.6*(sin(deg(6*(\x-7.5)))/(6*(\x-7.5)))^2}) -- (14.5,0) -- cycle;
\draw[figbleu,thick] plot[domain=0.5:14.5,samples=200] (\x,{2.6*(sin(deg(6*(\x-7.5)))/(6*(\x-7.5)))^2});
\draw[-{Latex[length=2mm]},black!70] (0.3,0) -- (15.0,0) node[right] {$\tau$};
\foreach \xx/\lab in {0.5/{$t-\fp$},7.5/{$t$},14.5/{$t+\fp$}} {\draw[black!70] (\xx,0.08) -- (\xx,-0.08); \node[below] at (\xx,-0.1) {\lab};}
\foreach \xx/\lab in {4.0/{$0$},11.0/{$\fp$}} {\fill[figorange!85!black] (\xx,0) circle (1.8pt); \node[below,figorange!85!black] at (\xx,-0.1) {\lab};}
\draw[decorate,decoration={brace,mirror,amplitude=3pt},black!75] (6.625,-0.62) -- (8.375,-0.62);
\node[below] at (7.5,-0.75) {$\lvert\tau-t\rvert\le\frac\fp8$};
\draw[|-|,black!70] (5.75,-1.6) -- (9.25,-1.6);
\node[anchor=west] at (9.4,-1.6) {$\Imac=[\frac14\fp,\frac34\fp]$, when $t\in\cG$};
\node[anchor=west,figbleu!80!black] at (8.9,1.75) {kernel $F_M\bigl((\tau-t)\log q\bigr)$};
\node[anchor=west] at (8.9,1.2) {mass off the neighbourhood $\le8/M$};
\draw[black!45] (0.3,3.2) -- (14.8,3.2);
\draw[thick,black!80] plot[smooth,tension=0.55] coordinates {(0.5,5.0) (0.7,5.3) (1.0,4.7) (1.6,4.1) (2.2,3.4) (2.8,4.0) (3.4,3.5) (4.0,4.1) (4.6,3.5) (5.2,4.0) (5.8,3.4) (6.4,4.1) (7.0,4.7) (7.3,5.3) (7.8,4.6) (8.4,3.7) (9.0,4.2) (9.6,3.5) (10.2,4.1) (11.0,3.7) (11.8,4.1) (12.4,3.5) (13.0,4.2) (13.6,3.7) (14.2,4.6) (14.5,5.05)};
\fill[figorange] (7.3,5.3) circle (1.8pt);
\draw[densely dashed,figorange!85!black,thick] (6.625,4.85) -- (9.2,4.85);
\node[anchor=west,figorange!85!black] at (9.25,4.85) {$\Phi_M(D;t)-\varepsilon_F$};
\node[anchor=west] at (1.4,5.55) {$\log\lvert L(\tfrac12+i\tau,\chi_D)\rvert$};
\node at (7.5,-2.4) {(b)};
\end{tikzpicture}
\caption{(a) The dyadic windows of \S\ref{II:ss:windows} near the symmetry point $0$, in logarithmic scale in $t$; the widths of the windows are dilated. The window $W_j$, $j\ge2$, is centred at $c_j=\fp\,2^{-j}$ and carries the grid $\cG^{(j)}$ of~\eqref{II:e:window}. Top: the term $\frac12\log\frac1{2t\log q}$ that Proposition~\ref{II:p:squares} adds to $\Phi^{(1)}_M(D;t)$; it equals $\frac12(jv-\log2\pi)$ at $c_j$ and grows as the window approaches the symmetry point, while the number $2^{L_j}$ of grid points decreases. (b) The localised Fejér inequality (Proposition~\ref{II:p:fejerloc}), schematically. Bottom: the kernel of the representation~\eqref{II:e:repr}; its mass off $\lvert\tau-t\rvert\le\fp/8$ is at most $8/M$ (Lemma~\ref{II:l:mass}). Top: if $\Phi_M(D;t)\ge\varepsilon_F$, the maximum of $\log\lvert L\rvert$ on the neighbourhood is at least $\Phi_M(D;t)-\varepsilon_F$; for $t\in\cG$, the neighbourhood lies in $\Imac$ (Corollary~\ref{II:c:fejerloc}).}\label{II:f:F3}
\end{figure}

\subsection{The squares term near a symmetry point}\label{II:ss:squares}

\begin{lemma}[{\cite[\lemw~5.1]{P10}}]\label{II:l:fejer0}
Let $H\ge1$ be an integer and $x\in\,]0,1]$ with $Hx\ge2\pi\bigl(\lvert\log\frac{3x}2\rvert+\log2\bigr)$. Then
\[\sum_{1\le d<H}\Bigl(1-\frac dH\Bigr)\frac{\cos(dx)}d\ge\log\frac1x-\log\frac32-1 .\]
\end{lemma}

\begin{proof}
For $0<r<1$, the proof of Lemma~\ref{II:l:logmean} gives $\sum_{1\le d<H}(1-\frac dH)\frac{r^d\cos(dx)}d=I_r:=\frac1{2\pi}\int_{x-\pi}^{x+\pi}F_H(x-\varphi)\psi_r(\varphi)\,d\varphi$. On $[\frac x2,\frac{3x}2]$, contained in this period as $x\le1$, $\lvert1-re^{i\varphi}\rvert\le(1-r)+2\sin\frac\varphi2\le(1-r)+\frac{3x}2$, so $\psi_r\ge h_r:=-\log((1-r)+\frac{3x}2)$; everywhere $\psi_r>-\log2$. With $\beta=x-\varphi$, $\varphi\notin[\frac x2,\frac{3x}2]$ means $\lvert\beta\rvert>\frac x2$; as $\lvert\sin\frac\beta2\rvert\ge\frac{\lvert\beta\rvert}\pi$ on $[-\pi,\pi]$, $F_H(\beta)=\frac1H\sin^2(\frac{H\beta}2)/\sin^2\frac\beta2\le\frac{\pi^2}{H\beta^2}$, and the mass $1-\mathfrak g$ of $F_H$ outside $[\frac x2,\frac{3x}2]$ is $\le\frac1\pi\int_{x/2}^\infty\frac{\pi^2}{H\beta^2}d\beta=\frac{2\pi}{Hx}$. As $F_H\ge0$ has mean $1$, $I_r\ge h_r\mathfrak g-(1-\mathfrak g)\log2\ge h_r-(\lvert h_r\rvert+\log2)\frac{2\pi}{Hx}$ (consider the signs of $h_r$). As $r\to1$, $h_r\to\log\frac1x-\log\frac32$, and the hypothesis bounds the last term by $1$.
\end{proof}

\begin{proposition}[Squares term near a symmetry point {\cite[\propw~5.2]{P10}}]\label{II:p:squares}
Let $M\ge2$ be even, $D\in\cH_n$ and $t\in\RR$ with $x=2t\log q\in\,]0,1]$ and $Mx\ge4\pi\bigl(\lvert\log\frac{3x}2\rvert+\log2\bigr)$. Then
\begin{cadre}
\[\sM_n(D)\ge\Phi^{(1)}_M(D;t)+\frac12\log\frac1{2t\log q}-2.05-\tfrac12S(D).\]
\end{cadre}
\end{proposition}

\begin{proof}
With $H=M/2$, the hypothesis reads $Hx\ge2\pi(\lvert\log\frac{3x}2\rvert+\log2)$; Lemma~\ref{II:l:fejer0} and Lemma~\ref{II:l:j2} give $\Phi^{(2),+}_M(t)\ge\frac12\log\frac1x-\frac12\log\frac32-\frac12-a_q$. By Theorem~\ref{II:t:fejer}, \eqref{II:e:dec}, Lemma~\ref{II:l:j3} and Lemma~\ref{II:l:j2}, $\sM_n(D)\ge\Phi^{(1)}_M(D;t)+\Phi^{(2),+}_M(t)-\frac12S(D)-0.471$; and $0.471+\frac12\log\frac32+\frac12+a_3\le2.0351$.
\end{proof}

At the centre $c_j=\fp2^{-j}$ of the window $W_j$, $\frac12\log\frac1{2c_j\log q}=\frac12(jv-\log2\pi)$: the bonus grows by $\frac v2$ per halving of the distance to the symmetry point.

\subsection{Localised Fejér inequality}\label{II:ss:localised}

\begin{lemma}[Integral representation {\cite[\lemw~6.1]{P10}}]\label{II:l:repr}
Let $D\in\cH_n$, $M\ge1$ an integer and $t\in\RR$. The function $\tau\mapsto\log\lvert L(\frac12+i\tau,\chi_D)\rvert$ is integrable on $[t-\fp,t+\fp]$, and
\begin{equation}\label{II:e:repr}
\Phi_M(D;t)=\frac{\log q}{2\pi}\int_{t-\fp}^{t+\fp}F_M\bigl((\tau-t)\log q\bigr)\log\bigl\lvert L(\tfrac12+i\tau,\chi_D)\bigr\rvert\,d\tau .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Factorisation.} By Step~1 of the proof of Theorem~\ref{II:t:fejer}, $\cL(q^{-1/2}z,\chi_D)=\prod_{k\le d'}(1-z/z_k)$, with $d'$ its degree and zeros $z_k=\lvert z_k\rvert e^{i\alpha'_k}$, $\lvert z_k\rvert\ge1$.

\emph{Domination.} For $0<r\le1$, $s'=r/\lvert z_k\rvert\in\,]0,1]$ and $\beta=\varphi-\alpha'_k$, $\lvert1-s'e^{i\beta}\rvert^2\in[\sin^2\beta,4]$, so $\bigl\lvert\log\lvert1-s'e^{i\beta}\rvert\bigr\rvert\le\log2+\lvert\log\lvert\sin\beta\rvert\rvert$. Hence $\psi^{\cL}_r(\varphi)=\log\lvert\cL(q^{-1/2}re^{i\varphi},\chi_D)\rvert$ satisfies $\lvert\psi^{\cL}_r\rvert\le\mathfrak H(\varphi)=\sum_{k\le d'}(\log2+\lvert\log\lvert\sin(\varphi-\alpha'_k)\rvert\rvert)$, and $\int_0^{2\pi}\mathfrak H=4\pi d'\log2<\infty$, as $\int_0^{2\pi}\lvert\log\lvert\sin u\rvert\rvert\,du=2\pi\log2$.

\emph{The case $r<1$.} By Steps~2--3 of the proof of Theorem~\ref{II:t:fejer} and the proof of Lemma~\ref{II:l:kernel} with $K=F_M$ and $\vartheta=-t\log q$, $\frac1{2\pi}\int_0^{2\pi}F_M(-t\log q-\varphi)\psi^{\cL}_r(\varphi)\,d\varphi=\sum_{1\le m<M}(1-\frac mM)c_mr^m\cos(mt\log q)$.

\emph{Limit.} As $r\to1$, the right-hand side tends to $\Phi_M(D;t)$; off the finite set $\{\alpha'_k:\lvert z_k\rvert=1\}+2\pi\ZZ$, $\psi^{\cL}_r\to\psi^{\cL}_1$; as $0\le F_M\le M$ and $\lvert\psi^{\cL}_r\rvert\le\mathfrak H$, dominated convergence gives $\Phi_M(D;t)=\frac1{2\pi}\int_0^{2\pi}F_M(-t\log q-\varphi)\psi^{\cL}_1(\varphi)\,d\varphi$. By periodicity we integrate over $[-t\log q-\pi,-t\log q+\pi]$ and put $\varphi=-\tau\log q$; then $\psi^{\cL}_1(-\tau\log q)=\log\lvert L(\frac12+i\tau,\chi_D)\rvert$, which gives~\eqref{II:e:repr} and the integrability.
\end{proof}

\begin{lemma}[Mass of the kernel off a neighbourhood {\cite[\lemw~6.2]{P10}}]\label{II:l:mass}
Let $M\ge1$ be an integer and $0<a\le\pi$. Then $\frac1{2\pi}\int_{-\pi}^\pi F_M=1$ and $\frac1{2\pi}\int_{a\le\lvert\psi\rvert\le\pi}F_M(\psi)\,d\psi\le\frac\pi{Ma}$.
\end{lemma}

\begin{proof}
The first equality is orthogonality. For $0<\lvert\psi\rvert\le\pi$, the geometric sum gives $\lvert\sum_{k<M}e^{ik\psi}\rvert\le1/\lvert\sin(\psi/2)\rvert\le\pi/\lvert\psi\rvert$, so $0\le F_M(\psi)\le\frac{\pi^2}{M\psi^2}$, and $\frac1\pi\int_a^\pi\frac{\pi^2}{M\psi^2}\,d\psi\le\frac\pi{Ma}$.
\end{proof}

\begin{proposition}[Localised Fejér inequality {\cite[\propw~6.3]{P10}}]\label{II:p:fejerloc}
Let $n_0(q)$ be the integer of \cite[\lemw~3.5]{PI}, $n\ge n_0(q)$, $D\in\cH_n$, $M\ge16$ an integer, $t\in\RR$ and $\varepsilon_F=\frac{16\,n\log q}{M\,N}$. If $\Phi_M(D;t)\ge\varepsilon_F$, then
\begin{cadre}
\[\max_{\lvert\tau-t\rvert\le\fp/8}\log\bigl\lvert L(\tfrac12+i\tau,\chi_D)\bigr\rvert\ge\Phi_M(D;t)-\varepsilon_F .\]
\end{cadre}
\end{proposition}

\begin{proof}
Let $f(\tau)=\log\lvert L(\frac12+i\tau,\chi_D)\rvert$, upper semicontinuous, and $\bar f$ its maximum over the compact $V=\{\lvert\tau-t\rvert\le\fp/8\}$. Let $\mathfrak g=\frac{\log q}{2\pi}\int_VF_M((\tau-t)\log q)\,d\tau=\frac1{2\pi}\int_{\lvert\psi\rvert\le\pi/8}F_M(\psi)\,d\psi$; by Lemma~\ref{II:l:mass} with $a=\frac\pi8$, $1-\mathfrak g\le\frac8M\le\frac12$. By Lemma~\ref{II:l:repr}, $f$ is integrable, hence finite almost everywhere, so $\bar f>-\infty$; as $f\le \bar f$ on $V$ and $f\le\sM_n(D)$ elsewhere, $\Phi_M(D;t)\le\mathfrak g\bar f+(1-\mathfrak g)\sM_n(D)$. Theorem~\ref{II:t:fejer} with $M=1$ (empty sum) gives $\sM_n(D)\ge0$, and \cite[\lemw~3.5]{PI} gives $\sM_n(D)\le2n\log q/N$; hence $(1-\mathfrak g)\sM_n(D)\le\varepsilon_F$ and $\mathfrak g\bar f\ge\Phi_M(D;t)-\varepsilon_F\ge0$. As $\mathfrak g\in[\frac12,1]$, $\bar f\ge0$ and $\bar f\ge\mathfrak g\bar f$.
\end{proof}

\begin{corollary}[On the grid {\cite[\corw~6.4]{P10}}]\label{II:c:fejerloc}
Let $g\ge1$ and $n\ge n_0(q)$ with $L_1\ge2$, and let $M$, $\theta$, $\cG$ be those of~\eqref{II:e:lengths} and~\eqref{II:e:grid}. For every $D\in\cH_n$ and $t\in\cG$ with $\Phi_M(D;t)\ge32\log q/(\theta N)$,
\[\max_{\tau\in\Imac}\log\bigl\lvert L(\tfrac12+i\tau,\chi_D)\bigr\rvert\ge\Phi_M(D;t)-\frac{32\log q}{\theta N}.\]
\end{corollary}

\begin{proof}
$J=i_0+g+L_1\ge9$, so $M\ge16$, and $M\ge\theta n/2$ (Lemma~\ref{II:l:M}); so $\varepsilon_F\le32\log q/(\theta N)$, and Proposition~\ref{II:p:fejerloc} applies. For $t=t_b\in\cG$, $\lvert t-\frac12\fp\rvert\le\frac14\fp\,2^{-i_0}\le\frac\fp{256}$, so $\{\lvert\tau-t\rvert\le\frac\fp8\}\subset[\frac12\fp-(\frac18+\frac1{256})\fp,\frac12\fp+(\frac18+\frac1{256})\fp]\subset\Imac$.
\end{proof}

Figure~\ref{II:f:F3} illustrates \S\S\ref{II:ss:squares}--\ref{II:ss:localised}, and Figure~\ref{II:f:chain} sums up the three lower bounds of this section.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize,
  bx/.style={draw=black!70,rounded corners=2pt,fill=figbleuclair!25,align=flush center,text width=4.3cm,minimum height=1.35cm,inner sep=2.5pt},
  th/.style={bx,fill=figbleu!20,draw=figbleu,line width=0.7pt},
  fl/.style={-{Latex[length=1.8mm]},black!75,line width=0.5pt}]
\node[th,text width=13.8cm] (fej) at (0,0) {Fejér inequality (Theorem~\ref{II:t:fejer}), for every $t\in\RR$ and every integer $M\ge1$:\\[2pt] $\sM_n(D)\ge\Phi_M(D;t)=\Phi^{(1)}_M(D;t)+\Phi^{(2)}_M(D;t)+\Phi^{(\ge3)}_M(D;t)$,\qquad $\lvert\Phi^{(\ge3)}_M\rvert\le0.471$};
\node[bx] (gen) at (-4.75,-2.25) {generic point, $M$ even\\[2pt] $\sM_n\ge\Phi^{(1)}_M-1.69-\frac12S(D)$\\[2pt] (Proposition~\ref{II:p:det})};
\node[bx] (sq) at (0,-2.25) {$x=2t\log q\in\,]0,1]$, $Mx$ large\\[2pt] $\sM_n\ge\Phi^{(1)}_M+\frac12\log\frac1x-2.05$\\[1pt] $-\frac12S(D)$\quad(Proposition~\ref{II:p:squares})};
\node[bx] (loc) at (4.75,-2.25) {$t\in\cG$, $n\ge n_0(q)$, $\Phi_M\ge\frac{32\log q}{\theta N}$\\[2pt] $\max_{\Imac}\log\lvert L\rvert\ge\Phi_M-\frac{32\log q}{\theta N}$\\[1pt] (Corollary~\ref{II:c:fejerloc})};
\node[bx,text width=13.8cm,fill=black!5] (div) at (0,-4.35) {Prime factors of $D$ (Lemma~\ref{II:l:div}): $S(D)<2+\log\nu$ outside an event of probability $\le q^{-\nu}$;\\[2pt] hence (Corollary~\ref{II:c:proba})\ \ $\PP_D\bigl(\sM_n\le y-2.69-\frac12\log\nu\bigr)\le\PP_D\bigl(\sup_{t\in\mathcal Y}\Phi^{(1)}_M(D;t)\le y\bigr)+q^{-\nu}$};
\draw[fl] (fej.south-|gen.north) -- (gen.north);
\draw[fl] (fej.south-|sq.north) -- (sq.north);
\draw[fl] (fej.south-|loc.north) -- (loc.north);
\draw[fl] (gen.south) -- (gen.south|-div.north);
\draw[fl] (sq.south) -- (sq.south|-div.north);
\end{tikzpicture}
\caption{The deterministic lower bounds of \S\ref{II:sec:tools}. The generic bound feeds the lower bound at precision $O(1)$ on the grid $\cG$ (\S4); the squares term near a symmetry point, used in the windows $W_j$ with $2t\log q\approx\pi2^{1-j}$, gives the extra $\frac12(jv-\log2\pi)$ that makes the exponent $1$ on the period (\S6); the localised bound transfers a lower bound on $\cG$ to the macroscopic window (\S5).}\label{II:f:chain}
\end{figure}


\section{Lower bound at precision \texorpdfstring{$O(1)$}{O(1)}}\label{II:sec:O1}

By Corollary~\ref{II:c:proba}, a lower bound for $\sM_n(D)$ follows from a lower bound for $\sup_{t\in\cG}\Phi^{(1)}_M(D;t)$ on the grid $\cG$ of~\eqref{II:e:grid}. This section bounds the probability of the latter from below, following \cite{P09}. On the grid, $\Phi^{(1)}_M$ is the sum of a prefix and of the blocks $\zeta^D_j$, $g<j\le L$ (Lemma~\ref{II:l:dec}); a point $t\in\cG$ is good if the path $(\zeta^D_j(t))_{g<j\le L}$ stays in a tube, below a barrier, and ends in a terminal window (Definition~\ref{II:d:tube}). The good points are counted with a positive polynomial weight (Definition~\ref{II:d:weight}), whose moments are those of the local model by the transfer lemma; the weighted Paley--Zygmund inequality (Proposition~\ref{II:p:PZ}) turns two moments into a probability. Subsections~4.1--4.2 set up the grid, the tube, the weight and the inequality; \S\S4.3--4.4 compute the moments in the local model, and \S4.5 concludes.

\textbf{Families.} Subsections~4.1--4.5 are written in \emph{family F0}: the grid $\cG$ of~\eqref{II:e:grid} and the tubes $\fA(A,x,w)$ of Definition~\ref{II:d:tube} with $(A,x,w)$ near $\mathsf K$ of~\eqref{II:e:K}. The forms of their statements used in \S\S5--7, in family F1 (the dyadic windows $W_j$ of \S\ref{II:ss:windows}), family F2 (other tubes and radii) and family F3 (the parameters of \cite{EXP}), are stated in \S4.6, with their sources. No statement is written for a product of families.

Throughout this section, $n$, $g$, $J$, $M$, $\theta$, $L$, $L_1$ are those of~\eqref{II:e:lengths}, with $L_1\ge2$, and $\mathsf D_j=2^{i_0+j-1}$.

\subsection{Grid, blocks, tube}\label{II:ss:tube}

The grid $\cG$, its nodes and the depth of a pair are defined in \S\ref{II:ss:grid}; Lemmas~\ref{II:l:M} and~\ref{II:l:grid} give the integer $M$ and the geometry of $\cG$.

\textbf{Reading of the local statements of \cite{P06}.} In \cite[\S1.1]{P06}, a constant $c\in\,]0,\frac12[$ is fixed; we take $c=\frac14$. For an integer $\tilde n\ge16$, $J_*(\tilde n)$ denotes there the largest integer $j\ge1$ with $2^{j+1}j^{16}\le\tilde n/4$.

\begin{lemma}[{\cite[\lemw~4.2]{P09}}]\label{II:l:Jstar}
The function $\tilde n\mapsto J_*(\tilde n)$ is non-decreasing, and every integer $j\ge1$ is a value $J_*(\tilde n)$ with $\tilde n\ge16$. Consequently, if an assertion $\mathfrak E(j)$ on an integer $j\ge1$ holds for $j=J_*(\tilde n)$ for every $\tilde n\ge\tilde n_0$, where $\tilde n_0\ge16$, then $\mathfrak E(j)$ holds for every integer $j>J_*(\tilde n_0)$.
\end{lemma}

\begin{idea}
The set of $j$ with $2^{j+1}j^{16}\le\tilde n/4$ grows with $\tilde n$; for $\tilde n=4\cdot2^{j+1}j^{16}$, $J_*(\tilde n)=j$. If $j>J_*(\tilde n_0)$ and $J_*(\tilde n)=j$, monotonicity forces $\tilde n\ge\tilde n_0$.
\end{idea}

\textbf{Convention.} The statements of \cite[\S7]{P06} cited here concern the local model and objects (mesh, blocks, events) defined from the single integer $J_*$; their hypothesis on $n$ is ``$n$ large enough'', the threshold depending on $q$ and, according to the statement, on $g$. By Lemma~\ref{II:l:Jstar}, each of them holds with any integer $J$ in place of $J_*$, provided $J\ge J^\circ_0(q,g)$, where $J^\circ_0(q,g)$ is an integer, non-decreasing in $g$, that suits the finitely many statements of \cite[\S7]{P06} cited in this paper. The phrase ``for $J\ge J^\circ_0(q,g)$'' refers to this reading, with the integer $J$ of~\eqref{II:e:lengths}.

\textbf{Blocks.} For $D\in\cH_n$, $t\in\RR$ and $j\ge1$, put
\begin{equation}\label{II:e:zeta}
\zeta_j(t)=Y^\loc_{i_0+j}(t),\qquad\zeta^D_j(t)=Y_{i_0+j}(D;t);
\end{equation}
the index $j$ is \emph{relative}. The primes of $\cD_{i_0+j}$ are those of degree $d$ with $\mathsf D_j<d\le2\mathsf D_j$, and $\mathsf D_j\ge64$. The families $(\zeta_j(t))_{t\in\RR}$, $j\ge1$, are independent under $\Ploc$.

\begin{lemma}[Decomposition of the field {\cite[\lemw~4.4]{P09}}]\label{II:l:dec}
For every $D\in\cH_n$ and $t\in\RR$,
\begin{equation}\label{II:e:decfield}
\Phi^{(1)}_M(D;t)=\sum_{i=0}^{i_0+g}Y_i(D;t)+\sum_{g<j\le L}\zeta^D_j(t)-E_M(D;t),\qquad E_M(D;t)=\sum_{\deg P\le M}\frac{\deg P}M\,\chi_D(P)\,a_P(t).
\end{equation}
\end{lemma}

\begin{proof}
In~\eqref{II:e:Phi1} the weight $1-\deg P/M$ vanishes for $\deg P=M$, so $\Phi^{(1)}_M(D;t)=\sum_{\deg P\le M}\chi_D(P)a_P(t)-E_M(D;t)$. As $M=2^J$ and $J=i_0+L$, the blocks $\cD_0,\dots,\cD_{i_0+L}$ partition the primes of degree at most $M$; we separate the blocks of index $i\le i_0+g$ from those of index $i_0+j$, $g<j\le L$.
\end{proof}

\begin{lemma}[Variance of a block on the grid {\cite[\lemw~4.5]{P09}}]\label{II:l:var}
For every $t\in\cG$ and $j\ge1$:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $V_{i_0+j}(t)\le\sum_{P\in\cD_{i_0+j}}\lvert P\rvert^{-1}\le v$;
\item $\bigl\lvert\Var_\loc\zeta_j(t)-\frac v2\bigr\rvert\le\frac1{\mathsf D_j}$ and $\frac v4\le\Var_\loc\zeta_j(t)\le v$;
\item for every $\lambda\in\RR$, $\Eloc e^{\lambda\zeta_j(t)}\le e^{v\lambda^2/2}\le e^{\lambda^2/2}$.
\end{enumerate}
Assertions~(i) and~(iii) hold for every $t\in\RR$.
\end{lemma}

\begin{proof}
Write $\mathsf D=\mathsf D_j$ and $\varphi=t\log q$. (i) is Lemma~\ref{II:l:trig}(iv). (iii) The $\xi_P$ are independent and $\Eloc e^{x\xi_P}\le e^{x^2/2}$, so $\Eloc e^{\lambda\zeta_j(t)}\le\exp(\frac{\lambda^2}2V_{i_0+j}(t))$; apply (i) and $v\le1$.

(ii) As the $\xi_P$ are independent and centred with $\Eloc\xi_P^2=\frac{\lvert P\rvert}{\lvert P\rvert+1}$,
\[\Var_\loc\zeta_j(t)=\sum_{\mathsf D<d\le2\mathsf D}\frac{N_q(d)}{q^d+1}\cos^2(d\varphi).\]
By~\eqref{II:e:Nq}, $\frac{N_q(d)}{q^d+1}\le\frac1d$; and, with $x=q^{-d/2}$, $N_q(d)q^{-d}\ge\frac1d(1-2x)$, $\frac{q^d}{q^d+1}\ge1-x^2$ and $(1-2x)(1-x^2)\ge1-3x$, so $\frac{N_q(d)}{q^d+1}\ge\frac1d(1-3q^{-d/2})$. With $\cos^2=\frac12(1+\cos2\,\cdot)$,
\begin{gather*}\tfrac12H+\tfrac12S-R\le\Var_\loc\zeta_j(t)\le\tfrac12H+\tfrac12S,\\ H=\sum_{\mathsf D<d\le2\mathsf D}\frac1d,\qquad S=\sum_{\mathsf D<d\le2\mathsf D}\frac{\cos(2d\varphi)}d,\qquad R=3\sum_{d>\mathsf D}\frac{q^{-d/2}}d.\end{gather*}
By the proof of Lemma~\ref{II:l:trig}, $v-\frac1{2\mathsf D}\le H\le v$. For $m\ge\mathsf D$, $C'_m=\sum_{d=\mathsf D+1}^m\cos(2d\varphi)$ has modulus $\le1/\lvert\sin\varphi\rvert\le\sqrt2$, by Lemma~\ref{II:l:grid}(i). Abel summation, $S=\frac{C'_{2\mathsf D}}{2\mathsf D}+\sum_{d=\mathsf D+1}^{2\mathsf D-1}C'_d(\frac1d-\frac1{d+1})$, gives $\lvert S\rvert\le\sqrt2(\frac1{2\mathsf D}+\frac1{\mathsf D+1}-\frac1{2\mathsf D})\le\frac{\sqrt2}{\mathsf D}$. As $q\ge3$ and $\mathsf D\ge64$, $R\le\frac3{\mathsf D}\cdot\frac{q^{-(\mathsf D+1)/2}}{1-q^{-1/2}}\le\frac{10^{-2}}{\mathsf D}$. Hence $\frac v2-\frac1{4\mathsf D}-\frac{\sqrt2}{2\mathsf D}-\frac{10^{-2}}{\mathsf D}\le\Var_\loc\zeta_j(t)\le\frac v2+\frac{\sqrt2}{2\mathsf D}$, which gives the first bound; and $\frac1{\mathsf D}\le0.016\le\frac v4$.
\end{proof}

For $t,t'\in\RR$ and $j\ge1$, the covariance of $\zeta_j(t)$ and $\zeta_j(t')$ is, up to the factor $\frac{\lvert P\rvert}{\lvert P\rvert+1}$, the sum $C_{i_0+j}(t,t')$ of~\eqref{II:e:SC}.

\begin{lemma}[Entries of a pair on the grid {\cite[Fact~4.6]{P09}}, {\cite[\lemw s~7.2(a), (b), 7.3]{P06}}]\label{II:l:cov}
For $J\ge J^\circ_0(q,g)$:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item for $t\ne t'$ in $\cG$ of depth $k'$ and $j\ge1$, $\sum_{P\in\cD_{i_0+j}}(a_P(t)-a_P(t'))^2\le\frac{\pi^2}4\,4^{j-k'}$;
\item for $t\ne t'$ in $\cG$ of depth $k'$ and $j>k'$, $\lvert C_{i_0+j}(t,t')\rvert\le6\cdot2^{-(j-k')}$;
\item let $1\le s\le g$ and $\mathsf u\ne\mathsf u'$ two nodes of generation $g$, multiples of $2^s$; for $t\in\cG_{\mathsf u}$, $t'\in\cG_{\mathsf u'}$ and $j>g$, $\lvert C_{i_0+j}(t,t')\rvert\le6\cdot2^{-s-(j-g)}$ and $\sum_{g<j\le L}\lvert C_{i_0+j}(t,t')\rvert\le6\cdot2^{-s}$.
\end{enumerate}
\end{lemma}

\begin{idea}
The proofs of Lemma~\ref{II:l:entries}(a), (b) and~(e) apply with $i_0$ in place of $i_j$ and Lemma~\ref{II:l:grid}(ii)--(iii) in place of Lemma~\ref{II:l:geo}(iv): the differences $a_P(t)-a_P(t')$ are bounded by the Lipschitz bound, the term $\frac12\mathfrak C_{i_0+j}(t-t')$ of Lemma~\ref{II:l:trig}(iii) by Lemma~\ref{II:l:trig}(i) and the depth, and the term $\frac12\mathfrak C_{i_0+j}(t+t')$ by Lemma~\ref{II:l:trig}(i), since $(t+t')\log q\in[\frac\pi2,\frac{3\pi}2]$ by Lemma~\ref{II:l:grid}(i). Two nodes multiple of $2^s$ give pairs of depth $\le g-s$. See \cite[\S7.2]{P06}.
\end{idea}

\textbf{The tube.} A \emph{path} is identified with the sequence $y=(y_j)_{g<j\le L}\in\RR^{L_1}$ of its increments. For $g\le r\le L$ put
\begin{equation}\label{II:e:barrier}
\sbr_r=\frac34\log\frac{L-r+1}{L_1},\qquad\text{so that}\quad\sbr_L=-\frac34\log L_1 .
\end{equation}

\begin{definition}[Tube {\cite[\defw~4.7]{P09}}]\label{II:d:tube}
For $A,x\in\RR$ and $w>0$, $\fA(A,x,w)$ is the set of paths $y\in\RR^{L_1}$ such that
\begin{cadre}
\begin{gather*}
\sum_{g<i\le r}y_i-v(r-g)\le A+\sbr_r\qquad(g<r<L),\\
\sum_{g<i\le L}y_i-vL_1\in\bigl[\sbr_L-x-w,\ \sbr_L-x\bigr].
\end{gather*}
\end{cadre}
For $t\in\RR$, $\cA^g_t(A,x,w)=\{(\zeta_j(t))_{g<j\le L}\in\fA(A,x,w)\}$; we write $\cA^{g,(J)}_t$ when the integer $J$ must be specified.
\end{definition}

The event $\cA^g_t(A,x,w)$ is the event of the counter of \cite[\S7.2]{P06}, written for the integer $J$. The domain of the parameters of \cite[\thmw~7.23]{P06} is
\begin{equation}\label{II:e:K}
\mathsf K=[2,6]\times[-\tfrac18,2]\times[1,2].
\end{equation}

\begin{lemma}[Deformation of a path {\cite[\lemw~4.8]{P09}}]\label{II:l:deform}
Let $u\in\fA(A,x,w)$, $y\in\RR^{L_1}$, $e_r=\sum_{g<i\le r}(u_i-y_i)$ for $g<r\le L$, $\rho\ge0$ and $c\ge0$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item If $e_r\ge-\rho$ for every $g<r\le L$ and $e_L\le c+\rho$, then $y\in\fA(A+\rho,\,x-\rho,\,w+c+2\rho)$.
\item In particular, if $\lvert e_r\rvert\le\rho$ for every $g<r\le L$, then $y\in\fA(A+\rho,\,x-\rho,\,w+2\rho)$.
\end{enumerate}
\end{lemma}

\begin{lemma}[Unit windows {\cite[\lemw~4.9]{P09}}]\label{II:l:unit}
For $A,x\in\RR$ and $w>0$, $\fA(A,x,w)\subset\bigcup_{0\le m<\lceil w\rceil}\fA(A,x+m,1)$.
\end{lemma}

\begin{idea}[of Lemmas~\ref{II:l:deform} and~\ref{II:l:unit}]
For $g<r<L$, $\sum_{g<i\le r}y_i-v(r-g)=\sum_{g<i\le r}u_i-v(r-g)-e_r\le A+\sbr_r+\rho$; at $r=L$, the terminal value of $y$ is that of $u$ minus $e_L\in[-\rho,c+\rho]$, so it lies in $[\sbr_L-(x-\rho)-(w+c+2\rho),\sbr_L-(x-\rho)]$. For Lemma~\ref{II:l:unit}, the terminal interval of length $w$ is covered by $\lceil w\rceil$ intervals of length $1$, and the barrier does not depend on $x$ and $w$.
\end{idea}

\textbf{Parameters.} For $g<j\le L$ put
\begin{equation}\label{II:e:d}
d_j=\min\{j-g,\ L-j\},\qquad\sd_j=\min\{i_0+j,\ J_n-i_0-j\}.
\end{equation}
Let $K_A\ge1$ be real. The \emph{radii} and the \emph{finenesses} are
\begin{equation}\label{II:e:param}
\boxed{\ A_j=K_A(1+d_j),\qquad\Delta_j=\max\{2^{20},\ \sd_j^{\,4}\}\qquad(g<j\le L).\ }
\end{equation}
Put $\cU_j=[0,\Delta_j^{-1}]$, $\cU_j^+=[-\Delta_j^{-10},\ \Delta_j^{-1}+\Delta_j^{-10}]$ and the \emph{tolerance}
\begin{equation}\label{II:e:rhotol}
\rho_{\mathrm{tol}}=\sum_{g<j\le L}\bigl(\Delta_j^{-1}+2\Delta_j^{-10}\bigr).
\end{equation}
The base parameters of the tube are $(A_\circ,x_\circ,w_\circ)=(3,1,\frac32)$, and the set of \emph{admissible paths} is
\begin{equation}\label{II:e:U}
\boxed{\ \mathbb U=\bigl\{u\in\fA(A_\circ,x_\circ,w_\circ):\ \lvert u_j\rvert\le A_j\ \ (g<j\le L)\bigr\},\ }
\end{equation}
a bounded Borel subset of $\RR^{L_1}$.

\textbf{Hypotheses.} Let $g_*=g_*(q)$ be the integer of \cite[\propw~7.9]{P06}, and $C_\flat\ge1$, $C_\circledast\ge1$, $\mathsf N\ge2$ reals. We consider:
\begin{itemize}[leftmargin=2.6em]
\item[$(\mathrm H_A)$] the radii are those of~\eqref{II:e:param}: $A_j=K_A(1+d_j)$;
\item[$(\mathrm H_g)$] $g\ge\max\{g_*,9\}$ and, for every $g<j\le L$, $12\,000\,A_j^2+\log C_\flat\le\frac12\mathsf D_j\log q$;
\item[$(\mathrm H_\Delta)$] for every $g<j\le L$, $\Delta_j\ge2^{20}$, $A_j+2\le\frac14\Delta_j^{120}$ and $\Delta_j^{18}\ge C_\circledast A_j^4+2\log\Delta_j+d_j+\mathsf N$; and $\rho_{\mathrm{tol}}\le0.002$.
\end{itemize}
In the applications, $K_A$, $C_\flat$ and $C_\circledast$ depend only on $q$.

\begin{lemma}[The hypotheses hold for large $g$ {\cite[\lemw~4.10]{P09}}]\label{II:l:hyp}
Let $K_A\ge1$, $C_\flat\ge1$, $C_\circledast\ge1$, $\mathsf N\ge2$, and let $g$ be an integer with
\begin{equation}\label{II:e:gcond}
g\ge\max\{g_*,32,K_A\},\qquad g^{67}-8g\ge C_\circledast K_A^4+\mathsf N+1,\qquad2^{i_0+g}\ge108\,000\,K_A^2+4\log C_\flat .
\end{equation}
Then, for every $n$ with $L_1\ge2$ and the parameters~\eqref{II:e:param}:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $\sd_j\ge g+d_j\ge32$ and $\Delta_j=\sd_j^{\,4}$ for every $g<j\le L$;
\item $(\mathrm H_A)$, $(\mathrm H_g)$ and $(\mathrm H_\Delta)$ hold, and $\rho_{\mathrm{tol}}\le7\cdot10^{-5}$;
\item the triples $(A_\circ-\rho_{\mathrm{tol}},\,x_\circ+\rho_{\mathrm{tol}},\,w_\circ-2\rho_{\mathrm{tol}})$ and $(A_\circ+\rho_{\mathrm{tol}},\,x_\circ-\rho_{\mathrm{tol}},\,w_\circ+2\rho_{\mathrm{tol}})$ lie in $\mathsf K$.
\end{enumerate}
\end{lemma}

\begin{idea}
(i) $i_0+j\ge g+(j-g)$ and $J_n-i_0-j=\delta_\star+(L-j)$ with $\delta_\star\ge g$. (ii) With $z=g+d_j\le\sd_j$: $A_j+2\le z^2+2\le\frac14\sd_j^{480}$; $x\mapsto x^{72}-8\log x$ increases, and $z^{72}\ge g^{67}(1+d_j)^5$, $8\log z\le8g(1+d_j)^5$ give the third condition of $(\mathrm H_\Delta)$ by~\eqref{II:e:gcond}; each value $d$ of $d_j$ is taken at most twice, whence $\rho_{\mathrm{tol}}\le6\sum_{z\ge32}z^{-4}\le7\cdot10^{-5}$; finally $(1+d)^2\le\frac94\,2^d$ and the third condition of~\eqref{II:e:gcond} give $12\,000A_j^2+\log C_\flat\le2^{i_0+j-2}=\frac12\mathsf D_j$. (iii) follows from $\rho_{\mathrm{tol}}\le7\cdot10^{-5}$.
\end{idea}

Figure~\ref{II:f:tube} shows a path of the tube and the radii; the grid is drawn as a tree in Figure~\ref{II:f:lengths}(b).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize]
\begin{axis}[width=11.4cm,height=6.0cm,xmin=0,xmax=41.5,ymin=-6,ymax=4.2,axis lines=left,
  xtick={0,40},xticklabels={$g$,$L$},ytick={0,3},yticklabels={$0$,$A_\circ$},
  xlabel={$r$},ylabel={$s_r$},ylabel style={rotate=-90},clip=false,tick label style={font=\footnotesize}]
\fill[figorange!25] (axis cs:39.55,-5.27) rectangle (axis cs:40.45,-3.77);
\draw[figorange!85!black] (axis cs:39.55,-5.27) rectangle (axis cs:40.45,-3.77);
\addplot[densely dashed,figgris,domain=0:40] {3};
\addplot[figbleu,very thick,domain=0:40,samples=200] {3+0.75*ln((41-x)/40)};
\addplot[black!85,thick] coordinates {(0,0.00) (1,-0.31) (2,-0.03) (3,-0.32) (4,-0.68) (5,-1.48) (6,-1.73) (7,-0.98) (8,-0.77) (9,-0.11) (10,-0.07) (11,0.07) (12,0.05) (13,-1.37) (14,-0.84) (15,-0.61) (16,-0.39) (17,-1.84) (18,-3.27) (19,-3.99) (20,-4.37) (21,-4.16) (22,-4.21) (23,-3.84) (24,-4.37) (25,-4.15) (26,-3.89) (27,-4.43) (28,-3.16) (29,-2.86) (30,-2.12) (31,-2.83) (32,-3.59) (33,-3.97) (34,-4.14) (35,-3.74) (36,-3.73) (37,-4.28) (38,-5.11) (39,-5.24) (40,-4.60)};
\fill (axis cs:40,-4.60) circle (1.6pt);
\node[above,figbleu!80!black] at (axis cs:20,3.05) {$A_\circ+\sbr_r$};
\draw[decorate,decoration={brace,amplitude=4pt}] (axis cs:41.0,3.0) -- (axis cs:41.0,0.23) node[midway,right=5pt] {$-\sbr_L=\frac34\log L_1$};
\node[right,align=left,figorange!85!black] at (axis cs:41.0,-4.52) {terminal window\\ $[\sbr_L-x_\circ-w_\circ,\ \sbr_L-x_\circ]$};
\node at (axis cs:20,-8.9) {(a)};
\end{axis}
\end{tikzpicture}

\medskip
\begin{tikzpicture}[font=\footnotesize]
\begin{axis}[width=11.4cm,height=4.6cm,xmin=0,xmax=41.5,ymin=-23,ymax=23,axis lines=middle,
  xtick={0,20,40},xticklabels={$g$,$\frac{g+L}2$,$L$},ytick=\empty,
  xlabel={$j$},clip=false,axis on top,tick label style={font=\footnotesize},x label style={anchor=west}]
\node[anchor=north east,font=\footnotesize] at (axis cs:0,0) {$g$};
\fill[figvert!25] (axis cs:1,-2) -- (axis cs:20,-21) -- (axis cs:40,-1) -- (axis cs:40,1) -- (axis cs:20,21) -- (axis cs:1,2) -- cycle;
\addplot[figvert!80!black,thick] coordinates {(1,2) (20,21) (40,1)};
\addplot[figvert!80!black,thick] coordinates {(1,-2) (20,-21) (40,-1)};
\addplot[black!80,thick,mark=*,mark size=0.8pt] coordinates {(1,0.38) (2,0.97) (3,0.40) (4,0.33) (5,-0.11) (6,0.44) (7,1.44) (8,0.90) (9,1.35) (10,0.73) (11,0.83) (12,0.67) (13,-0.73) (14,1.22) (15,0.92) (16,0.91) (17,-0.76) (18,-0.74) (19,-0.03) (20,0.31) (21,0.90) (22,0.64) (23,1.06) (24,0.16) (25,0.91) (26,0.95) (27,0.15) (28,1.96) (29,0.99) (30,1.43) (31,-0.02) (32,-0.07) (33,0.31) (34,0.52) (35,1.09) (36,0.70) (37,0.14) (38,-0.14) (39,0.56) (40,1.33)};
\node[figvert!70!black,anchor=south west] at (axis cs:26,17) {$\lvert u_j\rvert\le A_j=K_A(1+d_j)$};
\node[anchor=west] at (axis cs:27,-19) {increments $y_j$ of the path of (a)};
\draw[black!60] (axis cs:27,-17.5) -- (axis cs:24,-1.5);
\node at (axis cs:20,-31) {(b)};
\end{axis}
\end{tikzpicture}
\caption{(a) A path of the tube $\fA(A_\circ,x_\circ,w_\circ)$, in the coordinates $s_r=\sum_{g<i\le r}y_i-v(r-g)$ (here $L_1=40$, $A_\circ=3$, $x_\circ=1$, $w_\circ=\frac32$). It stays below the barrier $A_\circ+\sbr_r$, which decreases from $A_\circ$ (dashes) to $A_\circ-\frac34\log L_1$, mostly near $r=L$, and ends in the terminal window (orange). The shift $\sbr_L=-\frac34\log L_1$ produces the term $-\frac34\log L_1$ of~\eqref{II:e:gain}, hence the $-\frac34\log\log M$ of Corollary~\ref{II:c:proba}. (b) The radii: an admissible path $u\in\mathbb U$ also satisfies $\lvert u_j\rvert\le A_j$, where $A_j$ grows linearly with the distance $d_j$ to the ends of $]g,L]$ (here $K_A=1$, values for illustration); the increments $y_j$ of the path of (a) are drawn in black. The radii keep the degrees and masses of the weight under control (Lemma~\ref{II:l:window}); the finenesses $\Delta_j=\sd_j^{\,4}$, at least $2^{20}$, fix the width $\Delta_j^{-1}$ of the kernel windows $\cU_j$.}\label{II:f:tube}
\end{figure}

\subsection{Positive weight; weighted Paley--Zygmund}\label{II:ss:weight}

Throughout this subsection, $K_A\ge1$, $C_\flat\ge1$, $C_\circledast\ge1$ and $\mathsf N\ge2$ are reals, the parameters $A_j$, $\Delta_j$ are those of~\eqref{II:e:param}, and $g$ satisfies~\eqref{II:e:gcond}. The conclusions of Lemma~\ref{II:l:hyp} hold; in particular, for $g<j\le L$,
\begin{equation}\label{II:e:acquired}
\sd_j\ge g+d_j\ge32,\qquad\Delta_j=\sd_j^{\,4}\ge2^{20},\qquad A_j+2\le\tfrac14\Delta_j^{120},\qquad K_A\le g .
\end{equation}
No assumption is made on the parity of $n$. The algebra $\fX$, the degree, the mass, the rules~\eqref{II:e:rules}, the integrals of families of polynomials and the transfer (Lemma~\ref{II:l:transfer}) are those of \S\ref{II:ss:fromI}.

\textbf{The window kernel.} For $\Delta\ge2^{20}$, let $F_\Delta$ be the window polynomial of \cite[\S6.1.2]{P08}: the Taylor polynomial of degree $\Delta^{200}$ at $0$ of the entire function $G_\Delta$ of \cite[\lemw~6.2(b)]{P08}, a real polynomial of degree $\le\Delta^{200}$. Put $\varepsilon'_\Delta=3e^{-\Delta^{200}}$ and $\varepsilon_\Delta=5(e^{2^{215}}+1)e^{-\Delta^{19}}$.

\begin{lemma}[{\cite[Fact~5.2]{P09}}, {\cite[\lemw~6.3(ii)--(iv)]{P08}}]\label{II:l:kernelF}
Let $\Delta\ge2^{20}$ and $F_\Delta(x)=\sum_{0\le\mu\le\Delta^{200}}f_\mu x^\mu$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item For every $\mu$, $\lvert f_\mu\rvert\le2(2\pi)^\mu\Delta^{40(\mu+1)}/\mu!$.
\item For $\lvert x\rvert\le\Delta^{120}$, $F_\Delta(x)^2\le1+\varepsilon'_\Delta$ and $F_\Delta(x)^2\le\ind_{[-\Delta^{-10},\,\Delta^{-1}+\Delta^{-10}]}(x)+\varepsilon_\Delta$.
\item For $x\in[0,\Delta^{-1}]$, $1\le(1+\varepsilon_\Delta)F_\Delta(x)^2$.
\end{enumerate}
\end{lemma}

\begin{idea}
$G_\Delta$ is the convolution of the indicator of $[-\Delta^{-20},\Delta^{-1}+\Delta^{-20}]$ with Ingham's function \cite{Ing34} dilated by $\Delta^{40}$: its Fourier transform is supported in $[-\Delta^{40},\Delta^{40}]$, whence $\lvert G_\Delta^{(\mu)}(0)\rvert\le2\Delta^{40}(2\pi\Delta^{40})^\mu$ and~(a); the Taylor remainder of order $\Delta^{200}$ is at most $e^{-\Delta^{200}}$ on $\lvert x\rvert\le\Delta^{120}$; and the fast decay of Ingham's function gives $\ind_{[0,\Delta^{-1}]}\le(1+e^{2^{215}}e^{-\Delta^{19}})G_\Delta$ and $G_\Delta\le\ind_{[-\Delta^{-10},\Delta^{-1}+\Delta^{-10}]}+e^{2^{215}}e^{-\Delta^{19}}$, whence~(b) and~(c). See \cite[\S6.1.2]{P08}.
\end{idea}

For $g<j\le L$ we write $\varepsilon_{\Delta_j}$, $\varepsilon'_{\Delta_j}$ for the constants with $\Delta=\Delta_j$, and put
\begin{equation}\label{II:e:kj}
k_j(x)=\Delta_j\,F_{\Delta_j}(x)^2\ge0\qquad(x\in\RR).
\end{equation}
By~\eqref{II:e:acquired}, $\Delta_j$ is an integer $\ge2^{20}$, and $k_j$ is a real polynomial of degree $\le2\Delta_j^{200}$.

\begin{lemma}[{\cite[\lemw~5.3]{P09}}]\label{II:l:epsstar}
$\varepsilon_\star:=\sum_{g<j\le L}\varepsilon_{\Delta_j}\le e^{-2^{379}}$, and $\prod_{g<j\le L}(1+\varepsilon_{\Delta_j})^{-1}\ge1-\varepsilon_\star$.
\end{lemma}

\begin{idea}
By~\eqref{II:e:acquired}, $\Delta_j^{19}\ge(g+d_j)^{76}$ with $g+d_j\ge32$, and each value of $d_j$ is taken at most twice; so $\varepsilon_\star\le10(e^{2^{215}}+1)\sum_{z\ge32}e^{-z^{76}}\le20(e^{2^{215}}+1)e^{-2^{380}}\le e^{-2^{379}}$. Finally $\prod_j(1+\varepsilon_{\Delta_j})^{-1}\ge\prod_j(1-\varepsilon_{\Delta_j})\ge1-\varepsilon_\star$.
\end{idea}

\begin{definition}[Weight {\cite[\defw~5.4]{P09}}]\label{II:d:weight}
For $y=(y_j)_{g<j\le L}\in\RR^{L_1}$, put
\begin{cadre}
\begin{equation}\label{II:e:Q}
\mathsf Q(y)=\int_{\mathbb U}\ \prod_{g<j\le L}k_j(y_j-u_j)\,du .
\end{equation}
\end{cadre}
For $t\in\RR$ and $g<j\le L$, let $\mathsf y_j(t)=\sum_{P\in\cD_{i_0+j}}a_P(t)\,x_P\in\fX$, whose values at $\chi_D$ and $\xi$ are $\zeta^D_j(t)$ and $\zeta_j(t)$, and
\begin{equation}\label{II:e:Qpoly}
\begin{split}&\mathsf Q_t=\int_{\mathbb U}\ \prod_{g<j\le L}k_j\bigl(\mathsf y_j(t)-u_j\bigr)\,du\in\fX,\\&\text{so that}\quad\mathsf Q_t(\chi_D)=\mathsf Q\bigl((\zeta^D_j(t))_{g<j\le L}\bigr),\quad\mathsf Q_t(\xi)=\mathsf Q\bigl((\zeta_j(t))_{g<j\le L}\bigr).\end{split}
\end{equation}
The \emph{weight} of $t$ is $\mathsf Q_t(\chi_D)$ in the family and $\mathsf Q_t(\xi)$ in the local model.
\end{definition}

The function $\mathsf Q$ is a non-negative polynomial on $\RR^{L_1}$: the integrand is non-negative, it is a polynomial in $y$ whose coefficients are polynomials in $u$, and $\mathbb U$ is a bounded Borel set. The \emph{degrees} of the windows are
\begin{equation}\label{II:e:W}
\mathrm{dg}_j=4\,\Delta_j^{200}\,\mathsf D_j\quad(g<j\le L),\qquad W_{\mathrm{fen}}=\sum_{g<j\le L}\mathrm{dg}_j,\qquad W_{\mathrm{tot}}=W_{\mathrm{fen}}+2M .
\end{equation}

\begin{lemma}[Degree and mass of a window {\cite[\lemw~5.5]{P09}}]\label{II:l:window}
Let $g<j\le L$ and $t\in\RR$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $\mathsf y_j(t)$ has degree $\le2\mathsf D_j$, $\nrm{\mathsf y_j(t)}\le q^{\mathsf D_j}$, and $A_j\le q^{\mathsf D_j}$.
\item For every real $u$ with $\lvert u\rvert\le A_j$, $k_j(\mathsf y_j(t)-u)$ has degree $\le\mathrm{dg}_j$ and $\nrm{k_j(\mathsf y_j(t)-u)}\le e^{2\Delta_j^{200}}q^{\mathrm{dg}_j/2}$.
\item $\int_{-A_j}^{A_j}\nrm{k_j(\mathsf y_j(t)-u)}\,du\le q^{2\mathrm{dg}_j/3}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\Delta=\Delta_j$, $\nu=\Delta^{200}$ and $\mathsf D=\mathsf D_j$.

(i) The primes of $\cD_{i_0+j}$ have degree in $]\mathsf D,2\mathsf D]$. By~\eqref{II:e:Nq} and $\lvert a_P(t)\rvert\le\lvert P\rvert^{-1/2}$, $\nrm{\mathsf y_j(t)}\le\sum_{\mathsf D<d\le2\mathsf D}N_q(d)q^{-d/2}\le\frac1{\mathsf D}\sum_{d\le2\mathsf D}q^{d/2}\le\frac{q^{\mathsf D}}{\mathsf D(1-q^{-1/2})}\le q^{\mathsf D}$, as $\mathsf D\ge64$ and $(1-q^{-1/2})^{-1}\le2.4$. By~\eqref{II:e:acquired}, $K_A\le g$; as $d_j\le j-g$, $A_j\le g(1+j-g)\le j^2\le3^{2^j}$ and $2^j\le\mathsf D$, so $A_j\le q^{\mathsf D}$.

(ii) \emph{Degree.} $F_\Delta$ has degree $\le\nu$ and $\mathsf y_j(t)-u$ degree $\le2\mathsf D$; by~\eqref{II:e:rules}, $F_\Delta(\mathsf y_j(t)-u)^2$ has degree $\le2\cdot\nu\cdot2\mathsf D=\mathrm{dg}_j$. \emph{Mass.} By (i), $\nrm{\mathsf y_j(t)-u}\le q^{\mathsf D}+A_j\le2q^{\mathsf D}$, so $\nrm{(\mathsf y_j(t)-u)^\mu}\le(2q^{\mathsf D})^\nu$ for $\mu\le\nu$. By Lemma~\ref{II:l:kernelF}(a),
\[\nrm{F_\Delta(\mathsf y_j(t)-u)}\le(2q^{\mathsf D})^\nu\sum_\mu\lvert f_\mu\rvert\le(2q^{\mathsf D})^\nu\cdot2\Delta^{40}e^{2\pi\Delta^{40}},\]
so $\nrm{k_j(\mathsf y_j(t)-u)}\le\Delta\cdot4^\nu q^{2\nu\mathsf D}\cdot4\Delta^{80}e^{4\pi\Delta^{40}}$. As $\Delta\ge2^{20}$, $4\Delta^{81}e^{4\pi\Delta^{40}}\le e^{\Delta^{41}}$ and $4^\nu e^{\Delta^{41}}\le e^{1.4\,\nu+\Delta^{41}}\le e^{2\nu}$; and $q^{2\nu\mathsf D}=q^{\mathrm{dg}_j/2}$.

(iii) By~\eqref{II:e:acquired}, $2A_j\le\Delta^{120}\le e^\nu$; by (ii), the integral is at most $e^{3\nu}q^{2\nu\mathsf D}\le q^{3\nu+2\nu\mathsf D}$, as $\log q\ge1$; and $3\nu+2\nu\mathsf D=\mathrm{dg}_j(\frac12+\frac3{4\mathsf D})\le\frac23\mathrm{dg}_j$, as $\mathsf D\ge64$.
\end{proof}

\begin{lemma}[Degree and mass of the weight; budget {\cite[\lemw~5.6]{P09}}]\label{II:l:budget}
For every $t\in\RR$, $\mathsf Q_t$ has degree $\le W_{\mathrm{fen}}$ and $\nrm{\mathsf Q_t}\le q^{2W_{\mathrm{fen}}/3}$. Moreover
\begin{cadre}
\[W_{\mathrm{fen}}\le n\,2^{-1012},\qquad2M\le n\,2^{-11840},\qquad W_{\mathrm{tot}}\le n\,2^{-1011}.\]
\end{cadre}
\end{lemma}

\begin{proof}
\emph{Degree and mass.} By Lemma~\ref{II:l:window}(ii) and~\eqref{II:e:rules}, the integrand of~\eqref{II:e:Qpoly} has degree $\le\sum_j\mathrm{dg}_j=W_{\mathrm{fen}}$. As $\mathbb U\subset\prod_j[-A_j,A_j]$, the rules of \S\ref{II:ss:fromI} and Lemma~\ref{II:l:window}(iii) give
\begin{equation}\label{II:e:massQ}
\nrm{\mathsf Q_t}\le\int_{\mathbb U}\ \prod_{g<j\le L}\nrm{k_j(\mathsf y_j(t)-u_j)}\,du\le\prod_{g<j\le L}\int_{-A_j}^{A_j}\nrm{k_j(\mathsf y_j(t)-u)}\,du\le q^{2W_{\mathrm{fen}}/3}.
\end{equation}

\emph{Budget.} Let $z_j=J_n-i_0-j=\delta_\star+(L-j)$; the $z_j$ are distinct integers $\ge\delta_\star\ge11841$. By~\eqref{II:e:d} and~\eqref{II:e:acquired}, $\Delta_j=\sd_j^{\,4}\le z_j^4$, so $\Delta_j^{200}\le z_j^{800}$; and $2\mathsf D_j=2^{i_0+j}=2^{J_n-z_j}\le n2^{-z_j}$. Hence $W_{\mathrm{fen}}=\sum_j2\Delta_j^{200}\cdot2\mathsf D_j\le2n\sum_{z\ge\delta_\star}z^{800}2^{-z}$. For $z\ge11841$, the ratio of two consecutive terms of this series is $\frac12(1+\frac1z)^{800}\le\frac12e^{800/11841}\le0.536$, so the sum is $\le2.16\,\delta_\star^{800}2^{-\delta_\star}$. The function $h(\delta)=\delta-800\log_2\delta$ increases for $\delta\ge1155$ and $h(11841)\ge1015.7$; so $W_{\mathrm{fen}}\le4.32\,n\,2^{-1015.7}\le n2^{-1012}$. Finally $M\le\theta n\le n2^{-11841}$ by Lemma~\ref{II:l:M}, and $2^{-1012}+2^{-11840}\le2^{-1011}$.
\end{proof}

\begin{lemma}[Pointwise lower bound for the weight {\cite[\lemw~5.7]{P09}}]\label{II:l:minQ}
Let $y\in\fA(A_\circ-\rho_{\mathrm{tol}},\,x_\circ+\rho_{\mathrm{tol}},\,w_\circ-2\rho_{\mathrm{tol}})$ with $\lvert y_j\rvert\le A_j-1$ for every $g<j\le L$. Then
\begin{cadre}
\[\mathsf Q(y)\ge\prod_{g<j\le L}(1+\varepsilon_{\Delta_j})^{-1}\ge1-\varepsilon_\star .\]
\end{cadre}
\end{lemma}

\begin{proof}
Let $\cB=\prod_{g<j\le L}[y_j-\Delta_j^{-1},y_j]$; we show $\cB\subset\mathbb U$. Let $u\in\cB$. For $g<r\le L$, $0\le\sum_{g<i\le r}(y_i-u_i)\le\sum_i\Delta_i^{-1}\le\rho_{\mathrm{tol}}$. Lemma~\ref{II:l:deform}(ii), applied to the path $y$ of $\fA(A_\circ-\rho_{\mathrm{tol}},x_\circ+\rho_{\mathrm{tol}},w_\circ-2\rho_{\mathrm{tol}})$, to the path $u$ and to $\rho=\rho_{\mathrm{tol}}$, gives $u\in\fA(A_\circ,x_\circ,w_\circ)$; and $\lvert u_j\rvert\le\lvert y_j\rvert+\Delta_j^{-1}\le A_j$. So $u\in\mathbb U$. As the integrand of~\eqref{II:e:Q} is non-negative,
\[\mathsf Q(y)\ge\int_\cB\ \prod_{g<j\le L}k_j(y_j-u_j)\,du=\prod_{g<j\le L}\int_0^{\Delta_j^{-1}}\Delta_jF_{\Delta_j}(x)^2\,dx\ge\prod_{g<j\le L}(1+\varepsilon_{\Delta_j})^{-1},\]
by Lemma~\ref{II:l:kernelF}(c); we conclude with Lemma~\ref{II:l:epsstar}.
\end{proof}

Figure~\ref{II:f:weight} illustrates the kernel $k_j$ and the lower bound for the weight.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize]
\begin{axis}[width=6.1cm,height=4.9cm,xmin=-0.5,xmax=1.62,ymin=0,ymax=1.42,axis lines=left,
  xtick={0,1},xticklabels={$0$,$\Delta_j^{-1}$},ytick={1},yticklabels={$\Delta_j$},
  xlabel={$x$},clip=false,tick label style={font=\footnotesize}]
\addplot[figbleu,fill=figbleuclair!50,very thick,domain=-0.5:1.62,samples=400] {0.5*(tanh(40*(x+0.06))-tanh(40*(x-1.06)))} \closedcycle;
\draw[figgris,densely dashed] (axis cs:-0.12,0) -- (axis cs:-0.12,1.16);
\draw[figgris,densely dashed] (axis cs:1.12,0) -- (axis cs:1.12,1.16);
\draw[|-|] (axis cs:0,0.62) -- (axis cs:1,0.62) node[midway,above] {$\cU_j$};
\draw[black!60,|-|] (axis cs:-0.12,1.16) -- (axis cs:1.12,1.16) node[midway,above] {$\cU_j^+$};
\node[above,font=\footnotesize] at (axis cs:1.40,0.03) {$\le\Delta_j\varepsilon_{\Delta_j}$};
\node[figbleu!80!black,font=\footnotesize] at (axis cs:0.5,0.25) {$k_j$};
\node at (axis cs:0.55,-0.58) {(a)};
\end{axis}
\end{tikzpicture}\hfill
\begin{tikzpicture}[font=\footnotesize]
\begin{axis}[width=7.9cm,height=4.9cm,xmin=0,xmax=31,ymin=-5.6,ymax=3.6,axis lines=left,
  xtick={0,30},xticklabels={$g$,$L$},ytick=\empty,xlabel={$r$},ylabel={$s_r$},ylabel style={rotate=-90},clip=false,tick label style={font=\footnotesize}]
\fill[figorange!20] (axis cs:29.6,-5.05) rectangle (axis cs:30.4,-3.55);
\draw[figorange!80!black] (axis cs:29.6,-5.05) rectangle (axis cs:30.4,-3.55);
\draw[very thick,figorange!85!black] (axis cs:30,-4.65) -- (axis cs:30,-3.95);
\addplot[figbleu,thick,domain=0:30,samples=150] {3+0.75*ln((31-x)/30)};
\addplot[figbleu,densely dashed,domain=0:30,samples=150] {2.6+0.75*ln((31-x)/30)};
\addplot[fill=figvert!30,draw=none] coordinates {(0,0.00) (1,-0.88) (2,-0.77) (3,-0.30) (4,-0.75) (5,-1.69) (6,-1.83) (7,-1.65) (8,-1.10) (9,-1.98) (10,-2.87) (11,-2.51) (12,-2.32) (13,-1.51) (14,-1.09) (15,-1.35) (16,-1.71) (17,-0.35) (18,-0.83) (19,-1.59) (20,-2.52) (21,-2.64) (22,-2.74) (23,-3.14) (24,-3.34) (25,-3.34) (26,-3.12) (27,-2.75) (28,-3.14) (29,-4.80) (30,-4.30) (30,-4.70) (29,-5.20) (28,-3.54) (27,-3.15) (26,-3.52) (25,-3.74) (24,-3.74) (23,-3.54) (22,-3.14) (21,-3.04) (20,-2.92) (19,-1.99) (18,-1.23) (17,-0.75) (16,-2.11) (15,-1.75) (14,-1.49) (13,-1.91) (12,-2.72) (11,-2.91) (10,-3.27) (9,-2.38) (8,-1.50) (7,-2.05) (6,-2.23) (5,-2.09) (4,-1.15) (3,-0.60) (2,-0.97) (1,-0.98) (0,0.00)};
\addplot[black,thick] coordinates {(0,0.00) (1,-0.88) (2,-0.77) (3,-0.30) (4,-0.75) (5,-1.69) (6,-1.83) (7,-1.65) (8,-1.10) (9,-1.98) (10,-2.87) (11,-2.51) (12,-2.32) (13,-1.51) (14,-1.09) (15,-1.35) (16,-1.71) (17,-0.35) (18,-0.83) (19,-1.59) (20,-2.52) (21,-2.64) (22,-2.74) (23,-3.14) (24,-3.34) (25,-3.34) (26,-3.12) (27,-2.75) (28,-3.14) (29,-4.80) (30,-4.30)};
\node[above,figbleu!80!black] at (axis cs:15,3.0) {$A_\circ+\sbr_r$};
\node[below,figbleu!80!black] at (axis cs:7,2.35) {$A_\circ-\rho_{\mathrm{tol}}+\sbr_r$};
\node at (axis cs:17.6,0.25) {$y$};
\node[align=flush center,figvert!70!black] at (axis cs:7.0,-4.3) {admissible\\ paths $u$};
\draw[black!60] (axis cs:8.2,-3.75) -- (axis cs:9.9,-3.1);
\node at (axis cs:15,-8.9) {(b)};
\end{axis}
\end{tikzpicture}
\caption{(a) The kernel $k_j=\Delta_jF_{\Delta_j}^2$ (schematic): it is at least $\Delta_j(1+\varepsilon_{\Delta_j})^{-1}$ on $\cU_j=[0,\Delta_j^{-1}]$, at most $\Delta_j(1+\varepsilon'_{\Delta_j})$ on $[-\Delta_j^{120},\Delta_j^{120}]$, and at most $\Delta_j\varepsilon_{\Delta_j}$ off $\cU_j^+$ in this interval (Lemma~\ref{II:l:kernelF}). (b) A path $y$ of the shrunk tube (barrier in dashes, terminal window in orange): the paths $u$ with $y_j-u_j\in\cU_j$ for every $j$ (green) stay at distance at most $\rho_{\mathrm{tol}}$ below $y$, hence in the tube $\fA(A_\circ,x_\circ,w_\circ)$; whence $\mathsf Q(y)\ge1-\varepsilon_\star$ (Lemma~\ref{II:l:minQ}). The widths $\Delta_j^{-10}$ and $\rho_{\mathrm{tol}}\le7\cdot10^{-5}$ are dilated.}\label{II:f:weight}
\end{figure}

\textbf{Defect and counters.} For $g<j\le L$, the \emph{defect radius} is $\mathsf r_j=\Delta_j^{-1/2}$. Put
\begin{equation}\label{II:e:rho1}
\rho_1=\sum_{g<j\le L}\mathsf r_j\le2\sum_{z\ge32}z^{-2}\le\frac2{31}\le0.065;
\end{equation}
indeed $\mathsf r_j=\sd_j^{-2}\le(g+d_j)^{-2}$ by~\eqref{II:e:acquired}, each value of $d_j$ is taken at most twice, and $\sum_{z\ge32}z^{-2}\le\int_{31}^\infty x^{-2}dx$. With $E_M(D;t)$ of Lemma~\ref{II:l:dec}, put
\[E_{M,\loc}(t)=\sum_{\deg P\le M}\frac{\deg P}M\,a_P(t)\,\xi_P,\qquad\mathsf e_M(t)=\sum_{\deg P\le M}\frac{\deg P}M\,a_P(t)\,x_P\in\fX,\]
so that $\mathsf e_M(t)$ takes the value $E_M(D;t)$ at $\chi_D$ and $E_{M,\loc}(t)$ at $\xi$. In the rest of the subsection we are given a non-empty subset $\cG'$ of the grid $\cG$, two reals $C_E$ and $\mathsf r_E\ge1$, and a Borel function $\mathsf m_E:\mathbb U\to\RR$ such that, for every $u\in\mathbb U$,
\begin{equation}\label{II:e:mE}
\mathsf m_E(u)\le C_E-\mathsf r_E\qquad\text{and}\qquad\lvert\mathsf m_E(u)\rvert\le q^{M/2}.
\end{equation}

\begin{definition}[Counters and defect {\cite[\defw~5.8]{P09}}]\label{II:d:counters}
For $D\in\cH_n$ and $t\in\cG'$, write $y_j=\zeta^D_j(t)$, $E=E_M(D;t)$, and put
\begin{align*}
Z^0_t(D)&=\ind_{\{E\le C_E\}}\int_{\mathbb U}\ \prod_{g<j\le L}k_j(y_j-u_j)\prod_{g<j\le L}\ind_{\{\lvert y_j-u_j\rvert\le\mathsf r_j\}}\,du,\\
\mathrm{Def}_t(D)&=\int_{\mathbb U}\ \prod_{g<j\le L}k_j(y_j-u_j)\Bigl[\sum_{g<j\le L}\Bigl(\frac{y_j-u_j}{\mathsf r_j}\Bigr)^2+\Bigl(\frac{E-\mathsf m_E(u)}{\mathsf r_E}\Bigr)^2\Bigr]\,du .
\end{align*}
The \emph{counters} and the \emph{defect} are
\begin{cadre}
\[Z=\sum_{t\in\cG'}\mathsf Q_t(\chi_D),\qquad Z^0=\sum_{t\in\cG'}Z^0_t,\qquad\mathrm{Def}=\sum_{t\in\cG'}\mathrm{Def}_t .\]
\end{cadre}
$Z_\loc$ and $\mathrm{Def}_\loc$ denote the variables of the local model obtained by replacing $\zeta^D_j(t)$ by $\zeta_j(t)$ and $E_M(D;t)$ by $E_{M,\loc}(t)$ in $Z$ and $\mathrm{Def}$.
\end{definition}

\begin{lemma}[{\cite[\lemw~5.9]{P09}}]\label{II:l:counters}
For every $D\in\cH_n$:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $0\le Z^0(D)\le Z(D)$;
\item $Z^0(D)\ge Z(D)-\mathrm{Def}(D)$;
\item if $Z^0(D)>0$, there is $t\in\cG'$ with $E_M(D;t)\le C_E$ and $(\zeta^D_j(t))_{g<j\le L}\in\fA(A_\circ+\rho_1,\,x_\circ-\rho_1,\,w_\circ+2\rho_1)$; for such a $t$,
\begin{equation}\label{II:e:gain}
\Phi^{(1)}_M(D;t)\ge\sum_{i=0}^{i_0+g}Y_i(D;t)+vL_1-\frac34\log L_1-(x_\circ+w_\circ+\rho_1)-C_E .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The $k_j$ are non-negative and the indicators take values in $\{0,1\}$.

(ii) Let $t\in\cG'$, $u\in\mathbb U$, $y_j=\zeta^D_j(t)$ and $E=E_M(D;t)$. Then
\[1-\ind_{\{E\le C_E\}}\prod_j\ind_{\{\lvert y_j-u_j\rvert\le\mathsf r_j\}}\le\sum_j\ind_{\{\lvert y_j-u_j\rvert>\mathsf r_j\}}+\ind_{\{E>C_E\}}.\]
If $\lvert y_j-u_j\rvert>\mathsf r_j$, then $((y_j-u_j)/\mathsf r_j)^2>1$. If $E>C_E$, then $E-\mathsf m_E(u)>\mathsf r_E$ by~\eqref{II:e:mE}, so $((E-\mathsf m_E(u))/\mathsf r_E)^2>1$. The right-hand side is thus at most the bracket of Definition~\ref{II:d:counters}. Multiplying by $\prod_jk_j(y_j-u_j)\ge0$ and integrating over $\mathbb U$ gives $\mathsf Q_t(\chi_D)-Z^0_t(D)\le\mathrm{Def}_t(D)$; sum over $t\in\cG'$.

(iii) If $Z^0(D)>0$, some $t\in\cG'$ has $Z^0_t(D)>0$. Then $E_M(D;t)\le C_E$, and the integrand of $Z^0_t(D)$ does not vanish identically: there is $u\in\mathbb U$ with $\lvert\zeta^D_j(t)-u_j\rvert\le\mathsf r_j$ for every $j$. For this $u$, $\lvert\sum_{g<i\le r}(u_i-\zeta^D_i(t))\rvert\le\rho_1$ for $g<r\le L$; as $u\in\fA(A_\circ,x_\circ,w_\circ)$, Lemma~\ref{II:l:deform}(ii) gives the stated membership. The terminal condition of Definition~\ref{II:d:tube} then gives $\sum_{g<j\le L}\zeta^D_j(t)\ge vL_1+\sbr_L-(x_\circ-\rho_1)-(w_\circ+2\rho_1)$, and $\sbr_L=-\frac34\log L_1$. Insert this into~\eqref{II:e:decfield}, with $-E_M(D;t)\ge-C_E$.
\end{proof}

\begin{lemma}[Polynomials of the counters {\cite[\lemw~5.10]{P09}}]\label{II:l:polyZ}
There are $\mathsf Z,\mathsf R\in\fX$ such that, for every $D\in\cH_n$,
\[\mathsf Z(\chi_D)=Z(D),\quad\mathsf Z(\xi)=Z_\loc,\qquad\mathsf R(\chi_D)=\mathrm{Def}(D),\quad\mathsf R(\xi)=\mathrm{Def}_\loc,\]
with $\deg\mathsf Z\le W_{\mathrm{fen}}$, $\deg\mathsf R\le W_{\mathrm{tot}}$, $\deg\mathsf Z^2\le2W_{\mathrm{fen}}$, and
\[\nrm{\mathsf Z}\le n\,q^{2W_{\mathrm{fen}}/3},\qquad\nrm{\mathsf R}\le n^2q^{2W_{\mathrm{tot}}/3},\qquad\nrm{\mathsf Z^2}\le n^2q^{4W_{\mathrm{fen}}/3}.\]
\end{lemma}

\begin{proof}
By~\eqref{II:e:grid}, $\lvert\cG'\rvert\le2^L\le2^{J_n}\le n$, and $L_1+1\le2^L\le n$.

\emph{The polynomial $\mathsf Z$.} Put $\mathsf Z=\sum_{t\in\cG'}\mathsf Q_t$. By~\eqref{II:e:Qpoly} its values are as stated; Lemma~\ref{II:l:budget} and~\eqref{II:e:rules} give the degrees and $\nrm{\mathsf Z}\le nq^{2W_{\mathrm{fen}}/3}$, and $\nrm{\mathsf Z^2}\le\nrm{\mathsf Z}^2$.

\emph{The polynomial $\mathsf R$.} For $t\in\cG'$ and $g<j\le L$, let
\begin{align*}
\mathsf R_{t,j}&=\int_{\mathbb U}\ \prod_{g<i\le L}k_i(\mathsf y_i(t)-u_i)\cdot\Delta_j(\mathsf y_j(t)-u_j)^2\,du,\\
\mathsf R_{t,E}&=\int_{\mathbb U}\ \prod_{g<i\le L}k_i(\mathsf y_i(t)-u_i)\cdot\mathsf r_E^{-2}\bigl(\mathsf e_M(t)-\mathsf m_E(u)\bigr)^2\,du,
\end{align*}
and $\mathsf R=\sum_{t\in\cG'}(\sum_{g<j\le L}\mathsf R_{t,j}+\mathsf R_{t,E})$. As $\mathsf r_j^{-2}=\Delta_j$, the values of $\mathsf R$ at $\chi_D$ and $\xi$ are as stated.

\emph{The factor of $\mathsf R_{t,j}$.} Let $u\in\mathbb U$. By Lemma~\ref{II:l:window}(i), $\Delta_j(\mathsf y_j(t)-u_j)^2$ has degree $\le4\mathsf D_j$ and mass $\le\Delta_j(q^{\mathsf D_j}+A_j)^2\le4\Delta_jq^{2\mathsf D_j}$. Moreover $4\Delta_j\le q^{2\mathsf D_j/3}$: indeed $\Delta_j=\sd_j^{\,4}\le(i_0+j)^4$, $2\mathsf D_j=2^{i_0+j}$, $i_0+j\ge7$, and $4i^4\le3^{2^i/3}$ for every integer $i\ge7$ (true for $i=7$, as $4\cdot7^4=9604\le3^{42}$, and, when $i$ increases by $1$, the left-hand side is multiplied by less than $2$, while the right-hand side, at least $2$, is squared). So this factor has mass $\le q^{8\mathsf D_j/3}$; as $j\le L$, $4\mathsf D_j\le4\mathsf D_L=2^{i_0+L+1}=2M$, and it has degree $\le2M$ and mass $\le q^{(2/3)\cdot2M}$.

\emph{The factor of $\mathsf R_{t,E}$.} By~\eqref{II:e:Nq}, $\nrm{\mathsf e_M(t)}\le\sum_{d\le M}\frac dM\cdot\frac{q^d}d\cdot q^{-d/2}\le\frac{q^{M/2}}{M(1-q^{-1/2})}\le q^{M/2}$, as $M\ge4$. With~\eqref{II:e:mE} and $\mathsf r_E\ge1$, the factor $\mathsf r_E^{-2}(\mathsf e_M(t)-\mathsf m_E(u))^2$ has degree $\le2M$ and mass $\le4q^M\le q^{(2/3)\cdot2M}$, as $q^{M/3}\ge3^{4/3}\ge4$.

\emph{Degree and mass of $\mathsf R$.} By the above, \eqref{II:e:rules}, the integration rule of \S\ref{II:ss:fromI} and~\eqref{II:e:massQ}, each $\mathsf R_{t,j}$, $\mathsf R_{t,E}$ has degree $\le W_{\mathrm{fen}}+2M=W_{\mathrm{tot}}$ and mass $\le q^{(2/3)\cdot2M}q^{2W_{\mathrm{fen}}/3}=q^{2W_{\mathrm{tot}}/3}$. The polynomial $\mathsf R$ is the sum of at most $n(L_1+1)\le n^2$ such terms.
\end{proof}

\begin{lemma}[Transfer of the counters {\cite[\lemw~5.11]{P09}}]\label{II:l:transZ}
Each of the three quantities
\[\bigl\lvert\EE_DZ-\Eloc Z_\loc\bigr\rvert,\qquad\bigl\lvert\EE_D\mathrm{Def}-\Eloc\mathrm{Def}_\loc\bigr\rvert,\qquad\bigl\lvert\EE_D[Z^2]-\Eloc[Z_\loc^2]\bigr\rvert\]
is at most $q^{-n/3}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{II:l:polyZ}, each of the polynomials $\mathsf Z$, $\mathsf R$, $\mathsf Z^2$ has degree $\le\sw:=2W_{\mathrm{tot}}$ and mass $\le n^2q^{4W_{\mathrm{tot}}/3}$; their values at $\chi_D$ are $Z(D)$, $\mathrm{Def}(D)$, $Z(D)^2$, and at $\xi$ they are $Z_\loc$, $\mathrm{Def}_\loc$, $Z_\loc^2$. By Lemma~\ref{II:l:budget}, $\sw\le n2^{-1010}<n$, and $\sw\ge4M\ge1$. Lemma~\ref{II:l:transfer} bounds each difference by
\[\tfrac{15}4\cdot2W_{\mathrm{tot}}\cdot q^{-n/2+W_{\mathrm{tot}}}\cdot n^2q^{4W_{\mathrm{tot}}/3}\le n^3q^{-n/2+7W_{\mathrm{tot}}/3}\le n^3q^{-0.49\,n}.\]
By~\eqref{II:e:lengths}, $J_n\ge\delta_\star\ge11841$, so $n\ge2^{11841}$ and $n^3\le3^{0.15\,n}\le q^{0.15\,n}$; and $0.49-0.15\ge\frac13$.
\end{proof}

\begin{proposition}[Weighted Paley--Zygmund inequality {\cite[\propw~5.12]{P09}}]\label{II:p:PZ}
Let $\cE$ be the set of $D\in\cH_n$ for which there is $t\in\cG'$ with
\[E_M(D;t)\le C_E\qquad\text{and}\qquad(\zeta^D_j(t))_{g<j\le L}\in\fA(A_\circ+\rho_1,\,x_\circ-\rho_1,\,w_\circ+2\rho_1).\]
Then, with $x_+=\max\{x,0\}$,
\begin{cadre}
\[\PP_D(\cE)\ge\PP_D(Z^0>0)\ge\frac{\bigl((\Eloc Z_\loc-\Eloc\mathrm{Def}_\loc-2q^{-n/3})_+\bigr)^2}{\Eloc[Z_\loc^2]+q^{-n/3}},\]
\end{cadre}
and, for $D\in\cE$, inequality~\eqref{II:e:gain} holds at some $t\in\cG'$.
\end{proposition}

\begin{proof}
The first inequality and the last assertion are Lemma~\ref{II:l:counters}(iii). By the Cauchy--Schwarz inequality (the argument of Paley and Zygmund \cite{PZ32}) and Lemma~\ref{II:l:counters}(i),
\[(\EE_DZ^0)^2=\bigl(\EE_D[Z^0\ind_{\{Z^0>0\}}]\bigr)^2\le\EE_D[(Z^0)^2]\,\PP_D(Z^0>0)\le\EE_D[Z^2]\,\PP_D(Z^0>0).\]
By Lemma~\ref{II:l:counters}(ii) and Lemma~\ref{II:l:transZ}, $\EE_DZ^0\ge\EE_DZ-\EE_D\mathrm{Def}\ge\Eloc Z_\loc-\Eloc\mathrm{Def}_\loc-2q^{-n/3}$; as $\EE_DZ^0\ge0$, $\EE_DZ^0\ge(\Eloc Z_\loc-\Eloc\mathrm{Def}_\loc-2q^{-n/3})_+$. By Lemma~\ref{II:l:transZ}, $\EE_D[Z^2]\le\Eloc[Z_\loc^2]+q^{-n/3}$, which is positive. Divide.
\end{proof}

Figure~\ref{II:f:PZ} summarises the logic of this subsection; \S\S4.3--4.4 bound $\Eloc\mathrm{Def}_\loc$ from above and $\Eloc Z_\loc$, $\Eloc[Z_\loc^2]$ in terms of the local counters of \cite[\S7]{P06}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize,
  bx/.style={draw=black!70,rounded corners=2pt,fill=figbleuclair!25,align=flush center,text width=6.4cm,minimum height=1.2cm,inner sep=3pt},
  lo/.style={bx,fill=figvert!15,draw=figvert!70!black},
  th/.style={bx,fill=figbleu!20,draw=figbleu,line width=0.7pt},
  fl/.style={-{Latex[length=1.8mm]},black!75,line width=0.5pt}]
\node[bx] (w) at (-3.6,0) {positive weight of a point $t\in\cG'$ (Definition~\ref{II:d:weight})\\[2pt] $\mathsf Q_t(\chi_D)=\int_{\mathbb U}\prod_jk_j(\zeta^D_j(t)-u_j)\,du\ge0$};
\node[bx] (c) at (3.6,0) {counters (Definition~\ref{II:d:counters})\\[2pt] $Z=\sum_t\mathsf Q_t(\chi_D)$,\quad $Z-\mathrm{Def}\le Z^0\le Z$};
\node[bx] (t) at (-3.6,-2.2) {polynomials of degree $\le2W_{\mathrm{tot}}\le n2^{-1010}$\\[2pt] transfer (Lemmas~\ref{II:l:polyZ}, \ref{II:l:transZ}): $\EE_D=\Eloc\pm q^{-n/3}$};
\node[bx] (cs) at (3.6,-2.2) {Cauchy--Schwarz\\[2pt] $\PP_D(Z^0>0)\ge(\EE_DZ^0)^2/\EE_D[Z^2]$};
\node[lo] (loc) at (-3.6,-4.4) {local model (\S\S4.3--4.4)\\[2pt] $\Eloc Z_\loc$, \ $\Eloc\mathrm{Def}_\loc$, \ $\Eloc[Z_\loc^2]$};
\node[th] (g) at (3.6,-4.4) {$Z^0>0$ $\Rightarrow$ a point $t\in\cG'$ in the tube (Lemma~\ref{II:l:counters}(iii))\\[2pt] $\Phi^{(1)}_M\ge\sum_{i\le i_0+g}Y_i+vL_1-\frac34\log L_1-O(1)$};
\draw[fl] (w) -- (c);
\draw[fl] (c) -- (cs);
\draw[fl] (w) -- (t);
\draw[fl] (t) -- (cs);
\draw[fl] (loc) -- (t);
\draw[fl] (cs) -- (g);
\end{tikzpicture}
\caption{The weighted Paley--Zygmund inequality (Proposition~\ref{II:p:PZ}). The weight is a non-negative polynomial in the characters $\chi_D(P)$, of degree at most $n\,2^{-1010}$ (Lemma~\ref{II:l:budget}); its first two moments and the defect are therefore those of the local model up to $q^{-n/3}$, and the positivity of the weight lets Cauchy--Schwarz turn them into a lower bound for the probability that some point of $\cG'$ follows the tube, which gives a large value of $\Phi^{(1)}_M$ by Lemma~\ref{II:l:dec}.}\label{II:f:PZ}
\end{figure}


\subsection{Local laws; the Fejér defect}\label{II:ss:local}

Throughout \S\S4.3--4.5, the notation and hypotheses of \S\ref{II:ss:weight} are in force, and
\begin{equation}\label{II:e:C26}
C_\circledast\ge26 .
\end{equation}
The statements of this subsection concern the local model. The variables $\zeta_j(t)$ are polynomial functions of finitely many bounded variables $\xi_P$, so all expectations written are finite.

\textbf{Notation.} For $g<j\le L$, $t,t'\in\RR$ and $a,b\in\RR$, put $V^\zeta_j(t)=\Var_\loc\zeta_j(t)$ and
\begin{equation}\label{II:e:omega}
\begin{gathered}
\mathrm{cov}_j(t,t')=\Eloc\bigl[\zeta_j(t)\,\zeta_j(t')\bigr],\qquad\omega^t_j(a)=\Eloc\,k_j\bigl(\zeta_j(t)-a\bigr),\\
\omega^{t,t'}_j(a,b)=\Eloc\bigl[k_j\bigl(\zeta_j(t)-a\bigr)\,k_j\bigl(\zeta_j(t')-b\bigr)\bigr].
\end{gathered}
\end{equation}
By Lemma~\ref{II:l:var}(ii), $\frac v4\le V^\zeta_j(t)\le v$ for $t\in\cG$. Put
\begin{equation}\label{II:e:epsll}
\varepsilon^{\mathrm{ll}}_j=q^{-\mathsf D_j/4}+e^{-d_j-\mathsf N},\qquad\varepsilon^{\mathrm{ll}}_\star=\sum_{g<j\le L}\varepsilon^{\mathrm{ll}}_j .
\end{equation}
For $V>0$, $\gamma_V(x)=(2\pi V)^{-1/2}e^{-x^2/(2V)}$ is the centred Gaussian density of variance $V$. For $\Delta\ge2^{20}$, $G_\Delta$ is the entire function of \cite[\lemw~6.2(b)]{P08} recalled in \S\ref{II:ss:weight}; it is used with $\Delta=\Delta_j$.

\begin{lemma}[{\cite[Fact~6.1]{P09}}, {\cite[\lemw s~6.2(b), 6.3(i)]{P08}}]\label{II:l:G}
Let $\Delta\ge2^{20}$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $G_\Delta$ is continuous, $0\le G_\Delta\le1$ and $\int G_\Delta=\Delta^{-1}+2\Delta^{-20}$.
\item $\widehat{G_\Delta}(\alpha)=\int G_\Delta(x)e^{-2\pi i\alpha x}dx$ vanishes off $[-\Delta^{40},\Delta^{40}]$, and $\int\lvert\widehat{G_\Delta}\rvert\le2\Delta^{40}$.
\item $\ind_{[0,\Delta^{-1}]}\le(1+e^{2^{215}}e^{-\Delta^{19}})\,G_\Delta$ and $G_\Delta\le\ind_{[-\Delta^{-10},\,\Delta^{-1}+\Delta^{-10}]}+e^{2^{215}}e^{-\Delta^{19}}$.
\item For $\lvert x\rvert\le\Delta^{120}$, $\lvert G_\Delta(x)-F_\Delta(x)\rvert\le e^{-\Delta^{200}}$.
\end{enumerate}
\end{lemma}

\begin{idea}
This is the construction recalled in the idea of Lemma~\ref{II:l:kernelF}: the convolution of an indicator with Ingham's function \cite{Ing34} dilated by $\Delta^{40}$, and its Taylor polynomial $F_\Delta$. By (a) and (b), Fourier inversion gives $G_\Delta(x)=\int_{-\Delta^{40}}^{\Delta^{40}}\widehat{G_\Delta}(\alpha)e^{2\pi i\alpha x}d\alpha$ for every $x$. See \cite[\S6.1.2]{P08}.
\end{idea}

For $t\in\cG$ and $a\in\RR$, the \emph{Gaussian weight} is
\begin{equation}\label{II:e:omegabar}
\bar\omega^t_j(a)=\Delta_j\int_\RR G_{\Delta_j}(x-a)^2\,\gamma_{V^\zeta_j(t)}(x)\,dx .
\end{equation}

\begin{lemma}[Size of the parameters {\cite[\lemw~6.2]{P09}}]\label{II:l:sizes}
For every $g<j\le L$:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $\Delta_j^{500}\le q^{\mathsf D_j/4}$;
\item $A_j^2\le\Delta_j$ and $e^{24A_j^2}\le q^{\mathsf D_j/1000}$;
\item $\Delta_j^{300}\varepsilon_{\Delta_j}\le\frac14e^{-\Delta_j^{18}}$, $\Delta_j^{300}e^{-\Delta_j^{200}/2}\le\frac14e^{-\Delta_j^{18}}$ and $e^{2^{216}}e^{-2\Delta_j^{19}}\le\frac14e^{-\Delta_j^{18}}$;
\item $\Delta_j^2e^{-\Delta_j^{18}}\le e^{-C_\circledast A_j^4-d_j-\mathsf N}\le0.14\,e^{-24A_j^2}e^{-d_j-\mathsf N}\le0.019\,e^{-24A_j^2}$;
\item $\varepsilon^{\mathrm{ll}}_j\le\frac17$ and $\varepsilon^{\mathrm{ll}}_\star\le3.2\,e^{-\mathsf N}+2q^{-2^{i_0+g-2}}$.
\end{enumerate}
\end{lemma}

\begin{idea}
(i) With $i=i_0+j\ge39$, $\Delta_j=\sd_j^{\,4}\le i^4$ by~\eqref{II:e:acquired} and $\mathsf D_j/4=2^{i-3}$; then $i^{2000}\le3^{2^{i-3}}$ for $i\ge39$. (ii) $A_j\le g(1+d_j)\le(g+d_j)^2\le\Delta_j^{1/2}$, and $(\mathrm H_g)$. (iii) Comparison of exponents, as $\Delta_j\ge2^{20}$. (iv) The third condition of $(\mathrm H_\Delta)$, then~\eqref{II:e:C26}. (v) $\mathsf D_j\ge64$, $\mathsf N\ge2$, each value of $d_j$ is taken at most twice, and $\mathsf D_{j+1}=2\mathsf D_j$.
\end{idea}

\begin{lemma}[Kernel bounds and far zone {\cite[\lemw~6.3]{P09}}]\label{II:l:far}
Let $g<j\le L$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item For $\lvert x\rvert\le\Delta_j^{120}$, $\Delta_j\bigl(G_{\Delta_j}(x)^2-2e^{-\Delta_j^{200}}\bigr)\le k_j(x)\le\Delta_j\bigl(G_{\Delta_j}(x)^2+3e^{-\Delta_j^{200}}\bigr)$ and $k_j(x)\le\Delta_j(1+\varepsilon'_{\Delta_j})$.
\item Let $t\in\RR$, $a\in\RR$ with $\lvert a\rvert\le A_j$, and $\delta=\zeta_j(t)-a$. Then
\[\Eloc\Bigl[\bigl(1+k_j(\delta)^2\bigr)\bigl(1+\Delta_j\delta^2\bigr)\ind_{\{\lvert\delta\rvert>\Delta_j^{120}\}}\Bigr]\le e^{-\Delta_j^{200}} .\]
\item Under the hypotheses of (ii), $\Eloc[k_j(\delta)^2]\le(1.5\,\Delta_j)^2$.
\end{enumerate}
\end{lemma}

\begin{idea}
(i) follows from Lemma~\ref{II:l:G}(d) and Lemma~\ref{II:l:kernelF}(b). (ii) Lemma~\ref{II:l:kernelF}(a) gives the pointwise bound $(1+k_j(y)^2)(1+\Delta_jy^2)\le17\,\Delta_j^{163}e^{27\Delta_j^{40}\lvert y\rvert}$; the sub-Gaussian bound of Lemma~\ref{II:l:var}(iii) controls its second moment by $e^{14\Delta_j^{160}}$ and gives $\Ploc(\lvert\delta\rvert>\Delta_j^{120})\le2e^{-\Delta_j^{240}/4}$, as $\lvert a\rvert\le\frac14\Delta_j^{120}$; Cauchy--Schwarz concludes. (iii) follows from (i) and (ii).
\end{idea}

\begin{lemma}[Products {\cite[\lemw~6.4]{P09}}]\label{II:l:products}
For $t,t'\in\RR$,
\[\Eloc\,\mathsf Q_t(\xi)=\int_{\mathbb U}\ \prod_{g<j\le L}\omega^t_j(u_j)\,du,\qquad\Eloc\bigl[\mathsf Q_t(\xi)\,\mathsf Q_{t'}(\xi)\bigr]=\iint_{\mathbb U\times\mathbb U}\ \prod_{g<j\le L}\omega^{t,t'}_j(u_j,u'_j)\,du\,du' .\]
\end{lemma}

\begin{proof}
The integrands are non-negative (Fubini), and for fixed $u,u'$ the variables $k_j(\zeta_j(t)-u_j)k_j(\zeta_j(t')-u'_j)$, $g<j\le L$, are independent, since the families $(\zeta_j(s))_{s\in\RR}$ are.
\end{proof}

\begin{lemma}[Two-point kernel of a block {\cite[\lemw~6.5]{P09}}]\label{II:l:twokernel}
Let $g<j\le L$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $\int_{\cU_j}k_j\ge(1+\varepsilon_{\Delta_j})^{-1}$ and $\int_{\cU_j^+}k_j\le(1+\varepsilon'_{\Delta_j})(1+2\Delta_j^{-9})$.
\item Let $t,t'\in\RR$, $a,b\in\RR$ with $\lvert a\rvert,\lvert b\rvert\le A_j$, $\delta=\zeta_j(t)-a$, $\delta'=\zeta_j(t')-b$,
\[\omega^\circ_j(a,b)=\Eloc\bigl[k_j(\delta)k_j(\delta')\,\ind_{\{\delta\in\cU_j^+,\ \delta'\in\cU_j^+\}}\bigr],\qquad\omega^\times_j(a,b)=\omega^{t,t'}_j(a,b)-\omega^\circ_j(a,b).\]
Then
\begin{cadre}
\begin{gather*}\omega^\circ_j(a,b)\le\Delta_j^2(1+\varepsilon'_{\Delta_j})^2\,\Ploc\bigl(\zeta_j(t)\in a+\cU_j^+,\ \zeta_j(t')\in b+\cU_j^+\bigr),\\ 0\le\omega^\times_j(a,b)\le\Delta_j^2e^{-\Delta_j^{18}} .\end{gather*}
\end{cadre}
\end{enumerate}
\end{lemma}

\begin{idea}
(i) is Lemma~\ref{II:l:kernelF}(b), (c), with the lengths $\Delta_j^{-1}$ and $\Delta_j^{-1}(1+2\Delta_j^{-9})$. (ii) Off $\{\delta,\delta'\in\cU_j^+\}$, either $\lvert\delta\rvert$ or $\lvert\delta'\rvert$ exceeds $\Delta_j^{120}$, which costs $1.5\,\Delta_je^{-\Delta_j^{200}/2}$ by Lemma~\ref{II:l:far}(ii), (iii) and Cauchy--Schwarz, or one of $F_{\Delta_j}(\delta)^2$, $F_{\Delta_j}(\delta')^2$ is at most $\varepsilon_{\Delta_j}$; Lemma~\ref{II:l:sizes}(iii) sums the errors.
\end{idea}

\begin{lemma}[Gaussian comparison {\cite[\lemw~6.6]{P09}}]\label{II:l:gausscomp}
Let $g<j\le L$, $t,t'\in\cG$, $a,b\in\RR$, and let $\gamma^{t,t'}_j$ be the centred Gaussian law on $\RR^2$ with the covariance matrix of $(\zeta_j(t),\zeta_j(t'))$ under $\Ploc$. Then
\begin{gather*}
\Bigl\lvert\Eloc\bigl[G_{\Delta_j}(\zeta_j(t)-a)^2\bigr]-\int_\RR G_{\Delta_j}(x-a)^2\gamma_{V^\zeta_j(t)}(x)\,dx\Bigr\rvert\le\Delta_j^{321}q^{-\mathsf D_j},\\
\Bigl\lvert\Eloc\bigl[G_{\Delta_j}(\zeta_j(t)-a)^2G_{\Delta_j}(\zeta_j(t')-b)^2\bigr]-\int_{\RR^2}G_{\Delta_j}(x-a)^2G_{\Delta_j}(x'-b)^2\,\gamma^{t,t'}_j(dx,dx')\Bigr\rvert\\
\le\Delta_j^{321}q^{-\mathsf D_j}.
\end{gather*}
\end{lemma}

\begin{idea}
The characteristic function of $(\zeta_j(t),\zeta_j(t'))$ is $\prod_P(1-h_P(1-\cos z_P))$, with $h_P=\frac{\lvert P\rvert}{\lvert P\rvert+1}$ and $\lvert z_P\rvert\le8\pi\Delta_j^{40}q^{-\mathsf D_j/2}\le1$ for frequencies up to $4\pi\Delta_j^{40}$ (Lemma~\ref{II:l:sizes}(i)); a fourth-order expansion and $\sum_{P\in\cD_{i_0+j}}\lvert P\rvert^{-2}\le q^{-\mathsf D_j}/(2\mathsf D_j)$ bound its distance to the Gaussian one by $1560\,\Delta_j^{160}q^{-\mathsf D_j}$. Fourier inversion of $G_{\Delta_j}$ (Lemma~\ref{II:l:G}(b)) and $\int\lvert\widehat G_{\Delta_j}\rvert\le2\Delta_j^{40}$ conclude.
\end{idea}

\begin{proposition}[Local law of a windowed block {\cite[\propw~6.7]{P09}}]\label{II:p:locallaw}
Let $g<j\le L$, $t\in\cG$ and $a\in\RR$ with $\lvert a\rvert\le A_j$. Then
\begin{cadre}
\[\bigl\lvert\omega^t_j(a)-\bar\omega^t_j(a)\bigr\rvert\le\varepsilon^{\mathrm{ll}}_j\,\bar\omega^t_j(a),\qquad0.47\,e^{-3(\lvert a\rvert+1)^2}\le\bar\omega^t_j(a)\le1 .\]
\end{cadre}
In particular $\omega^t_j(a)\ge0.4\,e^{-3(\lvert a\rvert+1)^2}\ge0.4\,e^{-12A_j^2}$.
\end{proposition}

\begin{idea}
On the interval $[a,a+\Delta_j^{-1}]$, one has $G_{\Delta_j}^2\ge0.99$ (Lemma~\ref{II:l:G}(c)) and $\gamma_{V^\zeta_j(t)}\ge(2\pi v)^{-1/2}e^{-2(\lvert a\rvert+1)^2/v}$, which gives the lower bound; $\int G_{\Delta_j}^2\le\int G_{\Delta_j}$ gives the upper bound. Lemma~\ref{II:l:far}(i), (ii) reduce $\omega^t_j(a)$ to $\Delta_j\Eloc[G_{\Delta_j}(\zeta_j(t)-a)^2]$ up to $4\Delta_je^{-\Delta_j^{200}}$, and Lemma~\ref{II:l:gausscomp} to $\bar\omega^t_j(a)$ up to $\Delta_j^{322}q^{-\mathsf D_j}$; by Lemma~\ref{II:l:sizes}, both errors are at most $q^{-\mathsf D_j/4}\bar\omega^t_j(a)$ and $e^{-d_j-\mathsf N}\bar\omega^t_j(a)$ respectively, since $\bar\omega^t_j(a)\ge0.47\,e^{-12A_j^2}$.
\end{idea}

\begin{proposition}[Two-point factorisation {\cite[\propw~6.8]{P09}}]\label{II:p:twopoint}
Let $g<j\le L$, $t,t'\in\cG$ and $\bar c$ real with $\lvert\mathrm{cov}_j(t,t')\rvert\le\bar c\le\frac v8$. For all $a,b\in\RR$ with $\lvert a\rvert,\lvert b\rvert\le A_j$,
\begin{cadre}
\[\omega^{t,t'}_j(a,b)\le\exp\bigl(46\,\bar c\,(A_j+1)^2\bigr)\,(1+4\varepsilon^{\mathrm{ll}}_j)\,\omega^t_j(a)\,\omega^{t'}_j(b) .\]
\end{cadre}
\end{proposition}

\begin{idea}
As in Proposition~\ref{II:p:locallaw}, $\omega^{t,t'}_j(a,b)$ equals $\Delta_j^2\int G_{\Delta_j}(x-a)^2G_{\Delta_j}(x'-b)^2\gamma^{t,t'}_j(dx,dx')$ up to errors that are negligible in relative terms by Lemma~\ref{II:l:sizes}. The correlation of $\gamma^{t,t'}_j$ is at most $\frac4v\bar c\le\frac12$; on the square $(a+\cU_j^+)\times(b+\cU_j^+)$, where $\lvert x\rvert,\lvert x'\rvert\le A_j+1$, the ratio of its density to the product of its marginals is at most $\exp(46\,\bar c\,(A_j+1)^2)$, and off this square one of the two kernels is at most $e^{2^{215}}e^{-\Delta_j^{19}}$ (Lemma~\ref{II:l:G}(c)). One returns to $\omega$ by Proposition~\ref{II:p:locallaw}, with $1+x\le(1+4x)(1-x)^2$ for $0\le x\le\frac17$.
\end{idea}

\begin{lemma}[{\cite[\lemw~6.9]{P09}}]\label{II:l:covloc}
For $g<j\le L$ and $t,t'\in\RR$, $\bigl\lvert\mathrm{cov}_j(t,t')-C_{i_0+j}(t,t')\bigr\rvert\le q^{-\mathsf D_j}$.
\end{lemma}

\begin{proof}
$\mathrm{cov}_j(t,t')-C_{i_0+j}(t,t')=-\sum_{P\in\cD_{i_0+j}}\frac{a_P(t)a_P(t')}{\lvert P\rvert+1}$, of modulus at most $\sum_{P\in\cD_{i_0+j}}\lvert P\rvert^{-2}\le\sum_{d>\mathsf D_j}N_q(d)q^{-2d}\le q^{-\mathsf D_j}$ by~\eqref{II:e:Nq}.
\end{proof}

\begin{corollary}[Weight at two points {\cite[\corw~6.10]{P09}}]\label{II:c:twopoint}
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item Let $t,t'\in\cG$ and, for $g<j\le L$, reals $\bar c_j$ with $\lvert\mathrm{cov}_j(t,t')\rvert\le\bar c_j\le\frac v8$. Then
\[\Eloc\bigl[\mathsf Q_t(\xi)\mathsf Q_{t'}(\xi)\bigr]\le\exp\Bigl(46\sum_{g<j\le L}\bar c_j(A_j+1)^2+4\varepsilon^{\mathrm{ll}}_\star\Bigr)\,\Eloc\mathsf Q_t(\xi)\,\Eloc\mathsf Q_{t'}(\xi).\]
\item Let $J\ge J^\circ_0(q,g)$, $s$ an integer with $6\le s\le g$, and $\mathsf u\ne\mathsf u'$ two nodes of generation $g$, multiples of $2^s$. For $t\in\cG_{\mathsf u}$ and $t'\in\cG_{\mathsf u'}$,
\begin{cadre}
\[\Eloc\bigl[\mathsf Q_t(\xi)\mathsf Q_{t'}(\xi)\bigr]\le\exp\bigl(12\,144\,K_A^2\,2^{-s}+5\,\varepsilon^{\mathrm{ll}}_\star\bigr)\,\Eloc\mathsf Q_t(\xi)\,\Eloc\mathsf Q_{t'}(\xi).\]
\end{cadre}
\end{enumerate}
\end{corollary}

\begin{idea}
(i) Proposition~\ref{II:p:twopoint} for each $j$, the product over $j$ and Lemma~\ref{II:l:products}. (ii) By Lemma~\ref{II:l:cov}(c) and Lemma~\ref{II:l:covloc}, $\bar c_j=6\cdot2^{-s-(j-g)}+q^{-\mathsf D_j}\le\frac v8$; with $(A_j+1)^2\le4K_A^2(1+j-g)^2$ and $\sum_{m\ge1}2^{-m}(1+m)^2=11$, the first part of the exponent is at most $46\cdot6\cdot4\cdot11\,K_A^22^{-s}$, and the second at most $\varepsilon^{\mathrm{ll}}_\star$ by Lemma~\ref{II:l:sizes}(i), (ii).
\end{idea}

Figure~\ref{II:f:locallaw} illustrates Propositions~\ref{II:p:locallaw} and~\ref{II:p:twopoint}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize]
\begin{axis}[width=7.0cm,height=5.0cm,xmin=-2.3,xmax=2.3,ymin=0,ymax=0.82,axis lines=left,
  xtick={0,0.8},xticklabels={$0$,$a$},ytick=\empty,xlabel={$x$},clip=false,tick label style={font=\footnotesize}]
\addplot[figbleu,very thick,domain=-2.3:2.3,samples=160] {exp(-x^2/(2*0.3466))/sqrt(2*pi*0.3466)};
\fill[figorange!35] (axis cs:0.8,0) rectangle (axis cs:0.95,0.75);
\draw[figorange!85!black] (axis cs:0.8,0) rectangle (axis cs:0.95,0.75);
\draw[densely dotted,black!60] (axis cs:0.8,0.27) -- (axis cs:-2.2,0.27);
\node[anchor=south west,figbleu!80!black] at (axis cs:-2.25,0.27) {$\gamma_{V^\zeta_j(t)}(a)$};
\node[anchor=west,figorange!85!black,align=left] at (axis cs:1.0,0.62) {$k_j(x-a)$\\ (height $\Delta_j$, width $\Delta_j^{-1}$)};
\node[figbleu!80!black] at (axis cs:-1.45,0.58) {$\gamma_{V^\zeta_j(t)}$};
\node at (axis cs:0,-0.3) {(a)};
\end{axis}
\end{tikzpicture}\hfill
\begin{tikzpicture}[font=\footnotesize,x=1.05cm,y=1.05cm]
\draw[-{Latex[length=2mm]}] (-2.4,0) -- (2.6,0) node[right] {$x$};
\draw[-{Latex[length=2mm]}] (0,-2.2) -- (0,2.5) node[above] {$x'$};
\foreach \r in {0.55,1.05,1.55,2.05} {\draw[figbleu!70,rotate=45] (0,0) ellipse ({1.15*\r} and {0.87*\r});}
\fill[figorange!35] (0.8,-1.0) rectangle (1.05,-0.75);
\draw[figorange!85!black] (0.8,-1.0) rectangle (1.05,-0.75);
\draw[densely dotted,black!55] (0.8,0) -- (0.8,-0.75) (0,-1.0) -- (0.8,-1.0);
\node[below] at (0.92,0) {$a$};
\node[left] at (0,-0.88) {$b$};
\draw[black!60] (1.05,-0.9) -- (1.6,-1.5);
\node[anchor=north west,align=left,figorange!85!black] at (1.5,-1.45) {$(a+\cU_j^+)\times(b+\cU_j^+)$};
\node[anchor=west,figbleu!80!black,align=left] at (2.15,1.6) {$\gamma^{t,t'}_j$, correlation\\ $\le\frac4v\bar c$};
\node at (0.1,-2.9) {(b)};
\end{tikzpicture}
\caption{(a) Local law of a windowed block (Proposition~\ref{II:p:locallaw}), schematically: the kernel $k_j(x-a)=\Delta_jF_{\Delta_j}(x-a)^2$ has mass close to $1$ on a window of width $\Delta_j^{-1}$ at $a$ (dilated here), so that $\omega^t_j(a)=\Eloc k_j(\zeta_j(t)-a)$ is close to the Gaussian density of $\zeta_j(t)$ at $a$, up to the relative error $\varepsilon^{\mathrm{ll}}_j$. (b) Two points (Proposition~\ref{II:p:twopoint}): the joint law of $(\zeta_j(t),\zeta_j(t'))$ is close to the Gaussian $\gamma^{t,t'}_j$; on the tiny square where both kernels live, its density differs from the product of its marginals by a factor at most $\exp(46\,\bar c\,(A_j+1)^2)$. For points in distinct separated nodes, $\bar c$ is of order $2^{-s-(j-g)}$, and the weights at $t$ and $t'$ are almost independent (Corollary~\ref{II:c:twopoint}).}\label{II:f:locallaw}
\end{figure}

\begin{lemma}[Defect of a window {\cite[\lemw~6.11]{P09}}]\label{II:l:windef}
Let $g<j\le L$, $t\in\cG$, $a\in\RR$ with $\lvert a\rvert\le A_j$, and $\delta=\zeta_j(t)-a$. Then $\Eloc\bigl[k_j(\delta)\,\Delta_j\delta^2\bigr]\le1.03\,\Delta_j^{-1}\,\omega^t_j(a)$.
\end{lemma}

\begin{idea}
On $\{\delta\in\cU_j^+\}$, $\Delta_j\delta^2\le\Delta_j^{-1}(1+\Delta_j^{-9})^2$. Elsewhere, Lemma~\ref{II:l:kernelF}(b) for $\lvert\delta\rvert\le\Delta_j^{120}$ and Lemma~\ref{II:l:far}(ii) beyond give a contribution at most $\Delta_j^{242}\varepsilon_{\Delta_j}+e^{-\Delta_j^{200}}$, which is at most $0.024\,\Delta_j^{-1}\omega^t_j(a)$ by Lemma~\ref{II:l:sizes}(iii), (iv) and Proposition~\ref{II:p:locallaw}.
\end{idea}

\textbf{The Fejér correction under the weight.} For $t\in\RR$, the variable $E_{M,\loc}(t)$ of \S\ref{II:ss:weight} splits along the blocks:
\begin{equation}\label{II:e:Edec}
E_{M,\loc}(t)=E_{\le g}(t)+\sum_{g<j\le L}E_j(t),\qquad E_j(t)=\sum_{P\in\cD_{i_0+j}}\frac{\deg P}M\,a_P(t)\,\xi_P,
\end{equation}
where $E_{\le g}(t)$ is the sum of the same terms over the blocks $\cD_i$, $0\le i\le i_0+g$; the blocks $\cD_0,\dots,\cD_{i_0+L}$ partition the primes of degree at most $M$ (proof of Lemma~\ref{II:l:dec}).

\begin{lemma}[Moments of $E_j$ {\cite[\lemw~6.12]{P09}}]\label{II:l:momE}
Let $g<j\le L$ and $t\in\RR$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item For every $\lambda\in\RR$, $\Eloc e^{\lambda E_j(t)}\le\exp(\frac12\lambda^2v\,4^{j-L})$.
\item For every real $p\ge2$, $\bigl(\Eloc\lvert E_j(t)\rvert^{2p}\bigr)^{1/p}\le1.75\,p\,v\,4^{j-L}$.
\item $\Eloc[E_{\le g}(t)^2]\le4^{g-L}$.
\end{enumerate}
\end{lemma}

\begin{idea}
(i) $\frac{\deg P}M\le2^{j-L}$ on $\cD_{i_0+j}$, $\Eloc e^{x\xi_P}\le e^{x^2/2}$ and Lemma~\ref{II:l:var}(i). (ii) With $\sigma^2=v4^{j-L}$ and $s=1/(4\sigma^2)$, (i) and a Gaussian integral give $\Eloc e^{sE_j(t)^2}\le\sqrt2$, and $y^p\le(p/(es))^pe^{sy}$. (iii) $\Eloc\xi_P^2\le1$ and~\eqref{II:e:Nq}, with $\sum_{d\le2^{i_0+g}}d\le4^{i_0+g}$.
\end{idea}

\begin{lemma}[$E_j$ under the weight of a block {\cite[\lemw~6.13]{P09}}]\label{II:l:Eweight}
Let $g<j\le L$, $t\in\cG$ and $a\in\RR$ with $\lvert a\rvert\le A_j$. Then
\[\Eloc\bigl[k_j(\zeta_j(t)-a)\,E_j(t)^2\bigr]\le3.4\,\bigl(2+\log\Delta_j+12A_j^2\bigr)\,4^{j-L}\,\omega^t_j(a).\]
\end{lemma}

\begin{idea}
Hölder's inequality with the exponents $p=2+\log\Delta_j+12A_j^2$ and $p'=\frac p{p-1}$: by Lemma~\ref{II:l:far}, $(\Eloc k_j(\delta)^{p'})^{1/p'}\le1.024\,(1.01\Delta_j/\omega^t_j(a))^{1/p}\,\omega^t_j(a)$, and $1.01\Delta_j/\omega^t_j(a)\le e^p$ by Proposition~\ref{II:p:locallaw}; Lemma~\ref{II:l:momE}(ii) bounds the other factor.
\end{idea}

The constant of the Fejér correction is
\begin{equation}\label{II:e:CF}
C_F=2^{g-L}+\sum_{g<j\le L}\bigl(3.4\,(2+\log\Delta_j+12A_j^2)\bigr)^{1/2}\,2^{j-L}.
\end{equation}

\begin{proposition}[The Fejér defect {\cite[\propw~6.14]{P09}}]\label{II:p:defect}
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $C_F\le8\sqrt{\log\delta_\star}+39\,K_A$.
\item For $t\in\cG$ and $u\in\mathbb U$,
\[\Eloc\Bigl[\ \prod_{g<j\le L}k_j\bigl(\zeta_j(t)-u_j\bigr)\cdot E_{M,\loc}(t)^2\Bigr]\le C_F^2\prod_{g<j\le L}\omega^t_j(u_j).\]
\item In Definition~\ref{II:d:counters}, take $\mathsf m_E=0$, a real $\mathsf r_E\ge1$ and a real $C_E\ge\mathsf r_E$. Then~\eqref{II:e:mE} holds, and
\begin{cadre}
\[\Eloc\mathrm{Def}_\loc\le\Bigl(\frac{0.69}{(g-1)^3}+\frac{C_F^2}{\mathsf r_E^2}\Bigr)\,\Eloc Z_\loc .\]
\end{cadre}
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Let $g<j\le L$ and $m=L-j\ge0$. By~\eqref{II:e:d}, $d_j\le m$ and $\sd_j\le J_n-i_0-j=\delta_\star+m$; so $A_j\le K_A(1+m)$ and, by~\eqref{II:e:acquired}, $\log\Delta_j=4\log\sd_j\le4(\log\delta_\star+m)$. Hence $\sqrt{\log\Delta_j}\le2\sqrt{\log\delta_\star}+2\sqrt m\le2\sqrt{\log\delta_\star}+2m$, and
\[\bigl(2+\log\Delta_j+12A_j^2\bigr)^{1/2}\le\sqrt2+2\sqrt{\log\delta_\star}+2m+\sqrt{12}\,K_A(1+m).\]
As $\sum_{m\ge0}2^{-m}=2$, $\sum_{m\ge0}m2^{-m}=2$ and $\sum_{m\ge0}(1+m)2^{-m}=4$, the sum in~\eqref{II:e:CF} without its factor $\sqrt{3.4}$ is at most $2\sqrt2+4\sqrt{\log\delta_\star}+4+4\sqrt{12}\,K_A\le6.83+4\sqrt{\log\delta_\star}+13.86\,K_A$. As $\sqrt{3.4}\le1.85$ and $2^{g-L}\le\frac14$, $C_F\le12.9+7.4\sqrt{\log\delta_\star}+25.7\,K_A$; finally $K_A\ge1$.

(ii) Let $\mathsf k_u=\prod_{g<j\le L}k_j(\zeta_j(t)-u_j)\ge0$ and, for a real random variable $\mathsf X$, $\lVert\mathsf X\rVert_u=(\Eloc[\mathsf k_u\mathsf X^2])^{1/2}$, a seminorm (Minkowski's inequality for the measure $\mathsf k_u\,d\Ploc$). By~\eqref{II:e:Edec}, $\lVert E_{M,\loc}(t)\rVert_u\le\lVert E_{\le g}(t)\rVert_u+\sum_{g<j\le L}\lVert E_j(t)\rVert_u$. Let $\Omega=\prod_{g<j\le L}\omega^t_j(u_j)$. The variable $E_{\le g}(t)$ depends only on the blocks of index at most $i_0+g$, hence is independent of $\mathsf k_u$; by Lemma~\ref{II:l:momE}(iii), $\lVert E_{\le g}(t)\rVert_u^2=\Eloc[E_{\le g}(t)^2]\,\Omega\le4^{g-L}\Omega$. For $g<j\le L$, $k_j(\zeta_j(t)-u_j)E_j(t)^2$ depends only on the block $\cD_{i_0+j}$ and is independent of the $k_i(\zeta_i(t)-u_i)$, $i\ne j$; as $\lvert u_j\rvert\le A_j$, Lemma~\ref{II:l:Eweight} gives $\lVert E_j(t)\rVert_u^2\le3.4\,(2+\log\Delta_j+12A_j^2)4^{j-L}\,\Omega$. Hence $\lVert E_{M,\loc}(t)\rVert_u\le C_F\,\Omega^{1/2}$ by~\eqref{II:e:CF}.

(iii) With $\mathsf m_E=0$, \eqref{II:e:mE} reduces to $C_E-\mathsf r_E\ge0$. Let $t\in\cG'$, $\mathsf k_u$ as above and $\Omega_u=\prod_{g<i\le L}\omega^t_i(u_i)$. By Definition~\ref{II:d:counters} and Fubini's theorem (the integrand is non-negative), the local variable $\mathrm{Def}_{t,\loc}$ obtained from $\mathrm{Def}_t$ satisfies
\[\Eloc\mathrm{Def}_{t,\loc}=\int_{\mathbb U}\Bigl(\ \sum_{g<j\le L}\Eloc\bigl[\mathsf k_u\,\Delta_j(\zeta_j(t)-u_j)^2\bigr]+\mathsf r_E^{-2}\,\Eloc\bigl[\mathsf k_u\,E_{M,\loc}(t)^2\bigr]\Bigr)\,du .\]
By the independence of the blocks and Lemma~\ref{II:l:windef}, $\Eloc[\mathsf k_u\Delta_j(\zeta_j(t)-u_j)^2]\le1.03\,\Delta_j^{-1}\Omega_u$; by (ii), $\Eloc[\mathsf k_uE_{M,\loc}(t)^2]\le C_F^2\Omega_u$. By~\eqref{II:e:acquired}, $\Delta_j^{-1}\le(g+d_j)^{-4}$, and each value of $d_j$ is taken at most twice; so $1.03\sum_j\Delta_j^{-1}\le2.06\sum_{z\ge g}z^{-4}\le2.06\int_{g-1}^\infty x^{-4}dx\le0.69\,(g-1)^{-3}$. Hence $\Eloc\mathrm{Def}_{t,\loc}\le(0.69(g-1)^{-3}+C_F^2\mathsf r_E^{-2})\int_{\mathbb U}\Omega_u\,du$, and $\int_{\mathbb U}\Omega_u\,du=\Eloc\mathsf Q_t(\xi)$ by Lemma~\ref{II:l:products}. Sum over $t\in\cG'$.
\end{proof}

\subsection{Moments of the weight}\label{II:ss:moments}

In this subsection, beyond the hypotheses of \S\ref{II:ss:local}, we assume
\begin{equation}\label{II:e:hyp7}
L_1\ge3,\qquad J\ge J^\circ_0(q,g),\qquad J\ge\max\{2i_0,\ g^{10}\}.
\end{equation}
Further conditions, on $g$, $J$, $C_\flat$, $C_\circledast$ and $K_A$, are introduced in~\eqref{II:e:gsharp}, \eqref{II:e:Cflat}, \eqref{II:e:Jtr}, \eqref{II:e:Cstar} and~\eqref{II:e:KA}; each statement says which ones it uses.

\textbf{Tilted law.} For $t\in\RR$ put $\zeta_{>g}(t)=\sum_{g<j\le L}\zeta_j(t)$ and $\mathfrak n_t=\log\Eloc e^{2\zeta_{>g}(t)}$, and let $\QQ^t_g$ be the probability of density $e^{2\zeta_{>g}(t)-\mathfrak n_t}$ with respect to $\Ploc$, the tilted law of \cite[\S7.2]{P06} written for the integer $J$. For every event $\cE'$,
\begin{equation}\label{II:e:chgt}
\Ploc(\cE')=\EE_{\QQ^t_g}\bigl[e^{\mathfrak n_t-2\zeta_{>g}(t)}\ind_{\cE'}\bigr].
\end{equation}

\begin{lemma}[Tilt {\cite[\lemw~7.1]{P09}}]\label{II:l:tilt}
Let $t\in\cG$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $\lvert\mathfrak n_t-vL_1\rvert\le0.005$.
\item For $A,x\in\RR$ and $w>0$, on $\cA^g_t(A,x,w)$,
\[0.99\cdot2^{-L_1}L_1^{3/2}e^{2x}\le e^{\mathfrak n_t-2\zeta_{>g}(t)}\le1.01\cdot2^{-L_1}L_1^{3/2}e^{2(x+w)}.\]
\item For $g<j\le L$ and $z\in\RR$, $\QQ^t_g(\zeta_j(t)\ge z)\le\exp(-\frac12(z-1.4)_+^2)$.
\end{enumerate}
\end{lemma}

\begin{idea}
(i) $\log\Eloc e^{2a_P(t)\xi_P}=2h_Pa_P(t)^2+O(\lvert P\rvert^{-2})$ with $h_P=\frac{\lvert P\rvert}{\lvert P\rvert+1}$, so $\mathfrak n_t=2\sum_jV^\zeta_j(t)+O(\sum_jq^{-\mathsf D_j})$, and $\lvert2V^\zeta_j(t)-v\rvert\le\frac2{\mathsf D_j}$ by Lemma~\ref{II:l:var}(ii). (ii) The terminal condition of Definition~\ref{II:d:tube}, with $\sbr_L=-\frac34\log L_1$, and (i). (iii) Under $\QQ^t_g$ the $\xi_P$ are independent, $\EE_{\QQ^t_g}\zeta_j(t)\le2.01\,v\le1.4$, and Hoeffding's lemma \cite{Hoe63} gives a sub-Gaussian tail.
\end{idea}

\textbf{Cited statements of \cite[\S7]{P06}.} The first is the comparison, block by block, with a Gaussian walk that underlies them.

\begin{lemma}[Relative Gaussianisation {\cite[\propw~7.4]{P06}}, \cite{Ben04}]\label{II:l:chain}
Let $d\in\{1,2\}$ and $0\le r_0<N_{\mathrm{ch}}\le L$ be integers. For $r_0<i\le N_{\mathrm{ch}}$, let $X_i=\sum_{P\in\cD_{i_0+i}}X_P\in\RR^d$, the $X_P$ being independent and centred, with: (H1) $\lVert X_P\rVert\le3\lvert P\rvert^{-1/2}$; (H2) the covariance $\Sigma_i$ of $X_i$ satisfies $\frac v{16}\,\mathrm I\le\Sigma_i\le2v\,\mathrm I$; (H3) $\langle e,X_i\rangle$ is sub-Gaussian with factor $2v$ for every unit vector $e$. Let $\PP^{\mathrm{tr}}$ be the law of the $X_i$, and $\PP^{\mathrm G}$ that of independent $\Gamma_i\sim\mathcal N(0,\Sigma_i)$ in their place. Let $V_0>0$, $C_\lambda\ge0$, intervals $I^{(\beta)}\subset[0,V_0]$ of length at most $2$, and reals $\lambda^{(\beta)}_j$ ($r_0\le j\le N_{\mathrm{ch}}$, $\beta\le d$) with $\lvert\lambda^{(\beta)}_j-\lambda^{(\beta)}_r\rvert\le C_\lambda$ for $r_0\le r<j\le\min\{N_{\mathrm{ch}},J^{1/10}\}$. For $r_0\le r<N_{\mathrm{ch}}$ and $y\in\RR^d$, let $B(y)=\prod_\beta(1+y_\beta)$ and
\begin{gather*}E^{\mathrm{ch}}_r(y)=\bigl\{\mathfrak Y^{(\beta)}_j\ge0\ (r<j<N_{\mathrm{ch}}),\ \mathfrak Y^{(\beta)}_{N_{\mathrm{ch}}}\in I^{(\beta)}\ (\beta\le d)\bigr\},\\ \mathfrak Y^{(\beta)}_j=y_\beta+\lambda^{(\beta)}_j-\lambda^{(\beta)}_r-\sum_{r<i\le j}X^{(\beta)}_i .\end{gather*}
Assume (H4): there are $C_H,c_H>0$ with $\PP^{\mathrm G}(E^{\mathrm{ch}}_r(y))\le C_H\,B(y)\,(N_{\mathrm{ch}}-r+1)^{-3d/2}$ for $r_0\le r\le J^{1/10}$ and $y\in[0,c_HJ^{1/4}]^d$. Let $G_J=\min\{r\ge0:\ q^{-2^{i_0+r}/2}\le J^{-40}\}$. There is $r_\sharp$, depending only on $(q,C_H,C_\lambda,V_0)$, such that, for $J\ge J^\circ_0(q,g)$, $r_\sharp\le r_0<G_J$, $N_{\mathrm{ch}}\ge\frac12J$ and $y\in[0,\frac18c_HJ^{1/4}]^d$,
\[\bigl\lvert\PP^{\mathrm{tr}}(E^{\mathrm{ch}}_{r_0}(y))-\PP^{\mathrm G}(E^{\mathrm{ch}}_{r_0}(y))\bigr\rvert\le\eta_{\mathrm G}(r_0)\,B(y)\,(N_{\mathrm{ch}}-r_0+1)^{-3d/2},\qquad\eta_{\mathrm G}(r)=32\,q^{-2^{i_0+r}/4};\]
if $r_0\ge G_J$, the difference is at most $J^{-36}$.
\end{lemma}

\begin{idea}
A chain of hybrid models replaces the blocks by Gaussians one stage at a time; at each stage the Lyapunov bound of Bentkus \cite[\thmw~1.1]{Ben04} in dimension $d$ costs a convex-set error of order $q^{-2^{i_0+r}/2}$, and since the probability of the Gaussian future is log-concave in the current position \cite[\lemw~7.5]{P06}, \cite{Pre73}, the Gaussian kernel (H4) turns it into a relative error. The stages stop at $G_J$, beyond which the blocks are so long that the total Bentkus error is at most $J^{-36}$. See \cite[\S7.3]{P06}.
\end{idea}

\begin{lemma}[{\cite[Fact~7.2]{P09}}, {\cite[\propw s~7.9, 7.10, \thmw~7.23]{P06}}]\label{II:l:T3}
There are constants $c_{\mathrm{br}}\in\,]0,1]$, $C_{\mathrm{pm}}\ge1$ and $C_{\mathrm{sm}}\ge1$, depending only on $q$, such that, for $J\ge J^\circ_0(q,g)$, every $(A,x,w)\in\mathsf K$, every $t\in\cG$ and every node $\mathsf u$ of generation $g$:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $\QQ^t_g(\cA^g_t(A,x,w))\ge c_{\mathrm{br}}\,L_1^{-3/2}$;
\item $\Ploc(\cA^g_t(A,x,w))\le C_{\mathrm{pm}}\,2^{-L_1}$;
\item $\sum_{t,t'\in\cG_{\mathsf u}}\Ploc\bigl(\cA^g_t(A,x,w)\cap\cA^g_{t'}(A,x,w)\bigr)\le C_{\mathrm{sm}}$.
\end{enumerate}
By the convention of \S\ref{II:ss:tube}, these bounds also hold at the rank $J+m$, for every integer $m\ge0$.
\end{lemma}

\begin{idea}
(a) is a ballot estimate for the Gaussian walk under the barrier, transferred by Lemma~\ref{II:l:chain} with $d=1$; (b) follows from (a)'s upper counterpart and~\eqref{II:e:chgt}. (c) is the second moment of the counter $\sum_{t\in\cG_{\mathsf u}}\ind_{\cA^g_t}$ \cite[\thmw~7.23]{P06}: a pair of depth $k$ is handled by a change of measure on the common prefix, a buffer of blocks, a tail kernel and Lemma~\ref{II:l:chain} with $d=2$; the hypothesis $g\ge g_*$ is part of~\eqref{II:e:gcond}. See \cite[\S\S7.4--7.10]{P06}.
\end{idea}

\begin{lemma}[{\cite[Fact~7.3]{P09}}, {\cite[\lemw~7.8(a), \propw~7.4]{P06}}]\label{II:l:high}
There are a constant $C_H\ge1$, depending only on $q$, the constant $c_H=2^{-1/4}$ and an integer $g_\sharp\ge1$, depending only on $q$, such that, if
\begin{equation}\label{II:e:gsharp}
g\ge g_\sharp ,
\end{equation}
then, for $J\ge J^\circ_0(q,g)$, every $t\in\cG$ and all reals $A',x'$ with $0\le A'+\sbr_g\le\frac18c_HJ^{1/4}$ and $0\le A'+x'\le8$,
\[\QQ^t_g\bigl(\cA^g_t(A',x',2)\bigr)\le(C_H+1)\,(1+A'+\sbr_g)\,(L_1+1)^{-3/2}.\]
\end{lemma}

\begin{idea}
With $y=A'+\sbr_g$ and the terminal interval $[A'+x',A'+x'+2]\subset[0,10]$, the event $\cA^g_t(A',x',2)$ is the event $E^{\mathrm{ch}}_g(y)$ of Lemma~\ref{II:l:chain} for a branch ($d=1$, $r_0=g$, $N_{\mathrm{ch}}=L$), whose hypotheses (H1)--(H4) are \cite[\lemw~7.8(a)]{P06}; (H4) at the rank $r=g$ uses $g\le J^{1/10}$, from~\eqref{II:e:hyp7}. Lemma~\ref{II:l:chain}, with $N_{\mathrm{ch}}=L\ge\frac12J$, adds at most $(1+y)(L_1+1)^{-3/2}$; $g_\sharp$ is the larger of the integer of \cite[\lemw~7.8]{P06} and $r_\sharp$.
\end{idea}

\textbf{Lower bounds for one block.} Let $C_{\mathrm{BE}}$ be the absolute constant of the Berry--Esseen inequality \cite{Ber41,Ess42} and $c_{\mathrm{Bk}}$ the absolute constant of \cite[\thmw~1.1]{Ben04}. Put
\begin{equation}\label{II:e:CaCb}
C_a=\frac{4\,C_{\mathrm{BE}}}{\sqrt v},\qquad C_b=240\,c_{\mathrm{Bk}} .
\end{equation}

\begin{lemma}[One block, one point {\cite[\lemw~7.5]{P09}}]\label{II:l:onept}
Let $j\ge1$, $t\in\cG$, $R>0$ and $I\subset[-R,R]$ an interval of length $\lambda$. Then $\Ploc(\zeta_j(t)\in I)\ge\frac\lambda3e^{-3R^2}-C_a\,q^{-\mathsf D_j/2}$.
\end{lemma}

\begin{lemma}[One block, two points {\cite[\lemw s~7.4, 7.6]{P09}}]\label{II:l:twopt}
Let $t\ne t'$ be two points of a node of generation $g$, of depth $k'$, $j$ an integer with $j>g$ and $j>k'-4$, $R>0$, and $I,I'\subset[-R,R]$ two intervals of lengths $\lambda,\lambda'$. Then $\Ploc(\zeta_j(t)\in I,\ \zeta_j(t')\in I')\ge\frac{\lambda\lambda'}3e^{-2900R^2}-C_b\,q^{-\mathsf D_j/2}$.
\end{lemma}

\begin{lemma}[One block, two close points {\cite[\lemw~7.7]{P09}}]\label{II:l:close}
Let $t\ne t'$ in $\cG$, of depth $k'$, $j$ an integer with $1\le j\le k'-4$, and $a\ge1$. Then $\Ploc\bigl(\zeta_j(t)\in[-5a,-a],\ \zeta_j(t')\in[-5a,-a]\bigr)\ge\frac16e^{-27a^2}-C_a\,q^{-\mathsf D_j/2}$.
\end{lemma}

\begin{idea}[of Lemmas~\ref{II:l:onept}--\ref{II:l:close}]
Lemma~\ref{II:l:onept}: the Berry--Esseen inequality, as $\lvert a_P(t)\xi_P\rvert\le q^{-\mathsf D_j/2}$ and $V^\zeta_j(t)\in[\frac v4,v]$. Lemma~\ref{II:l:twopt}: with $\vartheta=\lvert t-t'\rvert\log q$ and $\alpha=2\mathsf D_j\vartheta\ge\frac\pi{32}$, $\lvert\mathrm{cov}_j(t,t')\rvert\le\frac12\lvert\int_{\alpha/2}^\alpha\cos x\,\frac{dx}x\rvert+1.6\cdot2^{-(i_0+g)}$, and the elementary bound $v-\lvert\int_{\alpha/2}^\alpha\cos x\,\frac{dx}x\rvert\ge\min\{0.006,\ 0.15\,\alpha^2\}$ \cite[\lemw~7.4]{P09} makes the least eigenvalue of the covariance at least $0.00035$; Bentkus' bound \cite[\thmw~1.1]{Ben04} in dimension $2$ for the rectangle $I\times I'$ concludes. Lemma~\ref{II:l:close}: for $j\le k'-4$, $\zeta_j(t')-\zeta_j(t)$ is sub-Gaussian with variance factor at most $\pi^2/1024$ (Lemma~\ref{II:l:grid}(ii)), so both points follow one.
\end{idea}

From now on we assume
\begin{equation}\label{II:e:Cflat}
C_\flat\ge12\max\{C_a,C_b\}.
\end{equation}

\begin{proposition}[Very negative blocks {\cite[\propw~7.8]{P09}}]\label{II:p:neg}
Assume~\eqref{II:e:Cflat}. Let $g<j\le L$ and $t,t'$ two points, equal or not, of a node of generation $g$, and
\[\mathsf H^{t,t'}_j=\bigl\{\zeta_j(t)\in[-5A_j,-A_j],\ \zeta_j(t')\in[-5A_j,-A_j]\bigr\}.\]
Then $\Ploc(\mathsf H^{t,t'}_j)\ge e^{-12\,000\,A_j^2}$.
\end{proposition}

\begin{idea}
By $(\mathrm H_g)$ and~\eqref{II:e:Cflat}, $\max\{C_a,C_b\}q^{-\mathsf D_j/2}\le\frac1{12}e^{-12\,000A_j^2}$. Apply Lemma~\ref{II:l:onept} if $t=t'$, Lemma~\ref{II:l:close} if $j\le k'-4$, and Lemma~\ref{II:l:twopt} with $I=I'=[-A_j-1,-A_j]$ and $R=2A_j$ otherwise; the worst bound is $\frac13e^{-11\,600A_j^2}-\frac1{12}e^{-12\,000A_j^2}$.
\end{idea}

\textbf{Terminal depth.} For an integer $m\ge1$, the objects of rank $J+m$ are those of \S\ref{II:ss:tube} with $J+m$ in place of $J$: $L$ and $L_1$ become $L+m$ and $L_1+m$, while $g$, $i_0$, the blocks and the points of $\cG^{(J)}\subset\cG^{(J+m)}$ are unchanged (Lemma~\ref{II:l:grid}(iv)).

\begin{lemma}[Insertion of blocks at the top {\cite[\lemw~7.9]{P09}}]\label{II:l:insert}
Let $A\in[2,5]$, $x\in[0.9,2]$, $c\ge0$, $m$ an integer with $c+1\le m\le L_1$, and $\kappa=\frac34\log(1+\frac m{L_1})\in[0,0.52]$. Let $y\in\fA(A,x+c,1)$ be a path of rank $J$, and $y_{L+1},\dots,y_{L+m}$ reals with
\[y_{L+i}-v\in\frac{c-\kappa}m+\Bigl[0,\frac1m\Bigr]\qquad(1\le i\le m).\]
Then the path $(y_j)_{g<j\le L+m}$ lies in the tube $\fA(A+\kappa,\,x-1,\,2)$ of rank $J+m$, the triple $(A+\kappa,x-1,2)$ lies in $\mathsf K$, and $\lvert y_{L+i}\rvert\le3$.
\end{lemma}

\begin{idea}
The barrier of rank $J+m$, raised by $\kappa$, is $\frac34\log\frac{L+m-r+1}{L_1}$, at least that of rank $J$; the inserted increments raise the path linearly by $c-\kappa+e$, $e\in[0,1]$, which keeps it under $\sbr_L+0.1$ and brings its end into the terminal window of $(A+\kappa,x-1,2)$ of rank $J+m$, since $\sbr^{(J+m)}_{L+m}=\sbr_L-\kappa$. See Figure~\ref{II:f:insert}.
\end{idea}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize]
\begin{axis}[width=11.6cm,height=6.2cm,xmin=0,xmax=39.5,ymin=-8.2,ymax=3.9,axis lines=left,
  xtick={0,30,38},xticklabels={$g$,$L$,$L+m$},ytick={0},yticklabels={$0$},
  xlabel={$r$},ylabel={$s_r$},ylabel style={rotate=-90},clip=false,tick label style={font=\footnotesize}]
\fill[figgris!35] (axis cs:29.55,-7.55) rectangle (axis cs:30.45,-6.55);
\draw[figgris!90!black] (axis cs:29.55,-7.55) rectangle (axis cs:30.45,-6.55);
\draw[densely dotted,thick] (axis cs:29.55,-4.55) rectangle (axis cs:30.45,-3.55);
\fill[figorange!25] (axis cs:37.55,-4.73) rectangle (axis cs:38.45,-2.73);
\draw[figorange!85!black] (axis cs:37.55,-4.73) rectangle (axis cs:38.45,-2.73);
\addplot[densely dashed,figgris,domain=0:30,samples=150] {3+0.75*ln((31-x)/30)};
\addplot[figbleu,very thick,domain=0:38,samples=150] {3+0.75*ln((39-x)/30)};
\addplot[black!80] coordinates {(0,0.00) (1,-1.06) (2,-2.07) (3,-1.77) (4,-3.57) (5,-3.81) (6,-5.51) (7,-4.80) (8,-4.76) (9,-3.91) (10,-4.41) (11,-4.26) (12,-4.61) (13,-5.26) (14,-5.26) (15,-6.25) (16,-6.54) (17,-6.09) (18,-6.12) (19,-6.48) (20,-4.99) (21,-5.15) (22,-5.77) (23,-5.81) (24,-6.35) (25,-6.73) (26,-7.03) (27,-5.60) (28,-6.05) (29,-6.40) (30,-7.00)};
\addplot[figorange!85!black,thick] coordinates {(30,-7.00) (31,-6.58) (32,-6.17) (33,-5.75) (34,-5.34) (35,-4.92) (36,-4.51) (37,-4.09) (38,-3.68)};
\fill (axis cs:30,-7.00) circle (1.5pt);
\fill[figorange!85!black] (axis cs:38,-3.68) circle (1.5pt);
\draw[decorate,decoration={brace,amplitude=4pt}] (axis cs:30.7,-3.55) -- (axis cs:30.7,-6.55) node[midway,right=5pt] {$c$};
\node[above,figbleu!80!black] at (axis cs:12,3.0) {barrier of rank $J+m$};
\node[below] at (axis cs:12,2.7) {(dashes: rank $J$)};
\node[right,align=left,figorange!85!black] at (axis cs:38.9,-3.73) {window of\\ $\fA(A+\kappa,x-1,2)$};
\node[right,align=left] at (axis cs:30.9,-7.05) {window of $\fA(A,x+c,1)$};
\end{axis}
\end{tikzpicture}
\caption{Insertion of blocks at the top (Lemma~\ref{II:l:insert}; here $L_1=30$, $m=8$, $c=3$, in the coordinates $s_r=\sum_{g<i\le r}y_i-v(r-g)$). A path of $\fA(A,x+c,1)$ of rank $J$ ends $c$ too low (grey window; the window of $\fA(A,x,1)$ is dotted). It is extended by $m$ blocks with increments $y_{L+i}-v\in\frac{c-\kappa}m+[0,\frac1m]$ (orange): the extended path stays under the barrier of rank $J+m$ and ends in the window of $\fA(A+\kappa,x-1,2)$. The probability of these $m$ increments is $e^{-O(m\log m)}$, whence the form of $\Xi_{\mathrm{dp}}$ in~\eqref{II:e:Xi} and the terminal-depth bound (Proposition~\ref{II:p:depth}).}\label{II:f:insert}
\end{figure}

Put
\begin{equation}\label{II:e:Xi}
K_{\mathrm{dp}}=\max\bigl\{37\,700,\ (C_{\mathrm{pm}}+C_{\mathrm{sm}})\,e^{52\,207}\bigr\},\qquad\Xi_{\mathrm{dp}}(c)=K_{\mathrm{dp}}\exp\bigl(K_{\mathrm{dp}}\,c\log(2+c)\bigr)\quad(c\ge0);
\end{equation}
the function $\Xi_{\mathrm{dp}}$ is increasing.

\begin{proposition}[Stability in terminal depth {\cite[\propw~7.10]{P09}}]\label{II:p:depth}
Assume~\eqref{II:e:Cflat}. Let $A\in[2,5]$, $x\in[0.9,2]$, $c,c'\ge0$, $t\in\cG$ and $\mathsf u$ a node of generation $g$. Then
\begin{cadre}
\begin{gather*}\Ploc\bigl(\cA^g_t(A,x+c,1)\bigr)\le2^{-L_1}\,\Xi_{\mathrm{dp}}(c),\\ \sum_{\substack{t,t'\in\cG_{\mathsf u}\\t\ne t'}}\Ploc\bigl(\cA^g_t(A,x+c,1)\cap\cA^g_{t'}(A,x+c',1)\bigr)\le\Xi_{\mathrm{dp}}(c+c').\end{gather*}
\end{cadre}
\end{proposition}

\begin{idea}
Let $m=\lceil\max\{c,c'\}\rceil+1$. If $m>L_1$, the bounds exceed the trivial ones. Otherwise, the event that the $m$ blocks of relative index $L+1,\dots,L+m$ follow the increments of Lemma~\ref{II:l:insert} is independent of the events of rank $J$, has probability at least $(\frac{e^{-27}}{6m})^m$ at one point (Lemma~\ref{II:l:onept}) and $(\frac{e^{-26\,100}}{6m^2})^m$ at two points (Lemma~\ref{II:l:twopt}, as $L+i>g$ and $L+i>k'-4$), the error terms being controlled by the third condition of~\eqref{II:e:gcond}, as $\mathsf D_{L+i}\ge2^{i_0+g}2^{L_1}$, and by~\eqref{II:e:Cflat}; Lemma~\ref{II:l:T3}(b), (c) at the rank $J+m$ conclude, since $(3e^{27}m)^m$ and $(6e^{26\,100}m^2)^m$ are at most $e^{52\,207}\exp(37\,700\,\sigma\log(2+\sigma))$ for $m\le\sigma+2$.
\end{idea}

\textbf{An increment far from its value.} Let $J_{\mathrm{tr}}$ be an integer, depending only on $q$, such that every $J\ge J_{\mathrm{tr}}$ satisfies
\begin{equation}\label{II:e:Jtr}
J^{3/2}\exp\Bigl(-\frac12\Bigl(\frac{c_H}{16}J^{1/4}-5\Bigr)_+^2\Bigr)\le1 .
\end{equation}
Let $\mathsf n_0\ge1$ be an integer with $K_{\mathrm{dp}}(\tilde n+2)\log(\tilde n+4)\le\frac14\tilde n^2$ for every integer $\tilde n\ge\mathsf n_0$, and put
\begin{equation}\label{II:e:Kinc}
C_+=\mathsf n_0\,\Xi_{\mathrm{dp}}(\mathsf n_0+2)+5K_{\mathrm{dp}},\qquad K_{\mathrm{inc}}=\max\Bigl\{8,\ C_{\mathrm{pm}}e^{1/8}+10\,C_+e^{(\mathsf n_0+1)^2/8},\ 7250\,(C_H+1)\Bigr\}.
\end{equation}

\begin{proposition}[An increment far from its value {\cite[\propw~7.11]{P09}}]\label{II:p:incr}
Assume~\eqref{II:e:gsharp}, \eqref{II:e:Cflat} and $J\ge J_{\mathrm{tr}}$. Let $A\in[2,4]$, $x\in[0.9,2]$, $t\in\cG$, $g<j\le L$ and $a\ge0$. Then
\begin{cadre}
\begin{gather*}
\Ploc\bigl(\cA^g_t(A,x,1)\cap\{\zeta_j(t)>a\}\bigr)\le K_{\mathrm{inc}}\,2^{-L_1}e^{-a^2/K_{\mathrm{inc}}},\\
\Ploc\bigl(\cA^g_t(A,x,1)\cap\{\zeta_j(t)<-a\}\bigr)\le K_{\mathrm{inc}}\,2^{-L_1}(1+a)\,e^{-4a}.
\end{gather*}
\end{cadre}
\end{proposition}

\begin{idea}
Upper tail: by independence, the probability is $\Eloc[\mathsf M(\zeta_j(t))\ind_{\{\zeta_j(t)>a\}}]$, where $\mathsf M(z)$ is the probability that the path with $z$ in place of $\zeta_j(t)$ lies in the tube; for $z\ge1$, replacing $z$ by a value in $[-1,1]$ (probability $\ge0.3$) gives a path of $\fA(A,x+z-1,3)$, so $\mathsf M(z)\le10\cdot2^{-L_1}\Xi_{\mathrm{dp}}(z+1)$ by Lemma~\ref{II:l:unit} and Proposition~\ref{II:p:depth}; the Gaussian tail of $\zeta_j(t)$ beats $\Xi_{\mathrm{dp}}$. Lower tail: the reflection $\xi_P\mapsto-\xi_P$ on $\cD_{i_0+j}$ maps $\{-\zeta_j(t)\in\,]\frac c2,\frac{c+1}2]\}$ into $\cA^g_t(A+c+1,x-c-1,2)\cap\{\zeta_j(t)\ge\frac c2\}$; the change of measure~\eqref{II:e:chgt}, Lemma~\ref{II:l:tilt}(ii) and Lemma~\ref{II:l:high} (or Lemma~\ref{II:l:tilt}(iii) and~\eqref{II:e:Jtr} when $A+c+1+\sbr_g>\frac18c_HJ^{1/4}$) give $2900\,(C_H+1)2^{-L_1}(1+c)e^{-2c}$, summed over $c=2a+n$.
\end{idea}

\textbf{Moments of the weight.} We now fix
\begin{equation}\label{II:e:Cstar}
C_\circledast=1000\,K_{\mathrm{dp}}+12\,010,
\end{equation}
which is compatible with~\eqref{II:e:C26}, and consider the condition on $K_A$
\begin{equation}\label{II:e:KA}
4K_{\mathrm{inc}}\sum_{d\ge0}\Bigl[e^{-(K_A(1+d)-1)^2/K_{\mathrm{inc}}}+K_A(1+d)\,e^{-4(K_A(1+d)-1)}\Bigr]\le3\,c_{\mathrm{br}} ;
\end{equation}
its left-hand side tends to $0$ as $K_A\to\infty$, so it holds as soon as $K_A$ exceeds a threshold depending only on $q$. For $t,t'\in\cG$ and $u,u'\in\mathbb U$, let $\omega^\circ_j(u_j,u'_j)$ be the quantity of Lemma~\ref{II:l:twokernel}(ii) for the pair $(t,t')$.

\begin{theorem}[Moments of the weight in a node {\cite[\thmw~7.12]{P09}}]\label{II:t:moments}
Assume~\eqref{II:e:Cflat} and~\eqref{II:e:Cstar}. Let $\mathsf u$ be a node of generation $g$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item If moreover~\eqref{II:e:gsharp}, $J\ge J_{\mathrm{tr}}$ and~\eqref{II:e:KA} hold, then, for every $t\in\cG$,
\begin{cadre}
\[\Eloc\mathsf Q_t(\xi)\ge3\,c_{\mathrm{br}}\,2^{-L_1}.\]
\end{cadre}
\item $\displaystyle\sum_{t,t'\in\cG_{\mathsf u}}\Eloc\bigl[\mathsf Q_t(\xi)\mathsf Q_{t'}(\xi)\bigr]\le1.001\,\bigl(C_{\mathrm{sm}}+4K_{\mathrm{dp}}e^{-\mathsf N}\bigr)$.
\item Write $\prod_j\omega^{t,t'}_j=\prod_j(\omega^\circ_j+\omega^\times_j)$ in Lemma~\ref{II:l:products}. The term $\sum_{t,t'\in\cG_{\mathsf u}}\iint_{\mathbb U\times\mathbb U}\prod_j\omega^\circ_j(u_j,u'_j)\,du\,du'$ is at most $1.001\,C_{\mathrm{sm}}$, and the sum of the other terms is at most $1.001\cdot4K_{\mathrm{dp}}e^{-\mathsf N}$.
\end{enumerate}
\end{theorem}

\begin{idea}
(i) By Lemma~\ref{II:l:minQ}, $\mathsf Q_t(\xi)\ge(1-\varepsilon_\star)\ind_{\cA^-_t}\prod_j\ind_{\{\lvert\zeta_j(t)\rvert\le A_j-1\}}$ for the shrunk tube $\cA^-_t$; the change of measure~\eqref{II:e:chgt}, Lemma~\ref{II:l:tilt}(ii) and Lemma~\ref{II:l:T3}(a) give $\Ploc(\cA^-_t)\ge7.3\,c_{\mathrm{br}}2^{-L_1}$, and Proposition~\ref{II:p:incr} with~\eqref{II:e:KA} bounds the loss by $3c_{\mathrm{br}}2^{-L_1}$. (iii) When all the kernels are in $\cU_j^+$, the paths at $t$ and $t'$ lie in the widened tube (Lemma~\ref{II:l:deform}(ii)), and Lemma~\ref{II:l:T3}(c) applies, with $\prod_j(1+\varepsilon'_{\Delta_j})^2(1+2\Delta_j^{-9})^2\le e^{6\rho_{\mathrm{tol}}}\le1.001$. For a non-empty set $S$ of blocks where a kernel is out of $\cU_j^+$, Lemma~\ref{II:l:twokernel}(ii) gives the factor $\Delta_j^2e^{-\Delta_j^{18}}$ for $j\in S$; comparing with the very negative blocks of Proposition~\ref{II:p:neg} (probability $e^{-12\,000A_j^2}$), the paths lie in a tube deepened by $6\sum_{j\in S}A_j$, and Proposition~\ref{II:p:depth} costs $K_{\mathrm{dp}}\exp(264K_{\mathrm{dp}}\sum_{j\in S}A_j^4)$; the third condition of $(\mathrm H_\Delta)$ with~\eqref{II:e:Cstar} makes each $j\in S$ cost at most $e^{-d_j-\mathsf N}$. (ii) is the sum of the two bounds of (iii).
\end{idea}

\subsection{Theorem A; precision \texorpdfstring{$O(1)$}{O(1)}}\label{II:ss:thmA}

\textbf{Constants depending only on $q$.} These are $i_0$ and $g_*$ (\S\S\ref{II:ss:grid}, \ref{II:ss:tube}), $c_{\mathrm{br}}$, $C_{\mathrm{pm}}$, $C_{\mathrm{sm}}$, $C_H$, $c_H$, $g_\sharp$ (Lemmas~\ref{II:l:T3} and~\ref{II:l:high}), $C_a$, $C_b$ \eqref{II:e:CaCb}, $K_{\mathrm{dp}}$ \eqref{II:e:Xi}, $K_{\mathrm{inc}}$ \eqref{II:e:Kinc} and $J_{\mathrm{tr}}$ \eqref{II:e:Jtr}. We fix moreover
\begin{equation}\label{II:e:cst}
\begin{gathered}
K_A\ge1\ \text{a real satisfying~\eqref{II:e:KA}},\qquad C_\flat=\max\bigl\{1,\ 12\max\{C_a,C_b\}\bigr\},\\
C_\circledast=1000\,K_{\mathrm{dp}}+12\,010,\qquad C_{\mathrm{nd}}=1.001\,(C_{\mathrm{sm}}+4K_{\mathrm{dp}}).
\end{gathered}
\end{equation}

\textbf{Parameters depending on $\varepsilon$.} Let $\varepsilon\in\,]0,1[$. Put
\begin{equation}\label{II:e:Ns}
\mathsf N=\max\Bigl\{2,\ \log\frac{288}\varepsilon\Bigr\},\qquad M_{\mathrm{nd}}=\Bigl\lceil\frac{5\,C_{\mathrm{nd}}}{9\,c_{\mathrm{br}}^2\,\varepsilon}\Bigr\rceil,
\end{equation}
and let $s_{\mathrm{nd}}$ be the least integer $\ge6$ with $12\,144\,K_A^2\,2^{-s_{\mathrm{nd}}}\le\frac\varepsilon{18}$. The \emph{starting generation} $g=g(\varepsilon,q)$ is the least integer satisfying~\eqref{II:e:gcond} for the constants $K_A$, $C_\flat$, $C_\circledast$, $\mathsf N$ above, and
\begin{equation}\label{II:e:gA}
g\ge\max\{g_\sharp,\ s_{\mathrm{nd}}\},\qquad2^g>(M_{\mathrm{nd}}-1)\,2^{s_{\mathrm{nd}}},\qquad(g-1)^3\ge\frac{6.9}\varepsilon,\qquad2^{i_0+g-2}\log q\ge\log\frac{180}\varepsilon .
\end{equation}
Such an integer exists, since each condition of~\eqref{II:e:gcond} and~\eqref{II:e:gA} holds for all large $g$. Then $\delta_\star=\max\{11841,g\}$ as in~\eqref{II:e:lengths}, and
\begin{equation}\label{II:e:rE}
\mathsf r_E=C_E=\max\Bigl\{1,\ \bigl(8\sqrt{\log\delta_\star}+39\,K_A\bigr)\sqrt{\frac{10}\varepsilon}\Bigr\},\qquad x_A=2.4\,q^{2^{i_0+g-1}}+v\,(i_0+g)+3+C_E .
\end{equation}
Finally $n_1=n_1(\varepsilon,q)$ is the least integer such that, for every $n\ge n_1$, the integer $J=J_n-\delta_\star$ satisfies
\begin{equation}\label{II:e:n1}
J\ge\max\bigl\{i_0+g+3,\ J^\circ_0(q,g),\ 2i_0,\ g^{10},\ J_{\mathrm{tr}}\bigr\}\qquad\text{and}\qquad q^{-n/3}\le\frac{\varepsilon\,c_{\mathrm{br}}^2}{10} ;
\end{equation}
it exists, since $J_n$ is non-decreasing and tends to infinity.

\begin{lemma}[The hypotheses of \S\S4.1--4.4 {\cite[\lemw~8.1]{P09}}]\label{II:l:hypA}
Let $\varepsilon\in\,]0,1[$ and $n\ge n_1(\varepsilon,q)$. With the constants~\eqref{II:e:cst} and the parameters~\eqref{II:e:Ns}--\eqref{II:e:rE}, all the hypotheses of \S\S\ref{II:ss:tube}--\ref{II:ss:moments} hold: $K_A\ge1$, $C_\flat\ge1$, $C_\circledast\ge1$, $\mathsf N\ge2$, $L_1\ge3$, \eqref{II:e:gcond}, \eqref{II:e:C26}, \eqref{II:e:hyp7}, \eqref{II:e:gsharp}, $J\ge J_{\mathrm{tr}}$, \eqref{II:e:Cflat}, \eqref{II:e:Cstar}, \eqref{II:e:KA}, and~\eqref{II:e:mE} for $\mathsf m_E=0$. Moreover $6\le s_{\mathrm{nd}}\le g$.
\end{lemma}

\begin{proof}
By~\eqref{II:e:n1}, $L_1=J-i_0-g\ge3$, $J\ge J^\circ_0(q,g)$, $J\ge\max\{2i_0,g^{10}\}$ and $J\ge J_{\mathrm{tr}}$. Conditions~\eqref{II:e:gcond} and~\eqref{II:e:gsharp} are part of the definition of $g$. By~\eqref{II:e:cst}, $K_A$ satisfies~\eqref{II:e:KA}, $C_\flat\ge1$ satisfies~\eqref{II:e:Cflat}, and $C_\circledast$ is that of~\eqref{II:e:Cstar}; as $K_{\mathrm{dp}}\ge1$, $C_\circledast\ge26$. By~\eqref{II:e:Ns}, $\mathsf N\ge2$. By~\eqref{II:e:rE}, $\mathsf r_E\ge1$ and $C_E-\mathsf r_E=0$, which is~\eqref{II:e:mE} for $\mathsf m_E=0$. Finally $s_{\mathrm{nd}}\ge6$ by definition, and $s_{\mathrm{nd}}\le g$ by~\eqref{II:e:gA}.
\end{proof}

\textbf{Separated nodes.} From now on $\varepsilon\in\,]0,1[$ and $n\ge n_1(\varepsilon,q)$ are fixed, with the parameters above. The set of \emph{separated nodes} is $\cV=\{(\mathsf i-1)2^{s_{\mathrm{nd}}}:\ 1\le\mathsf i\le M_{\mathrm{nd}}\}$; by~\eqref{II:e:gA}, these are $M_{\mathrm{nd}}$ distinct nodes of generation $g$, multiples of $2^{s_{\mathrm{nd}}}$. In \S\ref{II:ss:weight} we take
\[\cG'=\bigcup_{\mathsf u\in\cV}\cG_{\mathsf u},\qquad\mathsf m_E=0,\qquad\mathsf r_E=C_E\ \text{as in~\eqref{II:e:rE}},\]
and $Z$, $Z^0$, $\mathrm{Def}$ and $\cE$ are those of Definition~\ref{II:d:counters} and Proposition~\ref{II:p:PZ} for these choices. Put
\begin{equation}\label{II:e:eta}
\eta_{\mathrm{nd}}=12\,144\,K_A^2\,2^{-s_{\mathrm{nd}}}+5\,\varepsilon^{\mathrm{ll}}_\star,\qquad\delta_{\mathrm{def}}=\frac{0.69}{(g-1)^3}+\frac{C_F^2}{\mathsf r_E^2}.
\end{equation}

\begin{lemma}[Local moments of the counter {\cite[\lemw~8.2]{P09}}]\label{II:l:momloc}
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $\Eloc Z_\loc\ge3\,c_{\mathrm{br}}\,M_{\mathrm{nd}}$.
\item $\Eloc[Z_\loc^2]\le M_{\mathrm{nd}}\,C_{\mathrm{nd}}+e^{\eta_{\mathrm{nd}}}(\Eloc Z_\loc)^2$.
\item $\Eloc\mathrm{Def}_\loc\le\delta_{\mathrm{def}}\,\Eloc Z_\loc$.
\end{enumerate}
\end{lemma}

\begin{proof}
$Z_\loc=\sum_{t\in\cG'}\mathsf Q_t(\xi)$, and $\cG'$ is the disjoint union of the $\cG_{\mathsf u}$, $\mathsf u\in\cV$, each of cardinality $2^{L_1}$. (i) By Theorem~\ref{II:t:moments}(i), $\Eloc\mathsf Q_t(\xi)\ge3c_{\mathrm{br}}2^{-L_1}$ at each of the $M_{\mathrm{nd}}2^{L_1}$ points of $\cG'$. (ii) $\Eloc[Z_\loc^2]=\sum_{\mathsf u,\mathsf u'\in\cV}\sum_{t\in\cG_{\mathsf u}}\sum_{t'\in\cG_{\mathsf u'}}\Eloc[\mathsf Q_t(\xi)\mathsf Q_{t'}(\xi)]$. For $\mathsf u=\mathsf u'$ the inner sum is at most $1.001(C_{\mathrm{sm}}+4K_{\mathrm{dp}}e^{-\mathsf N})\le C_{\mathrm{nd}}$ by Theorem~\ref{II:t:moments}(ii), and there are $M_{\mathrm{nd}}$ such terms. For $\mathsf u\ne\mathsf u'$, Corollary~\ref{II:c:twopoint}(ii) with $s=s_{\mathrm{nd}}$ gives $\Eloc[\mathsf Q_t(\xi)\mathsf Q_{t'}(\xi)]\le e^{\eta_{\mathrm{nd}}}\Eloc\mathsf Q_t(\xi)\Eloc\mathsf Q_{t'}(\xi)$, and the sum of these terms is at most $e^{\eta_{\mathrm{nd}}}(\sum_{t\in\cG'}\Eloc\mathsf Q_t(\xi))^2$. (iii) is Proposition~\ref{II:p:defect}(iii).
\end{proof}

\begin{proposition}[Probability of the event $\cE$ {\cite[\propw~8.3]{P09}}]\label{II:p:E}
With the notation~\eqref{II:e:eta},
\begin{cadre}
\[\PP_D(\cE)\ge1-2\,\delta_{\mathrm{def}}-\bigl(e^{\eta_{\mathrm{nd}}}-1\bigr)-\frac{C_{\mathrm{nd}}}{9\,c_{\mathrm{br}}^2M_{\mathrm{nd}}}-\frac{2\,q^{-n/3}}{c_{\mathrm{br}}^2}.\]
\end{cadre}
\end{proposition}

\begin{proof}
Let $\bar Z=\Eloc Z_\loc$ and $\bar r=q^{-n/3}$. By Proposition~\ref{II:p:PZ} and Lemma~\ref{II:l:momloc}(ii), (iii),
\[\PP_D(\cE)\ge\frac{\bigl(((1-\delta_{\mathrm{def}})\bar Z-2\bar r)_+\bigr)^2}{e^{\eta_{\mathrm{nd}}}\bar Z^2+M_{\mathrm{nd}}C_{\mathrm{nd}}+\bar r}=\frac{\bigl((1-\delta')_+\bigr)^2}{1+\eta'},\]
where $\delta'=\delta_{\mathrm{def}}+\frac{2\bar r}{\bar Z}$ and $\eta'=(e^{\eta_{\mathrm{nd}}}-1)+\frac{M_{\mathrm{nd}}C_{\mathrm{nd}}}{\bar Z^2}+\frac{\bar r}{\bar Z^2}$. One has $\frac{((1-\delta')_+)^2}{1+\eta'}\ge1-2\delta'-\eta'$: if $\delta'\le\frac12$, the left-hand side is at least $(1-2\delta')(1-\eta')\ge1-2\delta'-\eta'$; otherwise the right-hand side is negative. By Lemma~\ref{II:l:momloc}(i) and $c_{\mathrm{br}}\le1\le M_{\mathrm{nd}}$: $\frac{4\bar r}{\bar Z}\le\frac{4\bar r}{3c_{\mathrm{br}}^2}$, $\frac{M_{\mathrm{nd}}C_{\mathrm{nd}}}{\bar Z^2}\le\frac{C_{\mathrm{nd}}}{9c_{\mathrm{br}}^2M_{\mathrm{nd}}}$ and $\frac{\bar r}{\bar Z^2}\le\frac{\bar r}{9c_{\mathrm{br}}^2}$; finally $\frac43+\frac19\le2$.
\end{proof}

\begin{lemma}[First generations {\cite[\lemw~8.4]{P09}}]\label{II:l:pre}
For every $D\in\cH_n$ and $t\in\RR$, $\bigl\lvert\sum_{i=0}^{i_0+g}Y_i(D;t)\bigr\rvert\le2.4\,q^{2^{i_0+g-1}}$.
\end{lemma}

\begin{proof}
The blocks $\cD_0,\dots,\cD_{i_0+g}$ consist of the primes of degree at most $m_0=2^{i_0+g}$, and $\lvert\chi_D(P)a_P(t)\rvert\le\lvert P\rvert^{-1/2}$. By~\eqref{II:e:Nq}, the sum has modulus at most $\sum_{d\le m_0}\frac{q^d}dq^{-d/2}\le\frac{q^{m_0/2}}{1-q^{-1/2}}\le2.4\,q^{m_0/2}$.
\end{proof}

\begin{theorem}[Theorem~A {\cite[\thmw~8.5]{P09}}]\label{II:t:A}
Let $q$ be a power of an odd prime. For every $\varepsilon\in\,]0,1[$, let $g=g(\varepsilon,q)$, $x_A=x_A(\varepsilon,q)$ and $n_1=n_1(\varepsilon,q)$ be as above. For every integer $n\ge n_1$, with $M=2^{J_n-\delta_\star}$, $\delta_\star=\max\{11841,g\}$, and the grid $\cG$ of~\eqref{II:e:grid},
\begin{cadre}
\[\PP_D\Bigl(\max_{t\in\cG}\Phi^{(1)}_M(D;t)\le\log M-\tfrac34\log\log M-x_A\Bigr)\le\varepsilon .\]
\end{cadre}
\end{theorem}

\begin{proof}
By Lemma~\ref{II:l:hypA}, the statements of \S\S\ref{II:ss:tube}--\ref{II:ss:moments} apply.

\emph{Step 1: on $\cE$.} Let $D\in\cE$. By Proposition~\ref{II:p:PZ}, \eqref{II:e:gain} holds at some $t\in\cG'\subset\cG$. With Lemma~\ref{II:l:pre}, $x_\circ+w_\circ+\rho_1\le2.57$ (by~\eqref{II:e:rho1}) and~\eqref{II:e:rE},
\[\Phi^{(1)}_M(D;t)\ge vL_1-\tfrac34\log L_1-2.4\,q^{2^{i_0+g-1}}-2.57-C_E .\]
As $M=2^J$ and $J=i_0+g+L_1$, $\log M=vJ$ and $vL_1=\log M-v(i_0+g)$. As $L_1\le J$, $\log L_1\le\log J=\log\log M-\log v$, so $-\frac34\log L_1\ge-\frac34\log\log M+\frac34\log v\ge-\frac34\log\log M-0.28$. Hence $\Phi^{(1)}_M(D;t)\ge\log M-\frac34\log\log M-x_A+0.15$ by~\eqref{II:e:rE}, and the event of the statement is contained in the complement of $\cE$.

\emph{Step 2: probability of $\cE$.} We bound the four terms of Proposition~\ref{II:p:E}. By~\eqref{II:e:gA}, $\frac{0.69}{(g-1)^3}\le\frac\varepsilon{10}$; by Proposition~\ref{II:p:defect}(i) and~\eqref{II:e:rE}, $\frac{C_F^2}{\mathsf r_E^2}\le\frac\varepsilon{10}$; so $2\delta_{\mathrm{def}}\le\frac{2\varepsilon}5$. By Lemma~\ref{II:l:sizes}(v), $5\varepsilon^{\mathrm{ll}}_\star\le16e^{-\mathsf N}+10q^{-2^{i_0+g-2}}$; by~\eqref{II:e:Ns}, $16e^{-\mathsf N}\le\frac\varepsilon{18}$; by~\eqref{II:e:gA}, $10q^{-2^{i_0+g-2}}\le\frac\varepsilon{18}$; by the definition of $s_{\mathrm{nd}}$, the first term of $\eta_{\mathrm{nd}}$ is at most $\frac\varepsilon{18}$. Hence $\eta_{\mathrm{nd}}\le\frac\varepsilon6\le\frac16$ and $e^{\eta_{\mathrm{nd}}}-1\le1.2\,\eta_{\mathrm{nd}}\le\frac\varepsilon5$. By~\eqref{II:e:Ns}, $\frac{C_{\mathrm{nd}}}{9c_{\mathrm{br}}^2M_{\mathrm{nd}}}\le\frac\varepsilon5$; by~\eqref{II:e:n1}, $\frac{2q^{-n/3}}{c_{\mathrm{br}}^2}\le\frac\varepsilon5$. Hence $\PP_D(\cE)\ge1-\varepsilon$.
\end{proof}

For $\varepsilon\in\,]0,1[$, let $g=g(\frac\varepsilon2,q)$, $x_A(\frac\varepsilon2,q)$ and $n_1(\frac\varepsilon2,q)$ be the numbers above for $\frac\varepsilon2$, $\delta_\star=\max\{11841,g\}$, and $\nu_\varepsilon$ the least integer $\ge1$ with $q^{-\nu_\varepsilon}\le\frac\varepsilon2$. Put
\begin{equation}\label{II:e:xinf}
\xinf(\varepsilon,q)=x_A\bigl(\tfrac\varepsilon2,q\bigr)+(\delta_\star+1)\,v+2.69+\tfrac12\log\nu_\varepsilon,\qquad n_{\mathrm{inf}}(\varepsilon,q)=n_1\bigl(\tfrac\varepsilon2,q\bigr).
\end{equation}

\begin{theorem}[Lower bound at precision $O(1)$ {\cite[\thmw~9.1]{P09}}]\label{II:t:O1}
Let $q$ be a power of an odd prime. For every $\varepsilon\in\,]0,1[$ and every integer $n\ge n_{\mathrm{inf}}(\varepsilon,q)$, even or odd,
\begin{cadre}
\[\PP_D\bigl(\sM_n(D)\le m_n-\xinf(\varepsilon,q)\bigr)\le\varepsilon .\]
\end{cadre}
\end{theorem}

\begin{proof}
Let $n\ge n_{\mathrm{inf}}(\varepsilon,q)$, $M=2^{J_n-\delta_\star}$ and $\theta=2^{-\delta_\star}$. By Lemma~\ref{II:l:M}, $M$ is even and $\max\{4,\theta n/2\}\le M\le n$. Apply~\eqref{II:e:reduction} of Corollary~\ref{II:c:proba} with this $M$, $\theta'=\theta$, $\nu=\nu_\varepsilon$, $\mathcal Y=\cG$ and $x=x_A(\frac\varepsilon2,q)$: as $m_n=\log n-\frac34\log\log n$ and $\log\frac2\theta=(\delta_\star+1)v$, the threshold on the left-hand side is $m_n-\xinf(\varepsilon,q)$ by~\eqref{II:e:xinf}. The grid $\cG$ is finite, so the supremum on the right-hand side is a maximum. By Theorem~\ref{II:t:A} applied to $\frac\varepsilon2$, the first term on the right-hand side is at most $\frac\varepsilon2$; and $q^{-\nu_\varepsilon}\le\frac\varepsilon2$.
\end{proof}

Figure~\ref{II:f:budget} sums up the choice of the parameters and the use of $\varepsilon$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize,
  bx/.style={draw=black!70,rounded corners=2pt,fill=figbleuclair!25,align=flush center,inner sep=3pt},
  fl/.style={-{Latex[length=1.8mm]},black!75,line width=0.5pt}]
\node[bx,text width=3.0cm] (eps) at (0,0) {$\varepsilon\in\,]0,1[$};
\node[bx,text width=4.4cm] (par) at (4.8,0) {$\mathsf N=\log\frac{288}\varepsilon$, \ $M_{\mathrm{nd}}\asymp\frac{C_{\mathrm{nd}}}{c_{\mathrm{br}}^2\varepsilon}$, \ $s_{\mathrm{nd}}$\\ (separated nodes $\cV$)};
\node[bx,text width=4.0cm] (g) at (10.0,0) {$g(\varepsilon,q)$: \eqref{II:e:gcond}, \eqref{II:e:gA}\\ $\delta_\star$, \ $C_E\asymp\varepsilon^{-1/2}$, \ $x_A$};
\node[bx,text width=4.0cm] (n) at (10.0,-1.6) {$n\ge n_1(\varepsilon,q)$: \eqref{II:e:n1}};
\draw[fl] (eps) -- (par);
\draw[fl] (par) -- (g);
\draw[fl] (g) -- (n);
\fill[figorange!45] (0,-3.6) rectangle (5.6,-3.05);
\fill[figvert!35] (5.6,-3.6) rectangle (8.4,-3.05);
\fill[figbleu!30] (8.4,-3.6) rectangle (11.2,-3.05);
\fill[figgris!45] (11.2,-3.6) rectangle (14.0,-3.05);
\draw[black!70] (0,-3.6) rectangle (14.0,-3.05);
\foreach \x in {5.6,8.4,11.2} {\draw[black!70] (\x,-3.6) -- (\x,-3.05);}
\node at (2.8,-3.325) {$2\delta_{\mathrm{def}}\le\frac25\varepsilon$};
\node at (7.0,-3.325) {$e^{\eta_{\mathrm{nd}}}-1\le\frac\varepsilon5$};
\node at (9.8,-3.325) {$\frac{C_{\mathrm{nd}}}{9c_{\mathrm{br}}^2M_{\mathrm{nd}}}\le\frac\varepsilon5$};
\node at (12.6,-3.325) {$\frac{2q^{-n/3}}{c_{\mathrm{br}}^2}\le\frac\varepsilon5$};
\draw[decorate,decoration={brace,mirror,amplitude=5pt}] (0,-3.7) -- (14.0,-3.7) node[midway,below=6pt] {$1-\PP_D(\cE)\le\varepsilon$ (Proposition~\ref{II:p:E})};
\node[anchor=south,align=flush center,text width=3.4cm] at (2.8,-3.0) {Fejér defect\\ (Proposition~\ref{II:p:defect})};
\node[anchor=south,align=flush center,text width=2.6cm] at (7.0,-3.0) {two nodes\\ (Corollary~\ref{II:c:twopoint})};
\node[anchor=south,align=flush center,text width=2.6cm] at (9.8,-3.0) {one node\\ (Theorem~\ref{II:t:moments})};
\node[anchor=south,align=flush center,text width=2.6cm] at (12.6,-3.0) {transfer\\ (Lemma~\ref{II:l:transZ})};
\end{tikzpicture}
\caption{The proof of Theorem~\ref{II:t:A}. Top: the order in which the parameters are chosen; each depends only on $(\varepsilon,q)$, and $g$ is the least integer satisfying all its conditions. Bottom: the four terms of Proposition~\ref{II:p:E} share $\varepsilon$; the $M_{\mathrm{nd}}$ separated nodes make the counter concentrate (its variance is $M_{\mathrm{nd}}C_{\mathrm{nd}}$ against a squared mean of order $M_{\mathrm{nd}}^2$), and the generation $g$ makes the two-node correlations and the defect negligible. Theorem~\ref{II:t:O1} adds the passage to $\sM_n(D)$ (Corollary~\ref{II:c:proba}) with $\frac\varepsilon2$.}\label{II:f:budget}
\end{figure}

\subsection{The families: dyadic windows, other tubes, other parameters}\label{II:ss:families}

The statements of \S\S\ref{II:ss:tube}--\ref{II:ss:thmA} are written in family F0. Sections~5 to~7 use some of them in three other families, listed in Table~\ref{II:tab:families}; each form is stated below with its source, and no statement is written for a product of families. The families are: family F1, the dyadic windows $W_j$ (\S\ref{II:ss:windows}), used in \S6; family F2, other tubes and other radii on the grid $\cG$, used in \S5; family F3, the parameters of \cite{EXP}, used in \S7.

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\extrarowheight}{2.5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{1.65cm}>{\raggedright\arraybackslash}p{3.3cm}>{\raggedright\arraybackslash}p{3.55cm}>{\raggedright\arraybackslash}p{3.55cm}@{}}
\toprule
\S4, F0 & F1: windows (\S6) & F2: tubes, radii (\S5) & F3: parameters of \cite{EXP} (\S7)\\
\midrule
4.1, with 2.3, 2.4 & \propw~\ref{II:p:uniform}(ii), with \lemw~\ref{II:l:geo} for \lemw~\ref{II:l:grid}(i); \lemw~\ref{II:l:cov} by \propw~\ref{II:p:uniform}(i) & unchanged; Definition~\ref{II:d:tube} and Lemma~\ref{II:l:deform} for all $A,x$, $w$; \lemw~\ref{II:l:grid}(iv) at the rank $J+m$ & \defw~\ref{II:d:F3}, \eqref{II:e:F3D}; the other statements in reading (\lemw~\ref{II:l:F3unch})\\
4.2 & \propw~\ref{II:p:uniform}(ii) & \lemw~\ref{II:l:readU} ($\mathbb U(A,x,w)$); \lemw~\ref{II:l:readK}(i) (radii); \lemw s~\ref{II:l:kernelF}, \ref{II:l:epsstar} unchanged & \lemw~\ref{II:l:F3unch}; \lemw s~\ref{II:l:budget}, \ref{II:l:polyZ}, \ref{II:l:transZ} replaced in \S7; \eqref{II:e:acquired} read\\
4.3 & \propw~\ref{II:p:uniform}(ii) & \lemw~\ref{II:l:readK}(i); \propw~\ref{II:p:defect}(iii) for $\mathbb U(A,x,w)$: \lemw~\ref{II:l:readK}(ii) & \lemw~\ref{II:l:sizes}(i) $\to$ \lemw~\ref{II:l:F3maj}(i); \lemw~\ref{II:l:Eweight}, \propw~\ref{II:p:defect} replaced in \S7\\
4.4 & \propw~\ref{II:p:uniform}(ii) for \cite{P09}, (i) for \cite{P06} & \lemw s~\ref{II:l:tilt}, \ref{II:l:high} for all $(A,x,w)$; \lemw s~\ref{II:l:onept}--\ref{II:l:close} unchanged; \propw~\ref{II:p:neg}: \lemw~\ref{II:l:readK}(i); \lemw~\ref{II:l:insert}, \propw s~\ref{II:p:depth}, \ref{II:p:incr}, \thmw~\ref{II:t:moments}: redone in \S5; \cite[\S\S7.7--7.10]{P06} for the raised tube: \lemw~\ref{II:l:terminal}, \S\ref{II:ss:sm5} & unchanged\\
4.5 & \lemw s~\ref{II:l:hypA}, \ref{II:l:momloc}: \propw~\ref{II:p:uniform}(ii); the rest unused & \lemw~\ref{II:l:pre} unchanged; the rest unused & replaced in \S7, except \lemw~\ref{II:l:pre}\\
\bottomrule
\end{tabular}
\caption{The forms of the statements of \S\S4.1--4.5 used in \S\S5--7. The form in family F0 is the statement itself; the demonstrations are made in family F0.}\label{II:tab:families}
\end{table}

\textbf{Family F1: dyadic windows.} We use the windows $W_j$, the grids $\cG^{(j)}$ and the integers $i_j=i_0+j$, $L_j=J-i_j$ of \S\ref{II:ss:windows}, with $J'=J$. For integers $J\ge1$ and $j\ge0$, the integer $G_J$ of Lemma~\ref{II:l:chain}, read in the window $j$, is
\begin{equation}\label{II:e:GJ}
G^{(j)}_J=\min\bigl\{r\ge0:\ q^{-2^{i_j+r}/2}\le J^{-40}\bigr\}.
\end{equation}

\begin{definition}[Ratio constraint and regimes {\cite[\defw~6.1]{P10bis}}]\label{II:d:regimes}
Let $J\ge1$ be an integer. An integer $j$ satisfies the \emph{ratio constraint at rank $J$} if
\begin{equation}\label{II:e:ratio}
3\le j\le\frac J2-i_0-J^{1/10}-2 .
\end{equation}
The pair $(J,j)$ is in the \emph{regime} (R-a) if $G^{(j)}_J\ge g+1$, and in the regime (R-b) if $G^{(j)}_J\le g$.
\end{definition}

\begin{lemma}[The integer $G^{(j)}_J$ {\cite[\lemw~6.2]{P10bis}}]\label{II:l:GJ}
Let $J$ be an integer with $\log\log J\ge3$, and $j\ge0$ an integer.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $G^{(j)}_J=\max\{G^{(0)}_J-j,0\}$ and $G^{(j)}_J\le G^{(0)}_J\le2\log\log J$.
\item For every integer $r\ge G^{(j)}_J$, $q^{-2^{i_j+r}/2}\le J^{-40}$. If $G^{(j)}_J\ge1$, then $2^{i_j+G^{(j)}_J}<160\log J/\log q$ and $q^{2^{i_j+G^{(j)}_J}}<J^{160}$.
\item In the regime (R-a), $j\le2\log\log J-g-1$ and $L_j-g\ge J-i_0-g-2\log\log J$.
\item If $J\ge g^{10}$ and $j$ satisfies~\eqref{II:e:ratio} at rank $J$, then $L_j\ge\frac J2+J^{1/10}+2$, $L_j-g\ge\frac J2+2$, $i_j+g+3\le J$ and $2i_j\le J$; moreover $j$ satisfies~\eqref{II:e:ratio} at every rank $J''\ge J$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) As $i_j+r=i_0+(j+r)$, an integer $r$ qualifies in~\eqref{II:e:GJ} for $j$ if and only if $j+r$ qualifies for $0$, and the condition is monotone in $r$; so $G^{(j)}_J=G^{(0)}_J-j$ if $G^{(0)}_J\ge j$, and $G^{(j)}_J=0$ otherwise. If $G^{(0)}_J\ge1$, minimality gives $q^{-2^{i_0+G^{(0)}_J-1}/2}>J^{-40}$, that is $2^{i_0+G^{(0)}_J}<160\log J/\log q$; as $\log q\ge1$ and $2^{i_0}\ge64$, $2^{G^{(0)}_J}<2.5\log J$. For $x=\log\log J\ge3$, $\log_2(2.5\,e^x)=(0.917+x)/v\le2x$, as $(0.917+3)/v\le5.66$ and the derivative of the left-hand side in $x$ is $1/v\le2$.

(b) The function $r\mapsto q^{-2^{i_j+r}/2}$ decreases. If $G=G^{(j)}_J\ge1$, minimality gives $q^{-2^{i_j+G-1}/2}>J^{-40}$, that is $2^{i_j+G-1}\log q<80\log J$; whence the two inequalities.

(c) In the regime (R-a), $G^{(j)}_J\ge g+1\ge1$, so $G^{(j)}_J=G^{(0)}_J-j$ by (a), and $j=G^{(0)}_J-G^{(j)}_J\le2\log\log J-g-1$. Finally $L_j-g=J-i_0-j-g$.

(d) By~\eqref{II:e:ratio}, $L_j=J-i_0-j\ge\frac J2+J^{1/10}+2$, and $L_j-g\ge\frac J2+2$ as $J^{1/10}\ge g$. Next $i_j=J-L_j\le\frac J2-J^{1/10}-2$, whence $i_j+g+3\le\frac J2+1\le J$ and $2i_j\le J$. Finally $J\mapsto\frac J2-J^{1/10}$ increases on $[1,\infty[$, its derivative $\frac12-\frac1{10}J^{-9/10}$ being positive.
\end{proof}

Figure~\ref{II:f:regimes} shows the two regimes.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize,x=0.66cm,y=0.5cm]
\fill[figbleu!14] (3,0) rectangle (4.5,8.2);
\fill[figorange!12] (4.5,0) rectangle (11.25,8.2);
\fill[figorange!12] (11.75,0) rectangle (19,8.2);
\draw[-{Latex[length=2mm]}] (0,0) -- (0,8.6) node[above] {$G^{(j)}_J$};
\draw (0,0) -- (11.25,0);
\draw[-{Latex[length=2mm]}] (11.75,0) -- (20,0) node[right] {$j$};
\draw (11.1,-0.25) -- (11.4,0.25);
\draw (11.6,-0.25) -- (11.9,0.25);
\draw[densely dashed,black!60] (0,3) -- (19,3);
\node[left] at (0,3) {$g+1$};
\draw[densely dashed,black!35] (0,2) -- (19,2);
\node[left] at (0,2) {$g$};
\node[left] at (0,7) {$G^{(0)}_J$};
\draw (0,7) -- (-0.15,7);
\draw[figbleu,line width=0.8pt] (0,7) -- (7,0) -- (11.25,0);
\draw[figbleu,line width=0.8pt] (11.75,0) -- (19,0);
\foreach \j in {0,...,7} {\fill[figbleu] (\j,7-\j) circle (1.6pt);}
\foreach \j in {8,9,10,11,12,...,19} {\fill[figbleu] (\j,0) circle (1.6pt);}
\foreach \xx/\t in {3/$3$,4/{},7/{}} {\draw (\xx,0) -- (\xx,-0.2); \node[below] at (\xx,-0.2) {\t};}
\node[below] at (4.6,-1.0) {$G^{(0)}_J-g-1$};
\draw[black!50] (4,-0.25) -- (4.5,-0.95);
\node[below] at (7,-0.2) {$G^{(0)}_J$};
\draw (19,0) -- (19,-0.2);
\node[below] at (17.6,-0.2) {$\frac J2-i_0-J^{1/10}-2$};
\draw[decorate,decoration={brace,amplitude=5pt,mirror}] (3,-2.0) -- (19,-2.0) node[midway,below=6pt] {ratio constraint~\eqref{II:e:ratio}};
\node[anchor=south] at (3.75,8.75) {(R-a): (T3)};
\draw[black!50] (3.75,8.75) -- (3.75,8.2);
\node[align=flush center] at (14.5,6.2) {(R-b): $G^{(j)}_J\le g$\\ (T1), (T2)};
\node[align=flush center,anchor=west] at (5.6,5.2) {$G^{(j)}_J=\max\{G^{(0)}_J-j,0\}$};
\end{tikzpicture}
\caption{The two regimes of the uniform reading (Definition~\ref{II:d:regimes}), schematically, with $G^{(0)}_J=7$ and $g=2$. The integer $G^{(j)}_J$ decreases by one per window, and $G^{(0)}_J\le2\log\log J$ (Lemma~\ref{II:l:GJ}(a)). In both regimes, (T0) of Definition~\ref{II:d:uniform} fixes the constants. The regime (R-a), where $g<G^{(j)}_J$, only occurs for $j\le2\log\log J-g-1$ and may be empty; the end of the proof of \cite[\propw~7.20]{P06} is then replaced by the text (T3). In the regime (R-b), the texts (T1) and (T2) replace the passages of \cite{P06} that assume $g<G_J$. Under the ratio constraint, all thresholds become uniform in $j$ (Proposition~\ref{II:p:uniform}).}\label{II:f:regimes}
\end{figure}

\begin{definition}[Reading $j$ {\cite[\defw~5.6]{P10}}]\label{II:d:readj}
Let $j\ge2$. The \emph{reading $j$} of one of the statements~7.2 to~7.23 of~\cite{P06}, or among the statements of \S\S\ref{II:ss:tube}--\ref{II:ss:thmA} and Lemmas~\ref{II:l:M} and~\ref{II:l:grid} that come from \cite[\S\S4--8]{P09} up to \cite[\propw~8.3]{P09} (that is, up to Proposition~\ref{II:p:E}), or of its proof in \cite{P06} or \cite{P09}, is the text obtained by the following substitutions:
\begin{enumerate}[label=(S\arabic*),leftmargin=2.6em]
\item the mesh of \cite[(7.1)]{P06} and the grid $\cG$ are replaced by $\cG^{(j)}$, for the same integer $J$;
\item each occurrence of the integer $i_0$ is replaced by $i_j$, except in the conditions~\eqref{II:e:gcond} and~\eqref{II:e:gA} that define $g$, and except in the passages of (S3);
\item in Lemma~\ref{II:l:var}(ii), the bound $1/\mathsf D_j$ becomes that of Lemma~\ref{II:l:varwin}; the reading $j$ of the end of the proof of \cite[\lemw~7.1(i)]{P09} and of the paragraph \enquote{Bilan} of step~1 and step~2 of the proof of \cite[\lemw~7.6]{P09} are the texts written at the point (F) of the proof of \cite[\propw~5.7]{P10}, which keep $i_0$ where this bound is combined with the size of the blocks.
\end{enumerate}
The objects defined from the grid and from $i_0$ thus become those of the window: $L$ becomes $L_j$, $L_1$ becomes $L_j-g$, the blocks $\zeta_k=Y^\loc_{i_0+k}$ become $Y^\loc_{i_j+k}$, and $\mathsf D_k=2^{i_0+k-1}$ becomes $\mathsf D^{(j)}_k=2^{i_j+k-1}=2^j\mathsf D_k$, except in the bound of (S3) and in the passages it concerns; likewise for the nodes, the depth, $\sd_k$, $A_k$, $\Delta_k$, the tube, the weight, the counters, the tilted laws, the events $\cA^g_t$ and the integer $G_J$, which becomes $G^{(j)}_J$.
\end{definition}

\begin{definition}[Uniform reading $j$ {\cite[\defw~6.3]{P10bis}}]\label{II:d:uniform}
Let $J\ge1$ and $j\ge3$ be integers. The \emph{uniform reading $j$ at rank $J$} of a statement or a proof among the statements~7.2 to~7.10 and~7.14 to~7.23 of~\cite{P06}, the statements of \S\S\ref{II:ss:tube}--\ref{II:ss:moments} and Lemmas~\ref{II:l:M}, \ref{II:l:grid} that come from \cite[\S\S4--7]{P09}, and Lemmas~\ref{II:l:hypA}, \ref{II:l:momloc}, is its reading $j$ (Definition~\ref{II:d:readj}) at rank $J$, with the following modifications.
\begin{enumerate}[label=(T\arabic*),start=0,leftmargin=2.6em]
\item The constants $C_{\mathrm N}$, $s_{\mathrm N}$, $\eta_*$ of \cite[\propw~7.20]{P06} and $h'$ of \cite[\S7.9]{P06} are the constants $C^\sharp_{\mathrm N}$, $s_{\mathrm N}$, $\eta_\sharp$ (written $\eta_*$ there), $h'$ of \cite[(6.2)]{P10bis} and the sentence after it.
\item In the regime (R-b), the paragraph \enquote{\'Ecart} of the proof of \cite[\propw~7.9]{P06} is replaced by the text (T1) of \cite[\S6.2]{P10bis}.
\item In the regime (R-b), the paragraph \enquote{Préambule} of \cite[\S7.9]{P06} and the proofs of \cite[\lemw~7.19]{P06} and \cite[\propw~7.20]{P06} are replaced by the text (T2) of \cite[\S6.2]{P10bis}.
\item In the regime (R-a), the end of step~2 of the proof of \cite[\propw~7.20]{P06}, from \enquote{Par définition de $G_J$}, and its step~3 are replaced by the text (T3) of \cite[\S6.2]{P10bis}.
\end{enumerate}
\end{definition}

The text (T3) uses the following exponential moment under the barrier, in the setting of Lemma~\ref{II:l:profiles}.

\begin{lemma}[Exponential moment under the barrier {\cite[\lemw~6.4]{P10bis}}]\label{II:l:expbar}
In the setting of Lemma~\ref{II:l:profiles}, for $0\le n''\le L'$, $u\ge0$ and $\kappa\ge0$, with $\Sigma_{n''}=\sum_{i\le n''}\widetilde Y_i$,
\begin{multline*}\EE_{\QQ'}\bigl[(1+u-\Sigma_{n''})\,e^{\kappa(u-\Sigma_{n''})}\ind_{\{\tau'>n''\}}\bigr]\\ \le(C_{\mathrm{pr}}+2)(1+u)\exp\Bigl(\kappa u+2v\kappa^2n''+2\sqrt v\,\kappa\sqrt{n''\log(n''+2)}\Bigr).\end{multline*}
\end{lemma}

\begin{idea}
Below the level $K=u+2\sqrt{v}\sqrt{n''\log(n''+2)}$, the factor $e^{\kappa(u-\Sigma_{n''})}$ is at most $e^{\kappa K}$ and Lemma~\ref{II:l:profiles}(iii) applies; above it, the sub-Gaussian bound of Lemma~\ref{II:l:profiles}(ii) gives $\QQ'(u-\Sigma_{n''}>K)\le(n''+2)^{-2}$, and Hölder's inequality with exponents $4$, $4$, $2$ concludes.
\end{idea}

\begin{proposition}[Uniform reading {\cite[\propw~6.5]{P10bis}}]\label{II:p:uniform}
There is an integer $J^\sharp_0=J^\sharp_0(q,g)$ such that, for every integer $J\ge J^\sharp_0$ and every integer $j$ satisfying the ratio constraint~\eqref{II:e:ratio} at rank $J$:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item the uniform reading $j$ at rank $J$ of each of the statements~7.2 to~7.10 and~7.14 to~7.23 of~\cite{P06} holds; its constants depend only on $q$; they are those of \cite{P06}, except $\eta_\sharp$, $s_{\mathrm N}$, $h'$, the constant of \cite[\propw~7.20]{P06} and those of the statements~7.14 to~7.17 and~7.21 to~7.23 of~\cite{P06};
\item the uniform reading $j$ at rank $J$ of each numbered statement of \S\S\ref{II:ss:tube}--\ref{II:ss:moments} and of Lemmas~\ref{II:l:M} and~\ref{II:l:grid} that comes from \cite[\S\S4--7]{P09}, other than Lemma~\ref{II:l:grid}(i), and that of Lemmas~\ref{II:l:hypA} and~\ref{II:l:momloc}, holds, with the constants of \cite[\S1.2]{P10bis} (level $\varepsilon_0=\frac14$); the threshold $J^\circ_0(q,g)$ is replaced by $J^\sharp_0$, and the condition $n\ge n_1(\varepsilon,q)$ of~\eqref{II:e:n1} by the conditions $J\ge\max\{J^\sharp_0,J_{\mathrm{tr}},g^{10}\}$ and $q^{-n/3}\le\varepsilon_0c_{\mathrm{br}}^2/10$;
\item in (i) and (ii), Lemma~\ref{II:l:grid}(i) is replaced by Lemma~\ref{II:l:geo}, and $\cG^{(j)}\subset W_j$.
\end{enumerate}
\end{proposition}

\begin{idea}
The proof of \cite[\propw~5.7]{P10} establishes each step of the texts read in $j$, under thresholds of its type (E), the other uses of the grid and of $i_0$ (types (A)--(D), (F)) needing no threshold. Under the ratio constraint, each threshold is implied by $J\ge J^\sharp_0$ through Lemma~\ref{II:l:GJ}: the quantities depending on $j$ are $G^{(j)}_J\le2\log\log J$, the numbers $2^{i_j+r}<160\log J/\log q$ for $r<G^{(j)}_J$, and $L_j$, $L_j-g$, between $\frac J2$ and $J$; the passages of \cite{P06} assuming $g<G_J$ are rewritten in the regime (R-b) by (T1)--(T2), and the end of \cite[\propw~7.20]{P06} in the regime (R-a) by (T3), with Lemma~\ref{II:l:expbar}. The list of thresholds is \cite[\tabw~1]{P10bis}. See \cite[\S6]{P10bis}.
\end{idea}

\textbf{Family F2: other tubes and other radii.} Put
\begin{equation}\label{II:e:rhoplus}
\rho_\oplus=q^{-2^{i_0+g}/2}.
\end{equation}

\begin{definition}[Tubes {\cite[\defw~6.5, first part]{P10}}]\label{II:d:tubes}
Let $A,x\in\RR$, $w>0$ and $K>0$. Put
\begin{gather*}\mathbb U(A,x,w;K)=\bigl\{u\in\fA(A,x,w):\ \lvert u_j\rvert\le K(1+d_j)\ (g<j\le L)\bigr\},\\ \mathbb U(A,x,w)=\mathbb U(A,x,w;K_A),\qquad\mathbb U^\oplus(A,x,w)=\mathbb U\bigl(A+\rho_\oplus,\ x-\rho_\oplus,\ w+2\rho_\oplus;\ K_A+\rho_\oplus\bigr).\end{gather*}
The set $\fA(A,x,w)$ is defined by finitely many non-strict affine inequalities; it is closed, and $\mathbb U(A,x,w;K)$ is a bounded Borel subset of $\prod_j[-K(1+d_j),K(1+d_j)]$. As $A_j=K_A(1+d_j)$, $\mathbb U(A_\circ,x_\circ,w_\circ)=\mathbb U$ of~\eqref{II:e:U}. We call \emph{counters and defect of the tube $\mathbb U(A,x,w)$} those of Definition~\ref{II:d:counters} written with $\mathbb U(A,x,w)$ in place of $\mathbb U$.
\end{definition}

\begin{lemma}[Reading of \S\ref{II:ss:weight} for every tube {\cite[\lemw~6.6]{P10}}]\label{II:l:readU}
Let $A,x\in\RR$, $w>0$, $\mathbb U'=\mathbb U(A,x,w)$, and, in Definition~\ref{II:d:counters}, $\mathsf m_E=0$ and $\mathsf r_E=C_E\ge1$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item Lemma~\ref{II:l:budget}, Lemma~\ref{II:l:counters}(i), (ii), Lemma~\ref{II:l:polyZ} and Lemma~\ref{II:l:transZ} hold with $\mathbb U'$ in place of $\mathbb U$, with the same constants.
\item If $Z^0(D)>0$, there is $t\in\cG'$ with $E_M(D;t)\le C_E$ and
\[\Phi^{(1)}_M(D;t)\ge\sum_{i=0}^{i_0+g}Y_i(D;t)+vL_1-\tfrac34\log L_1-(x+w+\rho_1)-C_E .\]
\end{enumerate}
\end{lemma}

\begin{idea}
In \S\ref{II:ss:weight}, the set $\mathbb U$ is used as a domain of integration, where only its being a bounded Borel subset of $\prod_j[-A_j,A_j]$ matters, as the domain of $\mathsf m_E$, here $0$, and through the inclusions $\mathbb U\subset\fA(A_\circ,x_\circ,w_\circ)$ and $\{u\in\fA(A_\circ,x_\circ,w_\circ):\lvert u_j\rvert\le A_j\}\subset\mathbb U$, used only in Lemmas~\ref{II:l:minQ} and~\ref{II:l:counters}(iii). For (ii), the proof of Lemma~\ref{II:l:counters}(iii) and Lemma~\ref{II:l:deform}(ii) give $(\zeta^D_j(t))_j\in\fA(A+\rho_1,x-\rho_1,w+2\rho_1)$.
\end{idea}

\begin{lemma}[Other radii and other tubes {\cite[\lemw~8.1]{P10}}]\label{II:l:readK}
Let $K\ge1$ be real such that $g$ satisfies~\eqref{II:e:gcond} for $(K,C_\flat,C_\circledast,\mathsf N)$, and $A^K_j=K(1+d_j)$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item The statements of \S\S\ref{II:ss:weight}--\ref{II:ss:local} and Proposition~\ref{II:p:neg} hold with $K$ in place of $K_A$, that is, with the radii $A^K_j$ in place of $A_j$.
\item For $A,x\in\RR$ and $w>0$, Proposition~\ref{II:p:defect}(iii) holds for the tube $\mathbb U(A,x,w)$: with $\mathsf m_E=0$ and $C_E\ge\mathsf r_E\ge1$, $\Eloc\mathrm{Def}_\loc\le(0.69(g-1)^{-3}+C_F^2\mathsf r_E^{-2})\,\Eloc Z_\loc$.
\end{enumerate}
\end{lemma}

\begin{idea}
(i) $K_A$ enters \S\S\ref{II:ss:weight}--\ref{II:ss:local} only through the radii and through~\eqref{II:e:gcond}, which gives $(\mathrm H_A)$, $(\mathrm H_g)$, $(\mathrm H_\Delta)$ and~\eqref{II:e:acquired} by Lemma~\ref{II:l:hyp}; the quantities $\Delta_j$, $k_j$, $\omega^t_j$, $\omega^{t,t'}_j$, $\varepsilon^{\mathrm{ll}}_j$, $\rho_{\mathrm{tol}}$, $\rho_1$ do not depend on $K_A$. (ii) The proof of Proposition~\ref{II:p:defect}(iii) uses of $\mathbb U$ only the inclusion in $\prod_j[-A_j,A_j]$ and Lemma~\ref{II:l:products}.
\end{idea}

\textbf{Family F3: the parameters of \cite{EXP}.}

\begin{definition}[Family F3 {\cite[\defw~8.2(i)--(iii)]{EXP}}]\label{II:d:F3}
Let $g$ be an integer satisfying~\eqref{II:e:gcond} for reals $K_A\ge1$, $C_\flat\ge1$, $C_\circledast\ge26$, $\mathsf N\ge2$, with $L_1\ge2$, let $\lambda\ge1$ be real and $r\ge1$ an integer. In family F3, the integer $\delta_\star$ of~\eqref{II:e:lengths} and the finenesses of~\eqref{II:e:param} are replaced by
\[\delta^\lambda_\star=\max\bigl\{g,\ 12062+\lceil223\log_2\lambda\rceil\bigr\},\qquad\Delta^\lambda_j=\lceil\lambda\,\sd_j^{\,4}\rceil\quad(g<j\le L),\]
the lengths~\eqref{II:e:lengths} being computed with $\delta^\lambda_\star$; the defect of Definition~\ref{II:d:counters} is replaced by the defect of order $2r$ of \S7, and $W_{\mathrm{tot}}$ by $W_{\mathrm{fen}}+2rM$. It is assumed that $1\le r\le2^{\delta^\lambda_\star-1013}$ and
\begin{equation}\label{II:e:F3cond}
2^{i_0+g-3}\log q\ge500\log(2\lambda).
\end{equation}
\end{definition}

For $g<j\le L$, $\sd_j\ge g+d_j\ge32$ (proof of Lemma~\ref{II:l:hyp}(i), which only uses $\delta^\lambda_\star\ge g$), hence
\begin{equation}\label{II:e:F3D}
\sd_j^{\,4}\le\lambda\sd_j^{\,4}\le\Delta^\lambda_j\le2\lambda\sd_j^{\,4},\qquad\Delta^\lambda_j\ge2^{20},
\end{equation}
and the following properties hold \cite[\S8.3]{EXP}: (a) $\Delta^\lambda_j\ge2^{20}$; (b) $A_j^2\le\Delta^\lambda_j$ and $A_j+2\le\frac14(\Delta^\lambda_j)^{120}$; (c) $(\Delta^\lambda_j)^{18}\ge C_\circledast A_j^4+2\log\Delta^\lambda_j+d_j+\mathsf N$; (d) $(\Delta^\lambda_j)^{-1}\le(g+d_j)^{-4}$, $\rho_{\mathrm{tol}}\le7\cdot10^{-5}$, $\rho_1\le0.065$ and $\varepsilon_\star\le e^{-2^{379}}$. Indeed, the proofs of Lemmas~\ref{II:l:hyp}(ii) and~\ref{II:l:sizes}(ii) use only~\eqref{II:e:gcond} and $\sd_j\ge g+d_j\ge32$, the function $\Delta\mapsto\Delta^{18}-2\log\Delta$ increases on $[1,\infty[$, and the sums of Lemmas~\ref{II:l:hyp}, \ref{II:l:epsstar} and~\eqref{II:e:rho1} only use $\Delta^\lambda_j\ge\sd_j^{\,4}$.

\begin{lemma}[Finenesses {\cite[\lemw~8.3]{EXP}}]\label{II:l:F3maj}
In family F3, for every $g<j\le L$:
\begin{cadre}
\[\text{(i)}\ \ (\Delta^\lambda_j)^{500}\le q^{\mathsf D_j/4},\qquad\text{(ii)}\ \ 4\Delta^\lambda_j\le q^{2\mathsf D_j/3}.\]
\end{cadre}
\end{lemma}

\begin{proof}
Let $i=i_0+j$. Then $i\ge i_0+g+1\ge39$, as $i_0\ge6$ and $g\ge32$; $\sd_j\le i$ by~\eqref{II:e:d}, so $\Delta^\lambda_j\le2\lambda i^4$ by~\eqref{II:e:F3D}; and $\mathsf D_j=2^{i-1}$. By~\eqref{II:e:F3cond}, as $i-4\ge i_0+g-3$, $500\log(2\lambda)\le2^{i-4}\log q$.

(i) One has $i^{2000}\le3^{2^{i-4}}$ for every integer $i\ge39$: for $i=39$, $\log(39^{2000})\le7328\le2^{35}\log3$; when $i$ increases by $1$, the left-hand side is multiplied by $(1+\frac1i)^{2000}\le e^{52}\le3^{48}$ and the right-hand side by $3^{2^{i-4}}\ge3^{2^{35}}$. Hence $(\Delta^\lambda_j)^{500}\le(2\lambda)^{500}i^{2000}\le q^{2^{i-4}}3^{2^{i-4}}\le q^{2^{i-3}}=q^{\mathsf D_j/4}$.

(ii) One has $4i^4\le3^{2^i/6}$ for every integer $i\ge7$: for $i=7$, $4\cdot7^4=9604\le3^{21}\le3^{128/6}$; when $i$ increases by $1$, the left-hand side is multiplied by $(1+\frac1i)^4\le(\frac87)^4\le2$, and the right-hand side, which is at least $2$, is squared. As $\log(2\lambda)\le\frac{2^{i-4}}{500}\log q\le\frac{2^i}6\log q$, $4\Delta^\lambda_j\le2\lambda\cdot4i^4\le q^{2^i/6}3^{2^i/6}\le q^{2^i/3}=q^{2\mathsf D_j/3}$.
\end{proof}

\begin{lemma}[Unchanged statements {\cite[\lemw~8.4, \propw~11.4]{EXP}}]\label{II:l:F3unch}
In family F3, the following statements hold with the same constants: Lemmas~\ref{II:l:M}, \ref{II:l:hyp}, \ref{II:l:epsstar}, \ref{II:l:window}, \ref{II:l:minQ}, \ref{II:l:counters}, \ref{II:l:sizes}(ii)--(v), \ref{II:l:far}--\ref{II:l:gausscomp}, \ref{II:l:covloc}, \ref{II:l:windef}, \ref{II:l:momE}, Propositions~\ref{II:p:locallaw}, \ref{II:p:twopoint} and Corollary~\ref{II:c:twopoint}. In Lemma~\ref{II:l:hyp}, \eqref{II:e:acquired} and the sentence after~\eqref{II:e:kj}, \enquote{$\Delta_j=\sd_j^{\,4}$} is read as \enquote{$2\lambda\sd_j^{\,4}\ge\Delta^\lambda_j\ge\sd_j^{\,4}$}, and \enquote{by~\eqref{II:e:acquired}, $\Delta_j$ is an integer} as \enquote{by~\eqref{II:e:param} and~\eqref{II:e:acquired}}; in the proofs of Lemma~\ref{II:l:epsstar}, of~\eqref{II:e:rho1} and of Lemma~\ref{II:l:sizes}(ii), the equalities $\Delta_j^{19}=\sd_j^{76}$, $\mathsf r_j=\sd_j^{-2}$, $\sd_j^{\,2}=\Delta_j^{1/2}$ are read as inequalities ($\ge$, $\le$, $\le$); in the proof of Lemma~\ref{II:l:counters}(ii), the square $\bigl(\frac{E-\mathsf m_E(u)}{\mathsf r_E}\bigr)^2$ becomes the power $2r$ \cite[\defw~8.2(iii)]{EXP}; the conclusions of Lemma~\ref{II:l:hyp}(ii) are the properties (b) and (c). The other statements of \S\S\ref{II:ss:tube}--\ref{II:ss:moments} hold in this reading; the exhaustiveness is \cite[\propw~11.4]{EXP} and its table of uses.
\end{lemma}

\begin{idea}
The proofs of these statements use $\Delta_j$ only through (a)--(d) and, for Lemma~\ref{II:l:gausscomp}, Propositions~\ref{II:p:locallaw}, \ref{II:p:twopoint} and Corollary~\ref{II:c:twopoint}, through Lemma~\ref{II:l:sizes}(i), which is Lemma~\ref{II:l:F3maj}(i); the equalities turned into inequalities are only used in the direction indicated. See \cite[\S8]{EXP}.
\end{idea}

The statements of \S4 that change in family F3 are replaced, in \S7, by statements of \cite{EXP}: Lemmas~\ref{II:l:budget}, \ref{II:l:polyZ} and~\ref{II:l:transZ} by \cite[\lemw s~10.2--10.4]{EXP}; Lemma~\ref{II:l:Eweight} and Proposition~\ref{II:p:defect} by \cite[\lemw~9.2, \propw s~9.3, 10.5]{EXP}; Lemma~\ref{II:l:hypA} by \cite[\lemw~11.2]{EXP}; step~2 of the proof of Theorem~\ref{II:t:A} by \cite[\propw~11.3]{EXP}. In~\eqref{II:e:gA}, the condition $(g-1)^3\ge6.9/\varepsilon$ is removed \cite[\defw~8.2(v)]{EXP}, and $g$ is that of \cite[\defw~8.1(a), (8.1)]{EXP}; \eqref{II:e:rE} and~\eqref{II:e:n1} become \cite[\defw~8.1(b)--(f)]{EXP}, and $\delta_{\mathrm{def}}$ of~\eqref{II:e:eta} becomes \cite[(11.1)]{EXP}. Lemma~\ref{II:l:pre} is unchanged.


\section{The macroscopic window: raised tubes}\label{II:sec:mac}

This section shows that the maximum of $\log\lvert L(\frac12+it,\chi_D)\rvert$ over $\Imac$ exceeds $m_n+y$ with probability at least $c(q)(1+y)e^{-2y}$ for $0\le y\le\ymac(n)$ (Theorem~\ref{II:t:mac}), following \cite[\S\S6--8]{P10}. The good points are those of a \emph{raised tube} $\fA(A_\circ+y,x_\circ-y,w)$, whose barrier and terminal window are raised by $y$ (Figure~\ref{II:f:raised}). Subsection~\ref{II:ss:red5} reduces the probability to three local moments of the weighted counter of such a tube; \S\S\ref{II:ss:pm5}--\ref{II:ss:sm5} compute the first and second moments of the counter of a node, and \S\ref{II:ss:weight5} those of the weighted counter; \S\ref{II:ss:mac} concludes. The statements of \S4 are used in family F2 (\S\ref{II:ss:families}).

\subsection{Raised tubes and the reduction}\label{II:ss:red5}

Throughout this section, $K_A\ge1$, $C_\flat\ge1$, $C_\circledast\ge1$ and $\mathsf N\ge2$ are reals, and $g$ is an integer satisfying~\eqref{II:e:gcond} for these constants. The integer $n$ satisfies $J_n\ge\delta_\star+i_0+g+2$, that is $L_1\ge2$, so that the conclusions of Lemma~\ref{II:l:hyp} hold. We are given a non-empty subset $\cG'$ of the grid $\cG$, a real $C_E\ge1$, and we put $\mathsf r_E=C_E$ and $\mathsf m_E=0$, so that~\eqref{II:e:mE} holds; we are also given an integer $\nu_0\ge1$. The real $\rho_\oplus$ and the tubes $\mathbb U(A,x,w;K)$, $\mathbb U(A,x,w)$, $\mathbb U^\oplus(A,x,w)$ are those of~\eqref{II:e:rhoplus} and Definition~\ref{II:d:tubes}.

\begin{definition}[Raised weights and counters {\cite[\defw~6.5, second part]{P10}}]\label{II:d:raised}
For a bounded Borel subset $\cV'$ of $\RR^{L_1}$ and $y\in\RR^{L_1}$, put
\[\mathsf Q^{\cV'}(y)=\int_{\cV'}\ \prod_{g<j\le L}k_j(y_j-u_j)\,du\ \ge0,\qquad Z^{\cV'}_\loc=\sum_{t\in\cG'}\mathsf Q^{\cV'}\bigl((\zeta_j(t))_{g<j\le L}\bigr).\]
Let $A,x\in\RR$ and $w>0$. The counters $Z$, $Z^0$, the defect $\mathrm{Def}$ and $Z_\loc$, $\mathrm{Def}_\loc$ are those of the tube $\mathbb U(A,x,w)$ (Definition~\ref{II:d:tubes}); thus $Z_\loc=Z^{\mathbb U(A,x,w)}_\loc$. We put $Z^\oplus_\loc=Z^{\mathbb U^\oplus(A,x,w)}_\loc$.
\end{definition}

For $(A,x,w)=(A_\circ,x_\circ,w_\circ)$, these objects are those of \S\ref{II:ss:weight}. For $D\in\cH_n$, put
\begin{equation}\label{II:e:Div}
\mathrm{Div}(D)=\sum_{P\mid D,\ \nu_0<\deg P<M/2}\frac1{\lvert P\rvert},\qquad\mathrm{Div}_\loc=\sum_{\nu_0<\deg P<M/2}\frac{\ind_{\{\xi_P=0\}}}{\lvert P\rvert}.
\end{equation}

\begin{lemma}[Second-order term {\cite[\lemw~6.7]{P10}}]\label{II:l:order2}
Let $M\ge2$ be an even integer, $D\in\cH_n$ and $t\in\RR$. Then
\[\Phi_M(D;t)\ge\Phi^{(1)}_M(D;t)-2.19-\tfrac12\log\nu_0-\tfrac12\mathrm{Div}(D).\]
In particular, if $\mathrm{Div}(D)<1$, then $\Phi_M(D;t)\ge\Phi^{(1)}_M(D;t)-2.69-\frac12\log\nu_0$.
\end{lemma}

\begin{proof}
By~\eqref{II:e:dec} and Lemma~\ref{II:l:j3}, $\Phi_M=\Phi^{(1)}_M+\Phi^{(2)}_M+\Phi^{(\ge3)}_M$ with $\Phi^{(\ge3)}_M\ge-0.471$. By Lemma~\ref{II:l:j2}, $\Phi^{(2)}_M=\Phi^{(2),+}_M-\Phi^{(2),-}_M$, and $\Phi^{(2),+}_M(t)\ge-\frac12\log2-a_q\ge-1.21$ by its second assertion and Lemma~\ref{II:l:logmean}. Each term of $\Phi^{(2),-}_M(D;t)$ has modulus at most $\frac12\lvert P\rvert^{-1}$; separating $\deg P\le\nu_0$ and $\nu_0<\deg P<M/2$, and by Lemma~\ref{II:l:div}(ii),
\[\Phi^{(2),-}_M(D;t)\le\frac12\sum_{P\mid D,\ \deg P\le\nu_0}\frac1{\lvert P\rvert}+\frac12\mathrm{Div}(D)\le\frac12(1+\log\nu_0)+\frac12\mathrm{Div}(D).\]
Finally $0.471+1.21+0.5\le2.19$, and $2.19+\frac12\mathrm{Div}(D)\le2.69$ if $\mathrm{Div}(D)<1$.
\end{proof}

\begin{lemma}[Translation in a block {\cite[\lemw~6.8]{P10}}]\label{II:l:transl}
Let $\cV'\subset\RR^{L_1}$ be a bounded Borel set, $y\in\RR^{L_1}$, $g<j\le L$, $h\in\RR$, and $e_j$ the $j$-th basis vector. Then $\mathsf Q^{\cV'}(y-he_j)=\mathsf Q^{\cV'+he_j}(y)$. Let $A,x\in\RR$ and $w>0$. If $\lvert h\rvert\le\rho_\oplus$, then $\mathsf Q^{\mathbb U(A,x,w)}(y-he_j)\le\mathsf Q^{\mathbb U^\oplus(A,x,w)}(y)$; in particular $Z_\loc\le Z^\oplus_\loc$.
\end{lemma}

\begin{proof}
In the integral defining $\mathsf Q^{\cV'}(y-he_j)$, put $u'=u+he_j$: the translation preserves Lebesgue measure, $u'$ ranges over $\cV'+he_j$, and $(y-he_j)_i-u_i=y_i-u'_i$ for every $i$. Let $u\in\mathbb U(A,x,w)$ and $u'=u+he_j$ with $\lvert h\rvert\le\rho_\oplus$. For $g<r\le L$, $\sum_{g<i\le r}(u_i-u'_i)$ equals $-h$ if $r\ge j$ and $0$ otherwise; Lemma~\ref{II:l:deform}(ii) gives $u'\in\fA(A+\rho_\oplus,x-\rho_\oplus,w+2\rho_\oplus)$; moreover $\lvert u'_i\rvert\le K_A(1+d_i)+\rho_\oplus\le(K_A+\rho_\oplus)(1+d_i)$. So $\mathbb U(A,x,w)+he_j\subset\mathbb U^\oplus(A,x,w)$, and, the integrand being non-negative, the equality gives the inequality. The case $h=0$, summed over $t\in\cG'$, gives $Z_\loc\le Z^\oplus_\loc$.
\end{proof}

\begin{lemma}[Divisor penalty {\cite[\lemw~6.9]{P10}}]\label{II:l:divpen}
Let $A,x\in\RR$, $w>0$, and $\mathsf P_{\mathrm{Div}}=\sum_{\nu_0<\deg P<M/2}\lvert P\rvert^{-1}(1-x_P^2)\in\fX$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $\mathsf P_{\mathrm{Div}}(\chi_D)=\mathrm{Div}(D)$, $\mathsf P_{\mathrm{Div}}(\xi)=\mathrm{Div}_\loc$, $\deg\mathsf P_{\mathrm{Div}}<M$ and $\nrm{\mathsf P_{\mathrm{Div}}}\le n$.
\item $\bigl\lvert\EE_D[Z\,\mathrm{Div}]-\Eloc[Z_\loc\mathrm{Div}_\loc]\bigr\rvert\le q^{-n/3}$.
\item $\Eloc[Z_\loc\mathrm{Div}_\loc]\le\dfrac{q^{-\nu_0}}{2(\nu_0+1)}\,\Eloc Z^\oplus_\loc$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For a prime $P$, $1-\chi_D(P)^2=\ind_{\{P\mid D\}}$ and $1-\xi_P^2=\ind_{\{\xi_P=0\}}$; evaluation is a morphism of algebras \cite[\S2.3]{PI}, whence the two values. The monomial $x_P^2$ has degree $2\deg P<M$. The mass of $\lvert P\rvert^{-1}(1-x_P^2)$ is $2\lvert P\rvert^{-1}$; by~\eqref{II:e:Nq}, $\nrm{\mathsf P_{\mathrm{Div}}}\le2\sum_{1\le d<M/2}N_q(d)q^{-d}\le2(1+\log M)$. The function $\mu'\mapsto\mu'-2-2\log\mu'$ increases on $[2,\infty[$ and is positive at $16$; as $M\ge16$ (proof of Corollary~\ref{II:c:fejerloc}), $2(1+\log M)\le M\le\theta n\le n$.

(ii) By Lemma~\ref{II:l:readU}(i) and Lemma~\ref{II:l:polyZ}, there is $\mathsf Z\in\fX$ with values $Z(D)$ at $\chi_D$ and $Z_\loc$ at $\xi$, $\deg\mathsf Z\le W_{\mathrm{fen}}$ and $\nrm{\mathsf Z}\le nq^{2W_{\mathrm{fen}}/3}$. As evaluation is a morphism, (i) and~\eqref{II:e:rules} show that $\mathsf Z\mathsf P_{\mathrm{Div}}$ has values $Z\,\mathrm{Div}$ and $Z_\loc\mathrm{Div}_\loc$, degree at most $W_{\mathrm{fen}}+M\le W_{\mathrm{tot}}$ and mass at most $n^2q^{2W_{\mathrm{tot}}/3}$. Apply Lemma~\ref{II:l:transfer} with $\sw=W_{\mathrm{tot}}$: $\sw\ge2M\ge1$ and $\sw\le n2^{-1011}<n$ by Lemma~\ref{II:l:budget}. The difference is at most
\[\tfrac{15}4W_{\mathrm{tot}}\,q^{-(n-W_{\mathrm{tot}})/2}\,n^2q^{2W_{\mathrm{tot}}/3}\le n^3q^{-n/2+7W_{\mathrm{tot}}/6}\le n^3q^{-0.49\,n},\]
as $\frac{15}4W_{\mathrm{tot}}\le n$ and $\frac76W_{\mathrm{tot}}\le0.01\,n$. As $J_n\ge\delta_\star\ge11841$, $n^3\le3^{0.15\,n}\le q^{0.15\,n}$, and $0.49-0.15\ge\frac13$.

(iii) Let $P$ be a prime with $\nu_0<\deg P<M/2$, and $Z^{(P)}$ the variable obtained from $Z_\loc$ by replacing $\xi_P$ by $0$. On $\{\xi_P=0\}$, $Z_\loc=Z^{(P)}$, and $Z^{(P)}$ is independent of $\xi_P$; hence $\Eloc[Z_\loc\ind_{\{\xi_P=0\}}]=\Eloc Z^{(P)}/(\lvert P\rvert+1)$. If $P\notin\bigcup_{g<j\le L}\cD_{i_0+j}$, no $\zeta_j(t)$, $g<j\le L$, depends on $\xi_P$, and $Z^{(P)}=Z_\loc\le Z^\oplus_\loc$ by Lemma~\ref{II:l:transl}. If $P\in\cD_{i_0+j}$ with $g<j\le L$, replacing $\xi_P$ by $0$ changes $\zeta_j(t)$ into $\zeta_j(t)-a_P(t)\xi_P$ and no other block, and $\lvert a_P(t)\xi_P\rvert\le\lvert P\rvert^{-1/2}<q^{-2^{i_0+g}/2}=\rho_\oplus$, as $\deg P>\mathsf D_j\ge\mathsf D_{g+1}=2^{i_0+g}$; Lemma~\ref{II:l:transl} gives $Z^{(P)}\le Z^\oplus_\loc$ pointwise. In both cases $\Eloc[Z_\loc\ind_{\{\xi_P=0\}}]\le\Eloc Z^\oplus_\loc/(\lvert P\rvert+1)$. Summing, with $\lvert P\rvert^{-1}(\lvert P\rvert+1)^{-1}\le\lvert P\rvert^{-2}$ and~\eqref{II:e:Nq},
\[\Eloc[Z_\loc\mathrm{Div}_\loc]\le\Eloc Z^\oplus_\loc\sum_{d>\nu_0}\frac{q^{-d}}d\le\Eloc Z^\oplus_\loc\,\frac{q^{-\nu_0-1}}{(\nu_0+1)(1-q^{-1})},\]
and $\frac{q^{-1}}{1-q^{-1}}=\frac1{q-1}\le\frac12$.
\end{proof}

Put
\begin{equation}\label{II:e:cstar}
\mathsf c_\star(w)=w+C_E+2.4\,q^{2^{i_0+g-1}}+v\,(1+\delta_\star+i_0+g)+\tfrac12\log\nu_0+5\qquad(w>0),
\end{equation}
and let $n_a(q,g)$ be the least integer such that every $n\ge n_a(q,g)$ satisfies
\begin{equation}\label{II:e:na}
n\ge n_0(q),\qquad J_n\ge\delta_\star+i_0+g+2,\qquad\log n\ge64\,2^{\delta_\star}\log q,
\end{equation}
where $n_0(q)$ is the integer of \cite[\lemw~3.5]{PI}; it exists, as each condition holds for all large $n$.

\begin{theorem}[Reduction {\cite[\thmw~6.10]{P10}}]\label{II:t:red}
Under the hypotheses above, let $n\ge n_a(q,g)$, $A,x\in\RR$, $w>0$ and $y\ge0$ with $x\le-y-\mathsf c_\star(w)$. Then
\begin{cadre}
\begin{gather*}
\PP_D\Bigl(\max_{\tau\in\Imac}\log\bigl\lvert L(\tfrac12+i\tau,\chi_D)\bigr\rvert>m_n+y\Bigr)\ge\frac{\bigl((\bar a)_+\bigr)^2}{\Eloc[Z_\loc^2]+q^{-n/3}},\\
\bar a=\Eloc Z_\loc-\Eloc\mathrm{Def}_\loc-\frac{q^{-\nu_0}}{2(\nu_0+1)}\,\Eloc Z^\oplus_\loc-3q^{-n/3},
\end{gather*}
\end{cadre}
where $Z$, $\mathrm{Def}$ and $Z^\oplus$ are those of Definition~\ref{II:d:raised} for the tube $(A,x,w)$.
\end{theorem}

\begin{proof}
Put $Z^{0\flat}(D)=Z^0(D)\,\ind_{\{\mathrm{Div}(D)<1\}}$.

\emph{Step 1: the event $\{Z^{0\flat}>0\}$.} Let $D$ with $Z^{0\flat}(D)>0$. Then $\mathrm{Div}(D)<1$ and $Z^0(D)>0$; let $t\in\cG'$ be given by Lemma~\ref{II:l:readU}(ii). By Lemma~\ref{II:l:pre}, $\sum_{i\le i_0+g}Y_i(D;t)\ge-2.4\,q^{2^{i_0+g-1}}$. As $J_n>\log_2n-1$, $vJ_n>N-v$, whence $vL_1=v(J_n-\delta_\star-i_0-g)>N-v(1+\delta_\star+i_0+g)$. As $1\le L_1\le J_n\le N/v$, $\frac34\log L_1\le\frac34\log N+0.28$. With $\rho_1\le0.065$, Lemma~\ref{II:l:readU}(ii) gives
\[\Phi^{(1)}_M(D;t)\ge m_n-x-\bigl(w+C_E+2.4\,q^{2^{i_0+g-1}}+v(1+\delta_\star+i_0+g)+0.345\bigr).\]
The integer $M=2^J$ is even; by Lemma~\ref{II:l:order2}, as $\mathrm{Div}(D)<1$,
\[\Phi_M(D;t)\ge m_n-x-\mathsf c_\star(w)+5-0.345-2.69\ge m_n+y+1.96,\]
since $-x\ge y+\mathsf c_\star(w)$. As $\log n\ge64\cdot2^{\delta_\star}\log q\ge1$, $m_n\ge0$; with $y\ge0$, $\Phi_M(D;t)\ge1.96$. Moreover $32\log q/(\theta N)=32\cdot2^{\delta_\star}\log q/N\le\frac12$ by~\eqref{II:e:na}. Corollary~\ref{II:c:fejerloc} applies, as $n\ge n_0(q)$, and gives
\[\max_{\tau\in\Imac}\log\bigl\lvert L(\tfrac12+i\tau,\chi_D)\bigr\rvert\ge\Phi_M(D;t)-\tfrac12\ge m_n+y+1.46>m_n+y .\]
So the event on the left-hand side contains $\{Z^{0\flat}>0\}$.

\emph{Step 2: lower bound for $\EE_DZ^{0\flat}$.} By Lemma~\ref{II:l:readU}(i) and Lemma~\ref{II:l:counters}(i), (ii), $0\le Z^0\le Z$ and $Z^0\ge Z-\mathrm{Def}$. If $\mathrm{Div}(D)<1$, $Z^{0\flat}=Z^0\ge Z^0(1-\mathrm{Div})$; if $\mathrm{Div}(D)\ge1$, $Z^{0\flat}=0\ge Z^0(1-\mathrm{Div})$. So, as $\mathrm{Div}\ge0$ and $Z^0\le Z$, $0\le Z^{0\flat}\le Z$ and $Z^{0\flat}\ge Z-\mathrm{Def}-Z\,\mathrm{Div}$. By Lemma~\ref{II:l:transZ} (Lemma~\ref{II:l:readU}(i)) for $Z$ and $\mathrm{Def}$, and by Lemma~\ref{II:l:divpen}(ii), (iii), $\EE_DZ^{0\flat}\ge\bar a$.

\emph{Step 3: Paley--Zygmund.} If $\bar a\le0$, there is nothing to prove. Otherwise $\EE_DZ^{0\flat}\ge\bar a>0$; by the Cauchy--Schwarz inequality and $0\le Z^{0\flat}\le Z$, $(\EE_DZ^{0\flat})^2\le\EE_D[Z^2]\,\PP_D(Z^{0\flat}>0)$, and $\EE_D[Z^2]\le\Eloc[Z^2_\loc]+q^{-n/3}$ by Lemma~\ref{II:l:transZ}. As $\EE_D[Z^2]>0$, $\PP_D(Z^{0\flat}>0)\ge\bar a^2/(\Eloc[Z_\loc^2]+q^{-n/3})$, and Step~1 concludes.
\end{proof}

Figure~\ref{II:f:mac} shows how the reduction and the local moments combine.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize,
  bx/.style={draw=black!70,rounded corners=2pt,fill=figbleuclair!25,align=flush center,text width=4.35cm,minimum height=1.15cm,inner sep=3pt},
  lo/.style={bx,fill=figvert!15,draw=figvert!70!black},
  th/.style={bx,fill=figbleu!20,draw=figbleu,line width=0.7pt},
  fl/.style={-{Latex[length=1.8mm]},black!75,line width=0.5pt}]
\node[bx] (fej) at (-4.8,0) {localised Fejér (Corollary~\ref{II:c:fejerloc})\\[2pt] $\Phi_M(D;t)\ge m_n+y+1.96$ $\Rightarrow$ $\max_{\Imac}\log\lvert L\rvert>m_n+y$};
\node[bx] (div) at (0,0) {second-order term, divisors\\[2pt] (Lemmas~\ref{II:l:order2}, \ref{II:l:divpen}): $\mathrm{Div}(D)<1$};
\node[bx] (tube) at (4.8,0) {raised tube $\mathbb U(A,x,w)$, $x=-y-\mathsf c_\star$\\[2pt] (Lemma~\ref{II:l:readU}(ii))};
\node[th,text width=9.0cm] (red) at (0,-2.5) {reduction (Theorem~\ref{II:t:red}): weighted Paley--Zygmund with the factor $\ind_{\{\mathrm{Div}<1\}}$\\[2pt] $\PP_D(\max_{\Imac}\log\lvert L\rvert>m_n+y)\ge(\Eloc Z_\loc-\Eloc\mathrm{Def}_\loc-\dots)_+^2/\Eloc[Z_\loc^2]$};
\node[lo] (pm) at (-4.8,-5.0) {first moment of a node\\[2pt] $\asymp(1+A)e^{2x}$ (Theorem~\ref{II:t:pm})};
\node[lo] (sm) at (0,-5.0) {second moment of a node\\[2pt] $\lesssim(1+A)e^{2x}$ (Theorem~\ref{II:t:sm})};
\node[lo] (wm) at (4.8,-5.0) {weighted counter\\[2pt] (Theorem~\ref{II:t:moments5})};
\node[th,text width=9.0cm] (fin) at (0,-7.3) {Theorem~\ref{II:t:mac}: $\PP_D(\max_{\Imac}\log\lvert L\rvert>m_n+y)\ge c(q)(1+y)e^{-2y}$, $0\le y\le\ymac(n)$};
\draw[fl] (fej) -- (fej|-red.north);
\draw[fl] (div) -- (red);
\draw[fl] (tube) -- (tube|-red.north);
\draw[fl] (pm) -- (sm);
\draw[fl] (sm) -- (wm);
\draw[fl] (pm.south) -- (pm.south|-fin.north);
\draw[fl] (wm.south) -- (wm.south|-fin.north);
\draw[fl] (red) -- (red|-sm.north);
\end{tikzpicture}
\caption{The proof of the lower bound on $\Imac$. The reduction (Theorem~\ref{II:t:red}) combines the localised Fejér inequality, the control of the squares term by the divisors of $D$, and the gain of a raised tube. With $A=4+y+\mathsf c_\star$ and $x=-y-\mathsf c_\star$, the local moments are of order $(1+A)e^{2x}\asymp(1+y)e^{-2y}$; the second moment of a node is of the same order, which is why the Paley--Zygmund ratio is of order $(1+y)e^{-2y}$.}\label{II:f:mac}
\end{figure}

\subsection{First moment of a raised tube}\label{II:ss:pm5}

In \S\S\ref{II:ss:pm5}--\ref{II:ss:weight5}, the hypotheses of \S\ref{II:ss:moments} are also in force: $C_\circledast\ge26$ and~\eqref{II:e:hyp7}. Let $c_G>0$ be the constant of the proof of \cite[\lemw~7.8]{P06}, so that $c_{\mathrm{br}}=2^{-5/2}c_G$ \cite[proof of \propw~7.9]{P06}. We assume
\begin{equation}\label{II:e:J34}
J^{34}\ge2/c_G .
\end{equation}
For $t\in\cG$, $A,x\in\RR$, consider the condition
\begin{equation}\label{II:e:hyp4}
0\le A+\sbr_g\le\tfrac18c_HJ^{1/4},\qquad0\le A+x\le8 .
\end{equation}

\begin{proposition}[A branch of a raised tube {\cite[\propw~6.11]{P10}}]\label{II:p:branch}
Let $t\in\cG$ and $A,x$ satisfying~\eqref{II:e:hyp4}.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item If $1\le w\le2$, $\QQ^t_g(\cA^g_t(A,x,w))\ge\frac12c_G(1+A+\sbr_g)(L_1+1)^{-3/2}\ge c_{\mathrm{br}}(1+A+\sbr_g)L_1^{-3/2}$.
\item If $0<w\le2$, $\QQ^t_g(\cA^g_t(A,x,w))\le(C_H+1)(1+A+\sbr_g)(L_1+1)^{-3/2}$.
\end{enumerate}
\end{proposition}

\begin{idea}
As in Lemma~\ref{II:l:high}, $\cA^g_t(A,x,w)$ is the event $E^{\mathrm{ch}}_g(A+\sbr_g)$ of Lemma~\ref{II:l:chain} for a branch, with terminal interval $[A+x,A+x+w]\subset[0,10]$; it contains the event $E^1$ with the interval $[A+x,A+x+1]$. The Gaussian ballot lower bound \cite[(R7)(b)]{P06} gives $\PP^{\mathrm G}(E^1)\ge c_G(1+A+\sbr_g)(L_1+1)^{-3/2}$, as $A+\sbr_g\le(L_1+1)^{1/4}$; Lemma~\ref{II:l:chain} costs at most $\frac12c_G(1+A+\sbr_g)(L_1+1)^{-3/2}$, since $\eta_{\mathrm G}(g)\le\eta_{\mathrm G}(g_*)\le\frac12c_G$ if $g<G_J$, and $J^{-36}\le\frac12c_GJ^{-3/2}$ by~\eqref{II:e:J34} otherwise. (ii) is Lemma~\ref{II:l:high}, as $\cA^g_t(A,x,w)\subset\cA^g_t(A,x,2)$ and $g\ge g_*\ge g_\sharp$ \cite[proof of \propw~7.9]{P06}.
\end{idea}

For a node $\mathsf u$ of generation $g$ and a triple $(A,x,w)$, the \emph{counter of the node} is $Z^g_{\mathsf u}=\sum_{t\in\cG_{\mathsf u}}\ind_{\cA^g_t(A,x,w)}$.

\begin{theorem}[First moment of the counter {\cite[\thmw~6.12]{P10}}]\label{II:t:pm}
Let $\mathsf u$ be a node of generation $g$ and $A,x$ satisfying~\eqref{II:e:hyp4}.
\begin{cadre}
If $1\le w\le2$: for every $t\in\cG$, $\Ploc(\cA^g_t(A,x,w))\ge0.99\,c_{\mathrm{br}}(1+A+\sbr_g)e^{2x}2^{-L_1}$, and $\Eloc Z^g_{\mathsf u}\ge0.99\,c_{\mathrm{br}}(1+A+\sbr_g)e^{2x}$.

If $0<w\le2$: for every $t\in\cG$, $\Ploc(\cA^g_t(A,x,w))\le1.01(C_H+1)e^{2w}(1+A+\sbr_g)e^{2x}2^{-L_1}$, and $\Eloc Z^g_{\mathsf u}\le1.01(C_H+1)e^{2w}(1+A+\sbr_g)e^{2x}$.
\end{cadre}
\end{theorem}

\begin{idea}
The change of measure~\eqref{II:e:chgt}, the bounds of Lemma~\ref{II:l:tilt}(ii) on $e^{\mathfrak n_t-2\zeta_{>g}(t)}$ on $\cA^g_t(A,x,w)$, and Proposition~\ref{II:p:branch}; then $\lvert\cG_{\mathsf u}\rvert=2^{L_1}$.
\end{idea}

\begin{corollary}[Raised parameters {\cite[\corw~6.13]{P10}}]\label{II:c:raised}
Let $\mathsf u$ be a node of generation $g$, $1\le w\le2$ and $y$ real with $0\le y\le\frac18c_HJ^{1/4}-4$. The pair $(A,x)=(A_\circ+y,x_\circ-y)=(3+y,1-y)$ satisfies~\eqref{II:e:hyp4}, and
\begin{cadre}
\[0.99\,e^2c_{\mathrm{br}}\,(1+y)e^{-2y}\le\Eloc Z^g_{\mathsf u}(A_\circ+y,x_\circ-y,w)\le5e^6(C_H+1)\,(1+y)e^{-2y}.\]
\end{cadre}
\end{corollary}

\begin{proof}
$\sbr_g=\frac34\log\frac{L_1+1}{L_1}\in\,]0,\frac34\log2]$ and $\frac34\log2\le0.52$; so $A+\sbr_g\in[3+y,3.52+y]\subset[0,\frac18c_HJ^{1/4}]$ and $A+x=4$. By Theorem~\ref{II:t:pm}, with $e^{2x}=e^2e^{-2y}$: the lower bound follows from $1+A+\sbr_g\ge1+y$; for the upper bound, $1+A+\sbr_g\le4.52(1+y)$, $e^{2w}\le e^4$ and $1.01\cdot4.52\le5$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.255cm,y=0.55cm,font=\footnotesize]
\fill[figgris!35] (39.3,-5.27) rectangle (40.7,-3.77);
\draw[figgris!90!black] (39.3,-5.27) rectangle (40.7,-3.77);
\fill[figorange!30] (39.3,-3.27) rectangle (40.7,-1.77);
\draw[figorange] (39.3,-3.27) rectangle (40.7,-1.77);
\draw[-{Latex[length=2mm]},black!70] (0,-6.0) -- (0,6.3) node[above] {$s_r$};
\draw[-{Latex[length=2mm]},black!70] (0,0) -- (44.5,0) node[right] {$r$};
\draw[densely dashed,figgris,thick] plot[domain=0:40,samples=80] (\x,{3+0.75*ln((41-\x)/40)});
\draw[figbleu,very thick] plot[domain=0:40,samples=80] (\x,{5+0.75*ln((41-\x)/40)});
\draw[figbleu!60!black,thick] (0,0) -- (2,0.6) -- (4,-0.3) -- (6,0.9) -- (8,1.6) -- (10,0.8) -- (12,1.9) -- (14,2.6) -- (16,1.7) -- (18,2.9) -- (20,2.1) -- (22,3.0) -- (24,1.6) -- (26,0.9) -- (28,1.8) -- (30,0.4) -- (32,-0.3) -- (34,0.6) -- (36,-1.0) -- (38,-1.6) -- (40,-2.4);
\fill[figbleu!60!black] (40,-2.4) circle (1.6pt);
\node[left] at (0,0) {$0$};
\draw[black!70] (-0.3,3) -- (0.3,3); \node[left] at (-0.2,3) {$A_\circ$};
\draw[black!70] (-0.3,5) -- (0.3,5); \node[left] at (-0.2,5) {$A_\circ+y$};
\node[below] at (40,-0.1) {$L$};
\node[below right] at (0,-0.05) {$g$};
\node[anchor=south,figbleu!80!black] at (17,5.05) {raised barrier $A_\circ+y+\sbr_r$};
\node[anchor=north,black!65] at (5.2,2.85) {$A_\circ+\sbr_r$};
\draw[<->,black!70] (30,2.1) -- (30,3.95);
\node[right] at (30,3.05) {$y$};
\draw[<->,black!70] (41.5,-4.52) -- (41.5,-2.52);
\node[right,inner sep=1.5pt] at (41.5,-3.52) {$y$};
\node[anchor=west,align=left,figorange!85!black] at (42.8,-2.0) {raised tube:\\ $\fA(A_\circ+y,\,x_\circ-y,\,w)$};
\node[anchor=west,align=left,black!65] at (42.8,-5.0) {tube of \S4:\\ $\fA(A_\circ,x_\circ,w)$};
\end{tikzpicture}
\caption{The raised tube of Corollary~\ref{II:c:raised}, schematically, in the coordinates $s_r=\sum_{g<i\le r}u_i-v(r-g)$. Dashed and grey: the barrier $A_\circ+\sbr_r$ and the terminal window of the tube $\fA(A_\circ,x_\circ,w)$ of \S4. In colour: the tube $\fA(A_\circ+y,x_\circ-y,w)$, whose barrier and terminal window are raised by $y$, and a path of this tube. For $0\le y\le\frac18c_HJ^{1/4}-4$, the first moment of the counter of a node lies between two multiples of $(1+y)e^{-2y}$ (Corollary~\ref{II:c:raised}); with the second moment (\S\ref{II:ss:sm5}) and the weighted counter (\S\ref{II:ss:weight5}), this is the order of the tail on the macroscopic window.}\label{II:f:raised}
\end{figure}

\subsection{Second moment of a raised tube}\label{II:ss:sm5}

\textbf{Reading of \cite[\S\S7.7--7.10]{P06}.} These statements concern the local model and objects defined from the single integer $J$; by Lemma~\ref{II:l:Jstar}, each holds with the integer $J$ of~\eqref{II:e:lengths} as soon as $J$ exceeds a threshold depending only on $(q,g)$. In this subsection, \enquote{$J$ large enough} means $J\ge J^\flat_0(q,g)$, where $J^\flat_0(q,g)\ge J^\circ_0(q,g)$ is an integer suiting these statements of \cite{P06} and the finitely many explicit conditions of this subsection. The parameters satisfy
\begin{equation}\label{II:e:param5}
0\le A,\qquad A+\sbr_g\le\tfrac18c_HJ^{1/4},\qquad0\le A+x\le8,\qquad0<w\le2 ;
\end{equation}
then~\eqref{II:e:hyp4} holds, and the terminal window $[A+x,A+x+w]$ lies in $[0,10]$ and has length at most $2$. The \emph{heights} of a point $t$ are
\begin{equation}\label{II:e:height}
\mathfrak g^t_r=A+\sbr_r-\Bigl(\sum_{g<i\le r}\zeta_i(t)-v(r-g)\Bigr)\qquad(g\le r\le L),
\end{equation}
so that $\cA^g_t(A,x,w)=\{\mathfrak g^t_r\ge0\ (g<r<L),\ \mathfrak g^t_L\in[A+x,A+x+w]\}$ \cite[(7.35)]{P06}.

\begin{lemma}[Statements that only see the terminal window {\cite[\lemw~7.1]{P10}}]\label{II:l:terminal}
Under~\eqref{II:e:param5}, \cite[\lemw s~7.15, 7.16]{P06} hold with the same constants; \cite[\lemw~7.18, \lemw~7.19(a)]{P06} and the profile \cite[(7.72)]{P06} do not depend on $(A,x,w)$.
\end{lemma}

\begin{idea}
In \cite[\lemw~7.15]{P06}, $(A,x,w)$ enters only through the terminal window, and \cite[\lemw~7.8]{P06} holds for any terminal intervals in $[0,10]$ of length at most $2$; \cite[\lemw~7.16]{P06} uses the buffer blocks, whose law does not depend on $(A,x,w)$, the decrease of $\sbr$ and \cite[\lemw~7.15]{P06}; the others concern Gaussians or coefficients $a_P(t')-a_P(t)$ only.
\end{idea}

For a node $\mathsf u$ and $t\ne t'$ in $\cG_{\mathsf u}$ of relative depth $k\in\{0,\dots,L_1-1\}$, we use the objects of \cite[\S\S7.7--7.9]{P06}: $s=L_1-k$; the integer $h'$ of \cite[(7.85)]{P06} and $p=\max\{k-h',0\}$; the heights $\mathfrak g_j=\mathfrak g^t_{g+j}$, $\mathfrak g'_j=\mathfrak g^{t'}_{g+j}$; the law $\widehat\PP$ of \cite[(7.55)]{P06}, with expectation $\widehat\EE$; the event $S_p=\{\mathfrak g_j\ge0\ (1\le j\le p)\}$; and, for $\lambda\in[1,2]$ and $z\ge0$,
\[\mathfrak E_\lambda(z)=\EE_{\QQ^t_g}\bigl[(1+\mathfrak g_p)\,e^{-\lambda\mathfrak g_p}e^{\lambda(\mathfrak g_p-\mathfrak g'_p)}\ind_{S_p}\ind_{\{\mathfrak g_p\ge z\}}\bigr]\qquad\text{\cite[(7.65)]{P06}},\]
and $\widetilde\QQ_\lambda$ the law of density $e^{\lambda(\mathfrak g_p-\mathfrak g'_p)}/\EE_{\QQ^t_g}e^{\lambda(\mathfrak g_p-\mathfrak g'_p)}$ with respect to $\QQ^t_g$ on the blocks $j\le p$ \cite[(7.71)]{P06}.

\begin{lemma}[Prefix weight and kernel, uniformly in $A$ {\cite[\lemw s~7.2, 7.3, \propw~7.4, \lemw~7.5]{P10}}]\label{II:l:pairtools}
There are constants $C_{\mathrm{ch}}$, $C_{\mathrm I}$, $C_{\mathrm{II}}$, $C'_{\mathrm{II}}$ and an integer $s^\flat_{\mathrm N}\ge1$, depending only on $q$, such that, for $J$ large enough, under~\eqref{II:e:param5}, for $t\ne t'$ in $\cG_{\mathsf u}$, $\lambda\in[1,2]$ and $z\ge0$:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $\Ploc(\cA^g_t\cap\cA^g_{t'})\le C_{\mathrm{ch}}\,e^{2A+4x+4w}\,2^{-2L_1+k}L_1^{3/2}(s+1)^{3/2}\,\widehat\EE\bigl[e^{-2\mathfrak g'_p}\ind_{\cA^g_t\cap\cA^g_{t'}}\bigr]$;
\item if $p\le\frac12L_1$, $\mathfrak E_\lambda(z)\le C_{\mathrm I}(1+A)(p+1)^{-5/4}(1+z)^2e^{-z/2}$;
\item if $p>\frac12L_1$ and $L_1-p\ge s^\flat_{\mathrm N}$, then, for every integer $0\le m\le(p+1)^{1/4}$,
\[\widetilde\QQ_\lambda\bigl(S_p,\ \mathfrak g_p\in[m,m+1)\bigr)\le C_{\mathrm{II}}(1+A)(1+m)e^{m/4}(p+1)^{-3/2}+2J^{-30};\]
\item if $p>\frac12L_1$ and $L_1-p\ge s^\flat_{\mathrm N}$, $\mathfrak E_\lambda(z)\le C'_{\mathrm{II}}(1+A)(p+1)^{-3/2}(1+z)^2e^{-z/2}$.
\end{enumerate}
\end{lemma}

\begin{idea}
These are \cite[\lemw s~7.14, 7.17, \propw~7.20, \lemw~7.21]{P06} with the dependence on $(A,x,w)$ made explicit. (i) The change of measure of \cite[\lemw~7.14]{P06}, whose normaliser depends only on $(t,t',p)$. (ii) The local ballot bound of \cite[\propw~5.6(b)]{P06}, valid for every starting height $u\ge0$, applied with $u=A+C_{\mathrm{pf}}$ (Lemma~\ref{II:l:profiles}(i) bounds the drift of the prefix), then Hölder's inequality. (iii) After the preamble of \cite[\S7.9]{P06}, the Gaussianisation of \cite[\lemw~7.6]{P06}, the removal of the drift, a Girsanov change of measure and the flat ballot bound \cite[\lemw~7.18]{P06}, whose exponent is bounded by Abel summation; the average over the preamble uses \cite[\lemw~7.19(b), (c)]{P06}, the latter at the point $A=2$. (iv) follows from (iii) as \cite[\lemw~7.21]{P06} from \cite[\propw~7.20]{P06}. See \cite[\S7.2]{P10}.
\end{idea}

\begin{proposition}[Pair bound of a raised tube {\cite[\propw~7.6]{P10}}]\label{II:p:pair}
Let $s^\flat_{\mathrm P}=\max\{s_3,s^\flat_{\mathrm N}\}$, where $s_3$ is the integer of \cite[\lemw~7.16]{P06}. There is $C_{\mathrm P}$, depending only on $q$, such that, for $J$ large enough, under~\eqref{II:e:param5}, for $t\ne t'$ in $\cG_{\mathsf u}$ of relative depth $k$ with $s=L_1-k\ge s^\flat_{\mathrm P}$,
\[\Ploc(\cA^g_t\cap\cA^g_{t'})\le C_{\mathrm P}(1+A)\,e^{2A+4x+4w}\,2^{-2L_1+k}L_1^{3/2}(s+1)^{-3/2}\times\begin{cases}(k+1)^{-5/4}&\text{if }p\le\frac12L_1,\\(k+1)^{-3/2}&\text{if }p>\frac12L_1.\end{cases}\]
\end{proposition}

\begin{idea}
The proof of \cite[\propw~7.22]{P06}: three regions according to the heights at $p$, which use only \cite[\lemw~7.16]{P06} (Lemma~\ref{II:l:terminal}), the identity $\mathfrak g'_p=\mathfrak g_p-(\mathfrak g_p-\mathfrak g'_p)$, the independence of the blocks $j>p$ under $\widehat\PP$, and the quantities $\mathfrak E_\lambda(z)$ of Lemma~\ref{II:l:pairtools}; Lemma~\ref{II:l:pairtools}(i) and $(h'+1)(p+1)\ge k+1$ conclude.
\end{idea}

Figure~\ref{II:f:pair} shows the three parts of a pair.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.255cm,y=0.5cm,font=\footnotesize]
\fill[figbleuclair!25] (0,-5.6) rectangle (12,3.6);
\fill[figgris!25] (12,-5.6) rectangle (23,3.6);
\fill[figorange!30] (39.3,-5.27) rectangle (40.7,-3.77);
\draw[figorange] (39.3,-5.27) rectangle (40.7,-3.77);
\draw[-{Latex[length=2mm]},black!70] (0,-5.6) -- (0,4.6) node[above] {$s_r$};
\draw[-{Latex[length=2mm]},black!70] (0,0) -- (44.5,0) node[right] {$r$};
\draw[densely dashed,figbleu,thick] plot[domain=0:40,samples=80] (\x,{3+0.75*ln((41-\x)/40)});
\draw[figbleu!70!black,thick] (0,0) -- (2,0.6) -- (4,0.1) -- (6,0.9) -- (8,1.2) -- (10,0.5) -- (12,1.1) -- (14,1.4) -- (16,0.7) -- (18,1.0) -- (20,0.4) -- (22,0.9) -- (24,0.0) -- (26,0.3) -- (28,-0.8) -- (30,-0.5) -- (32,-1.6) -- (34,-1.9) -- (36,-2.8) -- (38,-3.3) -- (40,-4.2);
\draw[figorange!85!black,thick] (20,0.4) -- (22,-0.6) -- (24,-0.2) -- (26,-1.2) -- (28,-1.0) -- (30,-2.1) -- (32,-1.8) -- (34,-2.9) -- (36,-3.1) -- (38,-3.9) -- (40,-4.6);
\fill[figbleu!70!black] (40,-4.2) circle (1.6pt);
\fill[figorange!85!black] (40,-4.6) circle (1.6pt);
\node[anchor=west,figbleu!70!black,inner sep=1pt] at (40.9,-3.95) {$t$};
\node[anchor=west,figorange!85!black,inner sep=1pt] at (40.9,-4.85) {$t'$};
\draw[dotted,black!60] (12,-5.6) -- (12,3.6);
\draw[dotted,black!60] (20,-5.6) -- (20,3.6);
\node[below] at (0,-5.6) {$g$};
\node[below] at (12,-5.6) {$g+p$};
\node[below] at (20,-5.6) {$g+k$};
\node[below] at (40,-5.6) {$L$};
\node[align=flush center] at (6,4.35) {prefix, $j\le p$};
\node[align=flush center] at (17.5,4.35) {buffer};
\node[align=flush center] at (32,4.35) {$s=L_1-k$ blocks};
\node[align=flush center,text width=2.9cm] at (6,-3.2) {$\mathfrak E_\lambda(z)$\\ (Lemma~\ref{II:l:pairtools})};
\node[align=flush center,text width=3.0cm] at (28,-4.1) {two almost independent tails};
\node[anchor=south,figbleu!80!black] at (36.5,1.9) {barrier};
\end{tikzpicture}
\caption{A pair $t\ne t'$ of a node, of relative depth $k$ (Proposition~\ref{II:p:pair}), schematically, in the coordinates $s_r$ of Figure~\ref{II:f:raised}. Up to the depth $k$ the blocks at $t$ and at $t'$ are almost equal, and the two paths are drawn together. On the blocks $j\le p=\max\{k-h',0\}$, their common weight $\mathfrak E_\lambda(z)$ is of order $(1+A)(p+1)^{-5/4}$ if $p\le\frac12L_1$ (early separation) and $(1+A)(p+1)^{-3/2}$ otherwise (late separation), by Lemma~\ref{II:l:pairtools}. The blocks between $p$ and slightly beyond $k$ form the buffer of \cite[\lemw~7.16]{P06}. Beyond it, the blocks at $t$ and at $t'$ are almost independent; each path must stay under the barrier and end in the terminal window. These factors give Proposition~\ref{II:p:pair}, which Theorem~\ref{II:t:sm} sums over $k$.}\label{II:f:pair}
\end{figure}

\begin{theorem}[Local second moment of a raised tube {\cite[\thmw~7.7]{P10}}]\label{II:t:sm}
There is $C^\flat_{\mathrm{sm}}$, depending only on $q$, such that, for $J$ large enough, every node $\mathsf u$ of generation $g$ and every $(A,x,w)$ satisfying~\eqref{II:e:param5},
\begin{cadre}
\[\Eloc\bigl(Z^g_{\mathsf u}\bigr)^2\le C^\flat_{\mathrm{sm}}\,(1+A+\sbr_g)\,e^{2x}.\]
\end{cadre}
\end{theorem}

\begin{idea}
The diagonal is $\Eloc Z^g_{\mathsf u}$, bounded by Theorem~\ref{II:t:pm}. Pairs with $s<s^\flat_{\mathrm P}$ are at most $2\cdot2^{L_1+s}$ in number and bounded by $\Ploc(\cA^g_t)$. For $s\ge s^\flat_{\mathrm P}$, $e^{2A+4x+4w}\le e^{24}e^{2x}$ and Proposition~\ref{II:p:pair}: if $p\le\frac12L_1$, $L_1^{3/2}(s+1)^{-3/2}\le8$ and $\sum_k(k+1)^{-5/4}\le5$; if $p>\frac12L_1$, $L_1^{3/2}(k+1)^{-3/2}\le2^{3/2}$ and $\sum_s(s+1)^{-3/2}\le2$. See \cite[\thmw~7.23]{P06}.
\end{idea}

\begin{corollary}[Raised tube: second moment and local probability {\cite[\corw~7.8]{P10}}]\label{II:c:sm}
For $J$ large enough, every node $\mathsf u$ of generation $g$, $1\le w\le2$ and $0\le y\le\frac18c_HJ^{1/4}-4$, with $(A,x)=(A_\circ+y,x_\circ-y)$,
\begin{cadre}
\[\Eloc\bigl(Z^g_{\mathsf u}\bigr)^2\le5e^2C^\flat_{\mathrm{sm}}\,(1+y)e^{-2y},\qquad\Ploc\bigl(Z^g_{\mathsf u}\ge1\bigr)\ge\frac{(0.99\,e^2c_{\mathrm{br}})^2}{5e^2C^\flat_{\mathrm{sm}}}\,(1+y)e^{-2y}.\]
\end{cadre}
\end{corollary}

\begin{proof}
$A=3+y\ge0$, $A+\sbr_g\le3.52+y\le\frac18c_HJ^{1/4}$ and $A+x=4$: this is~\eqref{II:e:param5}. As $1+A+\sbr_g\le4.52(1+y)$ and $e^{2x}=e^2e^{-2y}$, Theorem~\ref{II:t:sm} gives the first inequality. By Cauchy--Schwarz, $(\Eloc Z^g_{\mathsf u})^2\le\Eloc(Z^g_{\mathsf u})^2\,\Ploc(Z^g_{\mathsf u}\ge1)$; Corollary~\ref{II:c:raised} gives $\Eloc Z^g_{\mathsf u}\ge0.99\,e^2c_{\mathrm{br}}(1+y)e^{-2y}$; divide.
\end{proof}

\subsection{The weighted counter of a raised tube}\label{II:ss:weight5}

Corollary~\ref{II:c:sm} gives the lower bound $(1+y)e^{-2y}$ in the local model, for one node; this subsection and the next give it under $\PP_D$, on the whole macroscopic window, through a weighted counter.

For $A,x\in\RR$ put
\begin{equation}\label{II:e:a}
\mathsf a(A,x)=(1+A)\,e^{2x}.
\end{equation}
The statements of \S\S\ref{II:ss:pm5}--\ref{II:ss:sm5} and of \S\S\ref{II:ss:tube}--\ref{II:ss:moments} concern the local model and objects defined from the single integer $J$; their thresholds depend only on $(q,g)$, so they hold at the rank $J+m$ for every integer $m\ge0$, with $L+m$ and $L_1+m$ in place of $L$ and $L_1$, the grids and nodes being preserved (Lemma~\ref{II:l:grid}(iv)). In this subsection and the next, \enquote{$J$ large enough} means $J\ge J^c_0(q,g)$, where $J^c_0(q,g)\ge J^\flat_0(q,g)$ is an integer such that every $J\ge J^c_0(q,g)$ satisfies
\begin{equation}\label{II:e:Jc}
\tfrac1{16}c_HJ^{1/4}+2\le\tfrac18c_HJ^{1/4},\qquad J^{3/2}\exp\Bigl(-\frac12\Bigl(\frac1{32}c_HJ^{1/4}-1.9\Bigr)_+^2\Bigr)\le1 .
\end{equation}
Put
\begin{equation}\label{II:e:Kflat}
\begin{gathered}
K^\flat=\max\Bigl\{37\,700,\ \bigl(2.1\,e^2(C_H+1)+2.04\,e^{-2}C^\flat_{\mathrm{sm}}\bigr)e^{52\,207}\Bigr\},\\
\Xi^\flat(c)=K^\flat\exp\bigl(K^\flat c\log(2+c)\bigr)\quad(c\ge0);
\end{gathered}
\end{equation}
$\Xi^\flat$ is increasing and depends only on $q$.

\begin{lemma}[Insertion of blocks at the top, raised tube {\cite[\lemw~8.2]{P10}}]\label{II:l:insert5}
Let $A\ge0$ and $x$ be reals with $A+x\ge1$, $c\ge0$, $m$ an integer with $c+1\le m\le L_1$, and $\kappa=\frac34\log(1+\frac m{L_1})\in[0,0.52]$. Let $y\in\fA(A,x+c,1)$ be a path of rank $J$, and $y_{L+i}$, $1\le i\le m$, reals with $y_{L+i}-v\in\frac{c-\kappa}m+[0,\frac1m]$. Then $(y_j)_{g<j\le L+m}$ lies in the tube $\fA(A+\kappa,x-1,2)$ of rank $J+m$, and $\lvert y_{L+i}\rvert\le3$.
\end{lemma}

\begin{idea}
The proof of Lemma~\ref{II:l:insert}, in which $A\in[2,5]$ and $x\in[0.9,2]$ are replaced by $A+x\ge1$, $A\ge0$: the inserted part stays below $\sbr_L+A$, and $A+\kappa+\sbr^{(J+m)}_{L+i}\ge A+\sbr_L$.
\end{idea}

\begin{proposition}[Stability in terminal depth, raised tube {\cite[\propw~8.3]{P10}}]\label{II:p:depth5}
For $J$ large enough, let $A\ge0$ and $x$ be reals with $1\le A+x\le8$ and $A+\sbr_g+2\le\frac18c_HJ^{1/4}$, $c,c'\ge0$, $t\in\cG$ and $\mathsf u$ a node of generation $g$. Then
\begin{cadre}
\begin{gather*}
\Ploc\bigl(\cA^g_t(A,x+c,1)\bigr)\le\mathsf a(A,x)\,2^{-L_1}\,\Xi^\flat(c),\\
\sum_{\substack{t,t'\in\cG_{\mathsf u}\\t\ne t'}}\Ploc\bigl(\cA^g_t(A,x+c,1)\cap\cA^g_{t'}(A,x+c',1)\bigr)\le\mathsf a(A,x)\,\Xi^\flat(c+c').
\end{gather*}
\end{cadre}
\end{proposition}

\begin{idea}
The proof of Proposition~\ref{II:p:depth}, with Lemma~\ref{II:l:insert5}, Theorem~\ref{II:t:pm} and Theorem~\ref{II:t:sm} at the rank $J+m$ in place of Lemma~\ref{II:l:T3}(b), (c): the triple $(A+\kappa,x-1,2)$ satisfies~\eqref{II:e:hyp4} and~\eqref{II:e:param5} at that rank, with $1+A+\kappa+\sbr^{(J+m)}_g\le2.04(1+A)$. If $m>L_1$, the bounds exceed the trivial ones, since $\mathsf a(A,x)\ge e^{2-J^{1/4}/4}$.
\end{idea}

Let $\mathsf n^\flat_0\ge1$ be an integer with $K^\flat(\tilde n+2)\log(\tilde n+4)\le\frac14\tilde n^2$ for every integer $\tilde n\ge\mathsf n^\flat_0$, and put
\begin{equation}\label{II:e:K1flat}
\begin{gathered}
C^\flat_+=\mathsf n^\flat_0\,\Xi^\flat(\mathsf n^\flat_0+2)+5K^\flat,\\
K^\flat_1=\max\Bigl\{8,\ 1.54\,e^2(C_H+1)e^{1/8}+10\,C^\flat_+e^{(\mathsf n^\flat_0+1)^2/8},\ 6.5\,e^2(C_H+1)\Bigr\}.
\end{gathered}
\end{equation}

\begin{proposition}[An increment far from its value, raised tube {\cite[\propw~8.4]{P10}}]\label{II:p:incr5}
For $J$ large enough, let $A\ge0$ and $x$ be reals with $1\le A+x\le8$ and $A+\sbr_g\le\frac1{16}c_HJ^{1/4}$, $t\in\cG$, $g<j\le L$ and $a\ge0$. Then
\begin{cadre}
\begin{gather*}
\Ploc\bigl(\cA^g_t(A,x,1)\cap\{\zeta_j(t)>a\}\bigr)\le K^\flat_1\,\mathsf a(A,x)\,2^{-L_1}e^{-a^2/K^\flat_1},\\
\Ploc\bigl(\cA^g_t(A,x,1)\cap\{\zeta_j(t)<-a\}\bigr)\le K^\flat_1\,\mathsf a(A,x)\,2^{-L_1}(1+a)e^{-4a}.
\end{gather*}
\end{cadre}
\end{proposition}

\begin{idea}
The proof of Proposition~\ref{II:p:incr}, with Proposition~\ref{II:p:depth5} in place of Proposition~\ref{II:p:depth}, Theorem~\ref{II:t:pm} for $\Ploc(\cA^g_t(A,x,1))\le1.54\,e^2(C_H+1)\,\mathsf a(A,x)2^{-L_1}$, and~\eqref{II:e:Jc} in place of~\eqref{II:e:Jtr} for the large values of $c$; both arguments use only the barrier and the terminal window, not the values of $(A,x)$.
\end{idea}

\textbf{Constants.} In this subsection and the next we fix
\begin{equation}\label{II:e:cst5}
\mathsf N=2,\qquad C_\flat=\max\bigl\{1,\ 12\max\{C_a,C_b\}\bigr\},\qquad C_\circledast=1000\,K^\flat+12\,010,
\end{equation}
and a real $K_A\ge1$ with
\begin{equation}\label{II:e:KA5}
4e^2K^\flat_1\sum_{d\ge0}\Bigl[e^{-(K_A(1+d)-1)^2/K^\flat_1}+K_A(1+d)\,e^{-4(K_A(1+d)-1)}\Bigr]\le\tfrac14c_{\mathrm{br}} ;
\end{equation}
the left-hand side tends to $0$ as $K_A\to\infty$. The integer $g$ satisfies~\eqref{II:e:gcond} for $(K_A+1,C_\flat,C_\circledast,\mathsf N)$; the three conditions of~\eqref{II:e:gcond} being increasing in the constant, it satisfies them for every $K\in[1,K_A+1]$, in particular for $K_A$ and $K_A+\rho_\oplus$, as $\rho_\oplus\le1$. The hypotheses of \S\ref{II:ss:moments} are in force: $C_\circledast\ge26$, \eqref{II:e:hyp7}, \eqref{II:e:gsharp} (as $g\ge g_*\ge g_\sharp$, proof of Proposition~\ref{II:p:branch}) and~\eqref{II:e:Cflat}. A triple $(A,x,w)$ satisfies $(\mathrm H^\flat)$ if
\begin{equation}\label{II:e:Hflat}
A\ge1,\qquad A+x=4,\qquad1+2\rho_{\mathrm{tol}}\le w\le2-2\rho_{\mathrm{tol}},\qquad A+1+\sbr_g\le\tfrac1{16}c_HJ^{1/4}.
\end{equation}
For $K\ge1$, $Z^K_\loc$ is the local counter $Z^{\mathbb U(A,x,w;K)}_\loc$ of Definition~\ref{II:d:raised} for $\cG'=\cG_{\mathsf u}$, and $Z_\loc=Z^{K_A}_\loc$.

\begin{lemma}[Pointwise lower bound for the weight {\cite[\lemw~8.5]{P10}}]\label{II:l:minQ5}
Let $(A,x,w)$ with $w>2\rho_{\mathrm{tol}}$, and $y\in\fA(A-\rho_{\mathrm{tol}},x+\rho_{\mathrm{tol}},w-2\rho_{\mathrm{tol}})$ with $\lvert y_j\rvert\le A_j-1$ for every $g<j\le L$. Then $\mathsf Q^{\mathbb U(A,x,w)}(y)\ge1-\varepsilon_\star$.
\end{lemma}

\begin{proof}
This is the proof of Lemma~\ref{II:l:minQ} with $(A,x,w)$ in place of $(A_\circ,x_\circ,w_\circ)$: the box $\prod_j[y_j-\Delta_j^{-1},y_j]$ lies in $\mathbb U(A,x,w)$ by Lemma~\ref{II:l:deform}(ii), and Lemmas~\ref{II:l:kernelF}(c) and~\ref{II:l:epsstar} conclude.
\end{proof}

\begin{lemma}[One point, off the window {\cite[\lemw~8.6]{P10}}]\label{II:l:omega5}
Let $K$ be as in Lemma~\ref{II:l:readK}, $g<j\le L$, $t\in\cG$ and $a$ real with $\lvert a\rvert\le A^K_j$. Let $\delta=\zeta_j(t)-a$, $\omega^{t,\circ}_j(a)=\Eloc[k_j(\delta)\ind_{\{\delta\in\cU_j^+\}}]$ and $\omega^{t,\times}_j(a)=\omega^t_j(a)-\omega^{t,\circ}_j(a)$. Then $0\le\omega^{t,\times}_j(a)\le\Delta_j^2e^{-\Delta_j^{18}}$.
\end{lemma}

\begin{proof}
$\omega^{t,\times}_j(a)=\Eloc[k_j(\delta)\ind_{\{\delta\notin\cU_j^+\}}]\ge0$. On $\{\lvert\delta\rvert\le\Delta_j^{120},\ \delta\notin\cU_j^+\}$, $k_j(\delta)\le\Delta_j\varepsilon_{\Delta_j}$ by Lemma~\ref{II:l:kernelF}(b). On $\{\lvert\delta\rvert>\Delta_j^{120}\}$, $k_j\le1+k_j^2$, and Lemma~\ref{II:l:far}(ii), valid for $\lvert a\rvert\le A^K_j$ by Lemma~\ref{II:l:readK}(i), bounds the contribution by $e^{-\Delta_j^{200}}$. By Lemma~\ref{II:l:sizes}(iii), the sum is at most $\frac12e^{-\Delta_j^{18}}\le\Delta_j^2e^{-\Delta_j^{18}}$.
\end{proof}

\begin{theorem}[Moments of the weight, raised tube {\cite[\thmw~8.7]{P10}}]\label{II:t:moments5}
For $J$ large enough, let $(A,x,w)$ satisfy $(\mathrm H^\flat)$, and $\mathsf a=\mathsf a(A,x)$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item For every $t\in\cG$, $\Eloc\mathsf Q^{\mathbb U(A,x,w)}\bigl((\zeta_j(t))_j\bigr)\ge0.72\,c_{\mathrm{br}}\,\mathsf a\,2^{-L_1}$; in particular $\Eloc Z_\loc\ge0.72\,c_{\mathrm{br}}\,\mathsf a$.
\item $\Eloc[Z_\loc^2]\le C^\flat_2\,\mathsf a$, with $C^\flat_2=1.6\,C^\flat_{\mathrm{sm}}+4.1\,K^\flat e^{-2}$.
\item For every $K\in[1,K_A+1]$, $\Eloc Z^K_\loc\le C^\flat_1\,\mathsf a$, with $C^\flat_1=1.01\bigl(1.55\,e^4(C_H+1)+4K^\flat e^{-2}\bigr)$.
\end{enumerate}
\end{theorem}

\begin{idea}
The proof of Theorem~\ref{II:t:moments} for the tube $(A,x,w)$, with the shrunk and widened triples $(A\mp\rho_{\mathrm{tol}},x\pm\rho_{\mathrm{tol}},w\mp2\rho_{\mathrm{tol}})$, which satisfy~\eqref{II:e:hyp4} and~\eqref{II:e:param5}. (i) Lemma~\ref{II:l:minQ5}, Theorem~\ref{II:t:pm} for the main term ($0.98\,c_{\mathrm{br}}\mathsf a2^{-L_1}$) and Proposition~\ref{II:p:incr5} with~\eqref{II:e:KA5} for the loss ($\frac14c_{\mathrm{br}}\mathsf a2^{-L_1}$). (ii) The decomposition of Theorem~\ref{II:t:moments}(iii): the term where all kernels are in $\cU_j^+$ is bounded by Theorem~\ref{II:t:sm}, the others by Propositions~\ref{II:p:neg} and~\ref{II:p:depth5}. (iii) The same decomposition for one point, with Lemma~\ref{II:l:omega5}, Theorem~\ref{II:t:pm}, Propositions~\ref{II:p:neg} and~\ref{II:p:depth5} and, for the radii $A^K_j$, Lemma~\ref{II:l:readK}(i).
\end{idea}

\subsection{The lower bound on the macroscopic window}\label{II:ss:mac}

\textbf{Constants.} With the constants of~\eqref{II:e:cst5}, \eqref{II:e:KA5} and the integer $g$ of \S\ref{II:ss:weight5}, put $\delta_\star=\max\{11841,g\}$, $C^\sharp_F=8\sqrt{\log\delta_\star}+39K_A$,
\begin{equation}\label{II:e:CE5}
C_E=\mathsf r_E=\max\{1,\ 3C^\sharp_F\},
\end{equation}
let $\nu_0$ be the least integer $\ge1$ with $1.001\,C^\flat_1q^{-\nu_0}/(2(\nu_0+1))\le0.18\,c_{\mathrm{br}}$, and $\mathsf c_\star=\mathsf c_\star(\frac32)$ of~\eqref{II:e:cstar} for these values of $C_E$ and $\nu_0$. Put
\begin{equation}\label{II:e:cfin}
c(q)=\frac{0.06\,c_{\mathrm{br}}^2\,e^{-2\mathsf c_\star}}{C^\flat_2},\qquad\ymac(n)=\tfrac1{16}c_HJ^{1/4}-\mathsf c_\star-7\quad(J=J_n-\delta_\star).
\end{equation}
Finally $n_b(q)$ is the least integer such that every $n\ge n_b(q)$ satisfies: $n\ge n_a(q,g)$; $J\ge J^c_0(q,g)$; \eqref{II:e:hyp7}, that is $L_1\ge3$, $J\ge J^\circ_0(q,g)$ and $J\ge\max\{2i_0,g^{10}\}$; \eqref{II:e:J34}; and $q^{-n/3}\le0.031\,c_{\mathrm{br}}\,e^{-2\mathsf c_\star-J^{1/4}}$. Each condition holds for all large $n$, as $J=J_n-\delta_\star\to\infty$ and $J^{1/4}=o(n)$. All these quantities depend only on $q$. Since $c_H=2^{-1/4}$ (Lemma~\ref{II:l:high}) and $J_n=\lfloor\log_2n\rfloor$, $\ymac(n)\sim2^{-17/4}(\log_2n)^{1/4}$.

\begin{theorem}[Lower bound on the macroscopic window {\cite[\thmw~8.8]{P10}}]\label{II:t:mac}
Let $q$ be a power of an odd prime. For every integer $n\ge n_b(q)$, even or odd, and every real $y$ with $0\le y\le\ymac(n)$,
\begin{cadre}
\[\PP_D\Bigl(\max_{\tau\in\Imac}\log\bigl\lvert L(\tfrac12+i\tau,\chi_D)\bigr\rvert>m_n+y\Bigr)\ge c(q)\,(1+y)\,e^{-2y}.\]
\end{cadre}
\end{theorem}

\begin{proof}
\emph{The tube.} Let $x=-y-\mathsf c_\star$, $A=4-x=4+y+\mathsf c_\star$ and $w=\frac32$. As $y\le\ymac(n)$, $A+1+\sbr_g+\rho_\oplus\le5.53+y+\mathsf c_\star\le\frac1{16}c_HJ^{1/4}$; and $1+2\rho_{\mathrm{tol}}\le\frac32$, $\frac32+2\rho_\oplus\le2-2\rho_{\mathrm{tol}}$. So $(A,x,w)$ and $(A+\rho_\oplus,x-\rho_\oplus,w+2\rho_\oplus)$ satisfy $(\mathrm H^\flat)$. Let $\mathsf a=\mathsf a(A,x)=(5+y+\mathsf c_\star)e^{-2\mathsf c_\star}e^{-2y}$.

\emph{The reduction.} By the choice of $n_b(q)$, the hypotheses of \S\ref{II:ss:weight5} hold for the integer $J=J_n-\delta_\star$, and so does the setting of \S\ref{II:ss:red5}: $g$ satisfies~\eqref{II:e:gcond} for $(K_A,C_\flat,C_\circledast,\mathsf N)$, $L_1\ge2$, $\cG'=\cG_{\mathsf u}$ for a node $\mathsf u$ of generation $g$, $\mathsf r_E=C_E\ge1$, $\mathsf m_E=0$, $\nu_0\ge1$. As $n\ge n_a(q,g)$ and $x=-y-\mathsf c_\star(w)$, Theorem~\ref{II:t:red} bounds the probability of the statement from below by $((\bar a)_+)^2/(\Eloc[Z_\loc^2]+q^{-n/3})$, with the quantity $\bar a$ of that theorem.

\emph{The moments.} By Theorem~\ref{II:t:moments5}(i), $\Eloc Z_\loc\ge0.72\,c_{\mathrm{br}}\,\mathsf a$. By Lemma~\ref{II:l:readK}(ii) and Proposition~\ref{II:p:defect}(i), $C_F\le C^\sharp_F$, so $C_F^2/\mathsf r_E^2\le\frac19$ and $\Eloc\mathrm{Def}_\loc\le(0.69/31^3+\frac19)\Eloc Z_\loc\le0.12\,\Eloc Z_\loc$, as $g\ge32$. By Definition~\ref{II:d:raised}, $Z^\oplus_\loc=Z^{K_A+\rho_\oplus}_\loc$ for the triple $(A+\rho_\oplus,x-\rho_\oplus,w+2\rho_\oplus)$; Theorem~\ref{II:t:moments5}(iii) with $K=K_A+\rho_\oplus$ gives $\Eloc Z^\oplus_\loc\le C^\flat_1\,\mathsf a(A+\rho_\oplus,x-\rho_\oplus)\le1.001\,C^\flat_1\,\mathsf a$. By the choice of $\nu_0$, $\frac{q^{-\nu_0}}{2(\nu_0+1)}\Eloc Z^\oplus_\loc\le0.18\,c_{\mathrm{br}}\,\mathsf a\le\frac14\Eloc Z_\loc$. By Theorem~\ref{II:t:moments5}(ii), $\Eloc[Z^2_\loc]\le C^\flat_2\,\mathsf a$.

\emph{The remainders.} As $y\le\ymac(n)\le\frac12J^{1/4}$, $\mathsf a\ge e^{-2\mathsf c_\star}e^{-2y}\ge e^{-2\mathsf c_\star-J^{1/4}}$; by the choice of $n_b(q)$, $3q^{-n/3}\le0.093\,c_{\mathrm{br}}\,\mathsf a\le0.13\,\Eloc Z_\loc$, and $q^{-n/3}\le C^\flat_2\,\mathsf a$, as $C^\flat_2\ge4.1\,K^\flat e^{-2}\ge1$.

\emph{Conclusion.} The numerator is at least $((1-0.12-0.25-0.13)\Eloc Z_\loc)^2\ge(0.36\,c_{\mathrm{br}}\,\mathsf a)^2$, and the denominator at most $2C^\flat_2\,\mathsf a$. The probability is therefore at least $\frac{0.1296}2c_{\mathrm{br}}^2\mathsf a/C^\flat_2\ge0.06\,c_{\mathrm{br}}^2e^{-2\mathsf c_\star}(1+y)e^{-2y}/C^\flat_2$, as $5+y+\mathsf c_\star\ge1+y$.
\end{proof}

\begin{corollary}[Bracketing {\cite[\corw~8.9]{P10}}]\label{II:c:bracket}
Let $q$ be a power of an odd prime. There is $C(q)$ such that, for every $n\ge n_b(q)$ and every $1\le y\le\ymac(n)$,
\begin{cadre}
\[c(q)\,(1+y)\,e^{-2y}\le\PP_D\Bigl(\max_{\tau\in\Imac}\log\bigl\lvert L(\tfrac12+i\tau,\chi_D)\bigr\rvert>m_n+y\Bigr)\le C(q)\,(1+y)\,e^{-2y}.\]
\end{cadre}
\end{corollary}

\begin{proof}
The lower bound is Theorem~\ref{II:t:mac}. The upper bound is \cite[\thmw~1.1(c)]{PI}, valid for every $n\ge2$ and every $y\ge1$; the maximum over $\Imac$ is the supremum there.
\end{proof}


\section{The central-point anomaly}\label{II:sec:central}

This section shows that $\PP_D(\sM_n>m_n+y)\ge c_\sharp(q)\,e^{-y}$ for $n\ge n_c(q)$ and $1\le y\le\frac N{10}$ (Theorem~\ref{II:t:period}), following \cite{P10bis}. With the upper bound of Paper~I, the upper tail over the whole period is bracketed up to the factor $1+y$ (Corollary~\ref{II:c:period}): at the central point, the exponent of the tail is $1$ instead of $2$.

The proof transposes to the local model of $\FF_q[t]$ the method of \cite{MIN}, written for $\mathrm{USp}(2N)$. The event is decomposed according to the first passage of the central walk $\sZ_k$ of \S\ref{II:ss:walk} above a level $\alpha$ close to $y$ (\S\ref{II:ss:passage}); \S\ref{II:ss:euler} shows that this walk is, up to a bounded error and a divisor term, the logarithm of the martingale of the Euler product. On the event $\{\tau_\alpha=k\}$, the field carried by the primes of degree at most $\bar d_k$ is bounded from below on the whole dyadic window $W_{k+3}$ (\S\ref{II:ss:coarse}), and the event is approximated by a polynomial weight $\mathfrak w_k$ (\S\ref{II:ss:weights6}). The primes of degree in $]\bar d_k,M]$ carry the fine counters (\S\ref{II:ss:fine}), read in the window $W_{k+3}$ with thresholds that do not depend on $k$ (family F1, \S\ref{II:ss:families}). A weighted Paley--Zygmund inequality, uniform in $k$, and an inclusion in which the terms in $k$ cancel conclude (\S\ref{II:ss:inclusion}). Figure~\ref{II:f:plan6} shows the organisation of the proofs.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize,
  bx/.style={draw=black!70,rounded corners=2pt,fill=figbleuclair!25,align=flush center,
             text width=6.6cm,minimum height=1.05cm,inner sep=2.5pt},
  ent/.style={draw=black!70,fill=black!6,align=flush center,text width=14.4cm,
             minimum height=0.75cm,inner sep=2.5pt},
  th/.style={bx,fill=figbleu!22,draw=figbleu,line width=0.8pt},
  lg/.style={th,text width=14.4cm},
  fl/.style={-latex,black!75,line width=0.5pt}]
\node[ent] (e) at (7.4,0) {Setting, walk and windows (\S\S\ref{II:ss:fromI}--\ref{II:ss:sign})\,; squares term (Proposition~\ref{II:p:squares})\,; uniform reading (\S\ref{II:ss:families})};
\node[font=\normalsize\scshape,anchor=west] at (3.75,-0.95) {coarse part};
\node[font=\normalsize\scshape,anchor=east] at (11.05,-0.95) {fine part};
\node[bx] (l1) at (3.55,-1.95) {\S\ref{II:ss:passage}\,: first passage (Proposition~\ref{II:p:passage})\\ $\cpp e^{-\alpha}\le\Ploc(\tau_\alpha\le k_\star)\le e^{-\alpha}$};
\node[bx] (l2) at (3.55,-3.45) {\S\ref{II:ss:coarse}\,: coarse field on the window $W_{k+3}$\\ (Lemmas~\ref{II:l:window6} to~\ref{II:l:inter})};
\node[th] (l3) at (3.55,-4.95) {\S\ref{II:ss:weights6}\,: weights $\mathfrak w_k$\,; $\Sigma_{\mathfrak w}\ge\frac78\cpp e^{-\alpha}$\,; remainders $\le\frac1{100}\cpp e^{-\alpha}$, and $\le\frac1{100}\Sigma_{\mathfrak w}$ for $h^{\mathrm{int}}_k$ (Theorem~\ref{II:t:balance})};
\node[bx] (r1) at (11.25,-1.95) {\S\ref{II:ss:families}\,: uniform reading in $W_j$, $j=k+3$\\ $J\ge J^\sharp_0(q,g)$ (Proposition~\ref{II:p:uniform})};
\node[th] (r2) at (11.25,-3.45) {\S\ref{II:ss:fine}\,: fine counters\,; $\delta_{\mathrm f}=\frac1{20}$, $\eta'_{\mathrm f}=\frac1{10}$\\ independent of $n$ and $k$ (Lemma~\ref{II:l:finemom})};
\node[th,lg] (m1) at (7.4,-6.55) {\S\ref{II:ss:inclusion}\,: transfer, weighted Paley--Zygmund, uniform in $k$ (Proposition~\ref{II:p:PZ6})\\ $\EE_D[\mathfrak w_k\ind_{F_k}]\ge\frac45\Eloc\mathfrak w_k-2c_{\mathrm{br}}^{-2}q^{-2n/5}$ for $0\le k\le k_\star$};
\node[th,lg] (m2) at (7.4,-8.05) {inclusion (Lemma~\ref{II:l:inclusion})\,; Theorem~\ref{II:t:period} and Corollary~\ref{II:c:period}\\ $\PP_D(\sM_n>m_n+y)\ge c_\sharp(q)\,e^{-y}$ for $n\ge n_c(q)$ and $1\le y\le\frac N{10}$};
\draw[fl] (e.south-|l1.north) -- (l1.north);
\draw[fl] (e.south-|r1.north) -- (r1.north);
\draw[fl] (l1) -- (l2);
\draw[fl] (l2) -- (l3);
\draw[fl] (r1) -- (r2);
\draw[fl] (l3.south) -- (l3.south|-m1.north);
\draw[fl] (r2.south) -- (r2.south|-m1.north);
\draw[fl] (m1) -- (m2);
\end{tikzpicture}
\caption{Organisation of the proofs of this section, after \cite[\figw~A]{P10bis}. The left column treats, in the local model, the primes of degree at most $\bar d_k$: first passage of the central walk at the rank $k$, lower bound for the coarse field on the window $W_{k+3}$, weights $\mathfrak w_k$ and their masses. The right column treats the primes of degree in $]\bar d_k,M]$: the statements of \S4 read in the window $W_{k+3}$, with thresholds and constants independent of $k$. The two columns meet in the weighted Paley--Zygmund inequality, then in the inclusion. Subsection~\ref{II:ss:euler} (the Euler martingale) explains the mechanism at the central point; it is not used by the other boxes.}\label{II:f:plan6}
\end{figure}

\subsection{The central walk and its first passage}\label{II:ss:passage}

Throughout this section we use the central walk of \S\ref{II:ss:walk}: the forms $\sB_i$, $\sS_k$, the sums $s_i$, $\bar s_i$, $\varrho_i$, $\sv_k$ of~\eqref{II:e:walk}, the functions $f_P$, the numbers $u_P=\lvert P\rvert^{-1/2}$, $\Lambda_i$, $\Lambda_{\le k}$, the walk $\sZ_k$ of~\eqref{II:e:Z}, the $\sigma$-fields $\cF_k$ and the first passage times $\tau_\alpha$. The local model lives on $\Omega_n$. Two classical inequalities take the place of the Gaussian law of the blocks.

\begin{lemma}[Hoeffding, Khintchine {\cite[\thmw~2 and its proof]{Hoe63}}, {\cite{Kh23}}, {\cite[\lemw~9.1]{EXP}}]\label{II:l:HK}\mbox{}
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item If a random variable $X$ is centred, with values in an interval of length $\lambda_X$, then $\log\EE e^{sX}\le\frac18s^2\lambda_X^2$ for $s\in\RR$. If $X_1,\dots,X_r$ are independent, $X_k$ with values in an interval of length $\lambda_k$, and $S=\sum_kX_k$, then $\PP(S-\EE S\ge x)\le\exp(-2x^2/\sum_k\lambda_k^2)$ for $x\ge0$.
\item If the $\eta_k$ are independent, symmetric, with $\lvert\eta_k\rvert\le1$, and $\mathsf X=\sum_kc_k\eta_k$ is a finite sum, then $\EE\mathsf X^{2r}\le(2r-1)!!\,s^{2r}\le r^rs^{2r}$ for every integer $r\ge1$, where $s^2=\sum_kc_k^2$.
\end{enumerate}
\end{lemma}

\begin{idea}
(i) By convexity, $e^{sx}$ lies below its chord on the interval, and the logarithm of the resulting two-point moment generating function is at most $\frac18s^2\lambda_X^2$ (Hoeffding's lemma); Markov's inequality for $e^{sS}$, optimised in $s$, gives the tail. (ii) In the expansion of $\mathsf X^{2r}$, the terms with an odd power of some $\eta_k$ have mean zero, and $\EE\eta_k^{2m}\le1\le(2m-1)!!=\EE G^{2m}$ for a standard Gaussian $G$; hence $\EE\mathsf X^{2r}\le\EE(sG)^{2r}=(2r-1)!!\,s^{2r}$, and $(2r-1)!!\le r^r$ by the inequality of arithmetic and geometric means.
\end{idea}

\begin{lemma}[One prime {\cite[\lemw~2.1]{P10bis}}]\label{II:l:oneprime}
Let $P$ be a prime. For $s\in\RR$,
\[f_P(s)=\log\frac{1+\lvert P\rvert\cosh s}{\lvert P\rvert+1},\qquad f'_P(s)=\frac{\lvert P\rvert\sinh s}{1+\lvert P\rvert\cosh s},\qquad f''_P(s)=\frac{\lvert P\rvert\cosh s+\lvert P\rvert^2}{(1+\lvert P\rvert\cosh s)^2}.\]
For $\lvert s\rvert\le\lvert P\rvert^{-1/2}$,
\begin{equation}\label{II:e:fpp}
\tfrac12\le f''_P(s)\le\frac{\lvert P\rvert}{\lvert P\rvert+1},\qquad f''_P(s)\ge\frac{\lvert P\rvert}{\lvert P\rvert+1}-\frac6{5\lvert P\rvert}.
\end{equation}
Consequently $f_P(u_P)$ and $u_Pf'_P(u_P)-f_P(u_P)$ lie in $\bigl[\frac1{2(\lvert P\rvert+1)}-\frac3{5\lvert P\rvert^2},\ \frac1{2(\lvert P\rvert+1)}\bigr]$, and $\frac12u_P\le f'_P(u_P)\le u_P$.
\end{lemma}

\begin{proof}
\emph{Formulas.} $\Eloc e^{s\xi_P}=\frac1{\lvert P\rvert+1}+\frac{\lvert P\rvert}{\lvert P\rvert+1}\cosh s$; differentiate twice, using $\cosh^2-\sinh^2=1$.

\emph{Upper bound.} Let $\phi(c)=\frac{\lvert P\rvert c+\lvert P\rvert^2}{(1+\lvert P\rvert c)^2}$, so that $f''_P(s)=\phi(\cosh s)$. For $c\ge1$, $\phi'(c)=\frac{\lvert P\rvert(1-\lvert P\rvert c-2\lvert P\rvert^2)}{(1+\lvert P\rvert c)^3}<0$; hence $f''_P(s)\le\phi(1)=\frac{\lvert P\rvert}{\lvert P\rvert+1}$.

\emph{Lower bound.} As $\frac{s^{2m}}{(2m)!}\le\frac{s^2}2\cdot\frac{s^{2m-2}}{(2m-2)!}$ for $m\ge1$, $\cosh s-1\le\frac{s^2}2\cosh s$. For $s^2\le\lvert P\rvert^{-1}\le\frac13$, $\cosh s\le\cosh(3^{-1/2})\le1.172$, so $\lvert P\rvert\cosh s\le\lvert P\rvert+0.586$ and
\[f''_P(s)\ge\psi_P(\lvert P\rvert),\qquad\psi_P(z)=\frac{z(z+1)}{(z+1.586)^2}.\]
The logarithmic derivative of $\psi_P$ is $\frac1z+\frac1{z+1}-\frac2{z+1.586}>0$; hence $\psi_P(\lvert P\rvert)\ge\psi_P(3)\ge0.57\ge\frac12$. Moreover
\[\frac z{z+1}-\psi_P(z)=\frac z{z+1}\cdot\frac{0.586\,(2z+2.586)}{(z+1.586)^2}\le\frac{1.172}z,\]
as $z(2z+2.586)\le2(z+1.586)^2$. This gives~\eqref{II:e:fpp}.

\emph{Consequences.} As $f_P(0)=f'_P(0)=0$, $f_P(u)=\int_0^u(u-s)f''_P(s)\,ds$ and $uf'_P(u)-f_P(u)=\int_0^usf''_P(s)\,ds$; both weights have integral $\frac{u^2}2=\frac1{2\lvert P\rvert}$ at $u=u_P$. By~\eqref{II:e:fpp}, both integrals lie between $\frac1{2\lvert P\rvert}(\frac{\lvert P\rvert}{\lvert P\rvert+1}-\frac6{5\lvert P\rvert})$ and $\frac1{2\lvert P\rvert}\cdot\frac{\lvert P\rvert}{\lvert P\rvert+1}$. Finally $f'_P(u_P)=\int_0^{u_P}f''_P$ and $\frac12\le f''_P\le1$.
\end{proof}

\begin{lemma}[Blocks {\cite[\lemw~2.2]{P10bis}}]\label{II:l:blocks}\mbox{}
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item For $i\ge0$: $\frac13\le\bar s_i\le1$, $\frac34\bar s_i\le s_i\le\bar s_i$ and $\bar s_i-s_i\le\varrho_i$; moreover $\sum_{i\ge0}\varrho_i\le\log\frac32\le0.406$.
\item For $k\ge0$: $kv-2.14\le\sv_k\le\sigma^2(\sS_k)\le kv+1$ and $\sigma^2(\sS_k)\le\sv_k+0.406$.
\item For $i\ge0$: $\frac12s_i-\frac35\varrho_i\le\Lambda_i\le\frac12s_i$. For $k\ge0$: $\frac12\sv_k-0.25\le\Lambda_{\le k}\le\frac12\sv_k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\bar s_0=N_q(1)q^{-1}=1$. The reducible monic polynomials of degree $2$ are the $q$ squares $(t-a)^2$ and the $\frac{q(q-1)}2$ products $(t-a)(t-b)$, $a\ne b$; hence $N_q(2)=\frac{q^2-q}2$ and $\bar s_1=\frac{q-1}{2q}\ge\frac13$. By~\eqref{II:e:Nq}, $N_q(d)q^{-d}\ge\frac1d(1-2q^{-d/2})$; hence $\bar s_2\ge\frac13(1-2\cdot3^{-3/2})+\frac14(1-2\cdot3^{-2})\ge0.39$. For $i\ge3$, $d\ge5$ and $1-2q^{-d/2}\ge0.87$, and $\sum_{2^{i-1}<d\le2^i}\frac1d\ge\log\frac{2^i+1}{2^{i-1}+1}\ge\log\frac95\ge0.58$; hence $\bar s_i\ge0.5$. For $i\ge1$, $\bar s_i\le\sum_{2^{i-1}<d\le2^i}\frac1d\le v$ by~\eqref{II:e:Nq}. As $\lvert P\rvert\ge3$, $\frac1{\lvert P\rvert+1}\ge\frac34\cdot\frac1{\lvert P\rvert}$, and $\bar s_i-s_i=\sum_{P\in\cD_i}\frac1{\lvert P\rvert(\lvert P\rvert+1)}\le\varrho_i$. Finally, by~\eqref{II:e:Nq}, $\sum_{i\ge0}\varrho_i=\sum_P\lvert P\rvert^{-2}\le\sum_{d\ge1}\frac{q^{-d}}d=-\log(1-q^{-1})\le\log\frac32$.

(b) The blocks $\cD_i$, $i\le k$, partition the primes of degree at most $2^k$; hence $\sigma^2(\sS_k)=\sum_{d\le2^k}N_q(d)q^{-d}$. By~\eqref{II:e:Nq}, this sum is at most $\sum_{d\le2^k}\frac1d\le1+kv$, and at least $\sum_{d\le2^k}\frac1d-2a_q\ge\log(2^k+1)-2a_q\ge kv-2a_q$. By (a), $\sv_k\le\sigma^2(\sS_k)\le\sv_k+\log\frac32$, and $2a_q+\log\frac32\le2.14$.

(c) Sum Lemma~\ref{II:l:oneprime} over $P\in\cD_i$, then over $i\le k$, with $\frac35\log\frac32\le0.25$.
\end{proof}

\begin{definition}[Tilted law {\cite[\defw~2.3]{P10bis}}]\label{II:d:Q}
Let $k_\star\ge0$ with $2^{k_\star}\le n$. The probability $\QQ=\QQ_{k_\star}$ on $\Omega_n$ has density $e^{\sZ_{k_\star}(\xi)}$ with respect to $\Ploc$. For a prime $P$, $\bar\xi_P=f'_P(u_P)$; for $0\le i\le k_\star$,
\[\widetilde{\sB}_i=\sum_{P\in\cD_i}\lvert P\rvert^{-1/2}(\xi_P-\bar\xi_P),\qquad\Lambda^*_i=\sum_{P\in\cD_i}\bigl(u_Pf'_P(u_P)-f_P(u_P)\bigr).\]
\end{definition}

\begin{lemma}[The walk under the tilted law {\cite[\lemw~2.4]{P10bis}}]\label{II:l:Q}
Let $k_\star\ge0$ with $2^{k_\star}\le n$, and $\QQ=\QQ_{k_\star}$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item Under $\QQ$ the $\xi_P$ are independent. For $\deg P\le2^{k_\star}$, $\EE_\QQ\xi_P=\bar\xi_P\in[\frac12u_P,u_P]$ and $\QQ(\xi_P=0)=\frac1{1+\lvert P\rvert\cosh u_P}\le\frac1{\lvert P\rvert+1}$; for $\deg P>2^{k_\star}$, the law of $\xi_P$ is that of $\Ploc$.
\item Let $c_P$, $\deg P\le2^{k_\star}$, be reals, $X=\sum_Pc_P(\xi_P-\bar\xi_P)$ and $\sigma^2=\sum_Pc_P^2$. For $\lambda\in\RR$ and $x\ge0$, $\EE_\QQ e^{\lambda X}\le e^{\lambda^2\sigma^2/2}$, $\QQ(\pm X\ge x)\le e^{-x^2/(2\sigma^2)}$ and $\EE_\QQ X^4\le16\sigma^4$.
\item For $0\le i\le k_\star$, $\sZ_i(\xi)-\sZ_{i-1}(\xi)=\widetilde{\sB}_i+\Lambda^*_i$, with $\frac12s_i-\frac35\varrho_i\le\Lambda^*_i\le\frac12s_i\le\frac12$; the $\widetilde{\sB}_i$ are centred and independent, and $\widetilde{\sB}_i$ is independent of $\cF_{i-1}$.
\item Let $0\le k\le k_\star$ and $\mathcal Y\ge0$ a function of the $\xi_P$, $\deg P\le2^k$. Then $\Eloc\mathcal Y=\EE_\QQ[e^{-\sZ_k(\xi)}\mathcal Y]$; in particular $\Ploc(E)=\EE_\QQ[e^{-\sZ_k(\xi)}\ind_E]$ for $E\in\cF_k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $e^{\sZ_{k_\star}(\xi)}=\prod_{\deg P\le2^{k_\star}}e^{u_P\xi_P-f_P(u_P)}$ is a product of functions of distinct coordinates, each of mean $1$ under $\Ploc$. Under the law of density $e^{u\xi_P-f_P(u)}$, $\xi_P$ has mean $f'_P(u)$ and $\QQ(\xi_P=0)=\frac1{\lvert P\rvert+1}e^{-f_P(u)}$. Apply Lemma~\ref{II:l:oneprime}.

(b) The variable $c_P(\xi_P-\bar\xi_P)$ is centred under $\QQ$, with values in an interval of length $2\lvert c_P\rvert$. By Lemma~\ref{II:l:HK}(i) and independence, $\log\EE_\QQ e^{\lambda X}\le\frac{\lambda^2}2\sigma^2$, and Hoeffding's inequality gives the tails. Finally $\EE_\QQ X^4=\int_0^\infty4x^3\QQ(\lvert X\rvert>x)\,dx\le8\int_0^\infty x^3e^{-x^2/(2\sigma^2)}dx=16\sigma^4$.

(c) $\sZ_i-\sZ_{i-1}=\sB_i(\xi)-\Lambda_i$ and $\EE_\QQ\sB_i(\xi)=\sum_{P\in\cD_i}u_P\bar\xi_P$; hence $\sZ_i-\sZ_{i-1}=\widetilde{\sB}_i+\Lambda^*_i$. The bounds on $\Lambda^*_i$ follow from Lemma~\ref{II:l:oneprime}, and $s_i\le1$ by Lemma~\ref{II:l:blocks}. The $\widetilde{\sB}_i$ bear on disjoint sets of coordinates.

(d) The variable $e^{\sZ_{k_\star}-\sZ_k}=\prod_{k<i\le k_\star}e^{\sB_i(\xi)-\Lambda_i}$ is independent of $\cF_k$ under $\Ploc$, of mean $1$; hence $\EE_\QQ[e^{-\sZ_k}\mathcal Y]=\Eloc[e^{\sZ_{k_\star}-\sZ_k}\mathcal Y]=\Eloc\mathcal Y$.
\end{proof}

Put
\begin{equation}\label{II:e:Cvis}
C_{\mathrm{vis}}=11+\sum_{r\ge11}\exp\Bigl(-\frac{(r-10)^2}{32\,(r+1.64)}\Bigr).
\end{equation}
Then $C_{\mathrm{vis}}=50.42\ldots\le51$: compute the terms $r\le2000$; as $(r-10)^2=(r+1.64)(r-21.64)+135.49$, the term of index $r$ is at most $e^{-(r-21.64)/32}$, and the remainder is at most $10^{-24}$.

\begin{lemma}[Visits {\cite[\lemw~2.5]{P10bis}}, {\cite[\lemw~2.5]{MIN}}]\label{II:l:visits}
Let $k_\star\ge0$ with $2^{k_\star}\le n$, and $\QQ=\QQ_{k_\star}$. For every interval $I\subset\RR$ of length at most $1$,
\[\sum_{m=0}^{k_\star}\QQ\bigl(\sZ_m(\xi)\in I\bigr)\le C_{\mathrm{vis}} .\]
\end{lemma}

\begin{proof}
Write $\sZ_m=\sZ_m(\xi)$. Let $a=\inf I$ and $\nu=\min\{m\le k_\star:\ \sZ_m\ge a\}$, with $\nu=\infty$ if this set is empty. If $\sZ_m\in I$, then $\sZ_m\ge a$, so $\nu\le m$, and $\sZ_m\le a+1\le\sZ_\nu+1$, as $I$ has length at most $1$ \cite[\lemw~2.5]{MIN}. Hence
\[\sum_{m\le k_\star}\ind_{\{\sZ_m\in I\}}\le\sum_{t\le k_\star}\ind_{\{\nu=t\}}\sum_{r=0}^{k_\star-t}\ind_{\{\sZ_{t+r}-\sZ_t\le1\}} .\]
The event $\{\nu=t\}$ lies in $\cF_t$, and $\sZ_{t+r}-\sZ_t=\sum_{t<i\le t+r}(\widetilde{\sB}_i+\Lambda^*_i)$ is independent of it (Lemma~\ref{II:l:Q}).

\emph{One increment.} Let $r\ge11$, $S=\sum_{t<i\le t+r}s_i$ and $\bar S=\sum_{t<i\le t+r}\bar s_i$. By Lemma~\ref{II:l:blocks}, $S\ge\frac r4\ge2.75$ and $\bar S\le S+0.406$; by Lemma~\ref{II:l:Q}(c), $\sum_{t<i\le t+r}\Lambda^*_i\ge\frac12S-0.25$. Lemma~\ref{II:l:Q}(b), with $c_P=u_P$ for the primes of the blocks $t+1,\dots,t+r$, gives
\[\QQ(\sZ_{t+r}-\sZ_t\le1)\le\QQ\Bigl(\sum_{t<i\le t+r}\widetilde{\sB}_i\le-\bigl(\tfrac12S-1.25\bigr)\Bigr)\le\exp\Bigl(-\frac{(\frac12S-1.25)^2}{2(S+0.41)}\Bigr).\]
The logarithmic derivative of $S\mapsto(\frac12S-1.25)^2/(S+0.41)$ is $\frac2{S-2.5}-\frac1{S+0.41}>0$ for $S>2.5$; we may thus replace $S$ by $\frac r4$, which gives the bound $\exp(-\frac{(r-10)^2}{32(r+1.64)})$. For $r\le10$, bound by $1$.

\emph{Sum.} Take expectations and sum over $t$: the total is at most $C_{\mathrm{vis}}\sum_t\QQ(\nu=t)\le C_{\mathrm{vis}}$.
\end{proof}

\begin{lemma}[Mean at the first passage {\cite[\lemw~2.6]{P10bis}}]\label{II:l:meanpp}
Let $k_\star\ge0$ with $2^{k_\star}\le n$, $\QQ=\QQ_{k_\star}$, $\alpha>0$, $\tau=\tau_\alpha(\xi)$ and $l\ge0$ an integer. For $0\le j\le k_\star-l$, let $\mathcal Y_j\ge0$ be a function of the $\xi_P$, $P\in\cD_j\cup\dots\cup\cD_{j+l}$. Let $\psi:\RR\to[0,\infty[$ be non-increasing with $\EE_\QQ[\mathcal Y_j\ind_{\{\sZ_{j+l}(\xi)-\sZ_{j-1}(\xi)\ge w\}}]\le\psi(w)$ for every $j$ and every $w>0$. Then
\[\EE_\QQ\bigl[\mathcal Y_{\tau-l}\ind_{\{l\le\tau\le k_\star\}}\bigr]\le(1+C_{\mathrm{vis}})\sum_{m\ge0}\psi(m).\]
\end{lemma}

\begin{proof}
\emph{Decomposition.} The left-hand side is $\sum_{0\le j\le k_\star-l}\EE_\QQ[\mathcal Y_j\ind_{\{\tau=j+l\}}]$. On $\{\tau=j+l\}$, $\tau>j-1$ and $\sZ_{j+l}-\sZ_{j-1}\ge\alpha-\sZ_{j-1}$.

\emph{Conditioning.} The event $\{\tau>j-1\}$ and the variable $\sZ_{j-1}$ are $\cF_{j-1}$-measurable, and the pair $(\mathcal Y_j,\sZ_{j+l}-\sZ_{j-1})$ is independent of $\cF_{j-1}$ under $\QQ$ (Lemma~\ref{II:l:Q}(a)). On $\{\tau>j-1\}$, $w=\alpha-\sZ_{j-1}>0$. Hence $\EE_\QQ[\mathcal Y_j\ind_{\{\tau=j+l\}}]\le\EE_\QQ[\ind_{\{\tau>j-1\}}\psi(\alpha-\sZ_{j-1})]$.

\emph{Visits.} For $w\in[m,m+1[$, $\psi(w)\le\psi(m)$. The term $j=0$ corresponds to $w=\alpha$; for $j\ge1$, $\alpha-\sZ_{j-1}\in[m,m+1[$ means $\sZ_{j-1}\in I_m=\,]\alpha-m-1,\alpha-m]$. By Lemma~\ref{II:l:visits},
\[\sum_{j\le k_\star-l}\EE_\QQ\bigl[\ind_{\{\tau>j-1\}}\psi(\alpha-\sZ_{j-1})\bigr]\le\sum_{m\ge0}\psi(m)\Bigl(\ind_{\{\alpha\in[m,m+1[\}}+\sum_{j'=0}^{k_\star}\QQ(\sZ_{j'}\in I_m)\Bigr),\]
and the bracket is at most $1+C_{\mathrm{vis}}$.
\end{proof}

\begin{corollary}[Jump at the first passage {\cite[\corw~2.7]{P10bis}}, {\cite[\lemw~2.6]{MIN}}]\label{II:c:jump}
Let $k_\star$, $\QQ$, $\alpha$ and $\tau$ be as in Lemma~\ref{II:l:meanpp}. For every $x\ge0$,
\[\QQ\bigl(\tau\le k_\star,\ \lvert\widetilde{\sB}_\tau\rvert>x\bigr)\le6\,(1+C_{\mathrm{vis}})\,(x+2)\,e^{-x^2/2}.\]
\end{corollary}

\begin{proof}
Apply Lemma~\ref{II:l:meanpp} with $l=0$ and $\mathcal Y_j=\ind_{\{\lvert\widetilde{\sB}_j\rvert>x\}}$; then $\sZ_j-\sZ_{j-1}=\widetilde{\sB}_j+\Lambda^*_j$. By Lemma~\ref{II:l:Q}(b), with $\sigma^2=\bar s_j\le1$, and $\Lambda^*_j\le\frac12$,
\[\EE_\QQ\bigl[\mathcal Y_j\ind_{\{\sZ_j-\sZ_{j-1}\ge w\}}\bigr]\le\min\bigl\{\QQ(\lvert\widetilde{\sB}_j\rvert>x),\ \QQ(\widetilde{\sB}_j\ge w-\Lambda^*_j)\bigr\}\le\bar\psi(w),\]
with $\bar\psi(w)=\min\{h,\ \exp(-\frac12(w-\frac12)_+^2)\}$ and $h=2e^{-x^2/2}$, a non-increasing function. We bound $\sum_{m\ge0}\bar\psi(m)$ as in the paragraph \enquote{Somme} of the proof of \cite[\lemw~2.6]{MIN}. If $h\ge1$, the sum is at most $\sum_{m\ge0}\exp(-\frac12(m-\frac12)_+^2)\le2.26\le3h(x+2)$. If $h<1$, let $A=\sqrt{2\log(1/h)}\le x$ and $m_1=\lceil\frac12+A\rceil$: the terms $m\le m_1$, at most $A+2.5$ in number, are at most $h$; for $m=m_1+t$, $t\ge1$, $m-\frac12\ge A+t$, so $\bar\psi(m)\le e^{-(A+t)^2/2}\le h\,e^{-t^2/2}$, of sum at most $h\sqrt{\pi/2}$. In both cases $\sum_{m\ge0}\bar\psi(m)\le h(x+3.76)\le3h(x+2)=6(x+2)e^{-x^2/2}$.
\end{proof}

\begin{proposition}[First passage {\cite[\propw~2.8]{P10bis}}]\label{II:p:passage}
Let $\alpha>0$ and $k_\star\ge0$ with $2^{k_\star}\le n$ and $\sv_{k_\star}\ge4\alpha+9$. Then, with $\cpp=\frac12e^{-5}$,
\begin{cadre}
\[\cpp\,e^{-\alpha}\ \le\ \Ploc\bigl(\tau_\alpha(\xi)\le k_\star\bigr)\ \le\ e^{-\alpha}.\]
\end{cadre}
\end{proposition}

\begin{proof}
Write $\tau=\tau_\alpha(\xi)$, $\sZ_k=\sZ_k(\xi)$ and $\QQ=\QQ_{k_\star}$.

\emph{Change of measure.} By Lemma~\ref{II:l:Q}(d) applied to the events $\{\tau=k\}\in\cF_k$, $k\le k_\star$,
\begin{equation}\label{II:e:ppid}
\Ploc(\tau\le k_\star)=\EE_\QQ\bigl[e^{-\sZ_\tau}\ind_{\{\tau\le k_\star\}}\bigr].
\end{equation}
As $\sZ_\tau\ge\alpha$, this is the upper bound.

\emph{Overshoot.} On $\{\tau=k\}$, $\sZ_{k-1}<\alpha$; by Lemma~\ref{II:l:Q}(c), $0\le\sZ_k-\alpha<\sZ_k-\sZ_{k-1}\le\lvert\widetilde{\sB}_k\rvert+\frac12$. By~\eqref{II:e:ppid},
\[\Ploc(\tau\le k_\star)\ge e^{-\alpha-5}\,\QQ\bigl(\tau\le k_\star,\ \lvert\widetilde{\sB}_\tau\rvert\le\tfrac92\bigr).\]

\emph{Passage under $\QQ$.} Let $\sv=\sv_{k_\star}\ge9$. By Lemmas~\ref{II:l:Q}(c) and~\ref{II:l:blocks}(c), $\EE_\QQ\sZ_{k_\star}=\sum_{i\le k_\star}\Lambda^*_i\ge\frac12\sv-0.25$, so $\EE_\QQ\sZ_{k_\star}-\alpha\ge\frac14\sv+2$. The variable $\sZ_{k_\star}-\EE_\QQ\sZ_{k_\star}$ is the variable $X$ of Lemma~\ref{II:l:Q}(b) for $c_P=u_P$, with $\sigma^2=\sigma^2(\sS_{k_\star})\le\sv+0.41$ (Lemma~\ref{II:l:blocks}(b)). Hence
\[\QQ(\tau>k_\star)\le\QQ(\sZ_{k_\star}<\alpha)\le\exp\Bigl(-\frac{(\sv/4+2)^2}{2(\sv+0.41)}\Bigr)\le e^{-0.95}\le0.39,\]
as the function $z\mapsto(\frac z4+2)^2/(z+0.41)$ increases on $[7.2,\infty[$ and is at least $1.91$ at $z=9$.

\emph{Jump.} By Corollary~\ref{II:c:jump} and $C_{\mathrm{vis}}\le51$, $\QQ(\tau\le k_\star,\lvert\widetilde{\sB}_\tau\rvert>\frac92)\le312\cdot6.5\,e^{-81/8}\le0.09$.

\emph{Conclusion.} $\QQ(\tau\le k_\star,\lvert\widetilde{\sB}_\tau\rvert\le\frac92)\ge1-0.39-0.09\ge\frac12$.
\end{proof}

Figure~\ref{II:f:pp} shows a first passage and the splitting of the primes by degree used in the rest of the section; Figure~\ref{II:f:ppnum} gives a numerical estimate of the ratio $e^\alpha\Ploc(\tau_\alpha(\xi)\le k_\star)$ of Proposition~\ref{II:p:passage}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize,x=0.40cm,y=0.72cm]
\draw[-{Latex[length=2mm]}] (0,-1.5) -- (33.2,-1.5) node[right] {$k$};
\draw[-{Latex[length=2mm]}] (0,-1.5) -- (0,4.7);
\node[anchor=south west] at (0.2,4.25) {$\sZ_k(\xi)$};
\foreach \x in {0,5,...,30} {\draw (\x,-1.5) -- (\x,-1.62) node[below] {$\x$};}
\foreach \y in {-1,0,1,2} {\draw (0,\y) -- (-0.2,\y) node[left] {$\y$};}
\draw[black!25] (0,0) -- (32,0);
\draw[figorange,thick] (0,3) -- (32,3) node[right] {$\alpha=3$};
\draw[figbleu,line width=0.8pt] plot coordinates {(0,-0.363) (1,0.490) (2,1.067) (3,0.893) (4,0.553) (5,-0.481) (6,-0.514) (7,0.054) (8,-0.680) (9,-0.645) (10,0.243) (11,0.260) (12,1.616) (13,1.594) (14,1.756) (15,0.743) (16,1.126) (17,1.932) (18,1.774) (19,2.595) (20,2.880) (21,3.786) (22,2.162) (23,1.093) (24,0.202) (25,-0.160) (26,-0.416) (27,-0.038) (28,-0.952) (29,0.684) (30,0.164) (31,0.303)};
\foreach \p in {(0,-0.363),(1,0.490),(2,1.067),(3,0.893),(4,0.553),(5,-0.481),(6,-0.514),(7,0.054),(8,-0.680),(9,-0.645),(10,0.243),(11,0.260),(12,1.616),(13,1.594),(14,1.756),(15,0.743),(16,1.126),(17,1.932),(18,1.774),(19,2.595),(20,2.880),(22,2.162),(23,1.093),(24,0.202),(25,-0.160),(26,-0.416),(27,-0.038),(28,-0.952),(29,0.684),(30,0.164),(31,0.303)} {\fill[figbleu] \p circle (1.2pt);}
\draw[densely dotted] (21,-1.5) -- (21,3.786);
\fill[figorange] (21,3.786) circle (2pt);
\node[anchor=south] at (21,3.95) {$\tau_\alpha=21$};
\draw[decorate,decoration={brace,amplitude=3pt,mirror}] (21.35,3) -- (21.35,3.786) node[midway,right=3pt] {overshoot};
\draw[densely dashed] (31,-1.5) -- (31,4.4);
\node[anchor=south] at (31,4.4) {$k_\star=31$};
\node[font=\normalsize] at (-2.2,4.6) {(a)};
\end{tikzpicture}

\vspace{3mm}

\begin{tikzpicture}[font=\footnotesize,x=0.86cm,y=1cm]
\fill[figbleu!18] (0,0) rectangle (4.0,1.25);
\fill[figorange!14] (4.0,0) rectangle (8.0,1.25);
\fill[figvert!16] (8.0,0) rectangle (14.6,1.25);
\draw (0,0) rectangle (14.6,1.25);
\draw (4.0,0) -- (4.0,1.25);
\draw (8.0,0) -- (8.0,1.25);
\node[align=center] at (2.0,0.62) {walk $\sS_k$, weight $\mathfrak w_k$,\\ residue $h^R_k$};
\node[align=center] at (6.0,0.62) {intermediate part\\ $\mathsf I_k$, majorant $h^{\mathrm{int}}_k$};
\node[align=center] at (11.3,0.62) {fine counters $Z_k$, $Z^{0,f}_k$, defect $\mathrm{Def}^f_k$,\\ Fejér correction $E^f_k$};
\foreach \xx/\t in {0/$1$,4.0/$2^k$,8.0/$\bar d_k=2^{i_0+k+3+g}$,14.6/$M=2^J$} {\draw (\xx,0) -- (\xx,-0.1); \node[below] at (\xx,-0.1) {\t};}
\node[anchor=west] at (14.75,0.62) {$\deg P$};
\draw[decorate,decoration={brace,amplitude=5pt}] (0,1.35) -- (3.95,1.35) node[midway,above=5pt] {Lemmas~\ref{II:l:weights}, \ref{II:l:residue}};
\draw[decorate,decoration={brace,amplitude=5pt}] (4.05,1.35) -- (14.6,1.35) node[midway,above=5pt] {independent of $\mathfrak w_k$ under $\Ploc$ (Proposition~\ref{II:p:majorants}(ii), Lemma~\ref{II:l:transprod})};
\node[font=\normalsize] at (-0.9,1.9) {(b)};
\end{tikzpicture}
\caption{(a) A path of the central walk $\sZ_k(\xi)$ under $\Ploc$, simulated in \cite[\figw~1]{P10bis} for $q=3$ and $\alpha=3$, whence $k_\star=31$, among the paths that cross $\alpha$ before $k_\star$; here $\tau_\alpha=21$. The weight $\mathfrak w_{21}$ of \S\ref{II:ss:weights6} approximates the indicator of $\{\tau_\alpha=21\}$; the overshoot $\sZ_\tau-\alpha$ is at most $\lvert\widetilde{\sB}_\tau\rvert+\frac12$ (proof of Proposition~\ref{II:p:passage}). (b) The splitting of the primes by degree, on a logarithmic scale, for the rank $k=\tau_\alpha$. The variables of degree at most $2^k$ carry the weight $\mathfrak w_k$; those of degree in $]2^k,M]$ are independent of it under $\Ploc$. The polynomial $h^{\mathrm{div}}$, in the variables of degree at most $X_n$, is cut at the degree $2^k$ (Proposition~\ref{II:p:majorants}(iv)). The field is evaluated on the window $W_{k+3}$, of centre $c_{k+3}=\fp\,2^{-k-3}$.}\label{II:f:pp}
\end{figure}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\begin{groupplot}[group style={group size=2 by 1,horizontal sep=2.1cm},
  width=7.0cm,height=5.5cm,xmin=1.5,xmax=12.5,xtick={2,4,...,12},
  xlabel={$\alpha$},tick label style={font=\footnotesize},label style={font=\footnotesize},
  legend style={font=\footnotesize,draw=none,fill=none},legend cell align=left]
\nextgroupplot[ymode=log,ymin=1e-3,ymax=4,ylabel={$e^{\alpha}\,\Ploc(\tau_\alpha(\xi)\le k_\star)$}]
\addplot[figgris,dashed,domain=1.5:12.5,samples=2] {1};
\addplot[figgris,dashed,domain=1.5:12.5,samples=2] {0.003369};
\addplot[only marks,mark=*,mark size=1.1pt,figbleu] coordinates {(2,0.6141) (2.5,0.6059) (3,0.6050) (3.5,0.6044) (4,0.6045) (4.5,0.6027) (5,0.6032) (5.5,0.6052) (6,0.6056) (6.5,0.6064) (7,0.6066) (7.5,0.6072) (8,0.6081) (8.5,0.6080) (9,0.6090) (9.5,0.6092) (10,0.6105) (10.5,0.6097) (11,0.6102) (11.5,0.6110) (12,0.6113)};
\node[font=\footnotesize,anchor=south west] at (axis cs:1.7,1.05) {upper bound $1$};
\node[font=\footnotesize,anchor=south west] at (axis cs:1.7,0.0036) {lower bound $\cpp=\frac12e^{-5}$};
\nextgroupplot[ymin=0.598,ymax=0.6215,ytick={0.60,0.605,0.61,0.615,0.62},
  yticklabels={$0.600$,$0.605$,$0.610$,$0.615$,$0.620$},
  ylabel={$e^{\alpha}\,\Ploc(\tau_\alpha(\xi)\le k_\star)$},legend pos=south east,legend columns=3]
\addplot[only marks,mark=*,mark size=1.1pt,figbleu,error bars/.cd,y dir=both,y fixed=0.0004] coordinates {(2,0.6141) (2.5,0.6059) (3,0.6050) (3.5,0.6044) (4,0.6045) (4.5,0.6027) (5,0.6032) (5.5,0.6052) (6,0.6056) (6.5,0.6064) (7,0.6066) (7.5,0.6072) (8,0.6081) (8.5,0.6080) (9,0.6090) (9.5,0.6092) (10,0.6105) (10.5,0.6097) (11,0.6102) (11.5,0.6110) (12,0.6113)};
\addplot[only marks,mark=square*,mark size=1.0pt,figorange,error bars/.cd,y dir=both,y fixed=0.0004] coordinates {(2,0.6091) (2.5,0.6073) (3,0.6045) (3.5,0.6036) (4,0.6036) (4.5,0.6040) (5,0.6042) (5.5,0.6049) (6,0.6059) (6.5,0.6065) (7,0.6056) (7.5,0.6064) (8,0.6070) (8.5,0.6083) (9,0.6086) (9.5,0.6097) (10,0.6101) (10.5,0.6105) (11,0.6106) (11.5,0.6110) (12,0.6110)};
\addplot[only marks,mark=triangle*,mark size=1.3pt,figvert,error bars/.cd,y dir=both,y fixed=0.0004] coordinates {(2,0.6151) (2.5,0.6096) (3,0.6064) (3.5,0.6042) (4,0.6046) (4.5,0.6049) (5,0.6052) (5.5,0.6056) (6,0.6057) (6.5,0.6053) (7,0.6061) (7.5,0.6074) (8,0.6079) (8.5,0.6085) (9,0.6089) (9.5,0.6095) (10,0.6103) (10.5,0.6103) (11,0.6108) (11.5,0.6109) (12,0.6116)};
\legend{$q=3$,$q=5$,$q=9$}
\end{groupplot}
\end{tikzpicture}
\caption{Numerical estimate of $e^{\alpha}\,\Ploc(\tau_\alpha(\xi)\le k_\star)$, from \cite[\figw~2]{P10bis}, with $k_\star=\min\{k\ge0:\ \sv_k\ge4\alpha+9\}$, for $q\in\{3,5,9\}$ and $\alpha\in\{2;2.5;\dots;12\}$; then $24\le k_\star\le83$. By~\eqref{II:e:ppid}, this number equals $\EE_\QQ[e^{-(\sZ_\tau-\alpha)}\ind_{\{\tau\le k_\star\}}]$; each point is the mean of this variable over $4\cdot10^5$ paths drawn under $\QQ_{k_\star}$, with standard error at most $4\cdot10^{-4}$. The variables $\xi_P$ of degree at most $d_q$ ($d_3=42$, $d_5=28$, $d_9=20$) are drawn exactly; for $\deg P>d_q$, the sum of the $\lvert P\rvert^{-1/2}\xi_P$ of a given degree is replaced by a Gaussian variable with the same mean and variance. For $q=3$ and $\alpha=2$, a direct draw of $2\cdot10^5$ paths under $\Ploc$ gives $0.615\pm0.005$. Left, the case $q=3$ on a logarithmic scale, with the bounds $\cpp$ and $1$ of Proposition~\ref{II:p:passage}; right, enlargement. The ratio stays between $0.602$ and $0.616$; for each $q$ it varies by less than $0.012$ as $\alpha$ runs over $[2,12]$, and it depends little on $q$.}\label{II:f:ppnum}
\end{figure}

\begin{lemma}[Admissible levels {\cite[\lemw~2.9]{P10bis}}]\label{II:l:levels}
Let $k_\star\ge0$ with $2^{k_\star}\le n$, $\QQ=\QQ_{k_\star}$, $\delta\in\,]0,\frac18]$, $\bar\alpha\in\RR$, and, for $\alpha\in\RR$,
\[\mathfrak v(\alpha)=\sum_{i=0}^{k_\star}\QQ\bigl(\lvert\sZ_i(\xi)-\alpha\rvert\le2\delta\bigr),\qquad\cA^{\mathrm{lev}}(\bar\alpha)=\bigl\{\alpha\in[\bar\alpha-1,\bar\alpha]:\ \mathfrak v(\alpha)\le16\,\delta\,C_{\mathrm{vis}}\bigr\}.\]
The set $\cA^{\mathrm{lev}}(\bar\alpha)$ is a finite union of intervals, of measure at least $\frac12$. For $\alpha\in\cA^{\mathrm{lev}}(\bar\alpha)$,
\begin{cadre}
\[\sum_{i=0}^{k_\star}\Ploc\bigl(\lvert\sZ_i(\xi)-\alpha\rvert\le2\delta\bigr)\le16\,\delta\,C_{\mathrm{vis}}\,e^{2\delta}\,e^{-\alpha}.\]
\end{cadre}
\end{lemma}

\begin{proof}
\emph{Structure.} The set $\Omega_n$ is finite; $\mathfrak v$ is thus a step function with finitely many jumps, and $\cA^{\mathrm{lev}}(\bar\alpha)$ is a finite union of intervals.

\emph{Integral.} For $z\in\RR$, $\int_{\bar\alpha-1}^{\bar\alpha}\ind_{\{\lvert z-\alpha\rvert\le2\delta\}}d\alpha\le4\delta\,\ind_{\{z\in I\}}$, with $I=[\bar\alpha-1-2\delta,\bar\alpha+2\delta]$. The interval $I$ is the union of two intervals of length $\frac12+2\delta\le1$; by Lemma~\ref{II:l:visits},
\[\int_{\bar\alpha-1}^{\bar\alpha}\mathfrak v(\alpha)\,d\alpha\le4\delta\sum_{i\le k_\star}\QQ(\sZ_i\in I)\le8\,\delta\,C_{\mathrm{vis}} .\]
By Markov's inequality, $\{\alpha\in[\bar\alpha-1,\bar\alpha]:\ \mathfrak v(\alpha)>16\delta C_{\mathrm{vis}}\}$ has measure at most $\frac12$.

\emph{Bands.} The event $\{\lvert\sZ_i-\alpha\rvert\le2\delta\}$ lies in $\cF_i$, and $e^{-\sZ_i}\le e^{-\alpha+2\delta}$ on it; Lemma~\ref{II:l:Q}(d) gives $\Ploc(\lvert\sZ_i-\alpha\rvert\le2\delta)\le e^{-\alpha+2\delta}\QQ(\lvert\sZ_i-\alpha\rvert\le2\delta)$. Sum over $i$.
\end{proof}

\subsection{The Euler martingale}\label{II:ss:euler}

At the symmetry point $t=0$, $\sS_k(\chi_D)=\Psi_{2^k}(D;0)$ is the sum over primes of $\log L(\frac12,\chi_D)$, and the tilt $e^{\sZ_k}$ of Definition~\ref{II:d:Q} is a truncated Euler product. This subsection makes this precise. It explains the mechanism of the anomaly and is not used in the rest of the proof.

\textbf{Setting.} In this subsection the local model is the family $(\xi_P)_P$ indexed by all primes \cite[\defw~2.5]{PI}, on its product space, with $\Ploc$ and $\Eloc$. The primes are ordered by degree and, within each degree, in a fixed order $\preceq$; we add an element $\varnothing$ preceding every prime. For a prime $P$, with $u_P=\lvert P\rvert^{-1/2}$, put
\begin{equation}\label{II:e:eP}
e_P=\Eloc\bigl[(1-\xi_Pu_P)^{-1}\bigr],\qquad\phi_P(x)=\frac{(1-xu_P)^{-1}}{e_P}\quad(x\in\{-1,0,1\}),
\end{equation}
and
\begin{equation}\label{II:e:MP}
\mathcal M_P=\prod_{P'\preceq P}\phi_{P'}(\xi_{P'}),\qquad\cF^{\mathrm E}_P=\sigma\bigl(\xi_{P'}:\ P'\preceq P\bigr),\qquad\mathcal M_\varnothing=1,
\end{equation}
$\cF^{\mathrm E}_\varnothing$ being trivial and $\cF^{\mathrm E}_\infty$ the $\sigma$-field generated by all the $\xi_P$. For $k\ge0$, $\mathcal M^{(k)}=\prod_{\deg P\le2^k}\phi_P(\xi_P)$ is the value of $\mathcal M$ at the last prime of degree at most $2^k$, and $\cF_k$ is the corresponding $\cF^{\mathrm E}_P$. For $k\ge0$, $\sZ_k(\xi)=\sS_k(\xi)-\Lambda_{\le k}$ is given by~\eqref{II:e:Z}, now for every $k$. The \emph{Cramér law} $\QQ_\infty$ is the product over $P$ of the laws of density $e^{u_Px-f_P(u_P)}$ with respect to that of $\xi_P$ under $\Ploc$. For $n$ odd, $\PP^L_D$ denotes the probability on $\cH_n$ of density $L(\frac12,\chi_D)/\EE_DL(\frac12,\chi_D)$ with respect to $\PP_D$, when $\EE_DL(\frac12,\chi_D)>0$; this is the \emph{first-moment measure}.

The link with the first moment rests on the following asymptotic formula, written for a fixed twist.

\begin{lemma}[Twisted first moment {\cite[\S2, \thmw~2.4]{BF18}}]\label{II:l:BF}
Let $\ell=\ell_1\ell_2^2$ be a monic polynomial with $\ell_1$ squarefree. There is $A_q>0$, depending only on $q$, such that, for $n=2g'+1$ and $g'\to\infty$,
\[\EE_D\bigl[L(\tfrac12,\chi_D)\,\chi_D(\ell)\bigr]=A_q\prod_{P\mid\ell}\Bigl(1+\frac1{\lvert P\rvert}-\frac1{\lvert P\rvert^2}\Bigr)^{-1}\lvert\ell_1\rvert^{-1/2}\,g'+O_{q,\ell}(1).\]
\end{lemma}

This is the main term of \cite[\thmw~2.4]{BF18}, where the average is over $\cH_{2g'+1}$; it is proved there under the assumption $q\equiv1\pmod4$, and \cite[\S2]{BF18} notes that it holds for every odd $q$. The secondary term and the error term of that theorem are $O_{q,\ell}(1)$ for a fixed $\ell$, and $A_q=\eta_1(1;1)=\prod_P\bigl(1-\frac1{\lvert P\rvert(\lvert P\rvert+1)}\bigr)$ in the notation there, a convergent product of positive factors.

\begin{proposition}[The Euler martingale]\label{II:p:euler}
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item The family $(\mathcal M_P)$, indexed by $\{\varnothing\}$ and the primes in the order $\preceq$, is a positive $(\cF^{\mathrm E}_P)$-martingale of mean $1$ under $\Ploc$. It converges almost surely to $\mathcal M_\infty=0$.
\item For every $y\ge0$,
\begin{cadre}
\[(1-q^{-1/2})\,e^{-y}\le\Ploc\Bigl(\sup_P\log\mathcal M_P\ge y\Bigr)\le e^{-y},\]
\end{cadre}
the supremum being over $\{\varnothing\}$ and the primes.
\item For every $k\ge0$,
\[\log\mathcal M^{(k)}-\sZ_k(\xi)=\frac12\sum_{\deg P\le2^k}u_P^2\bigl(\xi_P^2-\Eloc\xi_P^2\bigr)+R_k,\qquad\lvert R_k\rvert\le2a_q,\]
and, as $k\to\infty$, the right-hand side converges almost surely and in $L^2(\Ploc)$.
\item There is a unique probability $\QQ_{\mathrm E}$ on $\cF^{\mathrm E}_\infty$ such that $d\QQ_{\mathrm E}|_{\cF^{\mathrm E}_P}=\mathcal M_P\,d\Ploc|_{\cF^{\mathrm E}_P}$ for every $P$. Under $\QQ_{\mathrm E}$ the $\xi_P$ are independent, with
\begin{gather*}\QQ_{\mathrm E}(\xi_P=0)=\frac{\lvert P\rvert-1}{\lvert P\rvert^2+\lvert P\rvert-1},\qquad\QQ_{\mathrm E}(\xi_P\ne0)=\EE_{\QQ_{\mathrm E}}\xi_P^2=\Bigl(1+\frac1{\lvert P\rvert}-\frac1{\lvert P\rvert^2}\Bigr)^{-1},\\ \EE_{\QQ_{\mathrm E}}\xi_P=u_P\,\EE_{\QQ_{\mathrm E}}\xi_P^2 .\end{gather*}
The law $\QQ_{\mathrm E}$ is singular with respect to $\Ploc$. It is equivalent to the Cramér law $\QQ_\infty$, but different from it: $\QQ_{\mathrm E}(\xi_P=0)<\QQ_\infty(\xi_P=0)$ for every $P$. For $k_\star\ge0$ with $2^{k_\star}\le n$, $\QQ_\infty$ and the law $\QQ_{k_\star}$ of Definition~\ref{II:d:Q} coincide on $\cF_{k_\star}$.
\item For $n$ odd, $L(\frac12,\chi_D)\ge0$ for every $D\in\cH_n$, and $\EE_DL(\frac12,\chi_D)>0$ for $n$ large enough. For every finite set $S$ of primes and every $(\epsilon_P)_{P\in S}\in\{-1,0,1\}^S$,
\[\PP^L_D\bigl(\chi_D(P)=\epsilon_P\ (P\in S)\bigr)\longrightarrow\QQ_{\mathrm E}\bigl(\xi_P=\epsilon_P\ (P\in S)\bigr)\qquad(n\to\infty,\ n\ \text{odd}).\]
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{The factors.} As $\lvert xu_P\rvert\le3^{-1/2}<1$, $\phi_P>0$. With $\Ploc(\xi_P=0)=\frac1{\lvert P\rvert+1}$ and $\Ploc(\xi_P=\pm1)=\frac{\lvert P\rvert}{2(\lvert P\rvert+1)}$,
\[e_P=\frac1{\lvert P\rvert+1}+\frac{\lvert P\rvert}{\lvert P\rvert+1}\cdot\frac1{1-u_P^2}=\frac{\lvert P\rvert^2+\lvert P\rvert-1}{\lvert P\rvert^2-1}=1+\frac{\lvert P\rvert}{\lvert P\rvert^2-1}\in\bigl[1,\tfrac{11}8\bigr],\]
as $\lvert P\rvert\ge3$. Hence $\Eloc\phi_P(\xi_P)=1$ and $\phi_P\le(1-u_P)^{-1}\le(1-q^{-1/2})^{-1}$.

(i) The factors are independent of mean $1$, so $(\mathcal M_P)$ is a positive martingale of mean $1$; it converges almost surely to some $\mathcal M_\infty\ge0$. As $\Eloc\phi_P=1$, $1-\Eloc\sqrt{\phi_P}=\frac12\Eloc(\sqrt{\phi_P}-1)^2$. As $(a-1)^2+(b-1)^2\ge\frac12(a-b)^2$ and $\Ploc(\xi_P=\pm1)\ge\frac38$, this is at least $\frac3{32}(\sqrt{\phi_P(1)}-\sqrt{\phi_P(-1)})^2$. The function $z\mapsto(1-z)^{-1/2}-(1+z)^{-1/2}$ vanishes at $0$ and has derivative at least $\frac12+\frac12(1+3^{-1/2})^{-3/2}\ge\frac34$ on $[0,3^{-1/2}]$; with $e_P\le\frac{11}8$, $\sqrt{\phi_P(1)}-\sqrt{\phi_P(-1)}\ge(\frac8{11})^{1/2}\frac34u_P$. Hence $1-\Eloc\sqrt{\phi_P}\ge\frac3{32}\cdot\frac8{11}\cdot\frac9{16}\,u_P^2\ge\frac1{27}\lvert P\rvert^{-1}$. By~\eqref{II:e:Nq}, $\sum_P\lvert P\rvert^{-1}=\sum_dN_q(d)q^{-d}\ge\sum_d\frac1d(1-2q^{-d/2})=\infty$. Thus $\Eloc\sqrt{\mathcal M_P}=\prod_{P'\preceq P}\Eloc\sqrt{\phi_{P'}}\le\exp\bigl(-\sum_{P'\preceq P}(1-\Eloc\sqrt{\phi_{P'}})\bigr)$ tends to $0$, and Fatou's lemma gives $\Eloc\sqrt{\mathcal M_\infty}=0$, that is $\mathcal M_\infty=0$ almost surely (the easy half of Kakutani's theorem \cite{Kak48}).

(ii) Let $\sigma$ be the first element of $\{\varnothing\}\cup\{\text{primes}\}$, in the order $\preceq$, with $\mathcal M_\sigma\ge e^y$, and $\sigma=\infty$ if there is none. As $\mathcal M_P\to0$ and $\mathcal M_\varnothing=1$, the supremum of the $\mathcal M_P$ is attained almost surely; hence $\{\sup_P\log\mathcal M_P\ge y\}=\{\sigma<\infty\}$ almost surely. For every prime $P$, the stopping theorem for the bounded stopping time $\sigma\wedge P$ gives $\Eloc\mathcal M_{\sigma\wedge P}=1$.

\emph{Upper bound} (Ville's inequality \cite{Vil39}). $1\ge\Eloc[\mathcal M_\sigma\ind_{\{\sigma\preceq P\}}]\ge e^y\,\Ploc(\sigma\preceq P)$; let $P$ run through all primes.

\emph{Lower bound.} Before $\sigma$, $\mathcal M<e^y$. At $\sigma$, either $\sigma=\varnothing$ and $y=0$, with $\mathcal M_\sigma=1$, or $\mathcal M_\sigma$ is the product of a value $<e^y$, or of $\mathcal M_\varnothing=1\le e^y$, by a factor $\phi_\sigma(\xi_\sigma)\le(1-q^{-1/2})^{-1}$. The stopped martingale is thus bounded by $e^y(1-q^{-1/2})^{-1}$. As $\mathcal M_P\to0$ almost surely, dominated convergence gives $1=\lim_P\Eloc\mathcal M_{\sigma\wedge P}=\Eloc[\mathcal M_\sigma\ind_{\{\sigma<\infty\}}]\le e^y(1-q^{-1/2})^{-1}\Ploc(\sigma<\infty)$.

(iii) As $\sZ_k(\xi)=\sum_{\deg P\le2^k}(u_P\xi_P-f_P(u_P))$ by~\eqref{II:e:Z}, $\log\mathcal M^{(k)}-\sZ_k(\xi)=\sum_{\deg P\le2^k}r_P(\xi_P)$ with
\[r_P(x)=-\log(1-u_Px)-u_Px-\log e_P+f_P(u_P)=\tfrac12u_P^2\bigl(x^2-\Eloc\xi_P^2\bigr)+\theta_P(x)+\kappa^{\mathrm E}_P,\]
where $\theta_P(x)=\sum_{m\ge3}(u_Px)^m/m$ and $\kappa^{\mathrm E}_P=f_P(u_P)-\log e_P+\frac12u_P^2\,\Eloc\xi_P^2$; note $\frac12u_P^2\Eloc\xi_P^2=\frac1{2(\lvert P\rvert+1)}$. First, $\lvert\theta_P(x)\rvert\le\frac{u_P^3}{3(1-u_P)}\le0.79\,u_P^3$. Next, with $a=\frac{\lvert P\rvert}{\lvert P\rvert^2-1}=\frac{u_P^2}{1-u_P^4}$, $a-\frac12a^2\le\log e_P\le a$, and $\frac1{2(\lvert P\rvert+1)}=\frac{u_P^2(1-u_P^2)}{2(1-u_P^4)}$; with Lemma~\ref{II:l:oneprime},
\[-\frac{u_P^4}{1-u_P^4}-\frac35u_P^4\le\kappa^{\mathrm E}_P\le-\frac{u_P^4}{1-u_P^4}+\frac{u_P^4}{2(1-u_P^4)^2}\le0,\]
so $\lvert\kappa^{\mathrm E}_P\rvert\le(\frac98+\frac35)u_P^4\le u_P^3$, as $u_P^4\le\frac19$ and $u_P\le3^{-1/2}$. Hence $R_k=\sum_{\deg P\le2^k}(\theta_P(\xi_P)+\kappa^{\mathrm E}_P)$ satisfies $\lvert R_k\rvert\le2\sum_P\lvert P\rvert^{-3/2}\le2a_q$, by~\eqref{II:e:Nq}, and $R_k$ converges as $k\to\infty$. The variables $\frac12u_P^2(\xi_P^2-\Eloc\xi_P^2)$ are independent, centred, of variance at most $\frac14u_P^4$, and $\sum_Pu_P^4=\sum_P\lvert P\rvert^{-2}\le\log\frac32$; their series converges almost surely and in $L^2$.

(iv) Let $\QQ_{\mathrm E}$ be the product of the laws $x\mapsto\Ploc(\xi_P=x)\,\phi_P(x)$, which are probabilities. Its restriction to $\cF^{\mathrm E}_P$ has density $\mathcal M_P$; two probabilities that agree on the $\pi$-system $\bigcup_P\cF^{\mathrm E}_P$ agree on $\cF^{\mathrm E}_\infty$, whence the uniqueness. The formulas follow from $e_P$: $\QQ_{\mathrm E}(\xi_P=0)=\frac1{(\lvert P\rvert+1)e_P}$, and $\EE_{\QQ_{\mathrm E}}\xi_P=\frac{\lvert P\rvert}{2(\lvert P\rvert+1)e_P}(\frac1{1-u_P}-\frac1{1+u_P})=\frac{\lvert P\rvert^2u_P}{\lvert P\rvert^2+\lvert P\rvert-1}$.

\emph{Singularity.} Under $\QQ_{\mathrm E}$, the $\phi_P(\xi_P)^{-1}$ are independent with $\EE_{\QQ_{\mathrm E}}\phi_P(\xi_P)^{-1}=\sum_x\Ploc(\xi_P=x)=1$; so $(\mathcal M_P^{-1})$ is a positive $\QQ_{\mathrm E}$-martingale, which converges $\QQ_{\mathrm E}$-almost surely to a finite limit. Hence the event $\{\mathcal M_P\to0\}$ has $\QQ_{\mathrm E}$-probability $0$ and, by (i), $\Ploc$-probability $1$.

\emph{Equivalence.} Let $\QQ^{(P)}_{\mathrm E}$ and $\QQ^{(P)}_\infty$ be the laws of $\xi_P$ under $\QQ_{\mathrm E}$ and $\QQ_\infty$. Both charge the three points, and $\log(\QQ^{(P)}_{\mathrm E}(x)/\QQ^{(P)}_\infty(x))=r_P(x)$ with the function $r_P$ of (iii). By (iii), $\lvert r_P(\pm1)\rvert\le\frac12u_P^2\cdot\frac1{\lvert P\rvert+1}+2u_P^3\le2.3\,u_P^3$ and $\lvert r_P(0)\rvert\le\frac12u_P^2+u_P^3\le1.08\,u_P^2$. As $(\sqrt a-\sqrt b)^2=b(e^{r/2}-1)^2\le b\,\frac{r^2}4e^{\lvert r\rvert}$ for $r=\log(a/b)$, and $\QQ^{(P)}_\infty(0)\le\frac1{\lvert P\rvert+1}\le u_P^2$, the squared Hellinger distance satisfies
\[H_P^2=\frac12\sum_x\Bigl(\sqrt{\QQ^{(P)}_{\mathrm E}(x)}-\sqrt{\QQ^{(P)}_\infty(x)}\Bigr)^2\le\frac12\bigl(0.42+2.07\bigr)u_P^6\le2\,\lvert P\rvert^{-3},\]
and $\sum_P\lvert P\rvert^{-3}\le\sum_d\frac{q^{-2d}}d<\infty$. By Kakutani's theorem \cite{Kak48}, $\QQ_{\mathrm E}$ and $\QQ_\infty$ are equivalent.

\emph{Difference.} $\QQ_\infty(\xi_P=0)^{-1}=1+\lvert P\rvert\cosh u_P\le\lvert P\rvert+1+\frac12\lvert P\rvert u_P^2\cosh u_P\le\lvert P\rvert+1.586$ (proof of Lemma~\ref{II:l:oneprime}), while $\QQ_{\mathrm E}(\xi_P=0)^{-1}=\lvert P\rvert+2+\frac1{\lvert P\rvert-1}$. Finally, by Lemma~\ref{II:l:Q}(a), the law of the $\xi_P$, $\deg P\le2^{k_\star}$, under $\QQ_{k_\star}$ is the product of the laws of density $e^{u_Px-f_P(u_P)}$.

(v) By \S\ref{II:ss:fromI}, for $n$ odd, $\cL(u,\chi_D)=\prod_{j\le n'}(1-\alpha_ju)$ has real coefficients and $\lvert\alpha_j\rvert=\sqrt q$. The non-real $\alpha_j$ come in conjugate pairs, which contribute $\lvert1-\alpha_jq^{-1/2}\rvert^2\ge0$ to $L(\frac12,\chi_D)=\cL(q^{-1/2},\chi_D)$, and a real $\alpha_j=\pm\sqrt q$ contributes $1\mp1\ge0$. By Lemma~\ref{II:l:BF} with $\ell=1$, $\EE_DL(\frac12,\chi_D)=A_qg'+O_q(1)>0$ for $n=2g'+1$ large. For $x\in\{-1,0,1\}$, $\ind_{\{x=0\}}=1-x^2$ and $\ind_{\{x=\epsilon\}}=\frac12(x^2+\epsilon x)$ for $\epsilon=\pm1$. Hence $\prod_{P\in S}\ind_{\{x_P=\epsilon_P\}}=\sum_{\mathbf a}c_{\mathbf a}\prod_{P\in S}x_P^{a_P}$, a finite sum over $\mathbf a\in\{0,1,2\}^S$, with coefficients $c_{\mathbf a}$ depending only on $(\epsilon_P)$. For $\mathbf a$ fixed, let $\ell=\prod_{P\in S}P^{a_P}$ and $\ell_1=\prod_{a_P=1}P$; then $\prod_{P\in S}\chi_D(P)^{a_P}=\chi_D(\ell)$, and Lemma~\ref{II:l:BF} gives
\begin{multline*}\frac{\EE_D[L(\frac12,\chi_D)\chi_D(\ell)]}{\EE_DL(\frac12,\chi_D)}\longrightarrow\lvert\ell_1\rvert^{-1/2}\prod_{a_P\ge1}\Bigl(1+\frac1{\lvert P\rvert}-\frac1{\lvert P\rvert^2}\Bigr)^{-1}\\ =\prod_{a_P=1}\EE_{\QQ_{\mathrm E}}\xi_P\prod_{a_P=2}\EE_{\QQ_{\mathrm E}}\xi_P^2=\EE_{\QQ_{\mathrm E}}\prod_{P\in S}\xi_P^{a_P},\end{multline*}
by (iv) and the independence under $\QQ_{\mathrm E}$. Multiply by $c_{\mathbf a}$ and sum over $\mathbf a$.
\end{proof}

As $\frac12u_P^2(\xi_P^2-\Eloc\xi_P^2)=\frac1{2\lvert P\rvert(\lvert P\rvert+1)}-\frac12\lvert P\rvert^{-1}\ind_{\{\xi_P=0\}}$ and $\sum_P\lvert P\rvert^{-2}\le\log\frac32$, (iii) shows that $\log\mathcal M^{(k)}-\sZ_k(\xi)$ differs from $-\frac12\sum_{\deg P\le2^k,\ \xi_P=0}\lvert P\rvert^{-1}$ by at most $\frac12\log\frac32+2a_q$; at $\xi=\chi_D$ the latter is the part of degree at most $2^k$ of the divisor term $-\frac12\sum_{P\mid D}\lvert P\rvert^{-1}$ of Proposition~\ref{II:p:squares}. Proposition~\ref{II:p:euler}(ii) is the analogue, for the Euler martingale and with the constant $1-q^{-1/2}$, of Proposition~\ref{II:p:passage} for the walk $\sZ_k$. On $\cF_{k_\star}$, the change of measure $\QQ_{k_\star}$ used there coincides with $\QQ_\infty$, which is equivalent to $\QQ_{\mathrm E}$, the limit of the first-moment measure (by (iv) and (v)). Figure~\ref{II:f:laws} compares the three laws of one $\xi_P$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\begin{groupplot}[group style={group size=2 by 1,horizontal sep=1.6cm},
  width=6.9cm,height=5.2cm,ybar=0pt,/pgf/bar width=7pt,ymin=0,ymax=0.72,
  xtick={-1,0,1},xmin=-1.6,xmax=1.6,enlarge x limits=false,
  ytick={0,0.2,0.4,0.6},yticklabels={$0$,$0.2$,$0.4$,$0.6$},
  tick label style={font=\footnotesize},label style={font=\footnotesize},title style={font=\footnotesize},
  legend style={font=\footnotesize,draw=none,fill=none,at={(0.02,0.98)},anchor=north west},legend cell align=left]
\nextgroupplot[title={$\lvert P\rvert=3$},xlabel={$x$}]
\addplot[fill=figgris!45,draw=figgris] coordinates {(-1,0.375) (0,0.25) (1,0.375)};
\addplot[fill=figorange!55,draw=figorange] coordinates {(-1,0.1865) (0,0.2215) (1,0.5919)};
\addplot[fill=figbleu!60,draw=figbleu] coordinates {(-1,0.1729) (0,0.1818) (1,0.6453)};
\legend{$\Ploc$,$\QQ_\infty$,$\QQ_{\mathrm E}$}
\nextgroupplot[title={$\lvert P\rvert=9$},xlabel={$x$}]
\addplot[fill=figgris!45,draw=figgris] coordinates {(-1,0.45) (0,0.1) (1,0.45)};
\addplot[fill=figorange!55,draw=figorange] coordinates {(-1,0.3069) (0,0.0952) (1,0.5979)};
\addplot[fill=figbleu!60,draw=figbleu] coordinates {(-1,0.3034) (0,0.0899) (1,0.6067)};
\end{groupplot}
\end{tikzpicture}
\caption{The law of $\xi_P$ under the local model $\Ploc$ (grey), the Cramér law $\QQ_\infty$, of density proportional to $e^{u_Px}$ (orange), and the Euler law $\QQ_{\mathrm E}$, of density proportional to $(1-u_Px)^{-1}$ (blue), for $\lvert P\rvert=3$ and $\lvert P\rvert=9$ (Proposition~\ref{II:p:euler}(iv)); exact values. Both tilts move a mass of order $u_P$ towards $x=1$; their means are $0.405$ and $0.472$ for $\lvert P\rvert=3$, $0.291$ and $0.303$ for $\lvert P\rvert=9$. As $\sum_P u_P^2=\infty$, each tilted product law is singular with respect to $\Ploc$; the two tilts differ by $O(u_P^3)$ at $x=\pm1$ and by a relative $O(u_P^2)$ at $x=0$, so that their product laws are equivalent. For $n$ odd, $\QQ_{\mathrm E}$ is the limit of the law of the $\chi_D(P)$ under the first-moment measure (Proposition~\ref{II:p:euler}(v)).}\label{II:f:laws}
\end{figure}
\subsection{The coarse field on a dyadic window}\label{II:ss:coarse}

\textbf{Parameters.} We fix $\varepsilon_0=\frac14$. The constants~\eqref{II:e:cst}, the parameters $\mathsf N$, $M_{\mathrm{nd}}$, $s_{\mathrm{nd}}$ of~\eqref{II:e:Ns}, the generation $g=g(\varepsilon_0,q)$ of~\eqref{II:e:gA} and $\mathsf r_E=C_E$ of~\eqref{II:e:rE} are taken at the level $\varepsilon=\varepsilon_0$, with the constants of the uniform reading (Proposition~\ref{II:p:uniform}(i)); they depend only on $q$ \cite[\S1.2]{P10bis}. The integers $\delta_\star$, $J$ and $M=2^J$ are those of~\eqref{II:e:lengths} for this $g$, and, for $k\ge0$,
\begin{equation}\label{II:e:dk}
\bar d_k=2^{i_0+k+3+g},\qquad\lambda_{\mathrm{int}}=\frac\pi4\,2^g,\qquad X_n=\lceil\log_qn\rceil+2 .
\end{equation}
The degree $\bar d_k=2^{i_j+g}$, with $j=k+3$, separates the coarse primes from those of the fine blocks of the window $W_j$ \cite[(1.5)]{P10bis}: the rank $k$ of the first passage and the index $j$ of the window are linked by $j=k+3$. For a window $j$ we take, as in \cite[\S5.4]{P10}, $\cV=\{(\mathsf i-1)2^{s_{\mathrm{nd}}}:\ 1\le\mathsf i\le M_{\mathrm{nd}}\}$, $\cG'=\bigcup_{\mathsf u\in\cV}\cG^{(j)}_{\mathsf u}$ and $\mathsf m_E=0$. Finally put
\begin{equation}\label{II:e:rhoq}
\rho_q=\frac\pi8\bigl(1+2^{-i_0-2}\bigr),\qquad\kappa_q=\cosh\rho_q-1,\qquad\kappa_{q,p}=\frac{\rho_q^{2p}}{(2p)!}\quad(p\ge1),
\end{equation}
so that $\sum_{p\ge1}\kappa_{q,p}=\kappa_q$. As $i_0\ge6$, $\rho_q\le0.3943$, $\frac12\rho_q^2\le0.078$ and $\kappa_q\le0.079$.

\begin{lemma}[The window {\cite[\lemw~3.1]{P10bis}}]\label{II:l:window6}
Let $k\ge0$ and $t\in W_{k+3}$. Then $t\log q\in\pi2^{-k-3}[1-2^{-i_0-2},1+2^{-i_0-2}]$, $0<2^kt\log q\le\rho_q$ and $\bar d_k\log q\,\lvert t-c_{k+3}\rvert\le\lambda_{\mathrm{int}}$.
\end{lemma}

\begin{proof}
Let $j=k+3$. Then $c_j\log q=\pi2^{-j}$ and $\lvert t-c_j\rvert\log q\le\frac14\fp\log q\,2^{-i_j}=\pi2^{-j}2^{-i_0-2}$. Finally $\bar d_k=2^{i_j+g}$, so $\bar d_k\log q\,\lvert t-c_j\rvert\le2^{i_j+g}\cdot\frac\pi4\,2^{-i_j}=\lambda_{\mathrm{int}}$.
\end{proof}

\begin{lemma}[Squares term and divisors {\cite[\lemw~3.2]{P10bis}}]\label{II:l:sqdiv}
Let $n\ge3$ and $\mathsf P^{\mathrm{div}}=\sum_{\deg P\le X_n}\lvert P\rvert^{-1}(1-x_P^2)\in\fX$; as $X_n\le\lceil\log_3n\rceil+2\le n$, $\mathsf P^{\mathrm{div}}$ only involves variables $x_P$ with $\deg P\le n$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item Let $k\ge0$ with $2^{J-k-3}(1-2^{-i_0-2})\ge2(k+2)v$, $D\in\cH_n$ and $t\in W_{k+3}$. Then
\begin{cadre}
\[\sM_n(D)\ge\Phi^{(1)}_M(D;t)+\tfrac12(k+3)\,v-2.98-\tfrac12S(D).\]
\end{cadre}
\item For $D\in\cH_n$, $S(D)=\sum_{P\mid D}\lvert P\rvert^{-1}\le\mathsf P^{\mathrm{div}}(\chi_D)+\frac1{50}$. For $\mathbf x\in\Omega_n$, $\mathsf P^{\mathrm{div}}(\mathbf x)\ge0$. The polynomial $\mathsf P^{\mathrm{div}}$ has degree at most $2X_n$ and mass at most $2(1+\log X_n)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $x=2t\log q$. By Lemma~\ref{II:l:window6}, $x\in2\pi2^{-k-3}[1-2^{-i_0-2},1+2^{-i_0-2}]$; as $i_0\ge6$, $0<x\le\frac\pi4(1+2^{-8})<1$. Moreover $\frac{3x}2\in\frac{3\pi}8\,2^{-k}[1-2^{-8},1+2^{-8}]$, so $\log\frac{3x}2\in[0.15-kv,\ 0.17]$ and $\lvert\log\frac{3x}2\rvert+\log2\le(k+1)v+0.17\le(k+2)v$. The hypothesis gives $Mx\ge2\pi2^{J-k-3}(1-2^{-i_0-2})\ge4\pi(k+2)v$; it also implies $J\ge k+5$, so $M\ge2$ is even. By Proposition~\ref{II:p:squares},
\[\sM_n(D)\ge\Phi^{(1)}_M(D;t)+\tfrac12\log\frac{2^{k+3}}{2\pi(1+2^{-i_0-2})}-2.05-\tfrac12S(D),\]
and $\frac12\log(2\pi(1+2^{-8}))\le0.921$.

(ii) For $\mathbf x\in\Omega_n$, $1-x_P^2\in\{0,1\}$. As $\chi_D(P)^2=1-\ind_{\{P\mid D\}}$, $\mathsf P^{\mathrm{div}}(\chi_D)=\sum_{P\mid D,\ \deg P\le X_n}\lvert P\rvert^{-1}$. The prime divisors of $D$ of degree $>X_n$ are at most $n/X_n$ in number, and each satisfies $\lvert P\rvert^{-1}\le q^{-X_n-1}\le q^{-3}n^{-1}$; their contribution is at most $\frac1{X_nq^3}\le\frac1{54}$. Finally $\deg x_P^2=2\deg P$ and, by~\eqref{II:e:Nq}, $\nrm{\mathsf P^{\mathrm{div}}}\le2\sum_{d\le X_n}N_q(d)q^{-d}\le2(1+\log X_n)$.
\end{proof}

\begin{definition}[Deviation at the point {\cite[\defw~3.3]{P10bis}}]\label{II:d:dev}
For $k\ge0$, $p\ge1$, $i\ge0$, $\mathbf x\in\RR^{\cP_{\le n}}$ and $t\in\RR$, with $2^k\le n$, put
\begin{gather*}
\sS_k(\mathbf x;t)=\sum_{\deg P\le2^k}a_P(t)\,x_P,\\
R_{k,p}(\mathbf x)=\sum_{\deg P\le2^k}\Bigl(\frac{\deg P}{2^k}\Bigr)^{2p}\frac{x_P-\bar\xi_P}{\lvert P\rvert^{1/2}},\qquad U_{i,p}(\mathbf x)=\sum_{P\in\cD_i}\Bigl(\frac{\deg P}{2^i}\Bigr)^{2p}\frac{x_P-\bar\xi_P}{\lvert P\rvert^{1/2}},
\end{gather*}
where $\bar\xi_P=f'_P(u_P)$ is that of Definition~\ref{II:d:Q}. Thus $\sS_k(\mathbf x;0)=\sS_k(\mathbf x)$, and $\sS_k(\mathbf x;t)-\sS_k(\mathbf x)=\sum_{\deg P\le2^k}(\cos(t\deg P\log q)-1)\lvert P\rvert^{-1/2}x_P$ is the deviation of the field from the central walk.
\end{definition}

\begin{lemma}[Deviation at the point {\cite[\lemw~3.4]{P10bis}}]\label{II:l:dev}
Let $k\ge0$ with $2^k\le n$, and $p\ge1$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item For $\mathbf x\in\RR^{\cP_{\le n}}$ and $t\in W_{k+3}$,
\begin{cadre}
\[\sS_k(\mathbf x;t)-\sS_k(\mathbf x)\ge-\tfrac12\rho_q^2-\sum_{p'\ge1}\kappa_{q,p'}\,\lvert R_{k,p'}(\mathbf x)\rvert .\]
\end{cadre}
\item $R_{k,p}=\sum_{i\le k}4^{-p(k-i)}\,U_{i,p}$.
\item Let $k_\star\ge i$ with $2^{k_\star}\le n$. The variable $U_{i,p}(\xi)$ is a function of the $\xi_P$, $P\in\cD_i$; under $\QQ_{k_\star}$ it is centred, $\EE_{\QQ_{k_\star}}U_{i,p}(\xi)^2\le1$ and $\EE_{\QQ_{k_\star}}U_{i,p}(\xi)^4\le16$.
\item $\Eloc R_{k,p}(\xi)^2\le2$ and $\Eloc R_{k,p}(\xi)^4\le32$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $\tilde x_P=x_P-\bar\xi_P$. The deviation is the sum of $\sum_{\deg P\le2^k}(\cos(t\deg P\log q)-1)\lvert P\rvert^{-1/2}\bar\xi_P$ and of the same sum with $\tilde x_P$ in place of $\bar\xi_P$.

\emph{Mean part.} By Lemma~\ref{II:l:Q}(a), $0\le\lvert P\rvert^{-1/2}\bar\xi_P\le\lvert P\rvert^{-1}$; with $1-\cos z\le\frac{z^2}2$, \eqref{II:e:Nq} and $\sum_{d\le2^k}d\le4^k$, the first sum is at least
\[-\frac{(t\log q)^2}2\sum_{d\le2^k}d^2N_q(d)q^{-d}\ge-\frac{(t\log q)^2}2\sum_{d\le2^k}d\ge-\tfrac12(2^kt\log q)^2\ge-\tfrac12\rho_q^2,\]
by Lemma~\ref{II:l:window6}.

\emph{Centred part.} The sum over $P$ is finite, and the expansion of $\cos$ gives
\[\sum_{\deg P\le2^k}\bigl(\cos(t\deg P\log q)-1\bigr)\lvert P\rvert^{-1/2}\tilde x_P=\sum_{p'\ge1}\frac{(-1)^{p'}(2^kt\log q)^{2p'}}{(2p')!}\,R_{k,p'}(\mathbf x),\]
and $(2^kt\log q)^{2p'}/(2p')!\le\kappa_{q,p'}$ by Lemma~\ref{II:l:window6}.

(ii) The blocks $\cD_i$, $i\le k$, partition the primes of degree at most $2^k$, and $(\deg P/2^k)^{2p}=4^{-p(k-i)}(\deg P/2^i)^{2p}$.

(iii) Lemma~\ref{II:l:Q}(b), with $c_P=(\deg P/2^i)^{2p}u_P$ for $P\in\cD_i$, applies with $\sigma^2\le\bar s_i\le1$; it gives the fourth moment, and the second moment is at most $\sigma^2$, as $\Var_\QQ\xi_P\le1$.

(iv) Let $c_P=(\deg P/2^k)^{2p}u_P$, $A=\sum_{\deg P\le2^k}c_P\xi_P$ and $b=\sum_{\deg P\le2^k}c_P\bar\xi_P$, so that $R_{k,p}(\xi)=A-b$. By~\eqref{II:e:Nq}, $\sum_Pc_P^2\le\sum_{d\le2^k}\frac1d(\frac d{2^k})^{4p}\le1$ and, as $0\le\bar\xi_P\le u_P$, $0\le b\le\sum_{d\le2^k}\frac1d(\frac d{2^k})^{2p}\le1$. Under $\Ploc$, $A$ is centred; by Lemma~\ref{II:l:HK}(ii), $\Eloc A^2\le1$ and $\Eloc A^4\le3$. Hence $\Eloc R_{k,p}(\xi)^2=\Eloc A^2+b^2\le2$ and $\Eloc R_{k,p}(\xi)^4\le8(\Eloc A^4+b^4)\le32$.
\end{proof}

\begin{definition}[Intermediate part and correction {\cite[\defw~3.5]{P10bis}}]\label{II:d:inter}
Let $k\ge0$ with $\bar d_k\le M$, and $c=c_{k+3}$. Put $N_{\mathrm{int}}=2^g$, $r_{\mathrm{int}}=\frac\pi4$, $b^{\mathrm{int}}_k=\frac\fp{4N_{\mathrm{int}}}2^{-i_{k+3}}$ and, for $1\le m\le N_{\mathrm{int}}$,
\[c_{k,m}=c+(2m-1-N_{\mathrm{int}})\,b^{\mathrm{int}}_k,\qquad W^{(m)}_{k+3}=\bigl[c_{k,m}-b^{\mathrm{int}}_k,\,c_{k,m}+b^{\mathrm{int}}_k\bigr],\]
so that $W_{k+3}=\bigcup_{m=1}^{N_{\mathrm{int}}}W^{(m)}_{k+3}$. For $1\le m\le N_{\mathrm{int}}$, $p\ge0$, $\mathbf x\in\RR^{\cP_{\le n}}$ and $t\in\RR$, put
\begin{gather*}
\mathsf I_k(\mathbf x;t)=\sum_{2^k<\deg P\le\bar d_k}a_P(t)\,x_P,\qquad E^c_k(\mathbf x;t)=\sum_{\deg P\le\bar d_k}\frac{\deg P}M\,a_P(t)\,x_P,\\
U^{\mathrm{int}}_{k,m,p}(\mathbf x)=\sum_{2^k<\deg P\le\bar d_k}\Bigl(\frac{\deg P}{\bar d_k}\Bigr)^p\cos^{(p)}(c_{k,m}\deg P\log q)\,\frac{x_P}{\lvert P\rvert^{1/2}},\\
U^E_{k,p}(\mathbf x)=\sum_{\deg P\le\bar d_k}\frac{\deg P}M\Bigl(\frac{\deg P}{\bar d_k}\Bigr)^p\cos^{(p)}(c\deg P\log q)\,\frac{x_P}{\lvert P\rvert^{1/2}},
\end{gather*}
where $\cos^{(p)}$ is the $p$-th derivative of $\cos$. Put $\sigma_{\mathrm{int}}=(v(i_0+3+g))^{1/2}$, $s_{\mathrm{int}}=g+2$, $C_{\mathrm{int}}=4e^{r_{\mathrm{int}}}\sigma_{\mathrm{int}}\sqrt{s_{\mathrm{int}}}$ and
\[h^{\mathrm{int}}_k=\frac{e^{r_{\mathrm{int}}(2s_{\mathrm{int}}-1)}}{C_{\mathrm{int}}^{2s_{\mathrm{int}}}}\sum_{m=1}^{N_{\mathrm{int}}}\sum_{p\ge0}\frac{r_{\mathrm{int}}^p}{p!}\bigl(U^{\mathrm{int}}_{k,m,p}\bigr)^{2s_{\mathrm{int}}},\qquad h^E_k=e^{\lambda_{\mathrm{int}}}\sum_{p\ge0}\frac{\lambda_{\mathrm{int}}^p}{p!}\bigl(U^E_{k,p}\bigr)^2 .\]
The series converge coefficientwise, on a finite set of monomials; $h^{\mathrm{int}}_k$ and $h^E_k$ are elements of $\fX$, non-negative at every point.
\end{definition}

\begin{lemma}[Intermediate part and correction {\cite[\lemw~3.6]{P10bis}}]\label{II:l:inter}
Let $k\ge0$ with $\bar d_k\le M$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item For $\mathbf x\in\RR^{\cP_{\le n}}$,
\[\ind_{\{\inf_{t\in W_{k+3}}\mathsf I_k(\mathbf x;t)<-C_{\mathrm{int}}\}}\le h^{\mathrm{int}}_k(\mathbf x),\qquad\ind_{\{\sup_{t\in W_{k+3}}\lvert E^c_k(\mathbf x;t)\rvert>1\}}\le h^E_k(\mathbf x).\]
\item $h^{\mathrm{int}}_k$ is a polynomial in the $x_P$, $2^k<\deg P\le\bar d_k$, and $\Eloc h^{\mathrm{int}}_k(\xi)\le\frac1{100}$.
\item $h^E_k$ is a polynomial in the $x_P$, $\deg P\le\bar d_k$, and $\Eloc h^E_k(\xi)^2\le3e^{4\lambda_{\mathrm{int}}}(\bar d_k/M)^4$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The intervals $W^{(m)}_{k+3}$ are consecutive: the right end of $W^{(m)}_{k+3}$ is the left end of $W^{(m+1)}_{k+3}$, the left end of $W^{(1)}_{k+3}$ is $c-N_{\mathrm{int}}b^{\mathrm{int}}_k$ and the right end of $W^{(N_{\mathrm{int}})}_{k+3}$ is $c+N_{\mathrm{int}}b^{\mathrm{int}}_k$; as $N_{\mathrm{int}}b^{\mathrm{int}}_k=\frac14\fp2^{-i_{k+3}}$, their union is $W_{k+3}$. Let $t\in W_{k+3}$ and $m$ with $t\in W^{(m)}_{k+3}$. As $\bar d_k=2^{i_{k+3}+g}$ and $\fp\log q=\pi$, $\bar d_k\log q\,\lvert t-c_{k,m}\rvert\le\bar d_k\log q\,b^{\mathrm{int}}_k=\frac\pi4\,2^gN_{\mathrm{int}}^{-1}=r_{\mathrm{int}}$. The Taylor expansion of $\cos$ at $c_{k,m}\deg P\log q$, applied to $\cos(t\deg P\log q)$ with $(t-c_{k,m})\deg P\log q=\frac{\deg P}{\bar d_k}\,\bar d_k\log q\,(t-c_{k,m})$, gives, the sum over $P$ being finite,
\[\mathsf I_k(\mathbf x;t)=\sum_{p\ge0}\frac{(\bar d_k\log q\,(t-c_{k,m}))^p}{p!}\,U^{\mathrm{int}}_{k,m,p}(\mathbf x),\qquad\lvert\mathsf I_k(\mathbf x;t)\rvert\le S_m:=\sum_{p\ge0}\frac{r_{\mathrm{int}}^p}{p!}\,\lvert U^{\mathrm{int}}_{k,m,p}(\mathbf x)\rvert .\]
The weights $\frac{r_{\mathrm{int}}^p}{p!}$, $p\ge0$, have sum $e^{r_{\mathrm{int}}}$; Jensen's inequality for the convex function $z\mapsto z^{2s_{\mathrm{int}}}$ gives
\[S_m^{2s_{\mathrm{int}}}\le e^{r_{\mathrm{int}}(2s_{\mathrm{int}}-1)}\sum_{p\ge0}\frac{r_{\mathrm{int}}^p}{p!}\bigl(U^{\mathrm{int}}_{k,m,p}(\mathbf x)\bigr)^{2s_{\mathrm{int}}}\le C_{\mathrm{int}}^{2s_{\mathrm{int}}}\,h^{\mathrm{int}}_k(\mathbf x),\]
the omitted terms of $h^{\mathrm{int}}_k$ being non-negative. If $\inf_{t\in W_{k+3}}\mathsf I_k(\mathbf x;t)<-C_{\mathrm{int}}$, some $m$ has $S_m>C_{\mathrm{int}}$, and $h^{\mathrm{int}}_k(\mathbf x)>1$. Likewise, the Taylor expansion at $c\deg P\log q$ gives $E^c_k(\mathbf x;t)=\sum_{p\ge0}\frac{(\bar d_k\log q\,(t-c))^p}{p!}U^E_{k,p}(\mathbf x)$, and $\lvert\bar d_k\log q\,(t-c)\rvert\le\lambda_{\mathrm{int}}$ by Lemma~\ref{II:l:window6}; by the weighted Cauchy--Schwarz inequality, with weights $\frac{\lambda_{\mathrm{int}}^p}{p!}$ of sum $e^{\lambda_{\mathrm{int}}}$, $(\sup_{t\in W_{k+3}}\lvert E^c_k(\mathbf x;t)\rvert)^2\le h^E_k(\mathbf x)$.

(ii) Under $\Ploc$ the $\xi_P$ are independent, symmetric, and $\lvert\xi_P\rvert\le1$. Let $1\le m\le N_{\mathrm{int}}$ and $p\ge0$. The coefficients $c_P$ of $U^{\mathrm{int}}_{k,m,p}$ satisfy $c_P^2\le\lvert P\rvert^{-1}$; by~\eqref{II:e:Nq},
\[\sum_Pc_P^2\le\sum_{2^k<d\le\bar d_k}N_q(d)q^{-d}\le\sum_{2^k<d\le\bar d_k}\frac1d\le v(i_0+3+g)=\sigma_{\mathrm{int}}^2,\]
as $]2^k,\bar d_k]$ is the union of the $i_0+3+g$ sets $]2^{i-1},2^i]$, $k<i\le k+i_0+3+g$, on each of which $\sum\frac1d\le v$. By Lemma~\ref{II:l:HK}(ii) with $r=s_{\mathrm{int}}$, $\Eloc U^{\mathrm{int}}_{k,m,p}(\xi)^{2s_{\mathrm{int}}}\le s_{\mathrm{int}}^{s_{\mathrm{int}}}\sigma_{\mathrm{int}}^{2s_{\mathrm{int}}}$. Hence
\begin{multline*}\Eloc h^{\mathrm{int}}_k(\xi)\le\frac{e^{r_{\mathrm{int}}(2s_{\mathrm{int}}-1)}}{C_{\mathrm{int}}^{2s_{\mathrm{int}}}}\,N_{\mathrm{int}}\,e^{r_{\mathrm{int}}}\,s_{\mathrm{int}}^{s_{\mathrm{int}}}\sigma_{\mathrm{int}}^{2s_{\mathrm{int}}}\\ =N_{\mathrm{int}}\Bigl(\frac{e^{2r_{\mathrm{int}}}s_{\mathrm{int}}\sigma_{\mathrm{int}}^2}{C_{\mathrm{int}}^2}\Bigr)^{s_{\mathrm{int}}}=2^g\,16^{-s_{\mathrm{int}}}=2^{-3g-8}\le\frac1{100}.\end{multline*}

(iii) The coefficients $c_P$ of $U^E_{k,p}$ satisfy $\sum_Pc_P^2\le\sum_{d\le\bar d_k}N_q(d)q^{-d}\frac{d^2}{M^2}\le\sum_{d\le\bar d_k}\frac d{M^2}\le\frac{\bar d_k^2}{M^2}$; by Lemma~\ref{II:l:HK}(ii), $\Eloc U^E_{k,p}(\xi)^4\le3\bar d_k^4M^{-4}$. By the Cauchy--Schwarz inequality, $(h^E_k)^2\le e^{2\lambda_{\mathrm{int}}}\cdot e^{\lambda_{\mathrm{int}}}\sum_{p\ge0}\frac{\lambda_{\mathrm{int}}^p}{p!}(U^E_{k,p})^4$, whence $\Eloc(h^E_k)^2\le3e^{4\lambda_{\mathrm{int}}}\bar d_k^4M^{-4}$.
\end{proof}
\subsection{Weights and the coarse balance}\label{II:ss:weights6}

The \emph{absolute constants} are $C_{\mathrm{vis}}$ of~\eqref{II:e:Cvis} and
\begin{equation}\label{II:e:abs6}
\cpp=\tfrac12e^{-5},\qquad\delta=4\cdot10^{-7},\qquad\vartheta_\circ=\frac{\cpp}{200},\qquad y_R=2000,\qquad c_{\mathrm{div}}=2\cdot10^5 .
\end{equation}
The constants depending on $(q,g)$ are $\lambda_{\mathrm{int}}$, $N_{\mathrm{int}}$, $s_{\mathrm{int}}$, $\sigma_{\mathrm{int}}$, $C_{\mathrm{int}}$ (Definition~\ref{II:d:inter}) and
\begin{equation}\label{II:e:Cgr}
C_{\mathrm{gr}}=\tfrac43+y_R+C_{\mathrm{int}},\qquad C_{\mathrm m}=6e^{2\lambda_{\mathrm{int}}}.
\end{equation}
The constant $\Csgn$ of Lemma~\ref{II:l:sign} may be enlarged; we take $\Csgn\ge1$. Finally $\rho_0=2+\sqrt5$ (Lemma~\ref{II:l:coeffs}).

\begin{definition}[Parameters and threshold {\cite[\defw~4.1]{P10bis}}]\label{II:d:param6}
Let $\bar\alpha\ge2$. Put
\begin{equation}\label{II:e:param6}
\begin{gathered}
k_\star=\min\{k\ge0:\ \sv_k\ge4\bar\alpha+9\},\qquad\varepsilon_{\mathrm w}=\frac{e^{-\bar\alpha}}{100\,(k_\star+1)},\qquad\sigma_{\mathrm w}^2=4\bar\alpha+11,\\
\mathfrak B=\max\Bigl\{3\bar\alpha+6,\ \frac{8e^3\rho_0^2\Csgn\,(k_\star+1)\,\sigma_{\mathrm w}^2\log(1/\varepsilon_{\mathrm w})}\delta\Bigr\},\qquad d_{\mathrm w}=\Bigl\lceil\frac{2\Csgn\mathfrak B\log(1/\varepsilon_{\mathrm w})}\delta\Bigr\rceil,\\
K_{\mathrm w}=2(k_\star+1)\,d_{\mathrm w},\qquad\sw_{\mathrm{gr}}=3K_{\mathrm w}2^{k_\star}+2s_{\mathrm{int}}\bar d_{k_\star}+2X_n .
\end{gathered}
\end{equation}
The \emph{coarse threshold} $(\mathrm S^{\mathrm{gr}})$ at $(n,\bar\alpha)$ is the conjunction of the four conditions
\begin{equation}\label{II:e:Sgr}
\begin{gathered}
\mathrm{(G1)}\ \ \sw_{\mathrm{gr}}\le\frac n8,\qquad\mathrm{(G2)}\ \ 2^{J-k_\star-3}(1-2^{-i_0-2})\ge2(k_\star+2)v\ \ \text{and}\ \ i_0+k_\star+3+g\le J,\\
\mathrm{(G3)}\ \ \tfrac43\sqrt6\,e^{2\lambda_{\mathrm{int}}}e^{\bar\alpha}\bar d_{k_\star}^2\le\vartheta_\circ M^2,\qquad\mathrm{(G4)}\ \ \tfrac{15}4\,n^2\,C_{\mathrm m}\le q^{n/10}.
\end{gathered}
\end{equation}
\end{definition}

\begin{lemma}[Parameters and threshold {\cite[\lemw~4.2]{P10bis}}]\label{II:l:param6}
Let $\bar\alpha\ge2$, with the notation~\eqref{II:e:param6} of Definition~\ref{II:d:param6}.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $24\le k_\star<\frac{4\bar\alpha+11.14}v+1$, $4\bar\alpha+9\le\sv_{k_\star}<4\bar\alpha+10$, $2^{k_\star}<2e^{4\bar\alpha+11.14}$ and $\sigma^2(\sS_i)\le\sigma_{\mathrm w}^2$ for $i\le k_\star$.
\item $\mathfrak B\ge3\bar\alpha+6$, $d_{\mathrm w}\ge3$, $\mathfrak B^2\ge e^3\rho_0^2K_{\mathrm w}\sigma_{\mathrm w}^2$ and $K_{\mathrm w}\ge12\log(1/\varepsilon_{\mathrm w})$, so that $e^{-K_{\mathrm w}}\le\varepsilon_{\mathrm w}^{12}$.
\item The quantities $k_\star$, $\log(1/\varepsilon_{\mathrm w})$, $\sigma_{\mathrm w}^2$, $\mathfrak B$, $d_{\mathrm w}$, $K_{\mathrm w}$, $\sw_{\mathrm{gr}}$, $\bar d_{k_\star}$ and $e^{\bar\alpha}$ are non-decreasing functions of $\bar\alpha$; if $(\mathrm S^{\mathrm{gr}})$ holds at $(n,\bar\alpha)$, it holds at $(n,\bar\alpha')$ for every $\bar\alpha'\in[2,\bar\alpha]$.
\item Under (G1), $2^{k_\star}\le n$, $\bar d_{k_\star}\le n$ and $5K_{\mathrm w}\le n\,2^{-26}$. Under (G2), $\bar d_{k_\star}\le M$ and, for $0\le k\le k_\star$, $2^{J-k-3}(1-2^{-i_0-2})\ge2(k+2)v$, which is the hypothesis of Lemma~\ref{II:l:sqdiv}(i).
\item For every real $C\ge0$ there is an integer $n^{\mathrm{gr}}=n^{\mathrm{gr}}(q,g,C)$ such that, for every $n\ge n^{\mathrm{gr}}$ and every $\bar\alpha\in[2,\frac N{10}+C]$, $(\mathrm S^{\mathrm{gr}})$ holds at $(n,\bar\alpha)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{II:l:blocks}(b), $\sv_k\le kv+1$; as $\sv_{k_\star}\ge17$, $k_\star\ge16/v$, so $k_\star\ge24$. As $k_\star\ge1$, $\sv_{k_\star-1}<4\bar\alpha+9$, so $(k_\star-1)v-2.14<4\bar\alpha+9$, and $\sv_{k_\star}=\sv_{k_\star-1}+s_{k_\star}<4\bar\alpha+10$, as $s_i\le1$. Finally $2^{k_\star}=e^{vk_\star}$, and $\sigma^2(\sS_i)\le\sv_{k_\star}+0.41<\sigma_{\mathrm w}^2$ by Lemma~\ref{II:l:blocks}(b).

(b) As $\mathfrak B\ge6$, $\delta<1$ and $\Csgn\ge1$, $\frac{2\Csgn\mathfrak B\log(1/\varepsilon_{\mathrm w})}\delta\ge12\log\frac1{\varepsilon_{\mathrm w}}\ge117$, since $\log\frac1{\varepsilon_{\mathrm w}}=\bar\alpha+\log(100(k_\star+1))\ge2+\log2500$ by (a); whence $d_{\mathrm w}\ge3$ and $K_{\mathrm w}\ge d_{\mathrm w}\ge12\log\frac1{\varepsilon_{\mathrm w}}$. Moreover $d_{\mathrm w}\le\frac{4\Csgn\mathfrak B\log(1/\varepsilon_{\mathrm w})}\delta$, so $e^3\rho_0^2K_{\mathrm w}\sigma_{\mathrm w}^2\le\mathfrak B\cdot\frac{8e^3\rho_0^2\Csgn(k_\star+1)\sigma_{\mathrm w}^2\log(1/\varepsilon_{\mathrm w})}\delta\le\mathfrak B^2$.

(c) $k_\star$ is non-decreasing in $\bar\alpha$, and $\log(1/\varepsilon_{\mathrm w})=\bar\alpha+\log(100(k_\star+1))$; the other quantities are non-decreasing functions of these. The left-hand sides of (G1), (G3) and of the second condition of (G2) are thus non-decreasing in $\bar\alpha$, and their right-hand sides do not depend on it. The first condition of (G2) reads $\varphi_J(k_\star)\ge0$, where $\varphi_J(k)=2^{J-k-3}(1-2^{-i_0-2})-2(k+2)v$ decreases in $k$; it thus also gets worse as $\bar\alpha$ grows. Condition (G4) does not depend on $\bar\alpha$.

(d) By (G1), $2^{k_\star}\le K_{\mathrm w}2^{k_\star}\le\frac n{24}$, $\bar d_{k_\star}\le\frac n{16s_{\mathrm{int}}}\le\frac n{16}$ and $K_{\mathrm w}\le\frac n{24\cdot2^{k_\star}}\le\frac n{24\cdot2^{24}}$. By (G2), $\bar d_{k_\star}=2^{i_0+k_\star+3+g}\le2^J=M$; and, for $k\le k_\star$, the left-hand side of the first condition of (G2), written at the rank $k$, decreases in $k$, and its right-hand side increases.

(e) Let $\bar\alpha_n=\frac N{10}+C$; by (c), it suffices to treat $\bar\alpha=\bar\alpha_n$, for $n$ so large that $\bar\alpha_n\ge2$. The constants $C',C''$ of this paragraph depend only on $(q,g,C)$. By (a), $k_\star\le0.4\log_2n+C'$ and $2^{k_\star}\le C'n^{0.4}$; then $\log(1/\varepsilon_{\mathrm w})$ and $\sigma_{\mathrm w}^2$ are $\le C'\log n$, $\mathfrak B\le C'(\log n)^3$, $d_{\mathrm w}\le C'(\log n)^4$, $K_{\mathrm w}\le C'(\log n)^5$, $\bar d_{k_\star}\le C'n^{0.4}$ and $X_n\le C'\log n$. Hence $\sw_{\mathrm{gr}}\le C''n^{0.4}(\log n)^5$, and (G1) holds for large $n$. As $2^{J_n+1}>n$, $2^J>n\,2^{-\delta_\star-1}$; whence $2^{J-k_\star-3}\ge C'^{-1}n^{0.6}$ and $J-(i_0+k_\star+3+g)\ge0.6\log_2n-C'$, which gives (G2) for large $n$. The left-hand side of (G3) is at most $C'n^{0.1}n^{0.8}$, and $M^2\ge n^24^{-\delta_\star-1}$: (G3) holds for large $n$, and so does (G4).
\end{proof}

\begin{definition}[Coarse sets {\cite[\defw~4.3]{P10bis}}]\label{II:d:sets}
Let $\bar\alpha\ge2$, $k_\star$ and the parameters of~\eqref{II:e:param6}, with $2^{k_\star}\le n$, and $\alpha\in[\bar\alpha-1,\bar\alpha]$. For $0\le k\le k_\star$,
\[\cE^\tau_k=\bigl\{\mathbf x\in\RR^{\cP_{\le n}}:\ \sZ_i(\mathbf x)<\alpha\ (0\le i<k),\ \sZ_k(\mathbf x)\ge\alpha\bigr\}=\{\tau_\alpha=k\},\]
and $\cE^{\tau,-}_k$ is defined likewise with $\sZ_i(\mathbf x)<\alpha-2\delta$ $(i<k)$ and $\sZ_k(\mathbf x)\ge\alpha+2\delta$. If moreover $\bar d_{k_\star}\le M$, $\cK_k$ is the set of $\mathbf x\in\Omega_n\cap\cE^\tau_k$ such that
\begin{equation}\label{II:e:Kk}
\sum_{p\ge1}\kappa_{q,p}\lvert R_{k,p}(\mathbf x)\rvert\le y_R,\quad\inf_{t\in W_{k+3}}\mathsf I_k(\mathbf x;t)\ge-C_{\mathrm{int}},\quad\sup_{t\in W_{k+3}}\lvert E^c_k(\mathbf x;t)\rvert\le1,\quad\mathsf P^{\mathrm{div}}(\mathbf x)\le c_{\mathrm{div}} .
\end{equation}
\end{definition}

The sets $\cE^\tau_k$, $0\le k\le k_\star$, are pairwise disjoint, and $\cE^{\tau,-}_k\subset\cE^\tau_k$.

\begin{lemma}[Coarse field on $\cK_k$ {\cite[\lemw~4.4]{P10bis}}]\label{II:l:coarse}
Under the hypotheses of Definition~\ref{II:d:sets}, with $\bar d_{k_\star}\le M$, let $0\le k\le k_\star$, $\mathbf x\in\cK_k$ and $t\in W_{k+3}$. Then
\begin{cadre}
\[\sum_{\deg P\le\bar d_k}\Bigl(1-\frac{\deg P}M\Bigr)a_P(t)\,x_P\ \ge\ \alpha+\tfrac12\sv_k-C_{\mathrm{gr}},\qquad\sv_k\ge kv-2.14,\qquad\mathsf P^{\mathrm{div}}(\mathbf x)\le c_{\mathrm{div}} .\]
\end{cadre}
\end{lemma}

\begin{proof}
By Definitions~\ref{II:d:dev} and~\ref{II:d:inter}, the left-hand side equals $\sS_k(\mathbf x)+(\sS_k(\mathbf x;t)-\sS_k(\mathbf x))+\mathsf I_k(\mathbf x;t)-E^c_k(\mathbf x;t)$. As $\mathbf x\in\cE^\tau_k$, $\sS_k(\mathbf x)=\sZ_k(\mathbf x)+\Lambda_{\le k}\ge\alpha+\frac12\sv_k-0.25$ (Lemma~\ref{II:l:blocks}(c)). By Lemma~\ref{II:l:dev}(i) and~\eqref{II:e:Kk}, $\sS_k(\mathbf x;t)-\sS_k(\mathbf x)\ge-0.078-y_R$; by~\eqref{II:e:Kk}, $\mathsf I_k(\mathbf x;t)\ge-C_{\mathrm{int}}$ and $-E^c_k(\mathbf x;t)\ge-1$. Finally $0.25+0.078+1\le\frac43$. The lower bound for $\sv_k$ is Lemma~\ref{II:l:blocks}(b).
\end{proof}

\begin{definition}[Weights {\cite[\defw~4.5]{P10bis}}]\label{II:d:weights}
Under the hypotheses of Definition~\ref{II:d:sets}, let $0\le k\le k_\star$. The \emph{constraints} of $\cE^\tau_k$ are, for $0\le i\le k$,
\[\mathsf F_{k,i}>z_{k,i}\ \ (i<k),\qquad\mathsf F_{k,k}\ge z_{k,k},\]
with $\mathsf F_{k,i}=-\sS_i$ and $z_{k,i}=-\alpha-\Lambda_{\le i}$ for $i<k$, and $\mathsf F_{k,k}=\sS_k$, $z_{k,k}=\alpha+\Lambda_{\le k}$. For each $(k,i)$, $p_{k,i}$ is a polynomial given by Lemma~\ref{II:l:step}, with $\mathfrak B$, $\delta$, $\epsilon=\varepsilon_{\mathrm w}$ and the centre $z=z_{k,i}+\delta$: of degree at most $d_{\mathrm w}$, with $0\le p_{k,i}\le1$ on $[-\mathfrak B,\mathfrak B]$, $p_{k,i}\le\varepsilon_{\mathrm w}$ on $[-\mathfrak B,z_{k,i}]$ and $p_{k,i}\ge1-\varepsilon_{\mathrm w}$ on $[z_{k,i}+2\delta,\mathfrak B]$. The \emph{weight} of rank $k$ is
\[\mathfrak w_k=\prod_{i=0}^kp_{k,i}(\mathsf F_{k,i})^2\ \in\fX .\]
The \emph{box} is $\cB=\{\mathbf x:\ \lvert\sS_i(\mathbf x)\rvert\le\mathfrak B\ (0\le i\le k_\star)\}$, $\cB^c$ is its complement, and $\mathsf O=\sum_{i\le k_\star}(\sS_i/\mathfrak B)^{K_{\mathrm w}}\in\fX$.
\end{definition}

The two polynomial steps of Figure~\ref{II:f:step} frame the indicator of one constraint; the weight is the product of the squares of these steps over the $k+1$ constraints.

\begin{lemma}[Weights {\cite[\lemw~4.6]{P10bis}}]\label{II:l:weights}
Under the hypotheses of Definition~\ref{II:d:weights}:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item the polynomials $p_{k,i}$ exist; $\mathfrak w_k\ge0$ at every point, $\mathfrak w_k$ is a polynomial in the $x_P$, $\deg P\le2^k$, and $\deg\mathfrak w_k\le K_{\mathrm w}2^{k_\star}$;
\item on $\cB$: $0\le\mathfrak w_k\le1$, $\mathfrak w_k\le\varepsilon_{\mathrm w}^2$ off $\cE^\tau_k$, $\mathfrak w_k\ge1-2(k_\star+1)\varepsilon_{\mathrm w}$ on $\cE^{\tau,-}_k$, and $\sum_{k\le k_\star}\mathfrak w_k\le\ind_{\{\tau_\alpha\le k_\star\}}+(k_\star+1)\varepsilon_{\mathrm w}^2$;
\item $\mathsf O\ge\ind_{\cB^c}$ at every point, and $\mathsf O$ has degree at most $K_{\mathrm w}2^{k_\star}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{II:l:blocks}(c) and Lemma~\ref{II:l:param6}(a), $\lvert z_{k,i}\rvert\le\bar\alpha+\frac12\sv_{k_\star}\le3\bar\alpha+5\le\mathfrak B-\delta$; hence $z_{k,i}+\delta\in[-\mathfrak B,\mathfrak B]$. As $\mathfrak B\ge1$, $\delta\le\mathfrak B$, $\varepsilon_{\mathrm w}<\frac12$ and $2\Csgn(\mathfrak B/\delta)\log(1/\varepsilon_{\mathrm w})\le d_{\mathrm w}$, Lemma~\ref{II:l:step} provides $p_{k,i}$, and $[-\mathfrak B,z_{k,i}]$, $[z_{k,i}+2\delta,\mathfrak B]$ are the intervals stated. The weight is a product of squares. The forms $\mathsf F_{k,i}$ have degree at most $2^k$; by~\eqref{II:e:rules}, $\mathfrak w_k$ has degree at most $2(k+1)d_{\mathrm w}2^k\le K_{\mathrm w}2^{k_\star}$.

(b) On $\cB$, each $\mathsf F_{k,i}(\mathbf x)$ lies in $[-\mathfrak B,\mathfrak B]$, so each factor lies in $[0,1]$. If $\mathbf x\in\cB\setminus\cE^\tau_k$, a constraint fails: $\mathsf F_{k,i}\le z_{k,i}$ for some $i<k$, or $\mathsf F_{k,k}<z_{k,k}$; in both cases the corresponding factor is at most $\varepsilon_{\mathrm w}^2$. On $\cE^{\tau,-}_k\cap\cB$, each constraint holds with the margin $2\delta$, and $\mathfrak w_k\ge(1-\varepsilon_{\mathrm w})^{2(k+1)}\ge1-2(k_\star+1)\varepsilon_{\mathrm w}$. As the $\cE^\tau_k$ are disjoint, at every point of $\cB$ at most one $\mathfrak w_k$ exceeds $\varepsilon_{\mathrm w}^2$; it is at most $1$, and it is the one of index $k=\tau_\alpha(\mathbf x)$.

(c) $K_{\mathrm w}$ is even; if $\lvert\sS_i(\mathbf x)\rvert>\mathfrak B$, the term of index $i$ of $\mathsf O$ exceeds $1$, and the others are non-negative. The degree follows from~\eqref{II:e:rules}.
\end{proof}

For a real polynomial $p(z)=\sum_jc_jz^j$ and $\mathfrak B>0$, put $\lvert p\rvert_{\mathfrak B}=\sum_j\lvert c_j\rvert\,\mathfrak B^j$; by Lemma~\ref{II:l:coeffs}, $\lvert p\rvert_{\mathfrak B}\le4\nrm p_{\mathfrak B}(d+1)\rho_0^d$ if $p$ has degree $d$ and $\mathfrak B\ge1$.

\begin{lemma}[Moments of products {\cite[\lemw~4.7]{P10bis}}, {\cite[\lemw~2.23(iii)]{USp}}]\label{II:l:prodmom}
Let $\mathsf F_1,\dots,\mathsf F_m$ be forms in variables $x_P$, $\deg P\le n$, with $\sigma^2(\mathsf F_b)\le\sigma_\circ^2$, let $\mathfrak B>0$ and $K\ge1$ an integer. Let $p_1,\dots,p_r$ be real polynomials of one variable, $b_1,\dots,b_r$ indices, and $\sP=\prod_{\varrho\le r}p_\varrho(\mathsf F_{b_\varrho})$, with $\sum_\varrho\deg p_\varrho\le2K$. Then, for every $b$,
\[\Eloc\bigl[\lvert\sP(\xi)\rvert\,\ind_{\{\lvert\mathsf F_b(\xi)\rvert>\mathfrak B\}}\bigr]\le\Bigl(\prod_\varrho\lvert p_\varrho\rvert_{\mathfrak B}\Bigr)\Bigl(\frac{K\sigma_\circ^2}{\mathfrak B^2}\Bigr)^K .\]
\end{lemma}

\begin{proof}
This is the proof of \cite[\lemw~2.23(iii)]{USp}, where the bound on the moments of order $2K$ is given by Lemma~\ref{II:l:HK}(ii): under $\Ploc$ the $\xi_P$ are independent, symmetric and bounded by $1$, so $\Eloc\mathsf F_b(\xi)^{2K}\le(K\sigma_\circ^2)^K$. Write $p_\varrho(z)=\sum_jc^{(\varrho)}_jz^j$. Expanding, $\lvert\sP\rvert\le\sum_{\vec\jmath}\prod_\varrho\lvert c^{(\varrho)}_{j_\varrho}\rvert\,\lvert\mathsf F_{b_\varrho}\rvert^{j_\varrho}$, with $\lvert\vec\jmath\rvert=\sum_\varrho j_\varrho\le2K$. On $\{\lvert\mathsf F_b\rvert>\mathfrak B\}$, each product is at most $\mathfrak B^{-s}\lvert\mathsf F_b\rvert^s\prod_\varrho\lvert\mathsf F_{b_\varrho}\rvert^{j_\varrho}$, with $s=2K-\lvert\vec\jmath\rvert$; the generalised Hölder inequality, for $2K$ factors, bounds its expectation by $\mathfrak B^{-s}(K\sigma_\circ^2)^K$. Summing, the bound is $\sum_{\vec\jmath}\prod_\varrho\lvert c^{(\varrho)}_{j_\varrho}\rvert\mathfrak B^{\lvert\vec\jmath\rvert}\cdot\mathfrak B^{-2K}(K\sigma_\circ^2)^K=\prod_\varrho\lvert p_\varrho\rvert_{\mathfrak B}\cdot(K\sigma_\circ^2/\mathfrak B^2)^K$.
\end{proof}

\begin{lemma}[Local box {\cite[\lemw~4.8]{P10bis}}]\label{II:l:box}
Under the hypotheses of Definition~\ref{II:d:weights}, for $0\le k\le k_\star$:
\[\begin{gathered}
\Ploc(\xi\in\cB^c)\le(k_\star+1)e^{-3K_{\mathrm w}},\qquad\Eloc\bigl[\mathfrak w_k(\xi)\ind_{\cB^c}\bigr]\le(k_\star+1)e^{-2K_{\mathrm w}},\\
\Eloc\bigl[\mathfrak w_k(\xi)^2\ind_{\cB^c}\bigr]\le(k_\star+1)e^{-K_{\mathrm w}},\qquad\Eloc\mathfrak w_k(\xi)^2\le2,\qquad\Eloc\bigl[\mathfrak w_k(\xi)\,\mathsf O(\xi)\bigr]\le2(k_\star+1)^2e^{-K_{\mathrm w}}.
\end{gathered}\]
\end{lemma}

\begin{proof}
The forms of the box are the $\sS_b$, $b\le k_\star$, with $\sigma^2(\sS_b)\le\sigma_{\mathrm w}^2$ (Lemma~\ref{II:l:param6}(a)); put $\theta_\circ=K_{\mathrm w}\sigma_{\mathrm w}^2/\mathfrak B^2\le e^{-3}\rho_0^{-2}$ (Lemma~\ref{II:l:param6}(b)). Each step has degree $d'\le d_{\mathrm w}$ and satisfies $0\le p_{k,i}\le1$ on $[-\mathfrak B,\mathfrak B]$; hence $\lvert p_{k,i}\rvert_{\mathfrak B}\le4(d'+1)\rho_0^{d'}\le4(d_{\mathrm w}+1)\rho_0^{d_{\mathrm w}}\le(e\rho_0)^{d_{\mathrm w}}$, as $\log(4(d_{\mathrm w}+1))\le d_{\mathrm w}$ for $d_{\mathrm w}\ge3$.

\emph{Box.} Markov's inequality of order $2K_{\mathrm w}$ and Lemma~\ref{II:l:HK}(ii) give $\Ploc(\lvert\sS_b(\xi)\rvert>\mathfrak B)\le\theta_\circ^{K_{\mathrm w}}\le e^{-3K_{\mathrm w}}$; sum over $b$.

\emph{$\mathfrak w_k$ and $\mathfrak w_k^2$.} The weight $\mathfrak w_k$ is a product of $2(k+1)$ steps, of degrees of sum at most $2(k+1)d_{\mathrm w}\le K_{\mathrm w}$; Lemma~\ref{II:l:prodmom} with $K=K_{\mathrm w}$ gives $\Eloc[\mathfrak w_k\ind_{\{\lvert\sS_b\rvert>\mathfrak B\}}]\le(e\rho_0)^{K_{\mathrm w}}\theta_\circ^{K_{\mathrm w}}\le e^{-2K_{\mathrm w}}$. The square $\mathfrak w_k^2$ is a product of $4(k+1)$ steps, of degrees of sum at most $2K_{\mathrm w}$, and the same lemma gives $(e\rho_0)^{2K_{\mathrm w}}\theta_\circ^{K_{\mathrm w}}\le e^{-K_{\mathrm w}}$. Sum over $b$. On $\cB$, $\mathfrak w_k^2\le1$, whence $\Eloc\mathfrak w_k^2\le1+(k_\star+1)e^{-K_{\mathrm w}}\le2$.

\emph{$\mathfrak w_k\mathsf O$.} On $\cB$, $\mathfrak w_k\le1$, and Lemma~\ref{II:l:HK}(ii) of order $K_{\mathrm w}$ gives $\Eloc(\sS_b/\mathfrak B)^{K_{\mathrm w}}\le(\frac12\theta_\circ)^{K_{\mathrm w}/2}\le e^{-3K_{\mathrm w}/2}$. Off $\cB$, apply Lemma~\ref{II:l:prodmom} to the product of $\mathfrak w_k$ and of the monomial $(z/\mathfrak B)^{K_{\mathrm w}}$ in $\sS_b$, with $\lvert\cdot\rvert_{\mathfrak B}=1$ and degrees of sum at most $2K_{\mathrm w}$, for each pair $(b,b')$: $\Eloc[\mathfrak w_k(\sS_b/\mathfrak B)^{K_{\mathrm w}}\ind_{\{\lvert\sS_{b'}\rvert>\mathfrak B\}}]\le(e\rho_0)^{K_{\mathrm w}}\theta_\circ^{K_{\mathrm w}}\le e^{-2K_{\mathrm w}}$. In total, $\Eloc[\mathfrak w_k\mathsf O]\le(k_\star+1)e^{-3K_{\mathrm w}/2}+(k_\star+1)^2e^{-2K_{\mathrm w}}$.
\end{proof}

\textbf{Masses and majorants.} In the rest of this subsection, $\bar\alpha\ge2$ and $n$ are such that $(\mathrm S^{\mathrm{gr}})$ holds at $(n,\bar\alpha)$; $k_\star$ and the parameters are those of~\eqref{II:e:param6}, $\QQ=\QQ_{k_\star}$, $\alpha\in\cA^{\mathrm{lev}}(\bar\alpha)$ in the sense of Lemma~\ref{II:l:levels} with the $\delta$ of~\eqref{II:e:abs6}, and $\mathfrak w_k$, $\cE^\tau_k$, $\cK_k$, $\cB$, $\mathsf O$ are those defined above. By Lemma~\ref{II:l:param6}(d), $2^{k_\star}\le n$ and $\bar d_{k_\star}\le M$. Put
\[\Sigma_{\mathfrak w}=\sum_{k\le k_\star}\Eloc\mathfrak w_k(\xi),\qquad h^R_k=\frac{\kappa_q}{y_R^2}\sum_{p\ge1}\kappa_{q,p}R_{k,p}^2,\qquad h^{\mathrm{div}}=\frac{\mathsf P^{\mathrm{div}}}{c_{\mathrm{div}}} .\]
The polynomial $h^R_k$ is non-negative at every point, and $h^{\mathrm{div}}$ is non-negative on $\Omega_n$ (Lemma~\ref{II:l:sqdiv}(ii)).

\begin{lemma}[Mass {\cite[\lemw~5.1]{P10bis}}]\label{II:l:mass6}
$\frac78\cpp\,e^{-\alpha}\le\Sigma_{\mathfrak w}\le(1+10^{-6})\,e^{-\alpha}$.
\end{lemma}

\begin{proof}
\emph{Lower bound.} By Lemma~\ref{II:l:weights}(b), $\mathfrak w_k\ge0$ and $\mathfrak w_k\ge1-2(k_\star+1)\varepsilon_{\mathrm w}$ on $\cE^{\tau,-}_k\cap\cB$; as the $\cE^{\tau,-}_k$ are disjoint,
\[\Sigma_{\mathfrak w}\ge\bigl(1-2(k_\star+1)\varepsilon_{\mathrm w}\bigr)\Bigl(\sum_k\Ploc(\cE^{\tau,-}_k)-\Ploc(\cB^c)\Bigr).\]
By Definition~\ref{II:d:sets}, $\cE^\tau_k\setminus\cE^{\tau,-}_k$ is contained in $\{\exists i<k:\ \sZ_i\in[\alpha-2\delta,\alpha[\}\cup\{\sZ_k\in[\alpha,\alpha+2\delta[\}$; for $i$ fixed, the $\cE^\tau_k$, $k>i$, are disjoint. Hence $\sum_k\Ploc(\cE^\tau_k\setminus\cE^{\tau,-}_k)\le\sum_{i\le k_\star}\Ploc(\lvert\sZ_i-\alpha\rvert\le2\delta)\le16\delta C_{\mathrm{vis}}e^{2\delta}e^{-\alpha}$ by Lemma~\ref{II:l:levels}, and $16\delta C_{\mathrm{vis}}e^{2\delta}\le3.3\cdot10^{-4}\le\frac1{10}\cpp$. As $\sv_{k_\star}\ge4\bar\alpha+9\ge4\alpha+9$, Proposition~\ref{II:p:passage} gives $\sum_k\Ploc(\cE^\tau_k)=\Ploc(\tau_\alpha\le k_\star)\ge\cpp e^{-\alpha}$. Finally $2(k_\star+1)\varepsilon_{\mathrm w}\le\frac1{50}e^{-2}$ and, by Lemmas~\ref{II:l:box} and~\ref{II:l:param6}(b), $\Ploc(\cB^c)\le(k_\star+1)\varepsilon_{\mathrm w}^{36}\le10^{-6}\cpp e^{-\alpha}$. Hence $\Sigma_{\mathfrak w}\ge0.997\,(0.9-10^{-6})\cpp e^{-\alpha}\ge\frac78\cpp e^{-\alpha}$.

\emph{Upper bound.} By Lemma~\ref{II:l:weights}(b), $\sum_k\mathfrak w_k\le\ind_{\{\tau_\alpha\le k_\star\}}+(k_\star+1)\varepsilon_{\mathrm w}^2$ on $\cB$; by Lemma~\ref{II:l:box}, $\sum_k\Eloc[\mathfrak w_k\ind_{\cB^c}]\le(k_\star+1)^2e^{-2K_{\mathrm w}}$. Proposition~\ref{II:p:passage} gives $\Ploc(\tau_\alpha\le k_\star)\le e^{-\alpha}$, and $(k_\star+1)\varepsilon_{\mathrm w}^2+(k_\star+1)^2\varepsilon_{\mathrm w}^{24}\le10^{-6}e^{-\alpha}$.
\end{proof}

\begin{lemma}[Residue at the first passage {\cite[\lemw~5.2]{P10bis}}]\label{II:l:residue}
Let $\tau=\tau_\alpha(\xi)$. For $p\ge1$ and $l\ge0$,
\[\EE_\QQ\bigl[U_{\tau-l,p}(\xi)^2\ind_{\{l\le\tau\le k_\star\}}\bigr]\le8\,(1+C_{\mathrm{vis}})\,(l+3),\qquad\EE_\QQ\bigl[h^R_\tau(\xi)\ind_{\{\tau\le k_\star\}}\bigr]\le\frac{1280}{27}\,(1+C_{\mathrm{vis}})\,\frac{\kappa_q^2}{y_R^2}.\]
\end{lemma}

\begin{proof}
\emph{First inequality.} Apply Lemma~\ref{II:l:meanpp} with $\mathcal Y_j=U_{j,p}(\xi)^2$, a function of the $\xi_P$, $P\in\cD_j$ (Lemma~\ref{II:l:dev}(iii)). The variable $\sZ_{j+l}-\sZ_{j-1}=\sum_{j\le i\le j+l}(\widetilde{\sB}_i+\Lambda^*_i)$ has mean at most $\frac{l+1}2$ and, by Lemma~\ref{II:l:Q}(b) and $\bar s_i\le1$, satisfies $\QQ(\sZ_{j+l}-\sZ_{j-1}\ge w)\le\exp(-\frac{(w-(l+1)/2)_+^2}{2(l+1)})$. By the Cauchy--Schwarz inequality and Lemma~\ref{II:l:dev}(iii),
\begin{multline*}\EE_\QQ\bigl[\mathcal Y_j\ind_{\{\sZ_{j+l}-\sZ_{j-1}\ge w\}}\bigr]\le\min\bigl\{1,\ 4\,\QQ(\sZ_{j+l}-\sZ_{j-1}\ge w)^{1/2}\bigr\}\\ \le\psi(w):=\min\Bigl\{1,\ 4\exp\Bigl(-\frac{(w-\frac s2)_+^2}{4s}\Bigr)\Bigr\},\end{multline*}
with $s=l+1$. The indices $m\le\frac s2$ are at most $\frac s2+1$ in number; for the others, the numbers $m-\frac s2$ are positive and spaced by $1$, so their terms have sum at most $4(1+\int_0^\infty e^{-z^2/(4s)}dz)=4(1+\sqrt{\pi s})$. Thus $\sum_{m\ge0}\psi(m)\le\frac s2+5+4\sqrt{\pi s}\le\frac s2+5+3.55(s+1)\le8(s+2)$.

\emph{Second inequality.} By Lemma~\ref{II:l:dev}(ii) and the Cauchy--Schwarz inequality, with weights $4^{-pl}$ of sum at most $\frac43$, $R_{\tau,p}^2\le\frac43\sum_{l\le\tau}4^{-l}U_{\tau-l,p}^2$. With the first inequality and $\sum_{l\ge0}4^{-l}(l+3)=\frac{40}9$, $\EE_\QQ[R_{\tau,p}^2\ind_{\{\tau\le k_\star\}}]\le\frac43\cdot8(1+C_{\mathrm{vis}})\cdot\frac{40}9$. Multiply by $\frac{\kappa_q}{y_R^2}\kappa_{q,p}$ and sum over $p$.
\end{proof}

\begin{proposition}[Majorants {\cite[\propw~5.3]{P10bis}}]\label{II:p:majorants}
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $\sum_k\Eloc[\mathfrak w_kh^R_k]\le\frac14\vartheta_\circ\,e^{-\alpha}$.
\item $\sum_k\Eloc[\mathfrak w_kh^{\mathrm{int}}_k]\le\frac1{100}\Sigma_{\mathfrak w}$.
\item $\sum_k\Eloc[\mathfrak w_kh^E_k]\le\vartheta_\circ\,e^{-\alpha}$.
\item $\sum_k\Eloc[\mathfrak w_kh^{\mathrm{div}}]\le\frac14\vartheta_\circ\,e^{-\alpha}$.
\item $\sum_k\Eloc[\mathfrak w_k\mathsf O]+(k_\star+1)\varepsilon_{\mathrm w}^2\le\frac1{20}\vartheta_\circ\,e^{-\alpha}$.
\end{enumerate}
The polynomials are evaluated at $\xi$, and the sums are over $0\le k\le k_\star$.
\end{proposition}

\begin{proof}
\emph{Reduction.} Let $h\in\fX$ be non-negative on $\Omega_n$. By Lemma~\ref{II:l:weights}(b), $\mathfrak w_k\le\ind_{\cE^\tau_k}+\varepsilon_{\mathrm w}^2$ on $\cB$; hence
\begin{equation}\label{II:e:reduction6}
\Eloc[\mathfrak w_kh]\le\Eloc[\ind_{\cE^\tau_k}h]+\varepsilon_{\mathrm w}^2\Eloc h+\bigl(\Eloc[\mathfrak w_k^2\ind_{\cB^c}]\bigr)^{1/2}\bigl(\Eloc h^2\bigr)^{1/2}.
\end{equation}
By Lemmas~\ref{II:l:box} and~\ref{II:l:param6}(b), $(\Eloc[\mathfrak w_k^2\ind_{\cB^c}])^{1/2}\le(k_\star+1)^{1/2}\varepsilon_{\mathrm w}^6$.

(i) The polynomial $h^R_k$ depends only on the $x_P$, $\deg P\le2^k$, and $\cE^\tau_k=\{\tau_\alpha=k\}\in\cF_k$. By Lemma~\ref{II:l:Q}(d) and $\sZ_k\ge\alpha$ on $\cE^\tau_k$, $\Eloc[\ind_{\cE^\tau_k}h^R_k]\le e^{-\alpha}\EE_\QQ[\ind_{\{\tau=k\}}h^R_k]$; the sum over $k$ is at most $e^{-\alpha}\EE_\QQ[h^R_\tau\ind_{\{\tau\le k_\star\}}]$, which Lemma~\ref{II:l:residue} bounds by $e^{-\alpha}\frac{1280}{27}\cdot52\cdot\frac{0.079^2}{2000^2}\le4\cdot10^{-6}e^{-\alpha}$. By the Cauchy--Schwarz inequality, $(h^R_k)^2\le\frac{\kappa_q^3}{y_R^4}\sum_p\kappa_{q,p}R_{k,p}^4$; with Lemma~\ref{II:l:dev}(iv), $\Eloc h^R_k\le2\kappa_q^2y_R^{-2}$ and $\Eloc(h^R_k)^2\le32\kappa_q^4y_R^{-4}$. The last two terms of~\eqref{II:e:reduction6}, summed over $k$, are at most $10^{-10}e^{-\alpha}$. Finally $4\cdot10^{-6}+10^{-10}\le\frac14\vartheta_\circ$, as $\vartheta_\circ\ge1.68\cdot10^{-5}$.

(ii) The weight $\mathfrak w_k$ depends only on the $\xi_P$, $\deg P\le2^k$, and $h^{\mathrm{int}}_k$ on the $\xi_P$, $2^k<\deg P\le\bar d_k$; under $\Ploc$, $\Eloc[\mathfrak w_kh^{\mathrm{int}}_k]=\Eloc\mathfrak w_k\,\Eloc h^{\mathrm{int}}_k\le\frac1{100}\Eloc\mathfrak w_k$ by Lemma~\ref{II:l:inter}(ii).

(iii) By the Cauchy--Schwarz inequality, Lemma~\ref{II:l:box} and Lemma~\ref{II:l:inter}(iii), $\Eloc[\mathfrak w_kh^E_k]\le\sqrt2\cdot\sqrt3\,e^{2\lambda_{\mathrm{int}}}\bar d_k^2M^{-2}$. As $\bar d_k=2^{-(k_\star-k)}\bar d_{k_\star}$, $\sum_{k\le k_\star}\bar d_k^2\le\frac43\bar d_{k_\star}^2$, and (G3) concludes, as $e^{-\bar\alpha}\le e^{-\alpha}$.

(iv) Let $h_{\le k}$ (resp. $h_{>k}$) be the part of $h^{\mathrm{div}}$ carried by the primes of degree $\le2^k$ (resp. $>2^k$); both are non-negative on $\Omega_n$, and $h_{\le k}\le h_{\le k_\star}$ on $\Omega_n$. Under $\Ploc$, $h_{>k}$ is independent of $\mathfrak w_k$, and $\Eloc h_{>k}=c_{\mathrm{div}}^{-1}\sum_{2^k<\deg P\le X_n}\frac1{\lvert P\rvert(\lvert P\rvert+1)}\le c_{\mathrm{div}}^{-1}\log\frac32$. As in (i), $\sum_k\Eloc[\ind_{\cE^\tau_k}h_{\le k}]\le e^{-\alpha}\EE_\QQ[h_{\le k_\star}]$, and, by Lemma~\ref{II:l:Q}(a), $\EE_\QQ[1-\xi_P^2]=\QQ(\xi_P=0)\le\frac1{\lvert P\rvert+1}$, so $\EE_\QQ h_{\le k_\star}\le c_{\mathrm{div}}^{-1}\log\frac32$. The variables $1-\xi_P^2$ are independent indicators of means $\frac1{\lvert P\rvert+1}$ under $\Ploc$; hence $\Eloc(h^{\mathrm{div}})^2\le c_{\mathrm{div}}^{-2}((\log\frac32)^2+\log\frac32)\le c_{\mathrm{div}}^{-2}$, and $\Eloc h^{\mathrm{div}}\le c_{\mathrm{div}}^{-1}$. With~\eqref{II:e:reduction6} for $h_{\le k}$ and Lemma~\ref{II:l:mass6},
\[\sum_k\Eloc[\mathfrak w_kh^{\mathrm{div}}]\le c_{\mathrm{div}}^{-1}\log\tfrac32\,\bigl(\Sigma_{\mathfrak w}+e^{-\alpha}\bigr)+10^{-10}e^{-\alpha}\le\frac{0.406\cdot2.000001}{2\cdot10^5}e^{-\alpha}+10^{-10}e^{-\alpha}\le\tfrac14\vartheta_\circ e^{-\alpha}.\]

(v) By Lemmas~\ref{II:l:box} and~\ref{II:l:param6}(b), $\sum_k\Eloc[\mathfrak w_k\mathsf O]\le2(k_\star+1)^3\varepsilon_{\mathrm w}^{12}\le10^{-20}e^{-\alpha}$. As $k_\star\ge24$ and $\bar\alpha\ge2$, $(k_\star+1)\varepsilon_{\mathrm w}^2=\frac{e^{-2\bar\alpha}}{10^4(k_\star+1)}\le\frac{e^{-2}}{2.5\cdot10^5}e^{-\alpha}\le6\cdot10^{-7}e^{-\alpha}$, and $6\cdot10^{-7}+10^{-20}\le\frac1{20}\vartheta_\circ$.
\end{proof}

\begin{lemma}[Pointwise inequalities {\cite[\lemw~5.4]{P10bis}}]\label{II:l:pointwise}
For $\mathbf x\in\Omega_n$ and $0\le k\le k_\star$:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $\mathfrak w_k(\mathbf x)\,\ind_{\Omega_n\setminus\cK_k}(\mathbf x)\le\mathfrak w_k(\mathbf x)\bigl(\mathsf O+h^R_k+h^{\mathrm{int}}_k+h^E_k+h^{\mathrm{div}}\bigr)(\mathbf x)+\varepsilon_{\mathrm w}^2$;
\item $\bigl(\sum_{k\le k_\star}\mathfrak w_k(\mathbf x)-1\bigr)_+\le(k_\star+1)\varepsilon_{\mathrm w}^2+\sum_{k\le k_\star}\mathfrak w_k(\mathbf x)\,\mathsf O(\mathbf x)$.
\end{enumerate}
\end{lemma}

\begin{proof}
All the polynomials involved are non-negative on $\Omega_n$.

(i) If $\mathbf x\in\cB^c$, then $\mathsf O(\mathbf x)\ge1$ (Lemma~\ref{II:l:weights}(c)). If $\mathbf x\in\cB\setminus\cE^\tau_k$, then $\mathfrak w_k(\mathbf x)\le\varepsilon_{\mathrm w}^2$. If $\mathbf x\in\cB\cap\cE^\tau_k\setminus\cK_k$, one of the conditions of~\eqref{II:e:Kk} fails. If it is the first, the Cauchy--Schwarz inequality gives $y_R^2<(\sum_p\kappa_{q,p}\lvert R_{k,p}\rvert)^2\le\kappa_q\sum_p\kappa_{q,p}R_{k,p}^2=y_R^2h^R_k$. If it is the second or the third, Lemma~\ref{II:l:inter}(i) gives $h^{\mathrm{int}}_k\ge1$ or $h^E_k\ge1$. If it is the fourth, $h^{\mathrm{div}}>1$.

(ii) On $\cB$, this is Lemma~\ref{II:l:weights}(b). On $\cB^c$, $\mathsf O\ge1$ and $(\sum_k\mathfrak w_k-1)_+\le\sum_k\mathfrak w_k$.
\end{proof}

\begin{theorem}[Coarse balance {\cite[\thmw~5.5]{P10bis}}]\label{II:t:balance}
Let $\bar\alpha\ge2$ and $n$ be such that $(\mathrm S^{\mathrm{gr}})$ holds at $(n,\bar\alpha)$, and $\alpha\in\cA^{\mathrm{lev}}(\bar\alpha)$; the set $\cA^{\mathrm{lev}}(\bar\alpha)\subset[\bar\alpha-1,\bar\alpha]$ has measure at least $\frac12$. With the notation of this subsection, the polynomials being evaluated at $\xi$:
\begin{cadre}
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $\frac78\cpp\,e^{-\alpha}\le\Sigma_{\mathfrak w}\le(1+10^{-6})\,e^{-\alpha}$;
\item $\sum_{k\le k_\star}\Eloc\bigl[\mathfrak w_kh^{\mathrm{int}}_k\bigr]\le\frac1{100}\Sigma_{\mathfrak w}$;
\item $\sum_{k\le k_\star}\Eloc\bigl[\mathfrak w_k\bigl(\mathsf O+h^R_k+h^E_k+h^{\mathrm{div}}\bigr)\bigr]+(k_\star+1)\varepsilon_{\mathrm w}^2\le\frac1{100}\cpp\,e^{-\alpha}$;
\item for $\mathbf x\in\Omega_n$, the inequalities of Lemma~\ref{II:l:pointwise} hold, and, for $\mathbf x\in\cK_k$ and $t\in W_{k+3}$, the lower bound of Lemma~\ref{II:l:coarse} holds.
\end{enumerate}
\end{cadre}
\end{theorem}

\begin{proof}
(i) is Lemma~\ref{II:l:mass6}, (ii) is Proposition~\ref{II:p:majorants}(ii), and (iii) is the sum of the points (i), (iii), (iv), (v) of Proposition~\ref{II:p:majorants}, as $(\frac14+1+\frac14+\frac1{20})\vartheta_\circ\le2\vartheta_\circ=\frac1{100}\cpp$. Point (iv) is Lemma~\ref{II:l:pointwise} and Lemma~\ref{II:l:coarse}, whose hypotheses hold by Lemma~\ref{II:l:param6}(d).
\end{proof}
\subsection{Fine counters}\label{II:ss:fine}

In this subsection, $J=J_n-\delta_\star$ is the integer of~\eqref{II:e:lengths}; we assume $J\ge J^\sharp:=\max\{J^\sharp_0,J_{\mathrm{tr}},g^{10}\}$ and $q^{-n/3}\le\frac1{40}c_{\mathrm{br}}^2$, and $k\ge0$ is an integer such that $j=k+3$ satisfies the ratio constraint~\eqref{II:e:ratio} at rank $J$. The objects of \S\S\ref{II:ss:tube}--\ref{II:ss:thmA} are taken in uniform reading $j$ at rank $J$ (Definition~\ref{II:d:uniform}), with the parameters of \S\ref{II:ss:coarse}; in this reading the blocks are $\zeta^D_r(t)=Y_{i_j+r}(D;t)$, $g<r\le L_j$, and $L_1=L^{(j)}_1=L_j-g$. By Proposition~\ref{II:p:uniform}(ii), the conclusions of Lemma~\ref{II:l:hypA} at the level $\varepsilon_0$ hold in this reading.

\begin{definition}[Fine counters {\cite[\defw~6.6]{P10bis}}]\label{II:d:fine}
For $D\in\cH_n$ and $t\in\RR$, put
\[E^f_k(D;t)=\sum_{\bar d_k<\deg P\le M}\frac{\deg P}M\,\chi_D(P)\,a_P(t),\qquad\mathsf e^f_k(t)=\sum_{\bar d_k<\deg P\le M}\frac{\deg P}M\,a_P(t)\,x_P\in\fX,\]
and let $E^f_{k,\loc}(t)$ be the value of $\mathsf e^f_k(t)$ at $\xi$. For $t\in\cG'$, $Z^{0,f}_t(D)$ and $\mathrm{Def}^f_t(D)$ are defined as $Z^0_t(D)$ and $\mathrm{Def}_t(D)$ in Definition~\ref{II:d:counters}, with $E^f_k(D;t)$ in place of $E_M(D;t)$. The \emph{fine counters} are
\[Z_k=\sum_{t\in\cG'}\mathsf Q_t(\chi_D),\qquad Z^{0,f}_k=\sum_{t\in\cG'}Z^{0,f}_t,\qquad\mathrm{Def}^f_k=\sum_{t\in\cG'}\mathrm{Def}^f_t,\]
where $\mathsf Q_t$ is the weight of Definition~\ref{II:d:weight}; $Z_{k,\loc}$ and $\mathrm{Def}^f_{k,\loc}$ are their local versions. Put $F_k=\{D\in\cH_n:\ Z^{0,f}_k(D)>0\}$.
\end{definition}

The fine counter $Z_k$ should not be confused with the central walk $\sZ_k$ of \S\ref{II:ss:walk}. As $\bar d_k=2^{i_j+g}$ and $M=2^{i_j+L_j}$, the blocks $\cD_{i_j+r}$, $g<r\le L_j$, partition the primes $P$ with $\bar d_k<\deg P\le M$; hence $E^f_{k,\loc}(t)=\sum_{g<r\le L_j}E_r(t)$, where the $E_r(t)$ are the terms of~\eqref{II:e:Edec} in reading $j$. The fine counters thus only see the primes of degree in $]\bar d_k,M]$ (Figure~\ref{II:f:pp}(b)).

\begin{lemma}[Fine counters {\cite[\lemw~6.7]{P10bis}}]\label{II:l:fine}
For the fine counters of Definition~\ref{II:d:fine} and every $D\in\cH_n$:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $0\le Z^{0,f}_k(D)\le Z_k(D)$ and $Z^{0,f}_k(D)\ge Z_k(D)-\mathrm{Def}^f_k(D)$;
\item if $D\in F_k$, there is $t\in\cG'\subset W_{k+3}$ such that
\begin{equation}\label{II:e:gainf}
\Phi^{(1)}_M(D;t)\ge\sum_{\deg P\le\bar d_k}\Bigl(1-\frac{\deg P}M\Bigr)\chi_D(P)\,a_P(t)+v\,L^{(j)}_1-\tfrac34\log L^{(j)}_1-2.57-C_E .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) This is the proof of Lemma~\ref{II:l:counters}(i), (ii): on the variable $E$, it only uses the implication $E>C_E\Rightarrow E-\mathsf m_E(u)>\mathsf r_E$, true here as $\mathsf m_E=0$ and $\mathsf r_E=C_E$.

(ii) As in the proof of Lemma~\ref{II:l:counters}(iii), there is $t\in\cG'$ with $E^f_k(D;t)\le C_E$ and $(\zeta^D_r(t))_{g<r\le L_j}\in\fA(A_\circ+\rho_1,x_\circ-\rho_1,w_\circ+2\rho_1)$; the terminal condition of the tube gives $\sum_{g<r\le L_j}\zeta^D_r(t)\ge vL^{(j)}_1-\frac34\log L^{(j)}_1-(x_\circ+w_\circ+\rho_1)$, and $x_\circ+w_\circ+\rho_1\le1+\frac32+0.065\le2.57$ by~\eqref{II:e:rho1}. By~\eqref{II:e:Phi1}, the weight $1-\frac{\deg P}M$ vanishes for $\deg P=M$; with the partition above,
\[\Phi^{(1)}_M(D;t)=\sum_{\deg P\le\bar d_k}\Bigl(1-\frac{\deg P}M\Bigr)\chi_D(P)a_P(t)+\sum_{g<r\le L_j}\zeta^D_r(t)-E^f_k(D;t).\]
Conclude with $-E^f_k(D;t)\ge-C_E$. Finally $\cG'\subset\cG^{(j)}\subset W_j$ by Proposition~\ref{II:p:uniform}(iii).
\end{proof}

\begin{lemma}[Polynomials and moments of the fine counters {\cite[\lemw~6.8]{P10bis}}]\label{II:l:finemom}\mbox{}
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item There are $\mathsf Z^f_k,\mathsf R^f_k\in\fX$, in the variables $x_P$ with $\bar d_k<\deg P\le M$, such that $\mathsf Z^f_k(\chi_D)=Z_k(D)$ and $\mathsf R^f_k(\chi_D)=\mathrm{Def}^f_k(D)$ for every $D\in\cH_n$, and whose values at $\xi$ are $Z_{k,\loc}$ and $\mathrm{Def}^f_{k,\loc}$. Each of $\mathsf Z^f_k$, $(\mathsf Z^f_k)^2$, $\mathsf R^f_k$ has degree at most $2W_{\mathrm{tot}}\le n2^{-1010}$ and mass at most $n^2q^{4W_{\mathrm{tot}}/3}$.
\item With $\delta_{\mathrm f}=\frac1{20}$ and $\eta'_{\mathrm f}=\frac1{10}$,
\begin{cadre}
\begin{gather*}\Eloc Z_{k,\loc}\ge3\,c_{\mathrm{br}}M_{\mathrm{nd}}>0,\\ \Eloc\bigl[Z_{k,\loc}^2\bigr]\le(1+\eta'_{\mathrm f})\bigl(\Eloc Z_{k,\loc}\bigr)^2,\qquad\Eloc\mathrm{Def}^f_{k,\loc}\le\delta_{\mathrm f}\,\Eloc Z_{k,\loc},\end{gather*}
\end{cadre}
and $2\delta_{\mathrm f}+\eta'_{\mathrm f}=\frac15$.
\end{enumerate}
The numbers $\delta_{\mathrm f}$ and $\eta'_{\mathrm f}$ depend neither on $n$ nor on $k$.
\end{lemma}

\begin{proof}
(i) We follow the proof of Lemma~\ref{II:l:polyZ} in uniform reading $j$, with $\mathsf e^f_k(t)$ in place of $\mathsf e_M(t)$. The coefficients of $\mathsf e^f_k(t)$ are part of those of $\mathsf e_M(t)$; so $\deg\mathsf e^f_k(t)\le M$ and $\nrm{\mathsf e^f_k(t)}\le\nrm{\mathsf e_M(t)}\le q^{M/2}$, and the proof is unchanged. Put $\mathsf Z^f_k=\mathsf Z$ and $\mathsf R^f_k=\mathsf R$, the polynomials so obtained. Their variables are those of the windows $\mathsf y_r(t)$, $g<r\le L_j$, and of $\mathsf e^f_k(t)$, of degrees in $]2^{i_j+g},M]$. By Lemma~\ref{II:l:polyZ}, their degrees are at most $W_{\mathrm{fen}}$, $2W_{\mathrm{fen}}$, $W_{\mathrm{tot}}$, and their masses at most $nq^{2W_{\mathrm{fen}}/3}$, $n^2q^{4W_{\mathrm{fen}}/3}$, $n^2q^{2W_{\mathrm{tot}}/3}$; by Lemma~\ref{II:l:budget}, $W_{\mathrm{fen}}\le W_{\mathrm{tot}}\le n2^{-1011}$.

(ii) By Lemma~\ref{II:l:momloc}(i), (ii) in uniform reading $j$, $\Eloc Z_{k,\loc}\ge3c_{\mathrm{br}}M_{\mathrm{nd}}$ and $\Eloc[Z_{k,\loc}^2]\le M_{\mathrm{nd}}C_{\mathrm{nd}}+e^{\eta_{\mathrm{nd}}}(\Eloc Z_{k,\loc})^2$.

\emph{Defect.} In the proof of Proposition~\ref{II:p:defect}(ii), replace $E_{M,\loc}(t)=E_{\le g}(t)+\sum_{g<r\le L_j}E_r(t)$ by $E^f_{k,\loc}(t)=\sum_{g<r\le L_j}E_r(t)$. Minkowski's inequality for the seminorm $\lVert\cdot\rVert_u$ and Lemma~\ref{II:l:Eweight} give $\lVert E^f_{k,\loc}(t)\rVert_u\le\sum_r(3.4\,(2+\log\Delta_r+12A_r^2))^{1/2}2^{r-L_j}\,\Omega^{1/2}\le C_F\,\Omega^{1/2}$, by~\eqref{II:e:CF}. The proof of Proposition~\ref{II:p:defect}(iii) then gives $\Eloc\mathrm{Def}^f_{k,\loc}\le(\frac{0.69}{(g-1)^3}+\frac{C_F^2}{\mathsf r_E^2})\Eloc Z_{k,\loc}$.

\emph{Level $\varepsilon_0$.} By~\eqref{II:e:gA}, $\frac{0.69}{(g-1)^3}\le\frac{\varepsilon_0}{10}$; by Proposition~\ref{II:p:defect}(i) in uniform reading and~\eqref{II:e:rE}, $\frac{C_F^2}{\mathsf r_E^2}\le\frac{\varepsilon_0}{10}$; so the factor of the defect is at most $\frac{\varepsilon_0}5=\delta_{\mathrm f}$. Let $\eta_{\mathrm{nd}}$ be the number~\eqref{II:e:eta} in uniform reading $j$. By Lemma~\ref{II:l:sizes}(v) in uniform reading $j$, $5\varepsilon^{\mathrm{ll}}_\star\le16e^{-\mathsf N}+10q^{-2^{i_j+g-2}}$; by~\eqref{II:e:Ns}, $16e^{-\mathsf N}\le\frac{\varepsilon_0}{18}$; by~\eqref{II:e:gA} and $i_j\ge i_0$, $10q^{-2^{i_j+g-2}}\le\frac{\varepsilon_0}{18}$; by the definition of $s_{\mathrm{nd}}$, $12\,144\,K_A^22^{-s_{\mathrm{nd}}}\le\frac{\varepsilon_0}{18}$. Hence $\eta_{\mathrm{nd}}\le\frac{\varepsilon_0}6$ and $e^{\eta_{\mathrm{nd}}}-1\le1.2\,\eta_{\mathrm{nd}}\le\frac{\varepsilon_0}5$. By~\eqref{II:e:Ns}, $\frac{C_{\mathrm{nd}}}{9c_{\mathrm{br}}^2M_{\mathrm{nd}}}\le\frac{\varepsilon_0}5$; as $\Eloc Z_{k,\loc}\ge3c_{\mathrm{br}}M_{\mathrm{nd}}$, $M_{\mathrm{nd}}C_{\mathrm{nd}}\le\frac{C_{\mathrm{nd}}}{9c_{\mathrm{br}}^2M_{\mathrm{nd}}}(\Eloc Z_{k,\loc})^2$. Hence $\Eloc[Z_{k,\loc}^2]\le(1+\frac{2\varepsilon_0}5)(\Eloc Z_{k,\loc})^2$, and $2\delta_{\mathrm f}+\eta'_{\mathrm f}=\frac{4\varepsilon_0}5=\frac15$.
\end{proof}
\subsection{Transfer, weighted Paley--Zygmund inequality and inclusion}\label{II:ss:inclusion}

\begin{lemma}[Degrees and masses {\cite[\lemw~7.1]{P10bis}}]\label{II:l:masses6}
Under the hypotheses of the paragraph \enquote{Masses and majorants} of \S\ref{II:ss:weights6}, for $0\le i\le k_\star$ and $0\le k\le k_\star$:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $\nrm{\sS_i}\le2.4\,q^{2^{i-1}}$;
\item $\log_q\nrm{\mathfrak w_k}\le\frac12K_{\mathrm w}2^{k_\star}+3.1\,K_{\mathrm w}$ and $\log_q\nrm{\mathsf O}\le\frac12K_{\mathrm w}2^{k_\star}+0.8\,K_{\mathrm w}+\log_q(k_\star+1)$;
\item $\nrm{h^R_k}\le q^{2^k}$, $\nrm{h^{\mathrm{int}}_k}\le2^gq^{s_{\mathrm{int}}\bar d_k}$, $\nrm{h^E_k}\le C_{\mathrm m}q^{\bar d_k}$ and $\nrm{h^{\mathrm{div}}}\le n$;
\item each of the polynomials $\mathfrak w_k$, $\mathfrak w_k\mathsf O$, $\mathfrak w_kh^R_k$, $\mathfrak w_kh^{\mathrm{int}}_k$, $\mathfrak w_kh^E_k$, $\mathfrak w_kh^{\mathrm{div}}$ has degree at most $\sw_{\mathrm{gr}}$ and mass at most $n\,C_{\mathrm m}\,q^{\frac12\sw_{\mathrm{gr}}+5K_{\mathrm w}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By~\eqref{II:e:Nq}, $\nrm{\sS_i}=\sum_{d\le2^i}N_q(d)q^{-d/2}\le\sum_{d\le2^i}q^{d/2}\le\frac{q^{2^{i-1}}}{1-q^{-1/2}}$, and $(1-3^{-1/2})^{-1}\le2.37$.

(b) Let $p(z)=\sum_jc_jz^j$ be a step $p_{k,i}$, of degree $d'\le d_{\mathrm w}$. By~\eqref{II:e:rules}, $\nrm{p(\mathsf F_{k,i})}\le\sum_j\lvert c_j\rvert\,\nrm{\sS_i}^j\le\lvert p\rvert_{\mathfrak B}\max\{1,\nrm{\sS_i}/\mathfrak B\}^{d'}$. With the bound $\lvert p\rvert_{\mathfrak B}\le(e\rho_0)^{d_{\mathrm w}}$ of the proof of Lemma~\ref{II:l:box}, the point (a) and $\mathfrak B\ge1$, $\nrm{p(\mathsf F_{k,i})}\le(e\rho_0)^{d_{\mathrm w}}(2.4\,q^{2^{k_\star-1}})^{d_{\mathrm w}}$, and $\log_q(2.4\,e\rho_0)\le\log_327.7\le3.1$. The weight $\mathfrak w_k$ is a product of $2(k+1)\le2(k_\star+1)$ such factors. Likewise $\nrm{(\sS_b/\mathfrak B)^{K_{\mathrm w}}}\le(2.4\,q^{2^{k_\star-1}})^{K_{\mathrm w}}$, $\log_q2.4\le0.8$, and $\mathsf O$ has $k_\star+1$ terms.

(c) The series of Definition~\ref{II:d:inter} and of $h^R_k$ converge coefficientwise on a finite set of monomials; by the triangle inequality on each coefficient, the mass of the sum is at most the sum of the masses. The polynomial $R_{k,p}$ has a linear part of mass at most $\nrm{\sS_k}$ and a constant term of modulus at most $1$ (proof of Lemma~\ref{II:l:dev}(iv)); so $\nrm{R_{k,p}^2}\le(2.4\,q^{2^{k-1}}+1)^2\le12q^{2^k}$, and $\nrm{h^R_k}\le12\kappa_q^2y_R^{-2}q^{2^k}$. Each $U^{\mathrm{int}}_{k,m,p}$, $U^E_{k,p}$ has degree at most $\bar d_k$ and mass at most $\sum_{\deg P\le\bar d_k}\lvert P\rvert^{-1/2}\le2.4\,q^{\bar d_k/2}$; so $h^{\mathrm{int}}_k$ has degree at most $2s_{\mathrm{int}}\bar d_k$, $h^E_k$ degree at most $2\bar d_k$,
\[\nrm{h^{\mathrm{int}}_k}\le N_{\mathrm{int}}\,\frac{e^{r_{\mathrm{int}}(2s_{\mathrm{int}}-1)}}{C_{\mathrm{int}}^{2s_{\mathrm{int}}}}\,e^{r_{\mathrm{int}}}\,\bigl(2.4\,q^{\bar d_k/2}\bigr)^{2s_{\mathrm{int}}}=2^g\Bigl(\frac{2.4\,e^{r_{\mathrm{int}}}}{C_{\mathrm{int}}}\Bigr)^{2s_{\mathrm{int}}}q^{s_{\mathrm{int}}\bar d_k}\le2^gq^{s_{\mathrm{int}}\bar d_k},\]
as $C_{\mathrm{int}}\ge4e^{r_{\mathrm{int}}}$, and $\nrm{h^E_k}\le5.8\,e^{2\lambda_{\mathrm{int}}}q^{\bar d_k}$. Finally $\nrm{h^{\mathrm{div}}}\le2c_{\mathrm{div}}^{-1}(1+\log X_n)\le n$ by Lemma~\ref{II:l:sqdiv}(ii).

(d) By~\eqref{II:e:rules} and Lemma~\ref{II:l:weights}, the degrees are at most $K_{\mathrm w}2^{k_\star}+\max\{K_{\mathrm w}2^{k_\star},2^{k+1},2s_{\mathrm{int}}\bar d_k,2X_n\}\le\sw_{\mathrm{gr}}$. By (b), (c) and~\eqref{II:e:rules}, the $\log_q$ of the masses are at most
\[\tfrac12K_{\mathrm w}2^{k_\star}+3.1\,K_{\mathrm w}+\max\bigl\{\tfrac12K_{\mathrm w}2^{k_\star}+0.8\,K_{\mathrm w}+\log_q(k_\star+1),\ s_{\mathrm{int}}\bar d_{k_\star}+\log_qC_{\mathrm m},\ \log_qn\bigr\},\]
which is at most $\frac12\sw_{\mathrm{gr}}+5K_{\mathrm w}+\log_q(nC_{\mathrm m})$: the terms of the maximum are non-negative, $2^g\le e^{2\lambda_{\mathrm{int}}}\le C_{\mathrm m}$, $\frac12\sw_{\mathrm{gr}}\ge K_{\mathrm w}2^{k_\star}+s_{\mathrm{int}}\bar d_{k_\star}$, $2^k\le\frac12K_{\mathrm w}2^{k_\star}$, $\log_q(k_\star+1)\le K_{\mathrm w}$ and $3.1+0.8+1\le5$.
\end{proof}

\begin{proposition}[Transfer {\cite[\propw~7.2]{P10bis}}]\label{II:p:transfer6}
Under the hypotheses of the paragraph \enquote{Masses and majorants} of \S\ref{II:ss:weights6}, for $0\le k\le k_\star$ and each of the six polynomials $\sP$ of Lemma~\ref{II:l:masses6}(d),
\begin{cadre}
\[\bigl\lvert\EE_D\sP(\chi_D)-\Eloc\sP(\xi)\bigr\rvert\le q^{-n/4}.\]
\end{cadre}
\end{proposition}

\begin{proof}
By (G1), $1\le\sw_{\mathrm{gr}}\le\frac n8<n$. By Lemma~\ref{II:l:transfer} and Lemma~\ref{II:l:masses6}(d), the difference is at most $\frac{15}4\sw_{\mathrm{gr}}q^{-(n-\sw_{\mathrm{gr}})/2}\,nC_{\mathrm m}q^{\frac12\sw_{\mathrm{gr}}+5K_{\mathrm w}}\le\frac{15}4n^2C_{\mathrm m}\,q^{-n/2+\sw_{\mathrm{gr}}+5K_{\mathrm w}}$. By (G1), (G4) and Lemma~\ref{II:l:param6}(d), this is at most $q^{n/10}q^{-n/2+n/8+n2^{-26}}\le q^{-n/4}$.
\end{proof}

\textbf{Products.} In the rest of this subsection, up to Definition~\ref{II:d:Sq}, $\bar\alpha\ge2$ and $n$ are such that $(\mathrm S^{\mathrm{gr}})$ holds at $(n,\bar\alpha)$, $J\ge J^\sharp$, $q^{-n/3}\le\frac1{40}c_{\mathrm{br}}^2$, and $k_\star+3$ satisfies~\eqref{II:e:ratio} at rank $J$; we take $\alpha\in\cA^{\mathrm{lev}}(\bar\alpha)$ and the objects of \S\ref{II:ss:weights6}. For $0\le k\le k_\star$, $j=k+3$ then satisfies~\eqref{II:e:ratio}, and \S\ref{II:ss:fine} applies.

\begin{lemma}[Transfer of the products {\cite[\lemw~7.3]{P10bis}}]\label{II:l:transprod}
For $0\le k\le k_\star$ and $\mathsf Y\in\{\mathsf Z^f_k,(\mathsf Z^f_k)^2,\mathsf R^f_k\}$ (Lemma~\ref{II:l:finemom}),
\[\bigl\lvert\EE_D\bigl[\mathfrak w_k(\chi_D)\,\mathsf Y(\chi_D)\bigr]-\Eloc\mathfrak w_k(\xi)\ \Eloc\mathsf Y(\xi)\bigr\rvert\le q^{-2n/5}.\]
\end{lemma}

\begin{proof}
\emph{Independence.} The weight $\mathfrak w_k$ only depends on the $\xi_P$ with $\deg P\le2^k\le\bar d_k$, and $\mathsf Y$ on the $\xi_P$ with $\deg P>\bar d_k$; under $\Ploc$ these families are independent, so $\Eloc[\mathfrak w_k\mathsf Y]=\Eloc\mathfrak w_k\,\Eloc\mathsf Y$.

\emph{Degree and mass.} By Lemmas~\ref{II:l:weights}(a), \ref{II:l:masses6}(b), \eqref{II:e:rules} and Lemma~\ref{II:l:finemom}(i), $\mathfrak w_k\mathsf Y$ has degree at most $\sw':=K_{\mathrm w}2^{k_\star}+2W_{\mathrm{tot}}$, and $\log_q\nrm{\mathfrak w_k\mathsf Y}\le\frac12K_{\mathrm w}2^{k_\star}+3.1\,K_{\mathrm w}+2\log_qn+\frac43W_{\mathrm{tot}}$. By (G1) and Lemma~\ref{II:l:param6}(d), $3K_{\mathrm w}2^{k_\star}\le\sw_{\mathrm{gr}}\le\frac n8$ and $5K_{\mathrm w}\le n2^{-26}$; with $W_{\mathrm{tot}}\le n2^{-1011}$, $\sw'\le\frac n{24}+n2^{-1010}$ and $\log_q\nrm{\mathfrak w_k\mathsf Y}\le\frac n{48}+n2^{-26}+2\log_qn+n2^{-1010}$.

\emph{Transfer.} We have $1\le\sw'<n$. By Lemma~\ref{II:l:transfer}, the difference is at most $\frac{15}4\sw'q^{-(n-\sw')/2}\nrm{\mathfrak w_k\mathsf Y}\le\frac{15}4\sw'n^2q^{-x}$, with $x=\frac n2-\frac{\sw'}2-\frac n{48}-n2^{-26}-n2^{-1010}$. As $\frac{\sw'}2\le\frac n{48}+n2^{-1011}$, $x\ge\frac n2-\frac n{24}-n2^{-25}\ge0.458\,n$. As $J\ge1$, $n\ge2^{J_n}\ge2^{11842}$, so $\frac{15}4\sw'n^2\le n^3\le3^{0.05\,n}\le q^{0.05\,n}$. The difference is at most $q^{-0.408\,n}\le q^{-2n/5}$.
\end{proof}

\begin{proposition}[Weighted Paley--Zygmund inequality {\cite[\propw~7.4]{P10bis}}]\label{II:p:PZ6}
For $0\le k\le k_\star$,
\begin{cadre}
\[\EE_D\bigl[\mathfrak w_k(\chi_D)\,\ind_{F_k}\bigr]\ \ge\ \tfrac45\,\Eloc\mathfrak w_k(\xi)-2c_{\mathrm{br}}^{-2}q^{-2n/5}.\]
\end{cadre}
\end{proposition}

\begin{proof}
Write $W=\mathfrak w_k(\chi_D)\ge0$, $Z=Z_k(D)$, $Z^0=Z^{0,f}_k(D)$, $\mathrm{Def}=\mathrm{Def}^f_k(D)$, $x=\Eloc\mathfrak w_k(\xi)$, $\bar Z=\Eloc Z_{k,\loc}$, and $\delta_{\mathrm f}$, $\eta'_{\mathrm f}$ as in Lemma~\ref{II:l:finemom}. We have $\bar Z\ge3c_{\mathrm{br}}$ and $c_{\mathrm{br}}\le1$: $\bar Z\ge3c_{\mathrm{br}}M_{\mathrm{nd}}$ by Lemma~\ref{II:l:finemom}, $M_{\mathrm{nd}}$ is an integer $\ge1$ by~\eqref{II:e:Ns}, and $c_{\mathrm{br}}\in\,]0,1]$ by Lemma~\ref{II:l:T3}, which the text (T1) does not modify.

\emph{First moment.} By Lemma~\ref{II:l:fine}(i) and $W\ge0$, $\EE_D[WZ^0]\ge\EE_D[WZ]-\EE_D[W\mathrm{Def}]$. By Lemma~\ref{II:l:transprod} and Lemma~\ref{II:l:finemom}(ii), $\EE_D[WZ^0]\ge(1-\delta_{\mathrm f})\bar Zx-2q^{-2n/5}=:A'-2q^{-2n/5}$.

\emph{Second moment.} By Lemma~\ref{II:l:transprod} and Lemma~\ref{II:l:finemom}(ii), $\EE_D[WZ^2]\le(1+\eta'_{\mathrm f})\bar Z^2x+q^{-2n/5}=:B'+q^{-2n/5}$.

\emph{Case $A'<2q^{-2n/5}$.} Then $x<2q^{-2n/5}/((1-\delta_{\mathrm f})\bar Z)$ and, as $\bar Z\ge3c_{\mathrm{br}}$ and $c_{\mathrm{br}}\le1$, $\frac45x<\frac{8q^{-2n/5}}{5\cdot0.95\cdot3c_{\mathrm{br}}}\le2c_{\mathrm{br}}^{-2}q^{-2n/5}$: the inequality holds, its left-hand side being non-negative.

\emph{Case $A'\ge2q^{-2n/5}$.} As $0\le Z^0\le Z$ and $Z^0=Z^0\ind_{\{Z^0>0\}}$, the Cauchy--Schwarz inequality for the measure $W\,d\PP_D$, as in the proof of the Paley--Zygmund inequality \cite[\lemw~19]{PZ32}, gives
\[\bigl(A'-2q^{-2n/5}\bigr)^2\le\bigl(\EE_D[WZ^0]\bigr)^2\le\EE_D[WZ^2]\,\EE_D[W\ind_{F_k}]\le\bigl(B'+q^{-2n/5}\bigr)\,\EE_D[W\ind_{F_k}].\]
As $A'\ge2q^{-2n/5}>0$, $x>0$ and $B'>0$. As $(A'-2q^{-2n/5})^2\ge A'^2-4q^{-2n/5}A'$, $\frac1{B'+q^{-2n/5}}\ge\frac1{B'}-\frac{q^{-2n/5}}{B'^2}$ and $\frac1{B'+q^{-2n/5}}\le\frac1{B'}$,
\[\EE_D[W\ind_{F_k}]\ge\frac{A'^2}{B'}-\frac{A'^2q^{-2n/5}}{B'^2}-\frac{4q^{-2n/5}A'}{B'}\ge\frac{(1-\delta_{\mathrm f})^2}{1+\eta'_{\mathrm f}}\,x-\frac{q^{-2n/5}}{\bar Z^2}-\frac{4q^{-2n/5}}{\bar Z},\]
as $\frac{A'}{B'}=\frac{1-\delta_{\mathrm f}}{(1+\eta'_{\mathrm f})\bar Z}\le\frac1{\bar Z}$. As $2\delta_{\mathrm f}+\eta'_{\mathrm f}=\frac15$, $\frac{(1-\delta_{\mathrm f})^2}{1+\eta'_{\mathrm f}}\ge(1-2\delta_{\mathrm f})(1-\eta'_{\mathrm f})\ge1-2\delta_{\mathrm f}-\eta'_{\mathrm f}=\frac45$. Finally $\frac1{\bar Z^2}+\frac4{\bar Z}\le\frac1{9c_{\mathrm{br}}^2}+\frac4{3c_{\mathrm{br}}}\le2c_{\mathrm{br}}^{-2}$.
\end{proof}

Table~\ref{II:tab:poly} sums up the transferred polynomials, their degrees and their masses.

\begin{table}[htbp]
\centering\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{lllll}
\toprule
Polynomial & Variables ($\deg P$) & Degree & $\log_q$ of the mass & Reference\\
\midrule
$\mathfrak w_k$ & $\le2^k$ & $\le K_{\mathrm w}2^{k_\star}$ & $\le\frac12K_{\mathrm w}2^{k_\star}+3.1\,K_{\mathrm w}$ & Lemmas~\ref{II:l:weights}, \ref{II:l:masses6}\\
$\mathsf O$ & $\le2^{k_\star}$ & $\le K_{\mathrm w}2^{k_\star}$ & $\le\frac12K_{\mathrm w}2^{k_\star}+0.8\,K_{\mathrm w}+\log_q(k_\star+1)$ & Lemmas~\ref{II:l:weights}, \ref{II:l:masses6}\\
$h^R_k$ & $\le2^k$ & $\le2^{k+1}$ & $\le2^k$ & Lemma~\ref{II:l:masses6}\\
$h^{\mathrm{int}}_k$ & $]2^k,\bar d_k]$ & $\le2s_{\mathrm{int}}\bar d_k$ & $\le s_{\mathrm{int}}\bar d_k+g\log_q2$ & Lemmas~\ref{II:l:inter}, \ref{II:l:masses6}\\
$h^E_k$ & $\le\bar d_k$ & $\le2\bar d_k$ & $\le\bar d_k+\log_qC_{\mathrm m}$ & Lemmas~\ref{II:l:inter}, \ref{II:l:masses6}\\
$h^{\mathrm{div}}$ & $\le X_n$ & $\le2X_n$ & $\le\log_qn$ & Lemmas~\ref{II:l:sqdiv}, \ref{II:l:masses6}\\
$\mathsf Z^f_k$, $(\mathsf Z^f_k)^2$, $\mathsf R^f_k$ & $]\bar d_k,M]$ & $\le2W_{\mathrm{tot}}\le n2^{-1010}$ & $\le2\log_qn+\frac43W_{\mathrm{tot}}$ & Lemma~\ref{II:l:finemom}\\
\midrule
$\mathfrak w_k\mathsf O$, $\mathfrak w_kh^\bullet$ & union & $\le\sw_{\mathrm{gr}}\le\frac n8$ & $\le\frac12\sw_{\mathrm{gr}}+5K_{\mathrm w}+\log_q(nC_{\mathrm m})$ & Proposition~\ref{II:p:transfer6}\\
$\mathfrak w_k\mathsf Y$ & union & $\le\frac n{24}+n2^{-1010}$ & $\le\frac n{48}+n2^{-25}+2\log_qn$ & Lemma~\ref{II:l:transprod}\\
\bottomrule
\end{tabular}
\caption{The polynomials transferred by Lemma~\ref{II:l:transfer}, for $0\le k\le k_\star$, under the coarse threshold $(\mathrm S^{\mathrm{gr}})$ and, for the rows of $\mathsf Z^f_k$ and of $\mathfrak w_k\mathsf Y$, under the hypotheses of \S\ref{II:ss:fine} and of the paragraph \enquote{Products}; $\bullet\in\{R,\mathrm{int},E,\mathrm{div}\}$ and $\mathsf Y\in\{\mathsf Z^f_k,(\mathsf Z^f_k)^2,\mathsf R^f_k\}$. The budget is the degree $\sw_{\mathrm{gr}}\le\frac n8$ of condition (G1). The transfer error of $\mathfrak w_k$, of $\mathfrak w_k\mathsf O$ and of the $\mathfrak w_kh^\bullet$ is at most $q^{-n/4}$ (Proposition~\ref{II:p:transfer6}); that of the products $\mathfrak w_k\mathsf Y$, measured against $\Eloc\mathfrak w_k\,\Eloc\mathsf Y$, is at most $q^{-2n/5}$ (Lemma~\ref{II:l:transprod}).}\label{II:tab:poly}
\end{table}

\textbf{Threshold.} Put
\begin{equation}\label{II:e:Csh}
C_\sharp=v\,\bigl(2.5+\delta_\star+i_0+g\bigr)+C_{\mathrm{gr}}+C_E+\tfrac12c_{\mathrm{div}}+6.905,\qquad J^\sharp=\max\{J^\sharp_0,J_{\mathrm{tr}},g^{10}\}.
\end{equation}
These are constants depending only on $q$.

\begin{definition}[Threshold $(\mathrm S_q)$ {\cite[\defw~8.1]{P10bis}}]\label{II:d:Sq}
The \emph{threshold} $(\mathrm S_q)$ at $(n,\bar\alpha)$, for $n\ge3$ and $\bar\alpha\ge2$, is the conjunction of the five conditions
\begin{equation}\label{II:e:Sq}
\begin{gathered}
(\mathrm S^{\mathrm{gr}})\ \text{at}\ (n,\bar\alpha),\qquad J\ge J^\sharp,\qquad k_\star+3\le\frac J2-i_0-J^{1/10}-2,\\
q^{-n/3}\le\tfrac1{40}c_{\mathrm{br}}^2,\qquad(k_\star+1)\bigl(6q^{-n/4}+2c_{\mathrm{br}}^{-2}q^{-2n/5}\bigr)\le10^{-3}\cpp\,e^{-\bar\alpha},
\end{gathered}
\end{equation}
where $k_\star$ is that of~\eqref{II:e:param6} for $\bar\alpha$. For $n\ge3$, put $\bar\alpha_n=\frac N{10}+C_\sharp+1$ and
\begin{equation}\label{II:e:nc}
n_c(q)=\min\bigl\{n'\ge3:\ (\mathrm S_q)\ \text{holds at}\ (n,\bar\alpha_n)\ \text{for every}\ n\ge n'\bigr\}.
\end{equation}
\end{definition}

\begin{lemma}[Threshold {\cite[\lemw~8.2]{P10bis}}]\label{II:l:Sq}
The integer $n_c(q)$ exists. For $n\ge n_c(q)$ and $\bar\alpha\in[2,\bar\alpha_n]$, $(\mathrm S_q)$ holds at $(n,\bar\alpha)$.
\end{lemma}

\begin{proof}
\emph{Monotonicity.} For fixed $n$, the first condition of~\eqref{II:e:Sq} passes from $\bar\alpha$ to $\bar\alpha'\in[2,\bar\alpha]$ by Lemma~\ref{II:l:param6}(c); the second and the fourth do not depend on $\bar\alpha$; in the third and the fifth, $k_\star$ is non-decreasing in $\bar\alpha$ and $e^{-\bar\alpha}$ decreases. The second assertion thus follows from the first.

\emph{Existence.} Let $\bar\alpha=\bar\alpha_n$. By Lemma~\ref{II:l:param6}(e) with $C=C_\sharp+1$, the first condition holds for $n\ge n^{\mathrm{gr}}(q,g,C_\sharp+1)$. As $J\ge\log_2n-1-\delta_\star$, the second and the fourth hold for large $n$. By Lemma~\ref{II:l:param6}(a), $k_\star+3<\frac{4\bar\alpha_n+11.14}v+4=0.4\log_2n+C'_1$, with $C'_1=\frac{4C_\sharp+15.14}v+4$; and $\frac J2-i_0-J^{1/10}-2\ge\frac12\log_2n-(\log_2n)^{1/10}-C'_2$, with $C'_2=\frac12(1+\delta_\star)+i_0+2$; as $0.4<\frac12$, the third condition holds for large $n$. Finally $k_\star+1\le0.4\log_2n+C'_1$ and $e^{-\bar\alpha_n}=e^{-C_\sharp-1}n^{-1/10}$: the fifth condition holds for large $n$.
\end{proof}

\begin{lemma}[Inclusion {\cite[\lemw~8.3]{P10bis}}]\label{II:l:inclusion}
Let $\bar\alpha\ge2$ and $n\ge3$ be such that $(\mathrm S_q)$ holds at $(n,\bar\alpha)$, let $\alpha\in[\bar\alpha-1,\bar\alpha]$, $0\le k\le k_\star$, and $D\in\cH_n$ with $\chi_D\in\cK_k$ and $D\in F_k$. Then $\sM_n(D)>m_n+\alpha-C_\sharp$.
\end{lemma}

\begin{proof}
Let $j=k+3$. By Lemma~\ref{II:l:fine}(ii), there is $t\in W_{k+3}$ satisfying~\eqref{II:e:gainf}.

\emph{Coarse field.} As $\chi_D\in\cK_k$, Lemma~\ref{II:l:coarse}, whose hypothesis $\bar d_{k_\star}\le M$ holds by Lemma~\ref{II:l:param6}(d), gives
\[\sum_{\deg P\le\bar d_k}\Bigl(1-\frac{\deg P}M\Bigr)\chi_D(P)a_P(t)\ge\alpha+\tfrac12kv-1.07-C_{\mathrm{gr}},\qquad\mathsf P^{\mathrm{div}}(\chi_D)\le c_{\mathrm{div}} .\]

\emph{Squares term.} By Lemma~\ref{II:l:sqdiv}, whose hypothesis in (i) holds by Lemma~\ref{II:l:param6}(d), and by $\mathsf P^{\mathrm{div}}(\chi_D)\le c_{\mathrm{div}}$, $\sM_n(D)\ge\Phi^{(1)}_M(D;t)+\frac12(k+3)v-2.98-\frac12c_{\mathrm{div}}-0.01$.

\emph{Fine part.} We have $L^{(j)}_1=J_n-\delta_\star-i_0-k-3-g$, and $vJ_n>N-v$ as $2^{J_n+1}>n$; hence $vL^{(j)}_1>N-v(4+\delta_\star+i_0+g)-vk$. As $1\le L^{(j)}_1\le J_n\le N/v$ (Lemma~\ref{II:l:GJ}(d)), $-\frac34\log L^{(j)}_1\ge-\frac34\log N+\frac34\log v\ge-\frac34\log N-0.275$.

\emph{Sum.} By~\eqref{II:e:gainf} and these three lower bounds, the terms in $k$ cancel, as $\frac12kv-vk+\frac12kv=0$, and
\begin{multline*}\sM_n(D)>N-\tfrac34\log N+\alpha-v(4+\delta_\star+i_0+g)+\tfrac32v-C_{\mathrm{gr}}-C_E-\tfrac12c_{\mathrm{div}}\\ -\bigl(1.07+0.275+2.57+2.98+0.01\bigr).\end{multline*}
As $1.07+0.275+2.57+2.98+0.01=6.905$, the right-hand side is $m_n+\alpha-C_\sharp$ by~\eqref{II:e:Csh}.
\end{proof}

Figure~\ref{II:f:inclusion} shows the balance of this proof.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize,x=0.9cm,y=1cm]
\fill[figbleu!20] (0,1.3) rectangle (2.4,2.1);
\fill[figorange!18] (2.4,1.3) rectangle (4.3,2.1);
\fill[figvert!18] (4.3,1.3) rectangle (14,2.1);
\draw (0,1.3) rectangle (14,2.1);
\draw (2.4,1.3) -- (2.4,2.1);
\draw (4.3,1.3) -- (4.3,2.1);
\node at (1.2,1.7) {coarse};
\node at (3.35,1.7) {squares};
\node at (9.15,1.7) {fine field};
\node[left] at (-0.1,1.7) {$k=k_1$};
\fill[figbleu!20] (0,0) rectangle (4.4,0.8);
\fill[figorange!18] (4.4,0) rectangle (8.3,0.8);
\fill[figvert!18] (8.3,0) rectangle (14,0.8);
\draw (0,0) rectangle (14,0.8);
\draw (4.4,0) -- (4.4,0.8);
\draw (8.3,0) -- (8.3,0.8);
\node at (2.2,0.4) {coarse};
\node at (6.35,0.4) {squares};
\node at (11.15,0.4) {fine field};
\node[left] at (-0.1,0.4) {$k=k_2$};
\draw[densely dashed] (14,-0.25) -- (14,2.45);
\node[above] at (14,2.45) {$m_n+\alpha-C_\sharp$};
\draw[densely dashed] (0,-0.25) -- (0,2.45);
\node[above] at (0,2.45) {$0$};
\draw[decorate,decoration={brace,amplitude=4pt,mirror}] (2.4,-0.12) -- (4.4,-0.12) node[midway,below=4pt] {$+\frac12v(k_2-k_1)$};
\draw[decorate,decoration={brace,amplitude=4pt,mirror}] (6.3,-0.12) -- (8.3,-0.12) node[midway,below=4pt] {$+\frac12v(k_2-k_1)$};
\draw[decorate,decoration={brace,amplitude=4pt}] (4.3,2.2) -- (8.3,2.2) node[midway,above=4pt] {$-v(k_2-k_1)$};
\end{tikzpicture}

\vspace{2mm}
{\footnotesize
\begin{tabular}{@{}lll@{}}
coarse & $\alpha+\frac12kv-1.07-C_{\mathrm{gr}}$ & Lemma~\ref{II:l:coarse}, $\sv_k\ge kv-2.14$\\
squares & $\frac12(k+3)v-2.98-\frac12c_{\mathrm{div}}-0.01$ & Lemma~\ref{II:l:sqdiv}\\
fine field & $vL^{(j)}_1-\frac34\log L^{(j)}_1-2.57-C_E$ & Lemma~\ref{II:l:fine}\\
\end{tabular}}
\caption{The balance of the inclusion (Lemma~\ref{II:l:inclusion}) for two ranks of first passage $k_1<k_2$, schematically, after \cite[\figw~4]{P10bis}. The length of each bar is the lower bound given by the lemma indicated, at the point $t\in W_{k+3}$ of Lemma~\ref{II:l:fine}. The coarse field and the squares term each gain $\frac12v$ per unit of $k$, and the fine field, carried by $L^{(j)}_1=J-i_0-k-3-g$ blocks, loses $v$: the sum of the three lower bounds is at least $m_n+\alpha-C_\sharp$, whatever $k$. A later first passage puts more of the height into the coarse field, where it costs $e^{-\alpha}$ in all (Proposition~\ref{II:p:passage}), and less into the fine field.}\label{II:f:inclusion}
\end{figure}

\begin{theorem}[Lower bound on the period {\cite[\thmw~1.1]{P10bis}}]\label{II:t:period}
Let $q$ be a power of an odd prime. For every integer $n\ge n_c(q)$, even or odd, and every real $1\le y\le\frac N{10}$,
\begin{cadre}
\[\PP_D\bigl(\sM_n>m_n+y\bigr)\ \ge\ c_\sharp(q)\,e^{-y},\qquad c_\sharp(q)=\tfrac23\cpp\,e^{-C_\sharp-1}=\tfrac13e^{-6-C_\sharp},\]
\end{cadre}
where $C_\sharp$ and $n_c(q)$, defined in~\eqref{II:e:Csh} and~\eqref{II:e:nc}, depend only on $q$.
\end{theorem}

\begin{proof}
Let $n\ge n_c(q)$, $1\le y\le\frac N{10}$ and $\bar\alpha=y+C_\sharp+1\in[2,\bar\alpha_n]$. By Lemma~\ref{II:l:Sq}, $(\mathrm S_q)$ holds at $(n,\bar\alpha)$; we take $\alpha\in\cA^{\mathrm{lev}}(\bar\alpha)$, which is non-empty by Lemma~\ref{II:l:levels}. Subsection~\ref{II:ss:fine} and the paragraph \enquote{Products} apply.

\emph{Pointwise inequality.} Let $D\in\cH_n$, $\mathbf x=\chi_D\in\Omega_n$ and $0\le k\le k_\star$. If $\mathbf x\in\cK_k$, $\mathfrak w_k(\mathbf x)\le1+(\mathfrak w_k(\mathbf x)-1)_+$; otherwise $\mathfrak w_k(\mathbf x)=\mathfrak w_k(\mathbf x)\ind_{\Omega_n\setminus\cK_k}(\mathbf x)$. Moreover $(\mathfrak w_k-1)_+\le\mathfrak w_k\mathsf O$ on $\Omega_n$: this vanishes on $\cB$, where $\mathfrak w_k\le1$ (Lemma~\ref{II:l:weights}(b)), and on $\cB^c$, $(\mathfrak w_k-1)_+\le\mathfrak w_k\le\mathfrak w_k\mathsf O$ (Lemma~\ref{II:l:weights}(c)). With Lemma~\ref{II:l:pointwise}(i),
\[\mathfrak w_k(\mathbf x)\ind_{F_k}(D)\le\ind_{\cK_k}(\mathbf x)\ind_{F_k}(D)+\mathfrak w_k(\mathbf x)\bigl(2\mathsf O+h^R_k+h^{\mathrm{int}}_k+h^E_k+h^{\mathrm{div}}\bigr)(\mathbf x)+\varepsilon_{\mathrm w}^2 .\]
The $\cK_k$ are pairwise disjoint (Definition~\ref{II:d:sets}); by Lemma~\ref{II:l:inclusion} and $\alpha\ge\bar\alpha-1=y+C_\sharp$, $\ind_{\{\sM_n>m_n+y\}}\ge\sum_k\ind_{\cK_k}(\chi_D)\ind_{F_k}(D)$. Hence
\begin{equation}\label{II:e:ponctuel}
\ind_{\{\sM_n(D)>m_n+y\}}\ge\sum_{k\le k_\star}\mathfrak w_k(\chi_D)\ind_{F_k}(D)-\sum_{k\le k_\star}\bigl(\mathfrak w_k(2\mathsf O+h^R_k+h^{\mathrm{int}}_k+h^E_k+h^{\mathrm{div}})\bigr)(\chi_D)-(k_\star+1)\varepsilon_{\mathrm w}^2 .
\end{equation}

\emph{First term.} By Proposition~\ref{II:p:PZ6}, $\sum_k\EE_D[\mathfrak w_k\ind_{F_k}]\ge\frac45\Sigma_{\mathfrak w}-2(k_\star+1)c_{\mathrm{br}}^{-2}q^{-2n/5}$.

\emph{Second term.} By Proposition~\ref{II:p:transfer6}, each expectation under $\PP_D$ differs from the local expectation by at most $q^{-n/4}$, and there are six terms for each $k$. By Theorem~\ref{II:t:balance}(ii), (iii), and as $\sum_k\Eloc[\mathfrak w_k\mathsf O]$ is bounded by the same number as $\sum_k\Eloc[\mathfrak w_k(\mathsf O+h^R_k+h^E_k+h^{\mathrm{div}})]+(k_\star+1)\varepsilon_{\mathrm w}^2$,
\[\sum_k\EE_D\bigl[\mathfrak w_k(2\mathsf O+h^R_k+h^{\mathrm{int}}_k+h^E_k+h^{\mathrm{div}})\bigr]+(k_\star+1)\varepsilon_{\mathrm w}^2\le\tfrac1{100}\Sigma_{\mathfrak w}+\tfrac2{100}\cpp e^{-\alpha}+6(k_\star+1)q^{-n/4}.\]

\emph{Sum.} Take the expectation of~\eqref{II:e:ponctuel}. By the fifth condition of~\eqref{II:e:Sq} and $e^{-\bar\alpha}\le e^{-\alpha}$, the errors are at most $10^{-3}\cpp e^{-\alpha}$; with Theorem~\ref{II:t:balance}(i),
\[\PP_D(\sM_n>m_n+y)\ge\Bigl(\frac45-\frac1{100}\Bigr)\frac78\cpp e^{-\alpha}-\frac2{100}\cpp e^{-\alpha}-10^{-3}\cpp e^{-\alpha}\ge0.670\,\cpp e^{-\alpha}\ge\tfrac23\cpp e^{-\alpha}.\]
Finally $e^{-\alpha}\ge e^{-\bar\alpha}=e^{-C_\sharp-1}e^{-y}$.
\end{proof}

\begin{corollary}[The tail on the period {\cite[\corw~1.2]{P10bis}}]\label{II:c:period}
Let $c_\sharp(q)$ and $n_c(q)$ be those of Theorem~\ref{II:t:period}, and $C(q)$ that of \cite[\thmw~1.1(a)]{PI}.
\begin{cadre}
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item For every real $y\ge1$, $\liminf_{n\to\infty}\PP_D(\sM_n>m_n+y)\ge c_\sharp(q)\,e^{-y}$.
\item For every integer $n\ge n_c(q)$ and every real $1\le y\le\frac N{100}$,
\[c_\sharp(q)\,e^{-y}\le\PP_D\bigl(\sM_n>m_n+y\bigr)\le C(q)\,(1+y)\,e^{-y}.\]
\item $\displaystyle\lim_{y\to\infty}\frac1y\log\liminf_{n\to\infty}\PP_D(\sM_n>m_n+y)=\lim_{y\to\infty}\frac1y\log\limsup_{n\to\infty}\PP_D(\sM_n>m_n+y)=-1$.
\end{enumerate}
\end{cadre}
\end{corollary}

\begin{proof}
(i) For $n\ge\max\{n_c(q),e^{10y}\}$, $1\le y\le\frac N{10}$, and Theorem~\ref{II:t:period} applies.

(ii) The lower bound is Theorem~\ref{II:t:period}, as $\frac N{100}\le\frac N{10}$; the upper bound is \cite[\thmw~1.1(a)]{PI}.

(iii) Let $y\ge1$. For $n\ge\max\{n_c(q),e^{100y}\}$, the bracketing of (ii) holds; hence $c_\sharp(q)e^{-y}\le\liminf_n\PP_D(\sM_n>m_n+y)\le\limsup_n\PP_D(\sM_n>m_n+y)\le C(q)(1+y)e^{-y}$. Take the logarithm, divide by $y$ and let $y$ tend to infinity.
\end{proof}

On the macroscopic window the tail is of order $(1+y)e^{-2y}$ (Corollary~\ref{II:c:bracket}); on the period it is of order $e^{-y}$, up to the factor $1+y$. The difference comes from the symmetry points. Near $t=0$ the variance of the walk grows with slope $v$ instead of $\frac v2$ (Figure~\ref{II:f:variance}); the central walk $\sZ_k$, which is at $t=0$ the logarithm of a truncated Euler product up to a bounded error and a divisor term (\S\ref{II:ss:euler}), crosses a level $\alpha$ with probability of order $e^{-\alpha}$ (Proposition~\ref{II:p:passage}), and, on the window $W_{k+3}$ reached at the first passage, the fine field supplies the remaining height with a probability bounded from below, uniformly in $k$ (Proposition~\ref{II:p:PZ6}).
\subsection{The location of the maximum, after~\texorpdfstring{\cite{P17}}{[47]}}\label{II:ss:position}

This subsection describes, at the level of statements, the proof of Theorem~\ref{II:t:position} given in \cite{P17}; the numbers quoted are those of \cite{P17}. This proof transposes to $\FF_q[t]$ that of \cite[\thmw~1.3]{ORD} for the unitary symplectic matrix, and its statements hold for $n$ of either parity. Write $\sM_{\Imac}=\max_{t\in\Imac}\log\lvert L(\frac12+it,\chi_D)\rvert$.

\textbf{Lower bound} \cite[\S\S3 to~16]{P17}. Over $\FF_q[t]$, the local model is not Gaussian. For each degree $d$, let $\Xi_d=q^{-d/2}\sum_{\deg P=d}\xi_P$. A coupling space carries independent standard Gaussians $Z_d$ and a family $(\xi_P)_P$ of law $\Ploc$, built so that the number of positive signs in degree $d$, which is binomial, is the corresponding quantile of $Z_d$. Tusnády's inequality then gives, for $d\ge2$, $\lvert\Xi_d-Z_d/\sqrt d\rvert\le q^{-d/2}(3+Z_d^2+m'_d)$, where $m'_d$ is the number of primes $P$ of degree $d$ with $\xi_P=0$ \cite[\defw~3.3, \propw~3.4]{P17}.

The head, formed by the degrees $d\le d_H(q)$, with $d_H(q)\le64$ \cite[\defw~3.5, \lemw~3.6]{P17}, is not coupled: one conditions on it, and its contributions are bounded at every point by a constant that depends only on~$q$. Beyond the head, the coupled model takes $Z_d$ instead of $\sqrt d\,\Xi_d$ \cite[\defw~3.7]{P17}.

The coupled reading \cite[\defw~3.18]{P17} carries over to this model the method of \cite[\S\S12 to~23]{ORD}: a second moment weighted by weights $\varpi_k$ attached to the late first passage, at rank $k$, of the walk of the sums over the primes at the point $0$, under a tilted law, above a level $\alpha$, for ranks $k$ associated with $\sigma$. The mass $\Sigma_\sigma$ of the weights is at least $c\,\sigma^{1/8}(\log\frac1\sigma)^{-3/2}$, where $c>0$ depends only on the parameters; the factor $(\log\frac1\sigma)^{-3/2}$ is that of the late first passage \cite[\lemw~4.12, \corw~4.14, \thmw~6.1]{P17}. The reduction \cite[\thmw~6.1]{P17} gives, for $\sigma$ small enough and under the conditions of \cite{P17} on the parameters,
\[\liminf_{n\to\infty}\PP_D\bigl(s^*\log q\le\sigma\bigr)\ge0.7899\,\Sigma_\sigma-\limsup_{n\to\infty}\EE_D\bigl[\Pi_\sigma\ind_{\mathrm{Ext}}\bigr],\]
where $\Pi_\sigma$ is the sum of the weights $\varpi_k$ and $\mathrm{Ext}$ the event that $\log\lvert L(\frac12+i\tau,\chi_D)\rvert$ reaches a level $m_n+\alpha-C$, with $C$ depending only on $q$, at a point $\tau$ such that $s(\tau)\log q>\sigma$.

The subtracted term is bounded slice by slice, near $0$ \cite[\S\S7 to~11]{P17} and far from $0$ \cite[\S\S12 to~15]{P17}. The sum of the three upper-bound constants is at most $0.25$ \cite[\propw~16.4]{P17}; hence the lower bound by $(0.7899-0.25)\,\Sigma_\sigma=0.5399\,\Sigma_\sigma$, and assertion~(i) \cite[\thmw~16.5]{P17}.

\textbf{Upper bound} \cite[\S2]{P17}. Let $x\ge0$ and $x'=x+1$. If $s^*\le\sigma$ and $\sM_{\Imac}>m_n-x$, a point of the grid of \cite{P08}, at distance at most $\frac\pi{4n\log q}$ from a maximum point modulo $2\fp$, is a high point at level $-x'$, that is, a point where $\log\lvert L(\frac12+it,\chi_D)\rvert>m_n-x'$, and it lies at distance at most $2\sigma$ from $\fp\ZZ$ \cite[\lemw~2.8]{P17}. The reading at level $-x'$ of \S\S3 to~7 and Appendices~A and~B of \cite{P08}, and of \S\S2 to~6 of \cite{P16} \cite[\defw~2.9, \propw~2.14]{P17}, bounds, slice by slice, the probability that such a point exists. On the slice $\gamma$ of \cite[\S3.1]{P08}, where $s(t)\approx e^{-\gamma}$, with $\gamma\ge\log\frac1\sigma-\log2$, the target is $\gamma^{-1/2}e^{-\rho_*}$ if $\gamma\le\frac N{25}$, with $\rho_*=\kappa_\gamma^2/(2\gamma)$ and $\kappa_\gamma=\frac\gamma2-x'$; thus $\rho_*\ge\frac\gamma8-\frac{x'}2$, and the sum over these slices is of order $e^{x/2}\sigma^{1/8}(\log\frac1\sigma)^{-1/2}$. One obtains, for $0<\sigma\le\hat\sigma_0(q)$, an explicit threshold with $\hat\sigma_0(q)\le e^{-2^{17}}$, and $0\le x\le\frac14\log\frac1\sigma$,
\[\limsup_{n\to\infty}\PP_D\bigl(s^*\le\sigma\bigr)\le C_C(q)\,e^{x/2}\,\sigma^{1/8}\Bigl(\log\frac1\sigma\Bigr)^{-1/2}+\limsup_{n\to\infty}\PP_D\bigl(\sM_{\Imac}\le m_n-x\bigr)\]
\cite[\thmw~2.1]{P17}, with the constant $C_C(q)$ of \cite[\S2.1]{P17}: this is assertion~(ii) of \cite[\thmw~1.1]{P17}.

For $x\ge x_W(q)$ and every integer $n\ge n'_W(x,q)$, even or odd, $\PP_D(\sM_{\Imac}\le m_n-x)\le C_W(q)\,e^{-x/242}$, with the constants $C_W(q)$ and $x_W(q)$ of \cite[\S2.1]{P17} \cite[\propw~2.2]{P17}. The proof localises on the grid of \cite[(4.3)]{P09}, near $\frac12\fp$, that of \cite[\thmw~12.1]{EXP}, which \S\ref{II:sec:lower} follows: a localised Fejér inequality, whose neighbourhood is contained in $\Imac$, bounds $\sM_{\Imac}$ from below \cite[\lemw~2.5]{P17}, and the constant comes from \cite[\lemw~12.2]{EXP}.

If $\limsup_n\PP_D(\sM_{\Imac}\le m_n-x)\le C''e^{-cx}$ for $x$ large enough, the choice $x=\frac1{4(1+2c)}\log\frac1\sigma$, which equalises the exponents of the two terms, gives, for $\sigma$ small enough, the upper bound $(C_C(q)+C'')\,\sigma^{\frac18\cdot\frac{2c}{2c+1}}$ \cite[\corw~2.4(b)]{P17}. For $c=\frac1{242}$, $\frac18\cdot\frac{2c}{2c+1}=\frac18\cdot\frac1{122}=\frac1{976}$; hence \cite[\corw~2.3]{P17} and the upper bound of Theorem~\ref{II:t:position}(ii), with $C_{\mathrm{pos}}(q)=C_C(q)+C_W(q)$.

\textbf{Link with the Euler martingale.} The weights $\varpi_k$ follow the late first passage of the walk of the sums over the primes at the point $0$, under a tilted law. It is the analogue, in the coupled model, of the central walk $\sZ_k$ of \S\ref{II:ss:walk}, which is, up to a bounded error and the divisor term, the logarithm of the Euler martingale (Proposition~\ref{II:p:euler}(iii)). The proof of \cite{P17} does not use Proposition~\ref{II:p:euler}; the link is that of the heuristic paragraph \enquote{Second signature} of \S\ref{II:ss:anomaly}, which ties the exponent $\frac18$ to the drift and the variance of this walk.


\section{The lower tail}\label{II:sec:lower}

This section proves that $\PP_D(\sM_n\le m_n-x)\le C(q)\,e^{-x/242}$ for $x\ge x_0(q)$ and $n\ge n_2(x,q)$ (Theorem~\ref{II:t:lower}), following \cite[\S\S8--12]{EXP}; in assertion~(v) of \cite[\thmw~1.1]{P10}, this bound replaces $C(q)\,x^{-2}\log x$ (Corollary~\ref{II:c:lower}).

The lower bound at precision $O(1)$ of \S\ref{II:ss:thmA} holds at level $\varepsilon$ with a threshold that grows faster than any power of $\varepsilon^{-1}$: the prefix of Lemma~\ref{II:l:pre} is bounded deterministically, and the generation $g$ satisfies $(g-1)^3\ge6.9/\varepsilon$. With the prefix bounded in probability (Lemma~\ref{II:l:prefix} below), the threshold becomes of order $\varepsilon^{-1/2}(\log\frac1\varepsilon)^{1/2}$, whence the lower tail $C(q)\,x^{-2}\log x$ \cite[\thmw~9.5]{P09}. The order $\varepsilon^{-1/2}$ comes from the defect of the Paley--Zygmund inequality,
\[\frac{0.69}{(g-1)^3}+\frac{C_F^2}{\mathsf r_E^2},\]
which must be at most $\frac\varepsilon5$: the Fejér correction is controlled by its second moment, that is, by Chebyshev's inequality.

At level $\eta$, with $\lambda=1/\eta$, the parameters of family F3 (Definition~\ref{II:d:F3}) take finer windows, a longer margin and a moment of order $2r$ of the Fejér correction, with $r\asymp\log\frac1\eta$. The defect becomes
\[\frac{0.69}{\lambda\,(g-1)^3}+\Bigl(\frac{\sqrt r\,C_F}{\mathsf r_E}\Bigr)^{2r},\]
which is at most $\frac\eta5$ for $g\ge32$ and $\mathsf r_E=e\sqrt r\,C_F^+$, with no other condition on $g$ (Proposition~\ref{II:p:defect7} and Figure~\ref{II:f:F9}(a)). The cost is the lengthening $223\log_2\lambda$ of the margin, which pays for the degree $(\Delta^\lambda_j)^{200}$ of the finer windows (Lemma~\ref{II:l:budget7} and Figure~\ref{II:f:budget7}). This lengthening gives the slope $223$ of the term $(\delta^\lambda_\star+1)v$ in the threshold, whose total slope in $\log\frac1\eta$ is at most $242$ (Lemma~\ref{II:l:size7} and Figure~\ref{II:f:slope}). Table~\ref{II:tab:F3} compares the two sets of parameters.

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\extrarowheight}{2.5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{5.2cm}>{\raggedright\arraybackslash}p{6.2cm}@{}}
\toprule
& \S4.5, family F0, level $\varepsilon$ & \S7, family F3, level $\eta=1/\lambda$\\
\midrule
finenesses & $\Delta_j=\max\{2^{20},\sd_j^{\,4}\}$ & $\Delta^\lambda_j=\lceil\lambda\,\sd_j^{\,4}\rceil$\\
margin & $\delta_\star=\max\{11841,g\}$ & $\delta^\lambda_\star=\max\{g,\ 12062+\lceil223\log_2\lambda\rceil\}$\\
Fejér correction & moment of order $2$ & moment of order $2r$, $r=\lceil\frac12\log\frac{10}\eta\rceil$\\
radius $\mathsf r_E=C_E$ & $(8\sqrt{\log\delta_\star}+39K_A)\sqrt{10/\varepsilon}$ & $e\sqrt r\,(8\sqrt{\log\delta^\lambda_\star}+39K_A+4\sqrt{\log2\lambda})$\\
defect & $\dfrac{0.69}{(g-1)^3}+\dfrac{C_F^2}{\mathsf r_E^2}$ & $\dfrac{0.69}{\lambda\,(g-1)^3}+\Bigl(\dfrac{\sqrt r\,C_F}{\mathsf r_E}\Bigr)^{2r}$\\
condition on $g$ & $(g-1)^3\ge6.9/\varepsilon$ & removed\\
total degree & $W_{\mathrm{tot}}=W_{\mathrm{fen}}+2M$ & $W_{\mathrm{tot}}=W_{\mathrm{fen}}+2rM$\\
prefix & $2.4\,q^{2^{i_0+g-1}}$, deterministic (\lemw~\ref{II:l:pre}) & $x_G(\eta)$, in probability (\lemw~\ref{II:l:prefix})\\
threshold & $\xinf(\varepsilon,q)$, \eqref{II:e:xinf} & $x'_{\mathrm{inf}}(\varepsilon)\le242\log\frac4\varepsilon+b(q)$ (\lemw~\ref{II:l:size7})\\
\bottomrule
\end{tabular}
\caption{The parameters of the lower bound at precision $O(1)$ (\S\ref{II:ss:thmA}) and those of family F3 (\S\S\ref{II:ss:param7}--\ref{II:ss:tail7}); the maxima with $1$ are omitted in the radii.}\label{II:tab:F3}
\end{table}

\textbf{Reading.} In this section, the statements of \S4 are read in family F3 (\S\ref{II:ss:families}): the finenesses are the $\Delta^\lambda_j$, the lengths~\eqref{II:e:lengths} are computed with $\delta^\lambda_\star$, and the objects defined from the finenesses ($k_j$, $\omega^t_j$, $\mathsf r_j$, $\rho_1$, $\rho_{\mathrm{tol}}$, $C_F$, $W_{\mathrm{fen}}$\dots) are computed with the $\Delta^\lambda_j$. By Lemma~\ref{II:l:F3unch}, the statements of \S\S\ref{II:ss:tube}--\ref{II:ss:moments} that do not involve the defect or the budget hold in this reading with the same constants; those that change are replaced by the statements of \S\S\ref{II:ss:fejer7}--\ref{II:ss:budget7}.

\subsection{Parameters at level \texorpdfstring{$\eta$}{eta}}\label{II:ss:param7}

The constants $i_0$, $g_*$, $g_\sharp$, $c_{\mathrm{br}}$, $K_A$, $C_\flat$, $C_\circledast$, $C_{\mathrm{nd}}$ and $J_{\mathrm{tr}}$, which depend only on $q$, are those of \S\ref{II:ss:thmA}.

\begin{definition}[Parameters at level $\eta$ {\cite[\defw~8.1]{EXP}}]\label{II:d:param7}
Let $\eta\in\,]0,1[$ and $\lambda=1/\eta$. Let $\mathsf N$, $M_{\mathrm{nd}}$ and $s_{\mathrm{nd}}$ be given by~\eqref{II:e:Ns} and the sentence that follows it, with $\eta$ in place of $\varepsilon$; thus $\mathsf N=\log\frac{288}\eta$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item The generation $g=g(\eta)$ is the least integer satisfying~\eqref{II:e:gcond} for the constants $K_A$, $C_\flat$, $C_\circledast$, $\mathsf N$, and
\begin{equation}\label{II:e:g7}
g\ge\max\{g_\sharp,\ s_{\mathrm{nd}}\},\qquad2^g>(M_{\mathrm{nd}}-1)\,2^{s_{\mathrm{nd}}},\qquad2^{i_0+g-2}\log q\ge\log\frac{180}\eta .
\end{equation}
\item $\delta^\lambda_\star=\max\{g,\ 12062+\lceil223\log_2\lambda\rceil\}$, and the lengths are those of~\eqref{II:e:lengths} computed with $\delta^\lambda_\star$: $J=J_n-\delta^\lambda_\star$, $M=2^J$, $\theta=2^{-\delta^\lambda_\star}$, $L=J-i_0$, $L_1=L-g$.
\item $r=r(\eta)=\bigl\lceil\frac12\log\frac{10}\eta\bigr\rceil$.
\item $C_F^+(\eta)=8\sqrt{\log\delta^\lambda_\star}+39K_A+4\sqrt{\log2\lambda}$.
\item $\mathsf r_E=C_E=C_E(\eta)=\max\bigl\{1,\ e\sqrt{r(\eta)}\,C_F^+(\eta)\bigr\}$.
\item $n_1(\eta,q)$ is the least integer such that, for every $n\ge n_1(\eta,q)$, the integer $J=J_n-\delta^\lambda_\star$ satisfies~\eqref{II:e:n1} with $\eta$ in place of $\varepsilon$.
\end{enumerate}
\end{definition}

The integer $g(\eta)$ exists: each of its conditions, if it holds for an integer, holds for every larger integer, and it holds for $g$ large enough. The integer $n_1(\eta,q)$ exists, as $J_n$ is non-decreasing and tends to infinity. Condition~\eqref{II:e:g7} is~\eqref{II:e:gA} at level $\eta$ without the condition $(g-1)^3\ge6.9/\eta$. With these parameters, the finenesses and the length are those of family F3 (Definition~\ref{II:d:F3}) with $\lambda=1/\eta$ and $r=r(\eta)$.

\begin{lemma}[Size of $g$ {\cite[\lemw~11.1]{EXP}}]\label{II:l:g7}
Let
\begin{multline*}
c_1=\max\Bigl\{g_*,\ g_\sharp,\ 33+K_A,\ 1+\log_2\bigl(108\,000\,K_A^2+4\log C_\flat\bigr),\\
(2C_\circledast K_A^4+14)^{1/67}+4,\ 2+\log_2\Bigl(218\,592\,K_A^2\Bigl(1+\frac{5C_{\mathrm{nd}}}{9c_{\mathrm{br}}^2}\Bigr)\Bigr)\Bigr\}.
\end{multline*}
For every $\eta\in\,]0,1[$, $g(\eta)\le c_1+2\log_2\frac1\eta$.
\end{lemma}

\begin{proof}
Each condition of Definition~\ref{II:d:param7}(a) holds for every integer beyond a threshold, and $g(\eta)$ is at most the largest of the following thresholds. Let $\ell=\log_2\frac1\eta$.

\emph{The conditions $g\ge\max\{g_*,32,K_A,g_\sharp\}$ and $2^{i_0+g}\ge108\,000K_A^2+4\log C_\flat$.} Their thresholds are at most $\max\{g_*,g_\sharp,33+K_A\}$ and $1+\log_2(108\,000K_A^2+4\log C_\flat)$.

\emph{The condition $g^{67}-8g\ge C_\circledast K_A^4+\mathsf N+1$.} Let $T=C_\circledast K_A^4+\mathsf N+1$. For $g\ge2$, $8g\le\frac12g^{67}$; the condition holds as soon as $g\ge\max\{2,(2T)^{1/67}\}$. As $\mathsf N=\log288+v\ell$, $2T\le(2C_\circledast K_A^4+14)+2\ell$. The function $y\mapsto y^{1/67}$ is subadditive on $[0,\infty[$ and $y^{1/67}\le1+y$; so $(2T)^{1/67}\le(2C_\circledast K_A^4+14)^{1/67}+1+2\ell$, and the threshold is at most $(2T)^{1/67}+3\le2\ell+(2C_\circledast K_A^4+14)^{1/67}+4$.

\emph{The conditions $g\ge s_{\mathrm{nd}}$ and $2^g>(M_{\mathrm{nd}}-1)2^{s_{\mathrm{nd}}}$.} The integer $s_{\mathrm{nd}}$ is the least integer $\ge6$ with $2^{s_{\mathrm{nd}}}\ge218\,592\,K_A^2/\eta$, so $s_{\mathrm{nd}}\le\ell+\log_2(218\,592\,K_A^2)+1$; and $M_{\mathrm{nd}}\le(1+\frac{5C_{\mathrm{nd}}}{9c_{\mathrm{br}}^2})/\eta$. These conditions hold as soon as $g\ge s_{\mathrm{nd}}+\log_2M_{\mathrm{nd}}$, and their threshold is at most $2\ell+\log_2\bigl(218\,592\,K_A^2(1+\frac{5C_{\mathrm{nd}}}{9c_{\mathrm{br}}^2})\bigr)+2$.

\emph{The condition $2^{i_0+g-2}\log q\ge\log\frac{180}\eta$.} As $i_0\ge6$ and $\log q\ge1$, it holds as soon as $2^g\ge\log\frac{180}\eta$; and $\log\frac{180}\eta\le5.2+\frac1\eta\le\frac8\eta$, so its threshold is at most $\ell+4$.

\emph{Conclusion.} Each threshold is at most $2\ell+c_1$, as $c_1\ge33$.
\end{proof}

\begin{lemma}[The hypotheses hold {\cite[\lemw~11.2]{EXP}}]\label{II:l:hyp7}
Let $\eta\in\,]0,1[$ and $n\ge n_1(\eta,q)$. With the parameters of Definition~\ref{II:d:param7}, the conclusions of Lemma~\ref{II:l:hypA} hold, $\mathsf r_E=C_E\ge1$, and the hypotheses of family F3 hold: $\delta^\lambda_\star\ge\max\{g,12062\}$, $1\le r\le2^{\delta^\lambda_\star-1013}$ and~\eqref{II:e:F3cond}. Moreover $6\le s_{\mathrm{nd}}\le g$.
\end{lemma}

\begin{proof}
\emph{Lemma~\ref{II:l:hypA}.} Its proof applies: it uses neither the condition $(g-1)^3\ge6.9/\varepsilon$ nor $\delta_\star$, except through $J=J_n-\delta_\star$ and~\eqref{II:e:n1}. By Definition~\ref{II:d:param7}(e), $\mathsf r_E=C_E\ge1$.

\emph{The integer $r$.} One has $r\le1+\frac12\log\frac{10}\eta\le2.16+\log_2\lambda$, and $2^{\delta^\lambda_\star-1013}\ge2^{11049}\lambda^{223}\ge2.16+\log_2\lambda$.

\emph{Condition~\eqref{II:e:F3cond}.} By~\eqref{II:e:g7}, $g\ge s_{\mathrm{nd}}$, and $2^{s_{\mathrm{nd}}}\ge218\,592\,K_A^2/\eta\ge218\,592/\eta$. As $i_0\ge6$ and $\log q\ge1$, $2^{i_0+g-3}\log q\ge8\cdot2^{s_{\mathrm{nd}}}\ge1000/\eta$. On the other hand $500\log(2\lambda)=500\log\frac2\eta\le\frac{1000}\eta$, as $\log y\le y$.

\emph{The integer $s_{\mathrm{nd}}$.} One has $s_{\mathrm{nd}}\ge6$ by definition and $s_{\mathrm{nd}}\le g$ by~\eqref{II:e:g7}.
\end{proof}

\subsection{The Fejér correction of order \texorpdfstring{$2r$}{2r}}\label{II:ss:fejer7}

In this subsection, $g$ satisfies~\eqref{II:e:gcond} for reals $K_A\ge1$, $C_\flat\ge1$, $C_\circledast\ge26$, $\mathsf N\ge2$, with $L_1\ge2$; $\lambda\ge1$ is real, $r\ge1$ is an integer, and the hypotheses of family F3 hold (Definition~\ref{II:d:F3}). The variables $E_j(t)$ and $E_{\le g}(t)$ are those of~\eqref{II:e:Edec}, and $C_F$ is given by~\eqref{II:e:CF} with the finenesses $\Delta^\lambda_j$.

\begin{lemma}[$E_j$ under the weight of a block, order $2r$ {\cite[\lemw~9.2]{EXP}}]\label{II:l:Eweight7}
Let $g<j\le L$, $t\in\cG$, $a\in\RR$ with $\lvert a\rvert\le A_j$, and $r\ge1$ an integer. Then
\begin{cadre}
\[\Eloc\bigl[k_j(\zeta_j(t)-a)\,E_j(t)^{2r}\bigr]\le2.79\,\Bigl(1.75\,v\,r\,\bigl(2+\log\Delta^\lambda_j+12A_j^2\bigr)\,4^{j-L}\Bigr)^r\,\omega^t_j(a).\]
\end{cadre}
\end{lemma}

\begin{idea}
This is the proof of Lemma~\ref{II:l:Eweight}, with $E_j(t)^{2r}$ in place of $E_j(t)^2$. Let $p=2+\log\Delta^\lambda_j+12A_j^2$, $p'=\frac p{p-1}$ and $\delta=\zeta_j(t)-a$. Hölder's inequality bounds the left-hand side by $(\Eloc k_j(\delta)^{p'})^{1/p'}(\Eloc\lvert E_j(t)\rvert^{2rp})^{1/p}$. By Lemma~\ref{II:l:far}, Lemma~\ref{II:l:sizes}(iii)--(iv) and Proposition~\ref{II:p:locallaw}, $(\Eloc k_j(\delta)^{p'})^{1/p'}\le1.024\,(1.01\,\Delta^\lambda_j/\omega^t_j(a))^{1/p}\,\omega^t_j(a)\le1.024\,e\,\omega^t_j(a)\le2.79\,\omega^t_j(a)$. Lemma~\ref{II:l:momE}(ii), with the exponent $rp\ge2$, gives $(\Eloc\lvert E_j(t)\rvert^{2rp})^{1/p}\le(1.75\,rp\,v\,4^{j-L})^r$. These statements hold in family F3 with the same constants (Lemma~\ref{II:l:F3unch}). See \cite[\lemw~9.2]{EXP}.
\end{idea}

\begin{proposition}[The Fejér correction of order $2r$ {\cite[\propw~9.3]{EXP}}]\label{II:p:fejer7}\mbox{}
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $C_F\le8\sqrt{\log\delta^\lambda_\star}+39K_A+4\sqrt{\log2\lambda}$; with the parameters of Definition~\ref{II:d:param7}, the right-hand side is $C_F^+(\eta)$.
\item For $t\in\cG$ and $u\in\mathbb U$, with $\mathsf k_u=\prod_{g<j\le L}k_j(\zeta_j(t)-u_j)$ and $\Omega_u=\prod_{g<j\le L}\omega^t_j(u_j)$,
\begin{cadre}
\[\Eloc\bigl[\mathsf k_u\,E_{M,\loc}(t)^{2r}\bigr]\le\bigl(\sqrt r\,C_F\bigr)^{2r}\,\Omega_u .\]
\end{cadre}
\end{enumerate}
\end{proposition}

\begin{proof}
(i) \emph{One term.} Let $g<j\le L$ and $m=L-j\ge0$. By~\eqref{II:e:d}, $d_j\le m$ and $\sd_j\le J_n-i_0-j=\delta^\lambda_\star+m$; so $A_j\le K_A(1+m)$. By~\eqref{II:e:F3D} and $\log(\delta^\lambda_\star+m)\le\log\delta^\lambda_\star+m$, $\log\Delta^\lambda_j\le\log2\lambda+4(\log\delta^\lambda_\star+m)$. As $\sqrt m\le m$ for an integer $m$,
\[\bigl(2+\log\Delta^\lambda_j+12A_j^2\bigr)^{1/2}\le\sqrt2+\sqrt{\log2\lambda}+2\sqrt{\log\delta^\lambda_\star}+2m+\sqrt{12}\,K_A(1+m).\]

\emph{Sum.} As $\sum_{m\ge0}2^{-m}=\sum_{m\ge0}m2^{-m}=2$ and $\sum_{m\ge0}(1+m)2^{-m}=4$, the sum in~\eqref{II:e:CF} without its factor $\sqrt{3.4}$ is at most $6.83+2\sqrt{\log2\lambda}+4\sqrt{\log\delta^\lambda_\star}+13.86\,K_A$.

\emph{Conclusion.} As $\sqrt{3.4}\le1.85$ and $2^{g-L}\le\frac14$, $C_F\le12.9+3.7\sqrt{\log2\lambda}+7.4\sqrt{\log\delta^\lambda_\star}+25.7\,K_A$, and $12.9\le13.3\,K_A$.

(ii) \emph{Seminorm.} For a real random variable $\mathsf X$, let $\lVert\mathsf X\rVert_u=(\Eloc[\mathsf k_u\lvert\mathsf X\rvert^{2r}])^{1/2r}$; this is a seminorm (Minkowski's inequality for the measure $\mathsf k_u\,d\Ploc$). By~\eqref{II:e:Edec}, $\lVert E_{M,\loc}(t)\rVert_u\le\lVert E_{\le g}(t)\rVert_u+\sum_{g<j\le L}\lVert E_j(t)\rVert_u$.

\emph{The term $E_{\le g}(t)$.} This variable depends only on the blocks of index at most $i_0+g$, hence is independent of $\mathsf k_u$, and $\Eloc\mathsf k_u=\Omega_u$ by the independence of the blocks. It is the sum $\sum_Pc_P\xi_P$ over $\deg P\le2^{i_0+g}$, with $c_P=\frac{\deg P}M\,a_P(t)$, and the computation of the proof of Lemma~\ref{II:l:momE}(iii) gives $s^2=\sum_Pc_P^2\le4^{g-L}$. The $\xi_P$ are independent, symmetric, with $\lvert\xi_P\rvert\le1$; by Lemma~\ref{II:l:HK}(ii), $\Eloc E_{\le g}(t)^{2r}\le r^r4^{r(g-L)}$, whence $\lVert E_{\le g}(t)\rVert_u\le\sqrt r\,2^{g-L}\,\Omega_u^{1/2r}$.

\emph{The term $E_j(t)$.} The variable $k_j(\zeta_j(t)-u_j)E_j(t)^{2r}$ depends only on the block $\cD_{i_0+j}$, hence is independent of the $k_i(\zeta_i(t)-u_i)$, $i\ne j$. As $\lvert u_j\rvert\le A_j$, Lemma~\ref{II:l:Eweight7} gives
\begin{align*}
\lVert E_j(t)\rVert_u&\le2.79^{1/2r}\bigl(1.75\,v\,r\,(2+\log\Delta^\lambda_j+12A_j^2)\bigr)^{1/2}\,2^{j-L}\,\Omega_u^{1/2r}\\
&\le\sqrt r\,\bigl(3.4\,(2+\log\Delta^\lambda_j+12A_j^2)\bigr)^{1/2}\,2^{j-L}\,\Omega_u^{1/2r},
\end{align*}
as $2.79^{1/2r}\le2.79^{1/2}$ and $(2.79\cdot1.75\,v)^{1/2}\le1.8397\le\sqrt{3.4}$.

\emph{Conclusion.} Summing, $\lVert E_{M,\loc}(t)\rVert_u\le\sqrt r\,C_F\,\Omega_u^{1/2r}$ by~\eqref{II:e:CF}.
\end{proof}

Figure~\ref{II:f:F9} shows the radius of the Fejér correction at both orders and the profile of the finenesses.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\begin{groupplot}[group style={group size=2 by 1,horizontal sep=1.9cm},
  width=7.6cm,height=5.6cm,grid=major,grid style={figgris!30},
  tick label style={font=\footnotesize},label style={font=\normalsize},title style={font=\normalsize}]
\nextgroupplot[ymode=log,xmin=0,xmax=12,ymin=1,ymax=3e6,
  xlabel={$\log_{10}(1/\eta)$},ylabel={$\mathsf r_E/C_F^+$},title={(a)},
  legend style={at={(0.03,0.97)},anchor=north west,font=\footnotesize,draw=figgris,legend cell align=left}]
\addplot[figbleu,very thick,domain=0:12,samples=121]{sqrt(10)*10^(x/2)};
\addlegendentry{order $2$: $\sqrt{10/\eta}$}
\addplot[figorange,very thick,domain=0:12,samples=600,const plot]{exp(1)*sqrt(ceil(0.5*ln(10)*(1+x)))};
\addlegendentry{order $2r$: $e\sqrt{r(\eta)}$}
\nextgroupplot[xmin=3,xmax=46,ymin=10,ymax=42,
  xlabel={$j$},ylabel={$\log_2(\lambda\,\sd_j^{\,4})$},title={(b)},
  xtick={4,29,44},xticklabels={$g$,$j_{\max}$,$L$},
  legend style={at={(0.5,0.03)},anchor=south,font=\footnotesize,draw=figgris,legend columns=2}]
\addplot[figbleu,thick,mark=*,mark size=0.9pt,domain=5:44,samples=40]{4*ln(min(6+x,64-x))/ln(2)};
\addlegendentry{$\lambda=1$}
\addplot[figorange,thick,mark=*,mark size=0.9pt,domain=5:44,samples=40]{16+4*ln(min(6+x,64-x))/ln(2)};
\addlegendentry{$\lambda=2^{16}$}
\draw[densely dashed,figgris] (axis cs:44,10) -- (axis cs:44,42);
\node[font=\footnotesize,anchor=east] at (axis cs:43.7,39.3) {$\sd_L=\delta^\lambda_\star$};
\draw[{Latex[length=1.5mm]}-{Latex[length=1.5mm]},black!60] (axis cs:12,17.2) -- (axis cs:12,32.2)
  node[midway,right,font=\footnotesize,black] {$\log_2\lambda=16$};
\end{groupplot}
\end{tikzpicture}
\caption{(a) The radius $\mathsf r_E$ of the Fejér correction that makes its term in the defect at most $\frac\eta{10}$, in units of the bound $C_F^+$ of $C_F$ used at each order. At order $2$ (Chebyshev's inequality), $\mathsf r_E=C_F^+\sqrt{10/\eta}$. At order $2r$, $\mathsf r_E=e\sqrt r\,C_F^+$ and $(\sqrt r\,C_F/\mathsf r_E)^{2r}\le e^{-2r}\le\frac\eta{10}$ (Proposition~\ref{II:p:defect7}). (b) The profile $j\mapsto\log_2(\lambda\,\sd_j^{\,4})$, with $\sd_j=\min\{i_0+j,\ J_n-i_0-j\}$, for values chosen for illustration ($i_0=6$, $g=4$, $L=44$, $\delta^\lambda_\star=20$, so $J_n=70$ and $j_{\max}=29$), much lower than those of the hypotheses ($g\ge32$, $\delta^\lambda_\star\ge12062$). The finenesses $\Delta^\lambda_j=\lceil\lambda\,\sd_j^{\,4}\rceil$ are finer by a factor $\lambda$; the degree $(\Delta^\lambda_j)^{200}$ of the windows grows by a factor at most $(2\lambda)^{200}$, which the margin $\delta^\lambda_\star\ge12062+\lceil223\log_2\lambda\rceil$ pays for in the budget (Lemma~\ref{II:l:budget7}).}\label{II:f:F9}
\end{figure}

\subsection{Counters, budget and transfer}\label{II:ss:budget7}

The hypotheses are those of \S\ref{II:ss:fejer7}. In \S\ref{II:ss:weight}, the set $\cG'$, the reals $C_E$, $\mathsf r_E\ge1$ and the function $\mathsf m_E$ satisfying~\eqref{II:e:mE} are given.

\begin{definition}[Counters and defect of order $2r$ {\cite[\defw~10.1]{EXP}}]\label{II:d:counters7}
In family F3, the counters $Z$, $Z^0$ and the defect $\mathrm{Def}$ are those of Definition~\ref{II:d:counters}, except that the defect of a point is
\[\mathrm{Def}_t(D)=\int_{\mathbb U}\ \prod_{g<j\le L}k_j(y_j-u_j)\Bigl[\sum_{g<j\le L}\Bigl(\frac{y_j-u_j}{\mathsf r_j}\Bigr)^2+\Bigl(\frac{E-\mathsf m_E(u)}{\mathsf r_E}\Bigr)^{2r}\Bigr]\,du,\]
with $y_j=\zeta^D_j(t)$ and $E=E_M(D;t)$. The variables $Z_\loc$ and $\mathrm{Def}_\loc$ are obtained by replacing $\zeta^D_j(t)$ by $\zeta_j(t)$ and $E_M(D;t)$ by $E_{M,\loc}(t)$.
\end{definition}

Lemma~\ref{II:l:counters} holds for these counters: in its proof, if $E>C_E$, then $E-\mathsf m_E(u)>\mathsf r_E$ and $((E-\mathsf m_E(u))/\mathsf r_E)^{2r}>1$ (Lemma~\ref{II:l:F3unch}).

\begin{lemma}[Budget {\cite[\lemw~10.2]{EXP}}]\label{II:l:budget7}
For every $t\in\RR$, $\mathsf Q_t$ has degree $\le W_{\mathrm{fen}}$ and $\nrm{\mathsf Q_t}\le q^{2W_{\mathrm{fen}}/3}$. Moreover
\begin{cadre}
\[W_{\mathrm{fen}}\le n\,2^{-1013},\qquad2rM\le n\,2^{-1012},\qquad W_{\mathrm{tot}}=W_{\mathrm{fen}}+2rM\le n\,2^{-1011}.\]
\end{cadre}
\end{lemma}

\begin{proof}
\emph{Degree and mass.} This is the first part of the proof of Lemma~\ref{II:l:budget}; Lemma~\ref{II:l:window} uses the finenesses only through the properties (a) and (b) of \S\ref{II:ss:families}.

\emph{The term $W_{\mathrm{fen}}$.} Let $z_j=J_n-i_0-j=\delta^\lambda_\star+(L-j)$; the $z_j$ are distinct integers $\ge\delta^\lambda_\star\ge12062$. As $\sd_j\le z_j$, \eqref{II:e:F3D} gives $\Delta^\lambda_j\le2\lambda z_j^4$, so $(\Delta^\lambda_j)^{200}\le(2\lambda)^{200}z_j^{800}$; and $2\mathsf D_j=2^{J_n-z_j}\le n2^{-z_j}$. By~\eqref{II:e:W},
\[W_{\mathrm{fen}}\le2n\,(2\lambda)^{200}\sum_{z\ge\delta^\lambda_\star}z^{800}2^{-z}.\]
For $z\ge11841$, the ratio of two consecutive terms is $\frac12(1+\frac1z)^{800}\le0.536$; so the sum is at most $2.16\,(\delta^\lambda_\star)^{800}2^{-\delta^\lambda_\star}$, and $W_{\mathrm{fen}}\le2^{2.12}(2\lambda)^{200}\,n\,2^{-h(\delta^\lambda_\star)}$, with $h(\delta)=\delta-800\log_2\delta$. The function $h$ increases for $\delta\ge1155$, $h'(\delta)\ge0.9$ for $\delta\ge11841$, and $h(12062)\ge1215.4$. As $\delta^\lambda_\star\ge12062+223\log_2\lambda$, $h(\delta^\lambda_\star)\ge1215.4+200.7\log_2\lambda$, and
\[\log_2\frac{W_{\mathrm{fen}}}n\le2.12+200+200\log_2\lambda-1215.4-200.7\log_2\lambda\le-1013 .\]

\emph{The term $2rM$.} By Lemma~\ref{II:l:M}, $M\le\theta n=2^{-\delta^\lambda_\star}n$; as $r\le2^{\delta^\lambda_\star-1013}$, $2rM\le n2^{-1012}$. Finally $2^{-1013}+2^{-1012}\le2^{-1011}$.
\end{proof}

Figure~\ref{II:f:budget7} shows how the lengthening of the margin enters this budget.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\begin{axis}[width=12cm,height=6.4cm,xmin=0,xmax=12,ymin=-1300,ymax=700,
  xlabel={$\log_2\lambda$},ylabel={$\log_2(W_{\mathrm{fen}}/n)$},
  xtick={0,2,4,8,10,12},
  extra x ticks={5.06,6.08},extra x tick labels={$5.06$,$6.08$},
  extra x tick style={grid=major,grid style={densely dotted,black!60},tick label style={font=\scriptsize,yshift=-7pt}},
  ytick={-1000,-500,0,500},yticklabels={$-1000$,$-500$,$0$,$500$},
  grid=major,grid style={figgris!30},
  legend style={at={(0.985,0.17)},anchor=south east,font=\footnotesize,draw=figgris,legend cell align=left},
  tick label style={font=\footnotesize},label style={font=\normalsize}]
\addplot[figorange,very thick,domain=0:12,samples=2]{-1013.28+200*x};
\addlegendentry{$\delta=12062$: upper bound}
\addplot[figorange,thick,densely dashed,domain=0:12,samples=2]{-1215.46+200*x};
\addlegendentry{$\delta=12062$: lower bound}
\addplot[figbleu,very thick,domain=0:12,samples=2]{-1013.28-0.7*x};
\addlegendentry{$\delta=\delta^\lambda_\star$: upper bound}
\addplot[black,thick,domain=0:12,samples=2]{-1};
\addlegendentry{threshold $2W_{\mathrm{fen}}=n$}
\end{axis}
\end{tikzpicture}
\caption{The budget $\log_2(W_{\mathrm{fen}}/n)$ as a function of $\log_2\lambda$, for a margin $\delta$ in place of $\delta^\lambda_\star$, drawn when the second term of the maximum that defines $\delta^\lambda_\star$ prevails. With $\delta=\delta^\lambda_\star$, the proof of Lemma~\ref{II:l:budget7} gives the upper bound $-1013.28-0.7\log_2\lambda$: the condition $2W_{\mathrm{fen}}\le n$ holds for every $\lambda\ge1$. With a fixed margin $\delta=12062$, the same computation gives the upper bound $-1013.28+200\log_2\lambda$; and, if $J\ge\delta$, then $W_{\mathrm{fen}}\ge\mathrm{dg}_L>\lambda^{200}\delta^{800}2^{-\delta}n$, whence the lower bound $-1215.46+200\log_2\lambda$. The condition is then guaranteed for $\log_2\lambda\le5.06$ and lost for $\log_2\lambda\ge6.08$.}\label{II:f:budget7}
\end{figure}

\begin{lemma}[Polynomials of the counters {\cite[\lemw~10.3]{EXP}}]\label{II:l:polyZ7}
There are $\mathsf Z,\mathsf R\in\fX$ such that, for every $D\in\cH_n$, $\mathsf Z(\chi_D)=Z(D)$, $\mathsf Z(\xi)=Z_\loc$, $\mathsf R(\chi_D)=\mathrm{Def}(D)$ and $\mathsf R(\xi)=\mathrm{Def}_\loc$, with $\deg\mathsf Z\le W_{\mathrm{fen}}$, $\deg\mathsf R\le W_{\mathrm{tot}}$, $\deg\mathsf Z^2\le2W_{\mathrm{fen}}$ and
\[\nrm{\mathsf Z}\le n\,q^{2W_{\mathrm{fen}}/3},\qquad\nrm{\mathsf R}\le n^2q^{2W_{\mathrm{tot}}/3},\qquad\nrm{\mathsf Z^2}\le n^2q^{4W_{\mathrm{fen}}/3}.\]
\end{lemma}

\begin{proof}
This is the proof of Lemma~\ref{II:l:polyZ}, with Lemma~\ref{II:l:budget7} in place of Lemma~\ref{II:l:budget} and the following two changes.

\emph{The factor of $\mathsf R_{t,j}$.} The factor $\Delta^\lambda_j(\mathsf y_j(t)-u_j)^2$ has degree $\le4\mathsf D_j\le2M\le2rM$ and mass $\le4\Delta^\lambda_jq^{2\mathsf D_j}$ (Lemma~\ref{II:l:window}(i)). By Lemma~\ref{II:l:F3maj}(ii), $4\Delta^\lambda_j\le q^{2\mathsf D_j/3}$; so this mass is $\le q^{8\mathsf D_j/3}\le q^{(2/3)\cdot2rM}$.

\emph{The factor of $\mathsf R_{t,E}$.} It is now $\mathsf r_E^{-2r}(\mathsf e_M(t)-\mathsf m_E(u))^{2r}$. As $\nrm{\mathsf e_M(t)}\le q^{M/2}$ (proof of Lemma~\ref{II:l:polyZ}), $\mathsf r_E\ge1$ and $\lvert\mathsf m_E(u)\rvert\le q^{M/2}$ by~\eqref{II:e:mE}, this factor has degree $\le2rM$ and mass $\le(2q^{M/2})^{2r}=4^rq^{rM}\le q^{(2/3)\cdot2rM}$, as $q^{M/3}\ge3^{4/3}\ge4$.

\emph{Conclusion.} By~\eqref{II:e:rules}, the integration rule of \S\ref{II:ss:fromI} and~\eqref{II:e:massQ}, each $\mathsf R_{t,j}$, $\mathsf R_{t,E}$ has degree $\le W_{\mathrm{fen}}+2rM=W_{\mathrm{tot}}$ and mass $\le q^{(2/3)\cdot2rM}q^{2W_{\mathrm{fen}}/3}=q^{2W_{\mathrm{tot}}/3}$, and $\mathsf R$ is the sum of at most $n^2$ such polynomials.
\end{proof}

\begin{lemma}[Transfer of the counters {\cite[\lemw~10.4]{EXP}}]\label{II:l:transZ7}
Each of the three quantities $\lvert\EE_DZ-\Eloc Z_\loc\rvert$, $\lvert\EE_D\mathrm{Def}-\Eloc\mathrm{Def}_\loc\rvert$ and $\lvert\EE_D[Z^2]-\Eloc[Z_\loc^2]\rvert$ is at most $q^{-n/3}$. Consequently Proposition~\ref{II:p:PZ} holds for the counters of Definition~\ref{II:d:counters7}.
\end{lemma}

\begin{proof}
By Lemma~\ref{II:l:polyZ7}, the polynomials $\mathsf Z$, $\mathsf R$, $\mathsf Z^2$ have degree $\le\sw:=2W_{\mathrm{tot}}$ and mass $\le n^2q^{4W_{\mathrm{tot}}/3}$; by Lemma~\ref{II:l:budget7}, $1\le4rM\le\sw\le n2^{-1010}<n$. Lemma~\ref{II:l:transfer} bounds each difference by
\[\tfrac{15}4\cdot2W_{\mathrm{tot}}\cdot q^{-n/2+W_{\mathrm{tot}}}\cdot n^2q^{4W_{\mathrm{tot}}/3}\le n^3q^{-n/2+7W_{\mathrm{tot}}/3}\le n^3q^{-0.49\,n}.\]
As $J_n\ge\delta^\lambda_\star\ge12062$, $n\ge2^{12062}$, so $n^3\le3^{0.15\,n}\le q^{0.15\,n}$, and $0.49-0.15\ge\frac13$. The proof of Proposition~\ref{II:p:PZ} uses only Lemma~\ref{II:l:counters}, which holds by the remark after Definition~\ref{II:d:counters7}, and this transfer.
\end{proof}

\begin{proposition}[Expected defect of order $2r$ {\cite[\propw~10.5]{EXP}}]\label{II:p:defect7}
In Definition~\ref{II:d:counters7}, take $\mathsf m_E=0$, a real $\mathsf r_E\ge1$ and a real $C_E\ge\mathsf r_E$. Then~\eqref{II:e:mE} holds, and
\begin{cadre}
\[\Eloc\mathrm{Def}_\loc\le\Bigl(\frac{0.69}{\lambda\,(g-1)^3}+\Bigl(\frac{\sqrt r\,C_F}{\mathsf r_E}\Bigr)^{2r}\Bigr)\,\Eloc Z_\loc .\]
\end{cadre}
\end{proposition}

\begin{proof}
With $\mathsf m_E=0$, \eqref{II:e:mE} reduces to $C_E-\mathsf r_E\ge0$. Let $t\in\cG'$ and $\mathsf k_u$, $\Omega_u$ as in Proposition~\ref{II:p:fejer7}. By Fubini's theorem (the integrand is non-negative),
\[\Eloc\mathrm{Def}_{t,\loc}=\int_{\mathbb U}\Bigl(\ \sum_{g<j\le L}\Eloc\bigl[\mathsf k_u\,\Delta^\lambda_j(\zeta_j(t)-u_j)^2\bigr]+\mathsf r_E^{-2r}\,\Eloc\bigl[\mathsf k_u\,E_{M,\loc}(t)^{2r}\bigr]\Bigr)\,du .\]
By the independence of the blocks and Lemma~\ref{II:l:windef}, $\Eloc[\mathsf k_u\Delta^\lambda_j(\zeta_j(t)-u_j)^2]\le1.03\,(\Delta^\lambda_j)^{-1}\,\Omega_u$; by Proposition~\ref{II:p:fejer7}(ii), $\Eloc[\mathsf k_uE_{M,\loc}(t)^{2r}]\le(\sqrt r\,C_F)^{2r}\,\Omega_u$. By~\eqref{II:e:F3D}, $(\Delta^\lambda_j)^{-1}\le\lambda^{-1}\sd_j^{-4}\le\lambda^{-1}(g+d_j)^{-4}$, and each value of $d_j$ is taken at most twice; so
\[1.03\sum_{g<j\le L}(\Delta^\lambda_j)^{-1}\le\frac{2.06}\lambda\int_{g-1}^\infty x^{-4}\,dx\le\frac{0.69}{\lambda\,(g-1)^3}.\]
We integrate over $\mathbb U$, apply Lemma~\ref{II:l:products} ($\int_{\mathbb U}\Omega_u\,du=\Eloc\mathsf Q_t(\xi)$) and sum over $t\in\cG'$.
\end{proof}

\subsection{The event \texorpdfstring{$\cE$}{E}; the prefix in probability}\label{II:ss:event7}

\begin{proposition}[Probability of the event $\cE$ {\cite[\propw~11.3]{EXP}}]\label{II:p:E7}
Let $\eta\in\,]0,1[$ and $n\ge n_1(\eta,q)$, with the parameters of Definition~\ref{II:d:param7}, the separated nodes $\cV$ of \S\ref{II:ss:thmA}, $\cG'=\bigcup_{\mathsf u\in\cV}\cG_{\mathsf u}$, $\mathsf m_E=0$ and $\mathsf r_E=C_E(\eta)$. Let $\cE$ be the event of Proposition~\ref{II:p:PZ} for the counters of Definition~\ref{II:d:counters7}, and
\begin{equation}\label{II:e:ddef7}
\delta_{\mathrm{def}}=\frac{0.69}{\lambda\,(g-1)^3}+\Bigl(\frac{\sqrt r\,C_F}{\mathsf r_E}\Bigr)^{2r}.
\end{equation}
Then $\PP_D(\cE)\ge1-\eta$.
\end{proposition}

\begin{proof}
\emph{Paley--Zygmund.} By Lemma~\ref{II:l:hyp7}, the statements of \S\S\ref{II:ss:tube}--\ref{II:ss:moments} apply in family F3. Assertions~(i) and~(ii) of Lemma~\ref{II:l:momloc} hold with the same proof (Theorem~\ref{II:t:moments} and Corollary~\ref{II:c:twopoint} hold in family F3, Lemma~\ref{II:l:F3unch}), and assertion~(iii) holds with $\delta_{\mathrm{def}}$ of~\eqref{II:e:ddef7}, by Proposition~\ref{II:p:defect7}. The proof of Proposition~\ref{II:p:E}, with Lemma~\ref{II:l:transZ7}, gives
\[\PP_D(\cE)\ge1-2\,\delta_{\mathrm{def}}-\bigl(e^{\eta_{\mathrm{nd}}}-1\bigr)-\frac{C_{\mathrm{nd}}}{9\,c_{\mathrm{br}}^2M_{\mathrm{nd}}}-\frac{2\,q^{-n/3}}{c_{\mathrm{br}}^2}.\]

\emph{Defect of the windows.} As $g\ge32$, $\frac{0.69}{\lambda(g-1)^3}=\frac{0.69\,\eta}{(g-1)^3}\le\frac{0.69\,\eta}{31^3}\le\frac\eta{10}$.

\emph{Fejér correction.} By Proposition~\ref{II:p:fejer7}(i), $C_F\le C_F^+(\eta)$, and $\mathsf r_E\ge e\sqrt r\,C_F^+(\eta)$; so $(\sqrt r\,C_F/\mathsf r_E)^{2r}\le e^{-2r}\le\frac\eta{10}$, as $2r\ge\log\frac{10}\eta$. Hence $2\delta_{\mathrm{def}}\le\frac{2\eta}5$.

\emph{The other terms.} Each is at most $\frac\eta5$, as in step~2 of the proof of Theorem~\ref{II:t:A}: by Lemma~\ref{II:l:sizes}(v), \eqref{II:e:Ns}, the last condition of~\eqref{II:e:g7} and the definition of $s_{\mathrm{nd}}$, $\eta_{\mathrm{nd}}\le\frac\eta6$ and $e^{\eta_{\mathrm{nd}}}-1\le\frac\eta5$; by~\eqref{II:e:Ns}, $\frac{C_{\mathrm{nd}}}{9c_{\mathrm{br}}^2M_{\mathrm{nd}}}\le\frac\eta5$; by~\eqref{II:e:n1}, $\frac{2q^{-n/3}}{c_{\mathrm{br}}^2}\le\frac\eta5$. The sum of the bounds is at most $\eta$.
\end{proof}

The prefix of the field is now bounded in probability; this replaces the deterministic bound of Lemma~\ref{II:l:pre}. For an integer $G\ge1$ and $\eta\in\,]0,1[$, put
\begin{equation}\label{II:e:xG}
x_G(\eta)=\frac54\sqrt{2e\,(1+Gv)\Bigl(Gv+\log\frac{185}\eta\Bigr)} .
\end{equation}

\begin{lemma}[The prefix in probability {\cite[\lemw~9.4]{P09}}]\label{II:l:prefix}
Let $G\ge1$ be an integer and $\eta\in\,]0,1[$. If
\begin{equation}\label{II:e:prefixcond}
2\Bigl\lfloor Gv+\log\frac{185}\eta\Bigr\rfloor\,2^G\le\frac25\,n\qquad\text{and}\qquad17\cdot2^G\,\etr\le\frac\eta2,
\end{equation}
then
\begin{cadre}
\[\PP_D\Bigl(\sup_{t\in\RR}\bigl\lvert\Psi_{2^G}(D;t)\bigr\rvert\ge x_G(\eta)\Bigr)\le\eta .\]
\end{cadre}
\end{lemma}

\begin{proof}
\emph{Sampling.} The function $\Psi_{2^G}(D;\cdot)$ is a real trigonometric polynomial of degree at most $2^G$ in $t\log q$ \cite[(2.4)]{PI}. Let $R=16\cdot2^G+1>\pi2^G$. By \cite[\lemw~3.7]{PI}, as $\pi2^G/R<\frac\pi{16}$ and $(1-\frac\pi{16})^{-1}<\frac54$,
\[\sup_{t\in\RR}\bigl\lvert\Psi_{2^G}(D;t)\bigr\rvert\le\frac54\max_{0\le l<R}\bigl\lvert\Psi_{2^G}(D;t_l)\bigr\rvert,\qquad t_l=\frac{2\pi l}{R\log q}.\]

\emph{One node.} Let $\tau\in\RR$ and $H=2^G$. The variable $\sW=\Psi_{2^G}(D;\tau)$ is the form $\sW_{a(\tau)}$ of \cite[\defw~2.8]{PI}, with coefficients $a_P(\tau)$, $\deg P\le H$; indeed $\lvert a_P(\tau)\rvert\le\lvert P\rvert^{-1/2}$. By \cite[(2.2)]{PI},
\[\sigma_{a(\tau)}^2=\sum_{\deg P\le H}a_P(\tau)^2\le\sum_{d\le H}N_q(d)\,q^{-d}\le\sum_{d\le H}\frac1d\le1+\log H=1+Gv .\]
Let $w=\frac45x_G(\eta)$ and $k=\lfloor w^2/(2e(1+Gv))\rfloor=\lfloor Gv+\log\frac{185}\eta\rfloor$; then $k\ge5$, as $\log185\ge5.2$. By~\eqref{II:e:prefixcond}, $2k\,H\le\frac25n$, and \cite[\corw~2.9]{PI}, with $m=1$ and $r_1=2k$, gives $\lvert\EE_D\sW^{2k}-\Eloc(\sW^\loc_{a(\tau)})^{2k}\rvert\le\etr$. The $\xi_P$ are independent, symmetric, with $\lvert\xi_P\rvert\le1$; by Lemma~\ref{II:l:HK}(ii), $\Eloc(\sW^\loc_{a(\tau)})^{2k}\le k^k\sigma_{a(\tau)}^{2k}\le(k(1+Gv))^k$. Hence $\EE_D\sW^{2k}\le(k(1+Gv))^k+\etr$.

\emph{Markov's inequality.} As $k(1+Gv)/w^2\le\frac1{2e}$ and $w\ge1$,
\[\PP_D(\lvert\sW\rvert\ge w)\le\Bigl(\frac{k(1+Gv)}{w^2}\Bigr)^k+\frac{\etr}{w^{2k}}\le e^{-k}+\etr\le e\cdot2^{-G}\,\frac\eta{185}+\etr,\]
since $k>Gv+\log\frac{185}\eta-1$.

\emph{Union bound.} If $\sup_t\lvert\Psi_{2^G}(D;t)\rvert\ge x_G(\eta)$, the sampling gives a node $t_l$ with $\lvert\Psi_{2^G}(D;t_l)\rvert\ge w$. Summing over the $R\le17\cdot2^G$ nodes and using~\eqref{II:e:prefixcond}, the probability of the statement is at most $\frac{17e}{185}\,\eta+\frac\eta2\le\eta$, as $17e\le92.5$.
\end{proof}

For $\varepsilon\in\,]0,1[$, we take the parameters of Definition~\ref{II:d:param7} at level $\eta=\varepsilon/4$, and write $g$, $\delta^\lambda_\star$, $C_E$ for the corresponding quantities, $G=i_0+g$, and $\nu_\varepsilon$ for the least integer $\ge1$ with $q^{-\nu_\varepsilon}\le\frac\varepsilon2$. Put
\begin{equation}\label{II:e:xinf7}
x'_{\mathrm{inf}}(\varepsilon)=x_G(\eta)+vG+3+C_E+(\delta^\lambda_\star+1)\,v+2.69+\tfrac12\log\nu_\varepsilon,
\end{equation}
and let $n'(\varepsilon,q)$ be the least integer $\ge n_1(\eta,q)$ such that every $n\ge n'(\varepsilon,q)$ satisfies~\eqref{II:e:prefixcond} for this $G$ and this $\eta$. It exists, as $\etr\to0$.

\begin{theorem}[Lower bound with a random prefix {\cite[\thmw~12.1]{EXP}}]\label{II:t:six7}
Let $q$ be a power of an odd prime. For every $\varepsilon\in\,]0,1[$ and every integer $n\ge n'(\varepsilon,q)$, even or odd,
\begin{cadre}
\[\PP_D\bigl(\sM_n(D)\le m_n-x'_{\mathrm{inf}}(\varepsilon)\bigr)\le\varepsilon .\]
\end{cadre}
\end{theorem}

\begin{proof}
\emph{Step 1: the field on the grid.} By Proposition~\ref{II:p:E7} at level $\eta=\frac\varepsilon4$, $\PP_D(\cE)\ge1-\frac\varepsilon4$. Let $D\in\cE$. By Proposition~\ref{II:p:PZ} (Lemma~\ref{II:l:transZ7}), \eqref{II:e:gain} holds at some $t\in\cG'\subset\cG$. The blocks $\cD_0,\dots,\cD_G$ consist of the primes of degree at most $2^G$, so $\sum_{i\le G}Y_i(D;t)=\Psi_{2^G}(D;t)$. By Lemma~\ref{II:l:prefix} at level $\eta$, whose hypotheses hold for $n\ge n'(\varepsilon,q)$, $\Psi_{2^G}(D;t)>-x_G(\eta)$ for every $t$, outside an event of probability at most $\frac\varepsilon4$. Outside this event and on $\cE$, as in step~1 of the proof of Theorem~\ref{II:t:A} ($x_\circ+w_\circ+\rho_1\le2.57$, $vL_1=\log M-vG$ and $-\frac34\log L_1\ge-\frac34\log\log M-0.28$),
\[\Phi^{(1)}_M(D;t)\ge\log M-\tfrac34\log\log M-x'_A+0.15,\qquad x'_A=x_G(\eta)+vG+3+C_E .\]
Hence $\PP_D\bigl(\max_{t\in\cG}\Phi^{(1)}_M(D;t)\le\log M-\frac34\log\log M-x'_A\bigr)\le\frac\varepsilon2$.

\emph{Step 2: the maximum of $\log\lvert L\rvert$.} This is the proof of Theorem~\ref{II:t:O1}, with $x'_A$ in place of $x_A(\frac\varepsilon2,q)$. By Lemma~\ref{II:l:M}, $M=2^{J_n-\delta^\lambda_\star}$ is even and $\max\{4,\theta n/2\}\le M\le n$, with $\theta=2^{-\delta^\lambda_\star}$. Apply~\eqref{II:e:reduction} with $\theta'=\theta$, $\nu=\nu_\varepsilon$, $\mathcal Y=\cG$ and $x=x'_A$: as $\log\frac2\theta=(\delta^\lambda_\star+1)v$, the threshold on the left-hand side is $m_n-x'_{\mathrm{inf}}(\varepsilon)$ by~\eqref{II:e:xinf7}, and the right-hand side is at most $\frac\varepsilon2+q^{-\nu_\varepsilon}\le\varepsilon$ by step~1.
\end{proof}

\subsection{Size of the threshold; the lower tail}\label{II:ss:tail7}

\begin{lemma}[Size of the threshold {\cite[\lemw~12.2]{EXP}}]\label{II:l:size7}
Let $c_1$ be the constant of Lemma~\ref{II:l:g7},
\begin{gather*}
b_1=v\,(c_1+12064),\qquad b_2=1.46\,\bigl(6.23+2v(i_0+c_1)\bigr),\\
b_3=1405\,K_A^2+156\,K_A+119\log(c_1+12063)+1215,
\end{gather*}
and $b(q)=b_1+b_2+b_3+v(i_0+c_1)+31.3$. For every $\varepsilon\in\,]0,1[$,
\begin{cadre}
\[x'_{\mathrm{inf}}(\varepsilon)\le242\,\log\frac4\varepsilon+b(q).\]
\end{cadre}
\end{lemma}

\begin{proof}
Let $\eta=\frac\varepsilon4$, $\lambda=\frac1\eta$ and $\tau=\log\frac1\eta=\log\frac4\varepsilon$, so that $\log_2\lambda=\tau/v$. We bound each term of~\eqref{II:e:xinf7} by an affine function of $\tau$.

\emph{Generation and margin.} By Lemma~\ref{II:l:g7}, $g\le c_1+2\log_2\lambda$, so $vG\le v(i_0+c_1)+2\tau$. As $\log_2\lambda\ge0$, also $g\le c_1+223\log_2\lambda$; and $12062+\lceil223\log_2\lambda\rceil\le12063+223\log_2\lambda$. As $\delta^\lambda_\star$ is the larger of these two integers, $\delta^\lambda_\star\le c_1+12063+223\log_2\lambda$, and
\begin{equation}\label{II:e:t-long}
(\delta^\lambda_\star+1)\,v\le223\,\tau+b_1 .
\end{equation}

\emph{Prefix.} By $\sqrt{st}\le\frac12(s+t)$ with $s=1+Gv$ and $t=Gv+\tau+\log185$, $x_G(\eta)\le\frac{5\sqrt{2e}}8\,(1+\log185+2Gv+\tau)$. As $\frac{5\sqrt{2e}}8\le1.4573$, $1+\log185\le6.23$ and $2Gv\le2v(i_0+c_1)+4\tau$,
\begin{equation}\label{II:e:t-pre}
x_G(\eta)\le1.4573\,\bigl(5\tau+6.23+2v(i_0+c_1)\bigr)\le7.29\,\tau+b_2 .
\end{equation}

\emph{Fejér correction.} One has $C_E\le1+e\sqrt r\,C_F^+(\eta)$, $r\le\frac12\tau+2.152$ and $\log2\lambda=\tau+v$. We bound the three terms of $e\sqrt r\,C_F^+(\eta)$.
\begin{itemize}[leftmargin=1.5em]
\item As $(\frac12\tau+2.152)(\tau+0.694)\le\frac12(\tau+3)^2$, $4e\sqrt{r\log2\lambda}\le\frac{4e}{\sqrt2}(\tau+3)\le7.69\,\tau+23.1$.
\item As $\sqrt r\le\sqrt{\tau/2}+\sqrt{2.152}$ and $xy\le x^2+\frac{y^2}4$ with $x=\sqrt\tau$, $y=39eK_A/\sqrt2$, $39eK_A\sqrt r\le\tau+1405K_A^2+156K_A$, as $\frac{(39e)^2}8\le1405$ and $39e\sqrt{2.152}\le156$.
\item As $2\sqrt{ab}\le a+b$, $8e\sqrt{r\log\delta^\lambda_\star}\le r+16e^2\log\delta^\lambda_\star$. As $\delta^\lambda_\star\le c_1+12063+223\log_2\lambda$ and $\frac{223}v\le325$, $\delta^\lambda_\star\le c_1+12063+325\,\tau$, so $\log\delta^\lambda_\star\le\log(c_1+12063)+\log(1+325\tau)$. The maximum of $\tau\mapsto16e^2\log(1+325\tau)-\frac12\tau$ on $]0,\infty[$ is attained at $1+325\tau=32\cdot325\,e^2$ and is at most $1212$. As $16e^2\le119$, $8e\sqrt{r\log\delta^\lambda_\star}\le\tau+119\log(c_1+12063)+1215$.
\end{itemize}
Hence $e\sqrt r\,C_F^+(\eta)\le9.69\,\tau+b_3+23.1$, and
\begin{equation}\label{II:e:t-CE}
C_E\le9.69\,\tau+b_3+24.1.
\end{equation}

\emph{Divisors.} One has $\nu_\varepsilon\le1+\log\frac2\varepsilon/\log q\le1+\tau$, as $\log q\ge1$. The maximum of $\tau\mapsto\frac12\log(1+\tau)-0.01\,\tau$ on $]0,\infty[$ is attained at $\tau=49$ and equals $\frac12\log50-0.49\le1.47$; so $\frac12\log\nu_\varepsilon\le0.01\,\tau+1.47$.

\emph{Sum.} Summing, $x'_{\mathrm{inf}}(\varepsilon)\le242\,\tau+b(q)$, as $7.29+2+9.69+223+0.01=241.99\le242$ and $3+24.1+2.69+1.47\le31.3$.
\end{proof}

Figure~\ref{II:f:slope} decomposes the slope of the threshold.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.55cm,y=1cm,font=\footnotesize]
\fill[figbleu] (0,0) rectangle (6,0.7);
\fill[figorange] (6,0) rectangle (15.69,0.7);
\fill[figvert] (15.69,0) rectangle (22.98,0.7);
\fill[figgris] (22.98,0) rectangle (24.99,0.7);
\draw[black!70] (0,0) rectangle (24.99,0.7);
\draw[white,line width=2.4pt] (2.6,-0.12) -- (3.0,0.82);
\draw[white,line width=2.4pt] (3.2,-0.12) -- (3.6,0.82);
\draw (2.5,-0.12) -- (2.9,0.82) (3.3,-0.12) -- (3.7,0.82);
\node[white] at (1.3,0.35) {$223$};
\node[white] at (10.85,0.35) {$9.69$};
\node[white] at (19.33,0.35) {$7.29$};
\draw[densely dashed,black!70] (25,-0.35) -- (25,1.15);
\node[anchor=south] at (25,1.15) {$242$};
\node[anchor=west] at (25.3,0.35) {$241.99$};
\node[anchor=north,align=flush center,text width=3.0cm] at (3.0,-0.2) {margin $(\delta^\lambda_\star+1)v$\\ \eqref{II:e:t-long}};
\node[anchor=north,align=flush center,text width=3.6cm] at (10.85,-0.2) {Fejér correction $C_E$\\ \eqref{II:e:t-CE}};
\node[anchor=north,align=flush center,text width=3.4cm] at (19.33,-0.2) {prefix $x_G(\eta)$\\ \eqref{II:e:t-pre}};
\node[anchor=north,align=flush center,text width=2.6cm] at (24.0,-0.95) {generation, divisors $2+0.01$};
\draw[black!60] (23.98,0) -- (24.0,-0.95);
\end{tikzpicture}
\caption{The slope of the threshold $x'_{\mathrm{inf}}(\varepsilon)$ in $\tau=\log\frac1\eta=\log\frac4\varepsilon$ (Lemma~\ref{II:l:size7}): margin $223$, Fejér correction $9.69$, prefix $7.29$, generation $2$ and divisors $0.01$; the sum $241.99$ is at most $242$ (dashes). The bar of the margin is shortened (broken lines); the other bars are to scale.}\label{II:f:slope}
\end{figure}

\begin{cadre}
\begin{theorem}[The lower tail {\cite[\thmw~1.4]{EXP}}]\label{II:t:lower}
Let $q$ be a power of an odd prime. There are reals $C(q)$ and $x_0(q)$ and, for every $x\ge x_0(q)$, an integer $n_2(x,q)$ such that, for every integer $n\ge n_2(x,q)$, even or odd,
\[\PP_D\bigl(\sM_n(D)\le m_n-x\bigr)\le C(q)\,e^{-x/242}.\]
One can take $C(q)=4e^{b(q)/242}$ and $x_0(q)=b(q)+242\log8$, with $b(q)$ of Lemma~\ref{II:l:size7}.
\end{theorem}
\end{cadre}

\begin{proof}
\emph{Parameter.} Let $b=b(q)$ and $x\ge x_0(q)$, and let $\varepsilon(x)=4e^{-(x-b)/242}$; as $x-b\ge242\log8$, $\varepsilon(x)\in\,]0,\frac12]$. By Lemma~\ref{II:l:size7}, $x'_{\mathrm{inf}}(\varepsilon(x))\le242\cdot\frac{x-b}{242}+b=x$.

\emph{Conclusion.} Put $n_2(x,q)=n'(\varepsilon(x),q)$. For $n\ge n_2(x,q)$, Theorem~\ref{II:t:six7} gives
\[\PP_D\bigl(\sM_n(D)\le m_n-x\bigr)\le\PP_D\bigl(\sM_n(D)\le m_n-x'_{\mathrm{inf}}(\varepsilon(x))\bigr)\le\varepsilon(x)=4e^{b/242}e^{-x/242}.\qedhere\]
\end{proof}

The constant $x_0(q)$ depends only on $q$, and $n_2(x,q)$ only on $x$ and $q$.

\begin{corollary}[{\cite[\corw~1.5]{EXP}}]\label{II:c:lower}
Assertion~(v) of \cite[\thmw~1.1]{P10} holds with $C(q)\,e^{-x/242}$ in place of $C(q)\,x^{-2}\log x$, with the same thresholds $x_0(q)$, $n_2(x,q)$ as Theorem~\ref{II:t:lower}.
\end{corollary}

\begin{proof}
In \cite[\thmw~1.1]{P10}, assertion~(v) is \cite[\thmw~9.5]{P09}, for the same family, the same maximum $\sM_n$ and the same centring $m_n$. Replace \cite[\thmw~9.5]{P09} by Theorem~\ref{II:t:lower}.
\end{proof}


\section{Proof of Theorem~\ref{II:t:main}; numerical illustration}\label{II:sec:proof}

\subsection{Proof of Theorem~\ref{II:t:main} and of Proposition~\ref{II:p:mech}}\label{II:ss:proofmain}

\begin{proof}[Proof of Theorem~\ref{II:t:main}]
(i) Let $\varepsilon\in\,]0,1[$. By \cite[\corw~1.2]{PI}, there is $y=y(\frac\varepsilon2,q)\ge1$ such that $\PP_D(\sM_n>m_n+y)\le\frac\varepsilon2$ for every $n$ with $\log n\ge100\,y$. Let $x=\max\{\xinf(\frac\varepsilon2,q),0\}$. By Theorem~\ref{II:t:O1}, valid for every $n\ge n_{\mathrm{inf}}(\frac\varepsilon2,q)$, even or odd, $\PP_D(\sM_n<m_n-x)\le\PP_D(\sM_n\le m_n-\xinf(\frac\varepsilon2,q))\le\frac\varepsilon2$. Hence $\PP_D(-x\le\sM_n-m_n\le y)\ge1-\varepsilon$ for every $n\ge\max\{n_{\mathrm{inf}}(\frac\varepsilon2,q),e^{100y}\}$, and $x$, $y$ depend only on $\varepsilon$ and $q$. This is the argument of \cite[\corw~2.8(ii)]{P10}.

(ii) The lower bound is Theorem~\ref{II:t:mac}, and the bracketing for $1\le y\le\ymac(n)$ is Corollary~\ref{II:c:bracket}, whose upper bound is \cite[\thmw~1.1(c)]{PI}.

(iii) Assertion~(a) is Theorem~\ref{II:t:period}; assertions~(b) and~(c) are Corollary~\ref{II:c:period}(ii) and~(iii), whose upper bounds are \cite[\thmw~1.1(a)]{PI}.

(iv) This is Theorem~\ref{II:t:lower}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{II:p:mech}]
Assertions~(i)--(v) are those of Proposition~\ref{II:p:euler}.
\end{proof}

Assertion~(i) of Theorem~\ref{II:t:main} contains the analogue of the conjecture of Fyodorov, Hiary and Keating stated for $n$ odd in \cite[Conjecture~1.2]{P08}.

\subsection{Numerical illustration}\label{II:ss:num}

This subsection reproduces the computations of \cite[\S9]{P10}; they illustrate Theorem~\ref{II:t:main} and are not used in the proofs.

For $n$ odd, $\cL(u,\chi_D)=\prod_{j=1}^{n-1}(1-\alpha_ju)$ \cite[\thmw~2.2]{PI}; it is the numerator of the zeta function of the hyperelliptic curve defined by $D$ \cite[\S\S2.3--2.4]{Rud10}. For $q=3$, $n\in\{21,41,61,81\}$ and polynomials $D$ drawn uniformly in $\cH_n$, the polynomials $\cL(u,\chi_D)$ were computed with PARI/GP \cite{PARI}, from the characteristic polynomial of the Frobenius of this curve, whose coefficients are those of $\cL(u,\chi_D)$ in reverse order. The maximum over the period is computed on a grid of $64n$ points, then refined near the three largest values. For $U$ distributed according to the Haar measure on $\mathrm{USp}(n-1)$, sampled by the quaternionic orthonormalisation of complex Gaussian vectors, the maximum of $\log\lvert\det(I-e^{i\varphi}U)\rvert$ is computed in the same way from the eigenvalues.

Figure~\ref{II:f:traj} shows two paths of $t\mapsto\log\lvert L(\frac12+it,\chi_D)\rvert$ over a period: one attains its maximum in $\Imac$, the other at a symmetry point. Figure~\ref{II:f:numlaws} and Table~\ref{II:tab:num} compare the empirical laws of $\sM_n(D)-m_n$ and of $\max_\varphi\log\lvert\det(I-e^{i\varphi}U)\rvert-m_n$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\pgfplotsset{traj/.style={scale only axis,width=13.9cm,height=3cm,xmin=0,xmax=2,ymin=-6,ymax=5,axis lines=left,axis line style={-},xtick={0,0.25,...,2},ytick={-5,0,5},tick style={black!60},ylabel={$\log\lvert L(\frac12+it,\chi_D)\rvert$},title style={at={(0,1)},anchor=south west,font=\normalsize,yshift=2pt},clip=false}}
\begin{axis}[traj,title={maximum in the macroscopic window},xticklabels={}]
\fill[figorange!12] (axis cs:0.25,-6) rectangle (axis cs:0.75,5);
\fill[figorange!12] (axis cs:1.25,-6) rectangle (axis cs:1.75,5);
\draw[black!50,densely dotted] (axis cs:1,-6) -- (axis cs:1,5);
\draw[black!50,densely dotted] (axis cs:2,-6) -- (axis cs:2,5);
\draw[figorange,dashed,thick] (axis cs:0,3.284) -- (axis cs:2,3.284);
\node[figorange,above] at (axis cs:1.1,3.534) {$m_n$};
\addplot[figbleu,line width=0.55pt] coordinates {
(0,2.73)(0.002,2.71)(0.0038,2.67)(0.0074,2.48)(0.0106,2.17)(0.013,1.76)(0.0161,0.71)(0.0174,-0.96)(0.018,-0.96)(0.0192,0.59)
(0.0211,1.34)(0.0244,1.93)(0.0265,2.12)(0.029,2.25)(0.0311,2.29)(0.0333,2.29)(0.0355,2.24)(0.0377,2.14)(0.0417,1.81)(0.045,1.33)
(0.0472,0.77)(0.0488,0.1)(0.0504,-1.88)(0.0523,-0.04)(0.0554,0.84)(0.0582,1.11)(0.0598,1.17)(0.0616,1.19)(0.0634,1.16)(0.0652,1.08)
(0.0688,0.79)(0.0716,0.41)(0.0738,-0.07)(0.0768,-1.29)(0.078,-2.87)(0.0783,-5.96)(0.079,-2.3)(0.08,-1.44)(0.0818,-0.91)(0.0836,-0.71)
(0.0847,-0.68)(0.0858,-0.71)(0.088,-0.91)(0.0898,-1.27)(0.0921,-2.31)(0.0932,-3.95)(0.0951,-2.26)(0.0962,-1.84)(0.0976,-1.64)(0.0984,-1.63)
(0.0992,-1.69)(0.1004,-1.98)(0.1019,-3.49)(0.1024,-3.49)(0.1038,-1.57)(0.1071,-0.18)(0.1097,0.4)(0.1128,0.89)(0.1166,1.27)(0.1206,1.53)
(0.124,1.65)(0.1275,1.68)(0.131,1.63)(0.1344,1.5)(0.1376,1.29)(0.1405,1)(0.1455,0.24)(0.1488,-0.64)(0.1508,-1.69)(0.1523,-5)
(0.1537,-2.2)(0.1555,-1.68)(0.1567,-1.64)(0.1579,-1.74)(0.1602,-2.78)(0.1612,-5.12)(0.1618,-3.14)(0.163,-1.98)(0.1653,-1.12)(0.1688,-0.62)
(0.1708,-0.54)(0.1727,-0.59)(0.1744,-0.76)(0.1758,-1.04)(0.1774,-1.77)(0.1788,-3.36)(0.1796,-1.79)(0.1813,-0.75)(0.1844,0.08)(0.1888,0.66)
(0.1928,0.89)(0.1949,0.93)(0.1969,0.91)(0.1989,0.85)(0.2008,0.74)(0.204,0.38)(0.2063,-0.1)(0.208,-0.74)(0.2096,-2.59)(0.2102,-2.58)
(0.2113,-1.07)(0.213,-0.38)(0.216,0.11)(0.2178,0.2)(0.2197,0.16)(0.2225,-0.19)(0.2244,-0.87)(0.2259,-3.7)(0.2274,-0.61)(0.2296,0.3)
(0.233,0.98)(0.2362,1.32)(0.2397,1.49)(0.2414,1.5)(0.243,1.46)(0.2458,1.24)(0.2478,0.9)(0.2491,0.43)(0.2507,-1.33)(0.2513,-1.33)
(0.2528,0.61)(0.2545,1.3)(0.2569,1.89)(0.2603,2.41)(0.2645,2.81)(0.2693,3.06)(0.2719,3.14)(0.2745,3.17)(0.2774,3.16)(0.2802,3.11)
(0.2855,2.84)(0.2898,2.41)(0.2932,1.81)(0.2952,1.13)(0.2964,0.31)(0.2974,-2.47)(0.298,-0.39)(0.2991,0.7)(0.3014,1.51)(0.3052,1.98)
(0.3071,2.09)(0.3092,2.13)(0.3114,2.12)(0.3136,2.05)(0.3178,1.75)(0.3212,1.26)(0.3234,0.69)(0.325,-0.01)(0.3264,-2.07)(0.3282,-0.21)
(0.3309,0.68)(0.3332,0.97)(0.3362,1.09)(0.3378,1.08)(0.3394,1.03)(0.3424,0.79)(0.3464,0.07)(0.3488,-0.99)(0.3498,-2.39)(0.3501,-5.22)
(0.351,-1.5)(0.3524,-0.58)(0.3548,-0.03)(0.3571,0.16)(0.3583,0.19)(0.3596,0.16)(0.3619,-0.02)(0.3639,-0.36)(0.3662,-1.28)(0.3677,-3.12)
(0.3691,-1.11)(0.3706,-0.48)(0.3728,-0.03)(0.3747,0.16)(0.3767,0.21)(0.3786,0.13)(0.3802,-0.09)(0.3821,-0.74)(0.3833,-2.19)(0.3839,-2.22)
(0.3856,-0.27)(0.3873,0.45)(0.3896,1.05)(0.393,1.59)(0.397,1.99)(0.4017,2.26)(0.4042,2.34)(0.4068,2.38)(0.4095,2.38)(0.4121,2.34)
(0.4172,2.12)(0.4218,1.74)(0.4256,1.23)(0.4282,0.65)(0.43,-0.05)(0.4318,-2.04)(0.4324,-2.02)(0.4341,-0.34)(0.4354,0.12)(0.4373,0.43)
(0.4401,0.63)(0.4417,0.66)(0.4434,0.65)(0.4468,0.47)(0.4502,0.12)(0.4544,-0.68)(0.4574,-1.77)(0.4594,-3.11)(0.4606,-4.94)(0.4626,-4.94)
(0.4647,-2.36)(0.4666,-1.42)(0.4692,-0.66)(0.4722,-0.09)(0.4758,0.33)(0.48,0.58)(0.4821,0.63)(0.4842,0.64)(0.4879,0.53)(0.4912,0.3)
(0.494,-0.06)(0.4962,-0.53)(0.4988,-1.73)(0.4998,-3.64)(0.5013,-1.7)(0.5038,-0.75)(0.5061,-0.42)(0.5089,-0.27)(0.5104,-0.27)(0.5119,-0.32)
(0.5147,-0.56)(0.5172,-1.06)(0.5188,-1.76)(0.5202,-4.14)(0.5224,-1.45)(0.5248,-0.72)(0.5283,-0.24)(0.5318,-0.07)(0.5337,-0.06)(0.5356,-0.1)
(0.539,-0.32)(0.542,-0.73)(0.5454,-1.86)(0.5468,-3.77)(0.5486,-1.97)(0.5512,-1.07)(0.5534,-0.74)(0.5561,-0.56)(0.5576,-0.53)(0.5592,-0.53)
(0.5623,-0.66)(0.567,-1.19)(0.5704,-2.04)(0.5724,-3.1)(0.5734,-4.63)(0.5741,-4.63)(0.5748,-3.56)(0.5761,-2.95)(0.578,-2.73)(0.5798,-2.96)
(0.5816,-3.94)(0.5822,-5.96)(0.5838,-3.04)(0.5856,-2.14)(0.5884,-1.48)(0.5911,-1.14)(0.5941,-0.99)(0.5955,-1)(0.5968,-1.05)(0.5992,-1.32)
(0.6017,-2.24)(0.6032,-4.17)(0.6042,-2.15)(0.607,-0.84)(0.6095,-0.31)(0.6126,0.1)(0.6162,0.38)(0.62,0.5)(0.6218,0.51)(0.6236,0.47)
(0.6268,0.31)(0.6295,0.01)(0.6316,-0.41)(0.634,-1.5)(0.6353,-3.52)(0.6359,-1.95)(0.6372,-0.94)(0.6396,-0.19)(0.6432,0.3)(0.6465,0.49)
(0.6482,0.52)(0.6499,0.5)(0.6532,0.34)(0.6559,0.03)(0.6591,-0.85)(0.6608,-2.62)(0.6614,-2.62)(0.663,-0.85)(0.6647,-0.24)(0.667,0.22)
(0.6702,0.57)(0.6742,0.75)(0.6762,0.78)(0.6784,0.75)(0.6826,0.56)(0.6858,0.27)(0.6887,-0.14)(0.6932,-1.25)(0.6961,-2.76)(0.6976,-4.85)
(0.6994,-4.84)(0.7014,-2.4)(0.7054,-0.71)(0.7082,-0.12)(0.7113,0.33)(0.7149,0.65)(0.7186,0.8)(0.7204,0.8)(0.7222,0.77)(0.7252,0.58)
(0.7276,0.24)(0.7294,-0.25)(0.7311,-1.59)(0.7317,-4.29)(0.7324,-1.39)(0.7346,0.13)(0.7369,0.74)(0.74,1.22)(0.744,1.58)(0.7486,1.78)
(0.7517,1.82)(0.7548,1.8)(0.7578,1.71)(0.7607,1.56)(0.7658,1.1)(0.7697,0.44)(0.7721,-0.29)(0.7736,-1.17)(0.7748,-4.14)(0.7764,-1.04)
(0.7785,-0.33)(0.78,-0.11)(0.7818,0)(0.783,0.02)(0.7841,0.01)(0.7864,-0.11)(0.7901,-0.71)(0.7922,-1.63)(0.7933,-3.02)(0.794,-3.02)
(0.7955,-1.34)(0.7982,-0.55)(0.8004,-0.25)(0.803,-0.11)(0.8044,-0.1)(0.8058,-0.12)(0.8084,-0.3)(0.811,-0.72)(0.8129,-1.34)(0.8146,-3.4)
(0.8164,-1.48)(0.8194,-0.48)(0.822,-0.11)(0.825,0.1)(0.8268,0.14)(0.8284,0.14)(0.8317,-0.01)(0.8356,-0.52)(0.838,-1.35)(0.8392,-2.45)
(0.8399,-4.44)(0.8404,-2.53)(0.8416,-1.35)(0.8441,-0.54)(0.8479,-0.04)(0.8497,0.07)(0.8516,0.11)(0.8534,0.1)(0.8553,0.04)(0.8586,-0.25)
(0.8613,-0.71)(0.8641,-1.95)(0.8653,-4.29)(0.8666,-1.76)(0.8683,-1.03)(0.8708,-0.53)(0.8736,-0.31)(0.8752,-0.27)(0.8767,-0.28)(0.8796,-0.46)
(0.8819,-0.83)(0.8844,-1.85)(0.8858,-3.86)(0.8868,-1.91)(0.8894,-0.74)(0.8916,-0.29)(0.8943,0.03)(0.8976,0.2)(0.8992,0.23)(0.901,0.22)
(0.9042,0.09)(0.907,-0.17)(0.9094,-0.56)(0.9112,-1.07)(0.9131,-2.31)(0.914,-4.63)(0.9155,-1.75)(0.9175,-1.01)(0.9204,-0.6)(0.9224,-0.53)
(0.9244,-0.58)(0.9261,-0.76)(0.9276,-1.04)(0.9293,-1.77)(0.9309,-3.3)(0.9326,-1.31)(0.9342,-0.63)(0.9367,-0.09)(0.9402,0.35)(0.9443,0.59)
(0.9465,0.63)(0.9486,0.6)(0.9507,0.52)(0.9526,0.39)(0.9564,-0.15)(0.9589,-1)(0.96,-2.15)(0.9606,-4.14)(0.962,-1.27)(0.9637,-0.47)
(0.9664,0.08)(0.9695,0.36)(0.9712,0.42)(0.9729,0.42)(0.9746,0.37)(0.976,0.27)(0.9786,-0.08)(0.9814,-1.11)(0.9829,-3.18)(0.984,-1.11)
(0.987,0.16)(0.9896,0.65)(0.993,1)(0.997,1.2)(0.999,1.24)(1.0012,1.24)(1.0049,1.13)(1.0084,0.88)(1.0112,0.51)(1.0135,0.03)
(1.0161,-1.19)(1.0171,-3.18)(1.0186,-1.11)(1.0214,-0.07)(1.0241,0.28)(1.0256,0.38)(1.0273,0.42)(1.029,0.41)(1.0307,0.35)(1.0338,0.06)
(1.0364,-0.5)(1.0381,-1.31)(1.0394,-4.14)(1.04,-2.15)(1.0412,-1)(1.0436,-0.15)(1.0474,0.39)(1.0494,0.53)(1.0514,0.6)(1.0536,0.62)
(1.0558,0.59)(1.0598,0.35)(1.0634,-0.09)(1.0658,-0.63)(1.0674,-1.31)(1.0691,-3.3)(1.0707,-1.77)(1.0725,-1.04)(1.0739,-0.76)(1.0756,-0.58)
(1.0776,-0.53)(1.0796,-0.6)(1.0826,-1.02)(1.0846,-1.75)(1.0862,-4.66)(1.0869,-2.37)(1.089,-1.03)(1.0909,-0.51)(1.0934,-0.12)(1.0966,0.14)
(1.0983,0.21)(1.1,0.23)(1.1017,0.22)(1.1034,0.17)(1.1064,-0.03)(1.1089,-0.36)(1.1109,-0.81)(1.1132,-1.95)(1.1142,-3.86)(1.1156,-1.85)
(1.1182,-0.82)(1.1205,-0.46)(1.1234,-0.28)(1.125,-0.27)(1.1264,-0.31)(1.1292,-0.55)(1.1317,-1.03)(1.1334,-1.76)(1.1347,-4.29)(1.1359,-1.95)
(1.1387,-0.71)(1.1414,-0.24)(1.1448,0.04)(1.1467,0.11)(1.1486,0.11)(1.1504,0.06)(1.1522,-0.05)(1.156,-0.56)(1.1584,-1.38)(1.1596,-2.53)
(1.1601,-4.44)(1.1608,-2.45)(1.162,-1.35)(1.1644,-0.52)(1.1683,-0.01)(1.1716,0.14)(1.1733,0.14)(1.175,0.1)(1.178,-0.11)(1.1806,-0.48)
(1.1836,-1.48)(1.1854,-3.4)(1.1872,-1.34)(1.189,-0.72)(1.1917,-0.3)(1.1942,-0.12)(1.1956,-0.1)(1.197,-0.11)(1.1996,-0.25)(1.2018,-0.55)
(1.2045,-1.34)(1.206,-3.02)(1.2067,-3.02)(1.2078,-1.63)(1.2099,-0.71)(1.2137,-0.11)(1.2159,0.01)(1.217,0.02)(1.2182,0)(1.22,-0.11)
(1.2215,-0.33)(1.2237,-1.04)(1.2252,-4.14)(1.2262,-1.32)(1.2276,-0.44)(1.2296,0.27)(1.2329,0.92)(1.2372,1.41)(1.2424,1.72)(1.2452,1.8)
(1.248,1.82)(1.2506,1.79)(1.2532,1.72)(1.2581,1.42)(1.262,0.94)(1.2648,0.32)(1.2676,-1.25)(1.2683,-4.29)(1.2688,-1.78)(1.27,-0.56)
(1.2728,0.3)(1.2748,0.58)(1.2773,0.75)(1.2794,0.8)(1.2816,0.79)(1.284,0.71)(1.2862,0.57)(1.2904,0.12)(1.2939,-0.53)(1.2964,-1.3)
(1.2984,-2.24)(1.3007,-4.85)(1.3024,-4.85)(1.3041,-2.64)(1.3074,-1.07)(1.3118,-0.06)(1.3145,0.3)(1.3176,0.57)(1.3217,0.75)(1.3238,0.78)
(1.3259,0.75)(1.3298,0.57)(1.333,0.22)(1.3353,-0.24)(1.3369,-0.82)(1.3386,-2.59)(1.3392,-2.58)(1.341,-0.83)(1.3442,0.03)(1.3469,0.35)
(1.3501,0.5)(1.3518,0.52)(1.3536,0.49)(1.3568,0.3)(1.3604,-0.19)(1.3628,-0.94)(1.3641,-1.95)(1.3647,-3.52)(1.366,-1.5)(1.3684,-0.42)
(1.3705,0)(1.3732,0.3)(1.3764,0.47)(1.3781,0.51)(1.3799,0.51)(1.3838,0.38)(1.3874,0.1)(1.3905,-0.31)(1.393,-0.84)(1.3958,-2.15)
(1.3969,-4.17)(1.3983,-2.24)(1.4009,-1.32)(1.4032,-1.05)(1.4045,-1)(1.406,-0.99)(1.4089,-1.14)(1.4116,-1.48)(1.4144,-2.14)(1.4162,-3.04)
(1.4178,-5.96)(1.4184,-3.94)(1.4202,-2.96)(1.422,-2.73)(1.424,-2.97)(1.4253,-3.6)(1.426,-4.68)(1.4266,-4.69)(1.4276,-3.14)(1.4296,-2.06)
(1.433,-1.2)(1.4377,-0.66)(1.4408,-0.53)(1.4424,-0.53)(1.4439,-0.56)(1.4466,-0.74)(1.4488,-1.07)(1.4515,-1.97)(1.4532,-3.77)(1.4546,-1.86)
(1.458,-0.73)(1.461,-0.32)(1.4644,-0.1)(1.4664,-0.06)(1.4682,-0.07)(1.4717,-0.24)(1.4753,-0.72)(1.4776,-1.45)(1.4798,-4.14)(1.4812,-1.76)
(1.4828,-1.06)(1.4854,-0.56)(1.4881,-0.32)(1.4896,-0.27)(1.4911,-0.27)(1.4939,-0.42)(1.4962,-0.75)(1.4987,-1.7)(1.5002,-3.64)(1.5012,-1.73)
(1.5038,-0.53)(1.506,-0.06)(1.5088,0.3)(1.5121,0.53)(1.5158,0.64)(1.5179,0.63)(1.5201,0.58)(1.5242,0.33)(1.5278,-0.09)(1.5308,-0.66)
(1.5334,-1.42)(1.5353,-2.36)(1.5374,-4.94)(1.5394,-4.94)(1.5406,-3.17)(1.5425,-1.8)(1.5455,-0.72)(1.5496,0.08)(1.5529,0.45)(1.5564,0.64)
(1.5581,0.66)(1.5598,0.64)(1.5626,0.44)(1.5645,0.13)(1.5659,-0.32)(1.5676,-2.02)(1.5682,-2.04)(1.5698,-0.13)(1.5716,0.56)(1.574,1.13)
(1.5774,1.65)(1.5816,2.04)(1.5864,2.29)(1.5889,2.36)(1.5914,2.39)(1.5942,2.37)(1.5968,2.32)(1.6018,2.08)(1.6062,1.68)(1.6098,1.15)
(1.6125,0.54)(1.6143,-0.19)(1.6161,-2.19)(1.6167,-2.19)(1.6179,-0.74)(1.6198,-0.09)(1.6214,0.13)(1.6232,0.21)(1.6252,0.16)(1.6272,-0.02)
(1.6293,-0.45)(1.6309,-1.08)(1.6323,-3.12)(1.6338,-1.28)(1.6361,-0.36)(1.638,-0.02)(1.6404,0.16)(1.6416,0.19)(1.6428,0.16)(1.6451,-0.02)
(1.6476,-0.57)(1.649,-1.45)(1.6499,-5.22)(1.6502,-2.39)(1.6512,-0.99)(1.6536,0.07)(1.6576,0.79)(1.6606,1.03)(1.6622,1.08)(1.6638,1.09)
(1.6654,1.05)(1.6668,0.97)(1.6692,0.68)(1.6718,-0.21)(1.6736,-2.07)(1.675,-0.01)(1.6766,0.69)(1.6788,1.26)(1.6822,1.75)(1.6864,2.05)
(1.6886,2.12)(1.6908,2.13)(1.6929,2.09)(1.6948,1.98)(1.6986,1.51)(1.7009,0.7)(1.702,-0.39)(1.7026,-2.47)(1.7035,0.25)(1.7047,1.09)
(1.7066,1.76)(1.7098,2.35)(1.714,2.8)(1.719,3.08)(1.7218,3.15)(1.7246,3.18)(1.7272,3.16)(1.7299,3.09)(1.735,2.84)(1.7394,2.45)
(1.7429,1.93)(1.7454,1.33)(1.7471,0.64)(1.7488,-1.33)(1.7493,-1.33)(1.7509,0.43)(1.7541,1.23)(1.7569,1.46)(1.7585,1.5)(1.7602,1.49)
(1.7637,1.33)(1.7669,1)(1.7704,0.31)(1.7726,-0.61)(1.7742,-3.7)(1.7756,-0.87)(1.7775,-0.19)(1.7803,0.16)(1.7822,0.2)(1.784,0.11)
(1.787,-0.38)(1.7887,-1.07)(1.7898,-2.58)(1.7904,-2.59)(1.792,-0.74)(1.7937,-0.1)(1.796,0.38)(1.7992,0.74)(1.8011,0.85)(1.8031,0.91)
(1.8052,0.93)(1.8072,0.89)(1.8112,0.66)(1.8156,0.08)(1.8187,-0.75)(1.8204,-1.79)(1.8212,-3.36)(1.8226,-1.77)(1.8242,-1.04)(1.8256,-0.76)
(1.8273,-0.59)(1.8292,-0.54)(1.8312,-0.62)(1.8347,-1.12)(1.837,-1.98)(1.8382,-3.14)(1.8388,-5.12)(1.8398,-2.78)(1.8422,-1.74)(1.8434,-1.64)
(1.8445,-1.68)(1.8463,-2.2)(1.8477,-5)(1.8492,-1.69)(1.8512,-0.64)(1.8545,0.24)(1.8595,1)(1.8624,1.29)(1.8656,1.5)(1.869,1.63)
(1.8725,1.68)(1.876,1.65)(1.8794,1.53)(1.8834,1.27)(1.8872,0.89)(1.8903,0.4)(1.8929,-0.18)(1.8962,-1.57)(1.8976,-3.49)(1.8982,-3.49)
(1.8996,-1.98)(1.9008,-1.69)(1.9016,-1.63)(1.9024,-1.64)(1.9038,-1.84)(1.905,-2.26)(1.9068,-3.95)(1.9079,-2.31)(1.9102,-1.27)(1.912,-0.91)
(1.9142,-0.71)(1.9153,-0.68)(1.9164,-0.71)(1.9182,-0.91)(1.92,-1.44)(1.921,-2.3)(1.9217,-5.96)(1.922,-2.87)(1.9232,-1.29)(1.9262,-0.07)
(1.9284,0.41)(1.9312,0.79)(1.9348,1.08)(1.9366,1.16)(1.9384,1.19)(1.9402,1.17)(1.9418,1.11)(1.9446,0.84)(1.9477,-0.04)(1.9496,-1.88)
(1.9512,0.1)(1.9528,0.77)(1.955,1.33)(1.9583,1.81)(1.9623,2.14)(1.9645,2.24)(1.9668,2.29)(1.969,2.29)(1.9711,2.25)(1.9736,2.12)
(1.9757,1.92)(1.979,1.32)(1.9808,0.59)(1.982,-0.96)(1.9826,-0.99)(1.9838,0.67)(1.9869,1.75)(1.9894,2.17)(1.9925,2.47)(1.9961,2.67)
(1.998,2.71)(2,2.73)
};
\fill[figorange] (axis cs:1.7246,3.176) circle (2pt);
\end{axis}
\begin{axis}[traj,title={maximum at a symmetry point},at={(0,-4.6cm)},xlabel={$t\log q/\pi$}]
\fill[figorange!12] (axis cs:0.25,-6) rectangle (axis cs:0.75,5);
\fill[figorange!12] (axis cs:1.25,-6) rectangle (axis cs:1.75,5);
\draw[black!50,densely dotted] (axis cs:1,-6) -- (axis cs:1,5);
\draw[black!50,densely dotted] (axis cs:2,-6) -- (axis cs:2,5);
\draw[figorange,dashed,thick] (axis cs:0,3.284) -- (axis cs:2,3.284);
\node[figorange,above] at (axis cs:1.1,3.534) {$m_n$};
\addplot[figbleu,line width=0.55pt] coordinates {
(0,4.02)(0.0027,4)(0.0054,3.94)(0.0104,3.7)(0.0146,3.31)(0.018,2.8)(0.0203,2.21)(0.0218,1.5)(0.0233,-0.59)(0.0246,1.02)
(0.0261,1.81)(0.0289,2.4)(0.0308,2.58)(0.0329,2.69)(0.0345,2.72)(0.0362,2.7)(0.0394,2.55)(0.0422,2.25)(0.0445,1.83)(0.0472,0.72)
(0.0482,-1.08)(0.0496,0.57)(0.0511,1.4)(0.0539,2.07)(0.058,2.47)(0.0601,2.55)(0.0622,2.59)(0.0644,2.57)(0.0666,2.5)(0.0706,2.22)
(0.074,1.77)(0.0762,1.25)(0.0779,0.59)(0.0796,-1.33)(0.0801,-1.3)(0.0814,0.31)(0.0838,1.1)(0.0858,1.39)(0.0882,1.56)(0.0895,1.58)
(0.0908,1.58)(0.0935,1.45)(0.0974,0.91)(0.0997,0.01)(0.1008,-1.34)(0.1012,-3.67)(0.1016,-1.21)(0.1028,0.17)(0.1056,1.14)(0.1078,1.49)
(0.1104,1.76)(0.1128,1.91)(0.1156,1.99)(0.1184,2)(0.1213,1.94)(0.1242,1.81)(0.1269,1.62)(0.1315,1.05)(0.1345,0.4)(0.1365,-0.41)
(0.1382,-2.84)(0.1396,-0.98)(0.1417,-0.08)(0.1436,0.24)(0.1461,0.42)(0.1474,0.46)(0.1489,0.46)(0.152,0.35)(0.1552,0.06)(0.1581,-0.37)
(0.1621,-1.57)(0.1638,-3.09)(0.1644,-5.96)(0.165,-3.04)(0.1672,-1.79)(0.1686,-1.57)(0.1702,-1.52)(0.1718,-1.62)(0.1733,-1.87)(0.175,-2.58)
(0.1765,-4.1)(0.1776,-2.51)(0.1797,-1.48)(0.1835,-0.75)(0.186,-0.52)(0.1887,-0.4)(0.1907,-0.38)(0.1927,-0.41)(0.1965,-0.64)(0.1997,-1.06)
(0.202,-1.64)(0.2043,-3.1)(0.205,-5.96)(0.2063,-2.59)(0.2082,-1.75)(0.2113,-1.23)(0.2146,-1.04)(0.2164,-1.03)(0.2184,-1.08)(0.222,-1.34)
(0.2254,-1.8)(0.2284,-2.48)(0.2308,-3.31)(0.2336,-5.59)(0.2362,-5.59)(0.2386,-3.59)(0.2426,-2.19)(0.2454,-1.66)(0.2488,-1.28)(0.2524,-1.04)
(0.2544,-0.98)(0.2564,-0.96)(0.2583,-0.98)(0.2601,-1.03)(0.2637,-1.25)(0.267,-1.6)(0.2698,-2.08)(0.2741,-3.41)(0.2764,-5.25)(0.2787,-5.25)
(0.2798,-5.96)(0.2806,-5.96)(0.2822,-4.12)(0.2852,-2.76)(0.2899,-1.78)(0.2928,-1.46)(0.2961,-1.26)(0.2981,-1.2)(0.3001,-1.19)(0.3021,-1.23)
(0.304,-1.31)(0.3076,-1.59)(0.3106,-2.04)(0.3143,-3.25)(0.316,-5.12)(0.3166,-5.12)(0.3174,-3.95)(0.319,-3.26)(0.3213,-2.94)(0.322,-2.93)
(0.3226,-2.94)(0.3239,-3.06)(0.3264,-3.83)(0.328,-5.59)(0.3288,-4.07)(0.3304,-3.03)(0.3333,-2.25)(0.3352,-1.99)(0.3373,-1.82)(0.3395,-1.76)
(0.3416,-1.81)(0.3434,-1.98)(0.3449,-2.25)(0.3467,-2.96)(0.3478,-4.53)(0.3484,-4.54)(0.3492,-3.13)(0.3508,-2.17)(0.3536,-1.4)(0.3574,-0.86)
(0.3611,-0.62)(0.363,-0.57)(0.3648,-0.56)(0.3667,-0.61)(0.3684,-0.7)(0.3714,-1.01)(0.3748,-1.95)(0.377,-3.83)(0.3781,-2.25)(0.3806,-1.24)
(0.3826,-0.87)(0.385,-0.62)(0.3878,-0.49)(0.3892,-0.48)(0.3906,-0.51)(0.3926,-0.64)(0.3944,-0.84)(0.397,-1.48)(0.3984,-2.36)(0.3995,-4.04)
(0.4,-2.52)(0.4014,-1.49)(0.4037,-0.7)(0.4072,-0.14)(0.411,0.14)(0.413,0.21)(0.415,0.22)(0.417,0.17)(0.4188,0.08)(0.422,-0.27)
(0.424,-0.72)(0.4254,-1.31)(0.4272,-3.36)(0.4282,-1.54)(0.4308,-0.4)(0.4331,0.04)(0.4358,0.36)(0.4391,0.57)(0.4408,0.62)(0.4426,0.64)
(0.4444,0.63)(0.4462,0.57)(0.4496,0.37)(0.4524,0.03)(0.4545,-0.41)(0.457,-1.56)(0.458,-3.49)(0.4591,-1.78)(0.4605,-0.9)(0.4632,-0.21)
(0.467,0.2)(0.469,0.29)(0.471,0.32)(0.473,0.3)(0.475,0.23)(0.4788,-0.06)(0.4818,-0.52)(0.4855,-1.74)(0.4868,-3.7)(0.4886,-1.94)
(0.491,-1.08)(0.4932,-0.79)(0.4958,-0.65)(0.4972,-0.64)(0.4986,-0.67)(0.5016,-0.84)(0.5057,-1.41)(0.509,-2.29)(0.5116,-3.74)(0.5131,-5.74)
(0.5148,-5.74)(0.5163,-3.68)(0.5189,-2.21)(0.523,-1.1)(0.5256,-0.69)(0.5284,-0.4)(0.5314,-0.25)(0.533,-0.23)(0.5344,-0.24)(0.537,-0.38)
(0.5392,-0.66)(0.5418,-1.46)(0.5437,-3.15)(0.5453,-1.21)(0.547,-0.55)(0.5494,-0.01)(0.5528,0.43)(0.5569,0.69)(0.5591,0.73)(0.5612,0.72)
(0.5632,0.65)(0.5651,0.53)(0.569,0)(0.5714,-0.85)(0.5726,-2.04)(0.5732,-4.1)(0.5744,-1.14)(0.5761,-0.31)(0.5788,0.26)(0.5818,0.57)
(0.5836,0.64)(0.5854,0.66)(0.587,0.61)(0.5886,0.51)(0.5912,0.14)(0.5938,-0.93)(0.5951,-3.15)(0.5961,-0.9)(0.5988,0.42)(0.6014,0.94)
(0.6047,1.34)(0.6086,1.59)(0.6107,1.66)(0.6128,1.68)(0.615,1.66)(0.6172,1.59)(0.621,1.32)(0.6241,0.89)(0.6264,0.31)(0.6286,-1.18)
(0.6292,-4.14)(0.63,-0.94)(0.6312,-0.11)(0.6332,0.52)(0.6367,1.01)(0.6389,1.13)(0.6412,1.17)(0.6437,1.13)(0.646,1)(0.6502,0.51)
(0.6533,-0.31)(0.655,-1.41)(0.656,-5.9)(0.6567,-1.87)(0.6579,-0.9)(0.6599,-0.33)(0.6614,-0.17)(0.6622,-0.15)(0.6631,-0.16)(0.6647,-0.28)
(0.666,-0.54)(0.6676,-1.23)(0.669,-2.81)(0.6701,-1.03)(0.6728,0.16)(0.675,0.61)(0.6776,0.93)(0.6804,1.06)(0.6818,1.06)(0.6831,1.01)
(0.6856,0.69)(0.6873,0.12)(0.6891,-2.19)(0.6905,0.32)(0.6923,1.19)(0.695,1.9)(0.6991,2.56)(0.7042,3.07)(0.7102,3.38)(0.7133,3.47)
(0.7164,3.49)(0.719,3.47)(0.7214,3.42)(0.7261,3.2)(0.73,2.85)(0.7332,2.38)(0.737,1.2)(0.7386,-0.71)(0.7406,1)(0.7433,1.82)
(0.7456,2.11)(0.7484,2.24)(0.7499,2.25)(0.7514,2.21)(0.7543,2.01)(0.757,1.57)(0.759,0.92)(0.7607,-1.17)(0.7628,0.96)(0.7645,1.57)
(0.7668,2.05)(0.7705,2.44)(0.7726,2.56)(0.7748,2.63)(0.7772,2.64)(0.7795,2.59)(0.7838,2.34)(0.7883,1.67)(0.791,0.66)(0.7922,-0.73)
(0.7925,-3.36)(0.793,-0.56)(0.7946,0.89)(0.7961,1.43)(0.7982,1.83)(0.801,2.13)(0.8043,2.29)(0.8067,2.33)(0.8091,2.31)(0.8116,2.22)
(0.814,2.09)(0.8184,1.67)(0.822,1.08)(0.8244,0.42)(0.826,-0.35)(0.8274,-2.65)(0.8287,-0.9)(0.8306,-0.06)(0.8324,0.2)(0.8345,0.3)
(0.8356,0.29)(0.8368,0.23)(0.839,-0.02)(0.8412,-0.59)(0.8428,-1.4)(0.8438,-4.14)(0.845,-1.56)(0.8462,-0.83)(0.848,-0.32)(0.8502,-0.03)
(0.8514,0.03)(0.8526,0.04)(0.855,-0.1)(0.8569,-0.45)(0.8589,-1.5)(0.8599,-3.55)(0.8606,-1.48)(0.8626,-0.23)(0.8664,0.71)(0.8691,1.05)
(0.8722,1.29)(0.8746,1.39)(0.8772,1.43)(0.8797,1.41)(0.8822,1.33)(0.8869,0.99)(0.8907,0.45)(0.8933,-0.2)(0.895,-1)(0.8966,-3.36)
(0.898,-1.42)(0.9008,-0.57)(0.9024,-0.43)(0.9034,-0.42)(0.9042,-0.44)(0.906,-0.6)(0.9074,-0.89)(0.9091,-1.65)(0.9106,-3.24)(0.9116,-1.57)
(0.914,-0.51)(0.9159,-0.11)(0.9182,0.17)(0.9208,0.3)(0.9222,0.31)(0.9234,0.28)(0.9256,0.13)(0.9274,-0.14)(0.9298,-1.02)(0.9308,-2.38)
(0.9312,-4.88)(0.9318,-1.87)(0.9336,-0.33)(0.9356,0.28)(0.9383,0.77)(0.9417,1.12)(0.9456,1.3)(0.9478,1.33)(0.95,1.3)(0.9542,1.08)
(0.9578,0.67)(0.9604,0.09)(0.9632,-1.41)(0.964,-4.1)(0.9649,-1.56)(0.9674,-0.35)(0.969,-0.12)(0.9708,-0.04)(0.9724,-0.15)(0.9739,-0.43)
(0.9755,-1.24)(0.9766,-2.93)(0.9776,-0.93)(0.9802,0.41)(0.985,1.44)(0.9883,1.82)(0.9921,2.1)(0.9952,2.24)(0.9984,2.31)(1.0017,2.31)
(1.0049,2.24)(1.008,2.1)(1.0109,1.89)(1.0159,1.3)(1.0193,0.58)(1.0216,-0.31)(1.0234,-2.93)(1.0244,-1.29)(1.0259,-0.5)(1.027,-0.22)
(1.0286,-0.07)(1.0294,-0.04)(1.0302,-0.06)(1.0318,-0.2)(1.0337,-0.66)(1.035,-1.41)(1.0359,-4.1)(1.0369,-1.3)(1.0381,-0.46)(1.0401,0.23)
(1.0432,0.8)(1.0472,1.18)(1.0495,1.28)(1.0518,1.33)(1.0543,1.3)(1.0566,1.22)(1.06,0.97)(1.0628,0.59)(1.0667,-0.49)(1.0683,-1.96)
(1.0688,-4.88)(1.0692,-2.38)(1.0702,-1.02)(1.0726,-0.14)(1.0744,0.13)(1.0766,0.28)(1.0778,0.31)(1.0792,0.3)(1.0818,0.17)(1.0841,-0.11)
(1.086,-0.51)(1.0884,-1.57)(1.0894,-3.24)(1.0909,-1.65)(1.0926,-0.89)(1.094,-0.6)(1.0958,-0.44)(1.0967,-0.42)(1.0976,-0.43)(1.0992,-0.57)
(1.102,-1.42)(1.1034,-3.36)(1.105,-1)(1.1067,-0.2)(1.1093,0.45)(1.1131,0.99)(1.1178,1.33)(1.1203,1.41)(1.1229,1.43)(1.1254,1.39)
(1.1278,1.29)(1.1309,1.05)(1.1336,0.71)(1.1374,-0.23)(1.1394,-1.48)(1.1401,-3.55)(1.1411,-1.5)(1.1431,-0.45)(1.145,-0.1)(1.1474,0.04)
(1.1486,0.03)(1.1498,-0.03)(1.152,-0.32)(1.1538,-0.83)(1.1551,-1.56)(1.1562,-4.14)(1.1573,-1.4)(1.1588,-0.59)(1.1611,-0.02)(1.1632,0.23)
(1.1644,0.29)(1.1655,0.3)(1.1676,0.2)(1.1694,-0.06)(1.1713,-0.9)(1.1726,-2.65)(1.174,-0.35)(1.1756,0.42)(1.178,1.08)(1.1816,1.67)
(1.186,2.09)(1.1884,2.22)(1.1909,2.31)(1.1934,2.33)(1.1957,2.29)(1.199,2.13)(1.2018,1.83)(1.2039,1.43)(1.2055,0.89)(1.207,-0.56)
(1.2075,-3.36)(1.2078,-0.73)(1.209,0.66)(1.2117,1.67)(1.2162,2.34)(1.2206,2.59)(1.2228,2.64)(1.2252,2.63)(1.2274,2.56)(1.2295,2.44)
(1.2332,2.05)(1.2355,1.57)(1.2372,0.96)(1.2393,-1.17)(1.241,0.92)(1.243,1.57)(1.2458,2.01)(1.2486,2.21)(1.2501,2.25)(1.2516,2.24)
(1.2544,2.11)(1.2568,1.82)(1.2594,1)(1.2614,-0.71)(1.263,1.2)(1.2646,1.86)(1.2668,2.39)(1.2701,2.86)(1.2741,3.21)(1.2788,3.42)
(1.2812,3.48)(1.2838,3.49)(1.2869,3.46)(1.29,3.38)(1.2959,3.05)(1.301,2.55)(1.305,1.89)(1.3078,1.17)(1.3095,0.32)(1.311,-2.19)
(1.3127,0.12)(1.3144,0.69)(1.3169,1.01)(1.3182,1.06)(1.3196,1.06)(1.3224,0.93)(1.325,0.61)(1.3272,0.16)(1.3299,-1.03)(1.331,-2.81)
(1.3325,-1.23)(1.334,-0.54)(1.3354,-0.28)(1.3369,-0.16)(1.3378,-0.15)(1.3386,-0.17)(1.3401,-0.33)(1.3422,-0.9)(1.3434,-1.87)(1.344,-5.9)
(1.345,-1.41)(1.3467,-0.31)(1.3498,0.51)(1.354,1)(1.3563,1.13)(1.3588,1.17)(1.3611,1.13)(1.3633,1.01)(1.3669,0.52)(1.3688,-0.11)
(1.37,-0.94)(1.3708,-4.14)(1.3714,-1.18)(1.3736,0.31)(1.3759,0.89)(1.379,1.32)(1.3829,1.59)(1.385,1.66)(1.3872,1.68)(1.3893,1.66)
(1.3914,1.59)(1.3953,1.34)(1.3986,0.94)(1.4012,0.42)(1.404,-0.9)(1.405,-3.15)(1.4062,-0.93)(1.4089,0.14)(1.4115,0.51)(1.413,0.61)
(1.4146,0.66)(1.4164,0.64)(1.4182,0.57)(1.4213,0.26)(1.4239,-0.31)(1.4256,-1.14)(1.4269,-4.1)(1.4274,-2.04)(1.4286,-0.85)(1.4311,0)
(1.4349,0.53)(1.4368,0.65)(1.4388,0.72)(1.441,0.73)(1.4431,0.69)(1.4472,0.43)(1.4506,-0.01)(1.4531,-0.55)(1.4547,-1.21)(1.4564,-3.15)
(1.4582,-1.46)(1.4608,-0.66)(1.463,-0.38)(1.4656,-0.24)(1.467,-0.23)(1.4686,-0.25)(1.4716,-0.4)(1.4744,-0.69)(1.477,-1.1)(1.4811,-2.21)
(1.4837,-3.68)(1.4853,-5.74)(1.4869,-5.74)(1.4884,-3.74)(1.491,-2.29)(1.4943,-1.41)(1.4984,-0.84)(1.5014,-0.67)(1.5028,-0.64)(1.5042,-0.65)
(1.5068,-0.79)(1.509,-1.08)(1.5115,-1.94)(1.5132,-3.7)(1.5146,-1.74)(1.5182,-0.52)(1.5212,-0.06)(1.525,0.23)(1.527,0.3)(1.529,0.32)
(1.531,0.29)(1.533,0.2)(1.5368,-0.21)(1.5395,-0.9)(1.5409,-1.78)(1.542,-3.49)(1.543,-1.56)(1.5455,-0.41)(1.5476,0.03)(1.5505,0.37)
(1.5538,0.57)(1.5556,0.63)(1.5574,0.64)(1.5592,0.62)(1.5609,0.57)(1.5642,0.36)(1.567,0.04)(1.5692,-0.4)(1.5718,-1.54)(1.5728,-3.36)
(1.5746,-1.31)(1.576,-0.72)(1.5781,-0.27)(1.5812,0.08)(1.583,0.17)(1.585,0.22)(1.587,0.21)(1.589,0.14)(1.5928,-0.14)(1.5963,-0.7)
(1.5987,-1.49)(1.6,-2.52)(1.6006,-4.04)(1.6016,-2.36)(1.603,-1.48)(1.6056,-0.84)(1.6074,-0.64)(1.6094,-0.51)(1.6108,-0.48)(1.6122,-0.49)
(1.615,-0.62)(1.6174,-0.87)(1.6194,-1.24)(1.6219,-2.25)(1.6231,-3.83)(1.6252,-1.95)(1.6287,-1.01)(1.6316,-0.7)(1.6333,-0.61)(1.6352,-0.56)
(1.637,-0.57)(1.6389,-0.62)(1.6426,-0.86)(1.6464,-1.4)(1.6492,-2.17)(1.6508,-3.13)(1.6516,-4.54)(1.6522,-4.53)(1.6533,-2.96)(1.6551,-2.25)
(1.6566,-1.98)(1.6584,-1.81)(1.6605,-1.76)(1.6627,-1.82)(1.6648,-1.99)(1.6667,-2.25)(1.6696,-3.03)(1.6712,-4.07)(1.672,-5.59)(1.6736,-3.83)
(1.6762,-3.06)(1.6774,-2.94)(1.678,-2.93)(1.6787,-2.94)(1.681,-3.26)(1.6826,-3.95)(1.6834,-5.12)(1.684,-5.12)(1.6857,-3.25)(1.6894,-2.04)
(1.6924,-1.59)(1.696,-1.31)(1.6979,-1.23)(1.6999,-1.19)(1.7019,-1.2)(1.7039,-1.26)(1.7072,-1.46)(1.7101,-1.78)(1.7148,-2.76)(1.7178,-4.12)
(1.7194,-5.96)(1.7202,-5.96)(1.7212,-5.41)(1.7218,-5.49)(1.7234,-5.49)(1.7258,-3.48)(1.7302,-2.08)(1.733,-1.6)(1.7363,-1.25)(1.7399,-1.03)
(1.7418,-0.98)(1.7436,-0.96)(1.7456,-0.98)(1.7476,-1.04)(1.7512,-1.28)(1.7546,-1.66)(1.7574,-2.19)(1.7615,-3.59)(1.7638,-5.59)(1.7664,-5.59)
(1.7692,-3.31)(1.7716,-2.48)(1.7746,-1.8)(1.778,-1.34)(1.7816,-1.08)(1.7836,-1.03)(1.7854,-1.04)(1.7887,-1.23)(1.7918,-1.75)(1.7937,-2.59)
(1.795,-5.96)(1.7957,-3.1)(1.798,-1.64)(1.8004,-1.06)(1.8035,-0.64)(1.8073,-0.41)(1.8093,-0.38)(1.8113,-0.4)(1.814,-0.52)(1.8165,-0.75)
(1.8203,-1.48)(1.8224,-2.51)(1.8235,-4.1)(1.825,-2.58)(1.8268,-1.87)(1.8282,-1.62)(1.8298,-1.52)(1.8314,-1.57)(1.8328,-1.79)(1.835,-3.04)
(1.8356,-5.96)(1.8362,-3.09)(1.8379,-1.57)(1.8419,-0.37)(1.8448,0.06)(1.8481,0.35)(1.8511,0.46)(1.8526,0.46)(1.854,0.42)(1.8564,0.24)
(1.8583,-0.08)(1.8604,-0.98)(1.8618,-2.84)(1.8635,-0.41)(1.8655,0.4)(1.8685,1.05)(1.8732,1.62)(1.8758,1.81)(1.8787,1.94)(1.8816,2)
(1.8844,1.99)(1.8872,1.91)(1.8896,1.76)(1.8922,1.49)(1.8944,1.14)(1.8972,0.17)(1.8984,-1.21)(1.8988,-3.67)(1.8992,-1.34)(1.9003,0.01)
(1.9026,0.91)(1.9065,1.45)(1.9092,1.58)(1.9105,1.58)(1.9118,1.56)(1.9143,1.39)(1.9163,1.09)(1.9187,0.28)(1.9204,-1.39)(1.922,0.56)
(1.9236,1.22)(1.926,1.75)(1.9294,2.21)(1.9334,2.5)(1.9356,2.57)(1.9378,2.59)(1.94,2.55)(1.942,2.47)(1.9461,2.07)(1.949,1.4)
(1.9504,0.57)(1.9518,-1.08)(1.9529,0.72)(1.9555,1.83)(1.9578,2.25)(1.9606,2.55)(1.9638,2.7)(1.9655,2.72)(1.9671,2.69)(1.9692,2.58)
(1.9711,2.4)(1.9739,1.81)(1.9754,1.02)(1.9767,-0.59)(1.9782,1.5)(1.9797,2.21)(1.982,2.8)(1.9854,3.31)(1.9896,3.7)(1.9946,3.94)
(1.9973,4)(2,4.02)
};
\fill[figorange] (axis cs:0,4.025) circle (2pt);
\end{axis}
\end{tikzpicture}
\caption{The function $t\mapsto\log\lvert L(\frac12+it,\chi_D)\rvert$ over a period, for two polynomials $D\in\cH_{81}$ of $\FF_3[t]$ (data of \cite[\S9]{P10}). Shaded: the macroscopic window $\Imac$ and its symmetric $2\fp-\Imac$; dotted: the symmetry points; dashed: the level $m_n$; the dot marks the maximum. Values below $-6$ are replaced by $-6$.}\label{II:f:traj}
\end{figure}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\begin{groupplot}[group style={group size=2 by 2,horizontal sep=0.6cm,vertical sep=1.75cm},scale only axis,width=6.55cm,height=2.8cm,xmin=-2.5,xmax=4.5,ymin=0,ymax=0.75,axis lines=left,axis line style={-},xtick={-2,...,4},ytick={0,0.2,0.4,0.6},tick style={black!60},title style={yshift=4pt},legend cell align=left]
\nextgroupplot[title={$n=21$},ylabel={empirical density},legend style={at={(1.046,1.42)},anchor=south,draw=none,fill=none,font=\normalsize,row sep=1pt}]
\addplot[ybar interval,fill=figbleuclair,draw=none,area legend] coordinates {(-2.5,0)(-2.3,0)(-2.1,0)(-1.9,0)(-1.7,0)(-1.5,0)(-1.3,0)(-1.1,0.0275)(-0.9,0.0925)(-0.7,0.28)(-0.5,0.4875)(-0.3,0.6625)(-0.1,0.605)(0.1,0.6)(0.3,0.445)(0.5,0.4875)(0.7,0.3425)(0.9,0.2975)(1.1,0.2)(1.3,0.1675)(1.5,0.1225)(1.7,0.06)(1.9,0.06)(2.1,0.0225)(2.3,0.02)(2.5,0.015)(2.7,0.005)(2.9,0)(3.1,0)(3.3,0)(3.5,0)(3.7,0)(3.9,0)(4.1,0)(4.3,0)(4.5,0)};
\addplot[const plot,figorange,line width=1.1pt] coordinates {(-2.5,0)(-2.3,0)(-2.1,0)(-1.9,0)(-1.7,0)(-1.5,0)(-1.3,0)(-1.1,0.0176)(-0.9,0.0693)(-0.7,0.2292)(-0.5,0.3349)(-0.3,0.4835)(-0.1,0.5915)(0.1,0.5735)(0.3,0.5218)(0.5,0.452)(0.7,0.4047)(0.9,0.3439)(1.1,0.2539)(1.3,0.2089)(1.5,0.1639)(1.7,0.1054)(1.9,0.0784)(2.1,0.0648)(2.3,0.0423)(2.5,0.0288)(2.7,0.0176)(2.9,0.0063)(3.1,0.0041)(3.3,0.0018)(3.5,0.0018)(3.7,0)(3.9,0)(4.1,0)(4.3,0)(4.5,0)};
\addlegendentry{$q=3$: $\max_t\log\lvert L(\frac12+it,\chi_D)\rvert-m_n$}
\addlegendentry{Haar measure on $\mathrm{USp}(n-1)$: $\max_\varphi\log\lvert\det(I-e^{i\varphi}U)\rvert-m_n$}
\node[anchor=north east,black!60,font=\footnotesize] at (rel axis cs:0.97,0.95) {$2000$ / $3000$ samples};
\nextgroupplot[title={$n=41$},yticklabels={}]
\addplot[ybar interval,fill=figbleuclair,draw=none,area legend] coordinates {(-2.5,0)(-2.3,0)(-2.1,0)(-1.9,0)(-1.7,0)(-1.5,0)(-1.3,0.02)(-1.1,0.045)(-0.9,0.165)(-0.7,0.33)(-0.5,0.515)(-0.3,0.57)(-0.1,0.565)(0.1,0.51)(0.3,0.42)(0.5,0.41)(0.7,0.365)(0.9,0.285)(1.1,0.25)(1.3,0.145)(1.5,0.115)(1.7,0.085)(1.9,0.055)(2.1,0.055)(2.3,0.03)(2.5,0.02)(2.7,0.02)(2.9,0.015)(3.1,0.01)(3.3,0)(3.5,0)(3.7,0)(3.9,0)(4.1,0)(4.3,0)(4.5,0)};
\addplot[const plot,figorange,line width=1.1pt] coordinates {(-2.5,0)(-2.3,0)(-2.1,0)(-1.9,0)(-1.7,0)(-1.5,0)(-1.3,0.0086)(-1.1,0.0221)(-0.9,0.1011)(-0.7,0.232)(-0.5,0.3719)(-0.3,0.4644)(-0.1,0.4757)(0.1,0.5254)(0.3,0.4915)(0.5,0.4216)(0.7,0.3697)(0.9,0.3674)(1.1,0.2636)(1.3,0.223)(1.5,0.153)(1.7,0.1169)(1.9,0.1192)(2.1,0.0989)(2.3,0.0628)(2.5,0.0289)(2.7,0.0244)(2.9,0.0221)(3.1,0.0154)(3.3,0.0063)(3.5,0.0063)(3.7,0.0041)(3.9,0.0018)(4.1,0.0018)(4.3,0)(4.5,0)};
\node[anchor=north east,black!60,font=\footnotesize] at (rel axis cs:0.97,0.95) {$1000$ / $3000$ samples};
\nextgroupplot[title={$n=61$},ylabel={empirical density},xlabel={deviation from the centring $m_n$}]
\addplot[ybar interval,fill=figbleuclair,draw=none,area legend] coordinates {(-2.5,0)(-2.3,0)(-2.1,0)(-1.9,0)(-1.7,0)(-1.5,0)(-1.3,0.0167)(-1.1,0.1)(-0.9,0.1833)(-0.7,0.3333)(-0.5,0.55)(-0.3,0.5167)(-0.1,0.4667)(0.1,0.4667)(0.3,0.4167)(0.5,0.2333)(0.7,0.35)(0.9,0.3833)(1.1,0.2667)(1.3,0.2667)(1.5,0.1167)(1.7,0.0667)(1.9,0.1)(2.1,0.0333)(2.3,0.0167)(2.5,0.0333)(2.7,0)(2.9,0.0333)(3.1,0.0333)(3.3,0.0167)(3.5,0)(3.7,0)(3.9,0)(4.1,0)(4.3,0)(4.5,0)};
\addplot[const plot,figorange,line width=1.1pt] coordinates {(-2.5,0)(-2.3,0)(-2.1,0)(-1.9,0)(-1.7,0)(-1.5,0)(-1.3,0.0086)(-1.1,0.0539)(-0.9,0.1737)(-0.7,0.2099)(-0.5,0.4406)(-0.3,0.418)(-0.1,0.4587)(0.1,0.4746)(0.3,0.409)(0.5,0.418)(0.7,0.3343)(0.9,0.3479)(1.1,0.2439)(1.3,0.2665)(1.5,0.2009)(1.7,0.1308)(1.9,0.1172)(2.1,0.0742)(2.3,0.0561)(2.5,0.0471)(2.7,0.0403)(2.9,0.0222)(3.1,0.0199)(3.3,0.0177)(3.5,0.0041)(3.7,0.0018)(3.9,0.0064)(4.1,0.0018)(4.3,0.0018)(4.5,0.0018)};
\node[anchor=north east,black!60,font=\footnotesize] at (rel axis cs:0.97,0.95) {$300$ / $3000$ samples};
\nextgroupplot[title={$n=81$},yticklabels={},xlabel={deviation from the centring $m_n$}]
\addplot[ybar interval,fill=figbleuclair,draw=none,area legend] coordinates {(-2.5,0)(-2.3,0)(-2.1,0)(-1.9,0)(-1.7,0)(-1.5,0)(-1.3,0.0333)(-1.1,0.0333)(-0.9,0.2667)(-0.7,0.5333)(-0.5,0.4333)(-0.3,0.3)(-0.1,0.4667)(0.1,0.5333)(0.3,0.3333)(0.5,0.5667)(0.7,0.2667)(0.9,0.1667)(1.1,0.1667)(1.3,0.2333)(1.5,0.1667)(1.7,0.1)(1.9,0.1333)(2.1,0.0333)(2.3,0.0333)(2.5,0.0667)(2.7,0)(2.9,0.0667)(3.1,0)(3.3,0.0667)(3.5,0)(3.7,0)(3.9,0)(4.1,0)(4.3,0)(4.5,0)};
\addplot[const plot,figorange,line width=1.1pt] coordinates {(-2.5,0)(-2.3,0)(-2.1,0)(-1.9,0)(-1.7,0)(-1.5,0.0086)(-1.3,0.0154)(-1.1,0.0719)(-0.9,0.1669)(-0.7,0.2573)(-0.5,0.3749)(-0.3,0.4088)(-0.1,0.4925)(0.1,0.5038)(0.3,0.4382)(0.5,0.4156)(0.7,0.3184)(0.9,0.2822)(1.1,0.2573)(1.3,0.2008)(1.5,0.1827)(1.7,0.1488)(1.9,0.1375)(2.1,0.0697)(2.3,0.0561)(2.5,0.0471)(2.7,0.0606)(2.9,0.0222)(3.1,0.0177)(3.3,0.0154)(3.5,0.0154)(3.7,0.0086)(3.9,0.0018)(4.1,0.0018)(4.3,0.0018)(4.5,0.0018)};
\node[anchor=north east,black!60,font=\footnotesize] at (rel axis cs:0.97,0.95) {$150$ / $3000$ samples};
\end{groupplot}
\end{tikzpicture}
\caption{Empirical laws of $\sM_n(D)-m_n$ for $q=3$ and $n\in\{21,41,61,81\}$ (histograms), and of $\max_\varphi\log\lvert\det(I-e^{i\varphi}U)\rvert-m_n$ for $U$ distributed according to the Haar measure on $\mathrm{USp}(n-1)$ (steps); data of \cite[\S9]{P10}.}\label{II:f:numlaws}
\end{figure}

\begin{table}[htbp]
\centering\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|rrrr|rrrr}
\toprule
& \multicolumn{4}{c|}{$\FF_3[t]$} & \multicolumn{4}{c}{Haar measure on $\mathrm{USp}(n-1)$}\\
$n$ & samples & mean & st.~dev. & median & samples & mean & st.~dev. & median\\
\midrule
$21$ & $2000$ & $0.32\pm0.02$ & $0.68$ & $0.21$ & $3000$ & $0.49\pm0.01$ & $0.74$ & $0.37$\\
$41$ & $1000$ & $0.34\pm0.02$ & $0.77$ & $0.22$ & $3000$ & $0.55\pm0.02$ & $0.84$ & $0.43$\\
$61$ & $300$ & $0.39\pm0.05$ & $0.86$ & $0.23$ & $3000$ & $0.56\pm0.02$ & $0.90$ & $0.43$\\
$81$ & $150$ & $0.43\pm0.08$ & $0.94$ & $0.28$ & $3000$ & $0.56\pm0.02$ & $0.94$ & $0.39$\\
\bottomrule
\end{tabular}
\caption{Statistics of the laws of Figure~\ref{II:f:numlaws} (\cite[\tabw~1]{P10}); the mean is given with its standard error, the quotient of the standard deviation by the square root of the number of samples.}\label{II:tab:num}
\end{table}


\clearpage
\section*{Constants}\phantomsection\label{II:sec:constants}
\addcontentsline{toc}{section}{Constants}

\begin{table}[htbp]
\centering\footnotesize
\phareStretch{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.7cm}>{\raggedright\arraybackslash}p{7.3cm}>{\raggedright\arraybackslash}p{3.8cm}@{}}
\toprule
Constant & Value or bound & Reference\\
\midrule
$a_q$ & $-\log(1-q^{-1/2})\le a_3<0.862$ & \S\ref{II:ss:fromI}\\
$i_0=i_0(q)$, $\delta_\star$ & $2^{i_0}\ge64$; $\delta_\star=\max\{11841,g\}$ & \eqref{II:e:i0}, \eqref{II:e:lengths}\\
$K_A$, $C_\flat$, $C_\circledast$, $C_{\mathrm{nd}}$ & depend only on $q$ & \eqref{II:e:cst}\\
$g$, $C_E$, $x_A$, $n_1(\varepsilon,q)$ & level $\varepsilon\in\,]0,1[$ (\S\ref{II:sec:O1}) & \eqref{II:e:gA}--\eqref{II:e:n1}\\
$\xinf(\varepsilon,q)$, $n_{\mathrm{inf}}(\varepsilon,q)$ & $\varepsilon\in\,]0,1[$ & \eqref{II:e:xinf}, \thmw~\ref{II:t:O1}\\
$C_E$, $\mathsf c_\star$, $c(q)$, $\ymac(n)$, $n_b(q)$ & $c(q)=0.06\,c_{\mathrm{br}}^2e^{-2\mathsf c_\star}/C^\flat_2$; $\ymac(n)\sim2^{-17/4}(\log_2n)^{1/4}$ & \eqref{II:e:cstar}, \eqref{II:e:CE5}, \eqref{II:e:cfin}, \thmw~\ref{II:t:mac}\\
$\cpp$ & $\frac12e^{-5}$ (absolute) & \propw~\ref{II:p:passage}\\
$A_q$ & $\prod_P\bigl(1-\frac1{\lvert P\rvert(\lvert P\rvert+1)}\bigr)>0$ & \lemw~\ref{II:l:BF}\\
$C_\sharp$, $n_c(q)$, $c_\sharp(q)$ & $c_\sharp(q)=\frac13e^{-6-C_\sharp}$ & \eqref{II:e:Csh}, \eqref{II:e:nc}, \thmw~\ref{II:t:period}\\
$g(\eta)$, $\delta^\lambda_\star$, $r(\eta)$, $C_F^+(\eta)$, $C_E(\eta)$, $n_1(\eta,q)$ & $\eta\in\,]0,1[$, $\lambda=1/\eta$; $\delta^\lambda_\star=\max\{g,12062+\lceil223\log_2\lambda\rceil\}$ & \defw~\ref{II:d:param7}\\
$c_1$ & depends only on $q$ & \lemw~\ref{II:l:g7}\\
$x_G(\eta)$ & prefix threshold, $G=i_0+g$ & \eqref{II:e:xG}\\
$x'_{\mathrm{inf}}(\varepsilon)$, $n'(\varepsilon,q)$ & level $\eta=\frac\varepsilon4$ & \eqref{II:e:xinf7}\\
$b_1$, $b_2$, $b_3$, $b(q)$ & depend only on $q$ & \lemw~\ref{II:l:size7}\\
$C(q)$, $x_0(q)$, $n_2(x,q)$ & $4e^{b(q)/242}$; $b(q)+242\log8$; $n'\bigl(4e^{-(x-b(q))/242},q\bigr)$ & \thmw~\ref{II:t:lower}\\
$y(\varepsilon,q)$ & $\varepsilon\in\,]0,1[$; \cite[\corw~1.2]{PI} & \S\ref{II:ss:proofmain}\\
$C_{\mathrm{ex}}(q)$ & constant \cite[(7.2)]{P16}; $\log C_{\mathrm{ex}}(q)\ge2^{10020}+6\log(q+1)$ & \cite[\thmw~1.3]{PI}, \corw~\ref{II:c:exact}\\
$c_{\mathrm{pos}}(q)$, $\tau_0(q)$ & not given numerically; $\tau_0(q)\le e^{-2^{17}}$; for $q=3$, $\log\frac1{\tau_0(3)}$ and $\log\frac1{c_{\mathrm{pos}}(3)}$ exceed $10^{29}$ & \cite[(16.5), \S1.1]{P17}, \thmw~\ref{II:t:position}\\
$C_{\mathrm{pos}}(q)$, $\sigma_1(q)$ & not given numerically; denoted $C_\star(q)$ and $\sigma_1(q)$ in \cite[\S2.1]{P17} & \cite[\S2.1]{P17}, \thmw~\ref{II:t:position}\\
$C^{\QQ}_{\mathrm{ex}}$, $c^{\QQ}_\sharp$, $X_1$ & absolute; $C^{\QQ}_{\mathrm{ex}}\ge e^{8000}$, $c^{\QQ}_\sharp=\frac13e^{-6-C^{\QQ}_\sharp}$ with $C^{\QQ}_\sharp\ge10^5$ & \cite[(1.2), (15.1), (15.3)]{P18}, \propw~\ref{II:p:Q}\\
$C_{\QQ}$, $x_{\QQ}$, $X_2(x)$ & absolute; $X_2(x)\ge X_0$ & \cite[\thmw~1.6]{EXP}, \propw~\ref{II:p:Q}\\
$X_0$, $x_\varepsilon$, $y_\varepsilon$, $X_\varepsilon$ & $X_0=\exp(e^{10})$; $\varepsilon\in\,]0,1[$ & \cite[(1.2), \thmw~B(i)]{P12}, \propw~\ref{II:p:Q}\\
\bottomrule
\end{tabular}
\caption{The constants that appear in the statements.}\label{II:tab:constants}
\end{table}

\clearpage
\section*{Declaration of AI use}\phantomsection\label{II:sec:AI}
\addcontentsline{toc}{section}{Declaration of AI use}

Following the form proposed in~\cite{Gal24}, the use of generative artificial intelligence tools in the preparation of this article is declared below; \enquote{mixed} denotes a hybrid work, carried out jointly by the author and the tool. Line~IV completes the form.

\begin{center}\footnotesize
\phareStretch{1.2}%
\begin{tabular}{@{}lccc l@{}}
\toprule
\phareET{Step} & Yes & No & Mixed & \phareOBS{Observations}\\
\midrule
\multicolumn{5}{@{}l}{\emph{I. Plan}}\\
\phareET{Ideation} & & & $\checkmark$ & \phareOBS{Delimitation of the topic and choice of the target statements: author.\\ Work plan and proof outlines: mixed.}\\
\phareET{Information retrieval and synthesis of the state of the art} & & & $\checkmark$ & \phareOBS{References and reused statements located by the AI.}\\
\midrule
\multicolumn{5}{@{}l}{\emph{II. Write}}\\
\phareET{Drafting} & & & $\checkmark$ & \phareOBS{Mixed proofs written under the direction of the author, then submitted to audits by a second instance of the AI in adversarial mode.}\\
\phareET{Rephrasing} & & & & \phareOBS{}\\
\midrule
\multicolumn{5}{@{}l}{\emph{III. Revise}}\\
\phareET{Spelling and/or grammar correction} & $\checkmark$ & & & \phareOBS{}\\
\phareET{Abstract and/or keyword generation} & & & $\checkmark$ & \phareOBS{Keywords and MSC~2020 classification proposed by the AI, adopted by the author.}\\
\phareET{Transformation} & $\checkmark$ & & & \phareOBS{pdfLaTeX compilation; TikZ and pgfplots figures; English version translated by the AI from the French version; parity of the two versions checked by a script.}\\
\midrule
\multicolumn{5}{@{}l}{\emph{IV. Compute (added field)}}\\
\phareET{Numerical checks} & & & $\checkmark$ & \phareOBS{Numerical evaluation of the constants, sums and bounds of explicit functions by the AI; checking by the author.}\\
\bottomrule
\end{tabular}
\end{center}

The AI is not an author of this work. The author has checked all statements, proofs, computations and references, and bears sole responsibility for them.


{\phareRefnameIA
}


\begin{thebibliography}{99}

\bibitem{AK12} J.~C. Andrade, J.~P. Keating, \enquote{The mean value of $L(\frac12,\chi)$ in the hyperelliptic ensemble}, \emph{J. Number Theory} \textbf{132} (2012), p.~2793--2816.

\bibitem{ABB17} L.-P. Arguin, D.~Belius, P.~Bourgade, \enquote{Maximum of the characteristic polynomial of random unitary matrices}, \emph{Comm. Math. Phys.} \textbf{349} (2017), p.~703--751, \href{https://doi.org/10.1007/s00220-016-2740-6}{\nolinkurl{doi:10.1007/s00220-016-2740-6}}.

\bibitem{ABBRS19} L.-P. Arguin, D.~Belius, P.~Bourgade, M.~Radziwiłł, K.~Soundararajan, \enquote{Maximum of the Riemann zeta function on a short interval of the critical line}, \emph{Comm. Pure Appl. Math.} \textbf{72} (2019), no.~3, p.~500--535, \href{https://doi.org/10.1002/cpa.21791}{\nolinkurl{doi:10.1002/cpa.21791}}.

\bibitem{ABR1} L.-P. Arguin, P.~Bourgade, M.~Radziwiłł, \enquote{The Fyodorov--Hiary--Keating conjecture.~I}, preprint, 2020, \href{https://arxiv.org/abs/2007.00988}{\nolinkurl{arXiv:2007.00988}}.

\bibitem{ABR2} L.-P. Arguin, P.~Bourgade, M.~Radziwiłł, \enquote{The Fyodorov--Hiary--Keating conjecture.~II}, preprint, 2023, \href{https://arxiv.org/abs/2307.00982}{\nolinkurl{arXiv:2307.00982}}.

\bibitem{AGH26} C.~Atherfold, M.~Gerspach, J.~Hamdan, \enquote{Low moments of sums of extended Rademacher random multiplicative functions}, preprint, 2026, \href{https://arxiv.org/abs/2611.05492}{\nolinkurl{arXiv:2611.05492}}.

\bibitem{BK22} E.~C. Bailey, J.~P. Keating, \enquote{Maxima of log-correlated fields: some recent developments}, \emph{J. Phys.~A} \textbf{55} (2022), no.~5, article~053001, \href{https://doi.org/10.1088/1751-8121/ac4394}{\nolinkurl{doi:10.1088/1751-8121/ac4394}}.

\bibitem{Ben04} V.~Yu. Bentkus, \enquote{A Lyapunov-type bound in $\RR^d$}, \emph{Teor. Veroyatnost. i Primenen.} \textbf{49} (2004), no.~2, p.~400--410, \href{https://doi.org/10.4213/tvp230}{\nolinkurl{doi:10.4213/tvp230}}; English translation: \emph{Theory Probab. Appl.} \textbf{49} (2005), no.~2, p.~311--323, \href{https://doi.org/10.1137/S0040585X97981123}{\nolinkurl{doi:10.1137/S0040585X97981123}}.

\bibitem{Ber41} A.~C. Berry, \enquote{The accuracy of the Gaussian approximation to the sum of independent variates}, \emph{Trans. Amer. Math. Soc.} \textbf{49} (1941), p.~122--136, \href{https://doi.org/10.1090/S0002-9947-1941-0003498-3}{\nolinkurl{doi:10.1090/S0002-9947-1941-0003498-3}}.

\bibitem{BF18} H.~M. Bui, A.~Florea, \enquote{Hybrid Euler--Hadamard product for quadratic Dirichlet $L$-functions in function fields}, \emph{Proc. London Math. Soc.~(3)} \textbf{117} (2018), no.~1, p.~65--99.

\bibitem{CMN18} R.~Chhaibi, T.~Madaule, J.~Najnudel, \enquote{On the maximum of the C$\beta$E field}, \emph{Duke Math. J.} \textbf{167} (2018), no.~12, p.~2243--2345, \href{https://doi.org/10.1215/00127094-2018-0016}{\nolinkurl{doi:10.1215/00127094-2018-0016}}.

\bibitem{CDL25} F.~Çiçek, P.~Darbar, A.~Lumley, \enquote{Linear combinations of logarithms of $L$-functions over function fields at microscopic shifts and beyond}, preprint, 2025, \href{https://arxiv.org/abs/2511.14563}{\nolinkurl{arXiv:2511.14563}}.

\bibitem{CFK23} T.~Claeys, J.~Forkel, J.~P. Keating, \enquote{Moments of moments of the characteristic polynomials of random orthogonal and symplectic matrices}, \emph{Proc. R. Soc.~A} \textbf{479} (2023), article~20220652, \href{https://doi.org/10.1098/rspa.2022.0652}{\nolinkurl{doi:10.1098/rspa.2022.0652}}.

\bibitem{Ess42} C.-G. Esseen, \enquote{On the Liapounoff limit of error in the theory of probability}, \emph{Ark. Mat. Astr. Fys.} \textbf{28A} (1942), no.~9, p.~1--19.

\bibitem{F17} A.~Florea, \enquote{The fourth moment of quadratic Dirichlet $L$-functions over function fields}, \emph{Geom. Funct. Anal.} \textbf{27} (2017), no.~3, p.~541--595, \href{https://doi.org/10.1007/s00039-017-0409-8}{\nolinkurl{doi:10.1007/s00039-017-0409-8}}.

\bibitem{FK21} J.~Forkel, J.~P. Keating, \enquote{The classical compact groups and Gaussian multiplicative chaos}, \emph{Nonlinearity} \textbf{34} (2021), no.~9, p.~6050--6119, \href{https://doi.org/10.1088/1361-6544/ac1164}{\nolinkurl{doi:10.1088/1361-6544/ac1164}}.

\bibitem{FHK12} Y.~V. Fyodorov, G.~A. Hiary, J.~P. Keating, \enquote{Freezing transition, characteristic polynomials of random matrices, and the Riemann zeta function}, \emph{Phys. Rev. Lett.} \textbf{108} (2012), article~170601, \href{https://doi.org/10.1103/PhysRevLett.108.170601}{\nolinkurl{doi:10.1103/PhysRevLett.108.170601}}.

\bibitem{FK14} Y.~V. Fyodorov, J.~P. Keating, \enquote{Freezing transitions and extreme values: random matrix theory, and disordered landscapes}, \emph{Philos. Trans. R. Soc. Lond. Ser.~A} \textbf{372} (2014), no.~2007, article~20120503, \href{https://doi.org/10.1098/rsta.2012.0503}{\nolinkurl{doi:10.1098/rsta.2012.0503}}.

\bibitem{GZs} P.~Gao, L.~Zhao, \enquote{Upper bounds for shifted moments of quadratic Dirichlet $L$-functions over function fields}, \emph{Hardy-Ramanujan J.} \textbf{47} (2024), p.~92--106, \href{https://doi.org/10.46298/hrj.2025.14247}{\nolinkurl{doi:10.46298/hrj.2025.14247}}.

\bibitem{GSLW19} A.~Gilyén, Y.~Su, G.~H. Low, N.~Wiebe, \enquote{Quantum singular value transformation and beyond: exponential improvements for quantum matrix arithmetics}, in \emph{Proceedings of the 51st Annual ACM SIGACT Symposium on Theory of Computing (STOC 2019)}, ACM, New York, 2019, p.~193--204, \href{https://doi.org/10.1145/3313276.3316366}{\nolinkurl{doi:10.1145/3313276.3316366}}; long version \href{https://arxiv.org/abs/1806.01838}{\nolinkurl{arXiv:1806.01838}}.

\bibitem{Har19} A.~J. Harper, \enquote{On the partition function of the Riemann zeta function, and the Fyodorov--Hiary--Keating conjecture}, preprint, 2019, \href{https://arxiv.org/abs/1906.05783}{\nolinkurl{arXiv:1906.05783}}.

\bibitem{Hoe63} W.~Hoeffding, \enquote{Probability inequalities for sums of bounded random variables}, \emph{J. Amer. Statist. Assoc.} \textbf{58} (1963), no.~301, p.~13--30, \href{https://doi.org/10.1080/01621459.1963.10500830}{\nolinkurl{doi:10.1080/01621459.1963.10500830}}.

\bibitem{Ing34} A.~E. Ingham, \enquote{A note on Fourier transforms}, \emph{J. London Math. Soc.} \textbf{9} (1934), p.~29--32.

\bibitem{Kak48} S.~Kakutani, \enquote{On equivalence of infinite product measures}, \emph{Ann. of Math.~(2)} \textbf{49} (1948), p.~214--224, \href{https://doi.org/10.2307/1969123}{\nolinkurl{doi:10.2307/1969123}}.

\bibitem{KS99} N.~M. Katz, P.~Sarnak, \emph{Random matrices, Frobenius eigenvalues, and monodromy}, Amer. Math. Soc. Colloq. Publ.~45, Amer. Math. Soc., Providence, 1999.

\bibitem{KeS00} J.~P. Keating, N.~C. Snaith, \enquote{Random matrix theory and $L$-functions at $s=1/2$}, \emph{Comm. Math. Phys.} \textbf{214} (2000), p.~91--110, \href{https://doi.org/10.1007/s002200000262}{\nolinkurl{doi:10.1007/s002200000262}}.

\bibitem{Kh23} A.~Khintchine, \enquote{Über dyadische Brüche}, \emph{Math. Z.} \textbf{18} (1923), p.~109--116.

\bibitem{LC17} G.~H. Low, I.~L. Chuang, \enquote{Hamiltonian simulation by uniform spectral amplification}, preprint, 2017, \href{https://arxiv.org/abs/1707.05391}{\nolinkurl{arXiv:1707.05391}}.

\bibitem{Naj18} J.~Najnudel, \enquote{On the extreme values of the Riemann zeta function on random intervals of the critical line}, \emph{Probab. Theory Related Fields} \textbf{172} (2018), no.~1-2, p.~387--452, \href{https://doi.org/10.1007/s00440-017-0812-y}{\nolinkurl{doi:10.1007/s00440-017-0812-y}}.

\bibitem{PZ32} R.~E. A.~C. Paley, A.~Zygmund, \enquote{On some series of functions,~(3)}, \emph{Proc. Cambridge Philos. Soc.} \textbf{28} (1932), no.~2, p.~190--205, \href{https://doi.org/10.1017/S0305004100010860}{\nolinkurl{doi:10.1017/S0305004100010860}}.

\bibitem{PZe18} E.~Paquette, O.~Zeitouni, \enquote{The maximum of the CUE field}, \emph{Int. Math. Res. Not. IMRN} \textbf{2018} (2018), no.~16, p.~5028--5119, \href{https://doi.org/10.1093/imrn/rnx033}{\nolinkurl{doi:10.1093/imrn/rnx033}}.

\bibitem{PZe25} E.~Paquette, O.~Zeitouni, \enquote{The extremal landscape for the C$\beta$E ensemble}, \emph{Forum Math. Sigma} \textbf{13} (2025), article~e1, \href{https://doi.org/10.1017/fms.2024.129}{\nolinkurl{doi:10.1017/fms.2024.129}}.

\bibitem{PARI} The PARI~Group, \emph{PARI/GP}, version~2.19.1, Université de Bordeaux, 2026, \url{https://pari.math.u-bordeaux.fr/}.

\bibitem{Pre73} A.~Prékopa, \enquote{On logarithmic concave measures and functions}, \emph{Acta Sci. Math. (Szeged)} \textbf{34} (1973), p.~335--343.

\bibitem{P01} \RLpre{An arithmetic cascade over $\FF_q[t]$: polynomial transfer and speed of the maximum}{25494394}

\bibitem{P06} \RLpre{Tightness of the supremum over the whole period of a prime sum over $\FF_q[t]$: macroscopic window, dyadic windows and special points}{25517966}

\bibitem{P08} \RLpre{Upper bound for the supremum of $\log|L(\frac12+it,\chi_D)|$ over $\FF_q[t]$ to precision $O(1)$}{25522828}

\bibitem{P09} \RLpre{Lower bound for the supremum of $\log|L(\frac12+it,\chi_D)|$ over $\FF_q[t]$ to precision $O(1)$ and analogue of the Fyodorov--Hiary--Keating conjecture}{25523873}

\bibitem{P10} \RLpre{Tightness and tails of the supremum of $\log|L(\frac12+it,\chi_D)|$ over $\FF_q[t]$ for every odd prime power $q$}{25528200}

\bibitem{P10bis} \RLpre{Lower bound for the upper tail of the supremum of $\log|L(\frac12+it,\chi_D)|$ over $\FF_q[t]$: order $e^{-y}$ over the period}{25561342}

\bibitem{USp} \RLpre{Tightness of the maximum of the characteristic polynomial of a random unitary symplectic matrix}{25529800}

\bibitem{P12} \RLpre{Maximum of $\log|L(\frac12+it,\chi_{8d})|$ on a bounded interval under the generalized Riemann hypothesis: tightness and tails}{25531464}

\bibitem{MIN} \RLpre{A lower bound for the upper tail of the maximum of the characteristic polynomial of a random unitary symplectic matrix}{25532740}

\bibitem{ORD} \RLpre{Exact order of the upper tail and location of the maximum of the characteristic polynomial of a random unitary symplectic matrix}{25533641}

\bibitem{EXP} \RLpre{Exponential lower tail of the maximum: characteristic polynomial of a unitary symplectic matrix, quadratic $L$-functions over $\FF_q[t]$ and characters $\chi_{8d}$ under the generalized Riemann hypothesis}{25554871}

\bibitem{P16} \RLpre{Upper bound for the upper tail of the supremum of $\log|L(\frac12+it,\chi_D)|$ over $\FF_q[t]$: exact order $e^{-y}$}{25605452}

\bibitem{P17} \RLpre{Location of the maximum of $\log|L(\frac12+it,\chi_D)|$ over $\FF_q[t]$: a lower bound of order $\sigma^{1/8}$ and a reduction of the upper bound to the lower tail on a window}{25716931}

\bibitem{P18} \RLpre{Exact order of the upper tail of the maximum of $\log|L(\frac12+it,\chi_{8d})|$ over $[-1,1]$ under the generalized Riemann hypothesis}{25720823}

\bibitem{PI} J.-B.~Dit Adam, \enquote{The Fyodorov--Hiary--Keating conjecture for quadratic $L$-functions over function fields.~I. Upper bounds}, preprint, Zenodo, 2026, \href{https://doi.org/10.5281/zenodo.25562584}{\nolinkurl{doi:10.5281/zenodo.25562584}}.

\bibitem{RV19} R.~Rhodes, V.~Vargas, \enquote{The tail expansion of Gaussian multiplicative chaos and the Liouville reflection coefficient}, \emph{Ann. Probab.} \textbf{47} (2019), no.~5, p.~3082--3107, \href{https://doi.org/10.1214/18-AOP1333}{\nolinkurl{doi:10.1214/18-AOP1333}}.

\bibitem{Rud10} Z.~Rudnick, \enquote{Traces of high powers of the Frobenius class in the hyperelliptic ensemble}, \emph{Acta Arith.} \textbf{143} (2010), no.~1, p.~81--99, \href{https://doi.org/10.4064/aa143-1-5}{\nolinkurl{doi:10.4064/aa143-1-5}}.

\bibitem{Sak85} A.~I. Sakhanenko, \enquote{Estimates in an invariance principle}~(in Russian), \emph{Trudy Inst. Mat. (Novosibirsk)} \textbf{5} (1985), p.~27--44.

\bibitem{Vil39} J.~Ville, \emph{Étude critique de la notion de collectif}, Monographies des probabilités~3, Gauthier-Villars, Paris, 1939.

\end{thebibliography}

\begin{thebibliography}{IA9}

\bibitem[G]{Gal24} I.~Galleron, \enquote{Comment indiquer l'usage de l'IA dans une publication scientifique ?}, guide \enquote{Citer l'IA}, version~1, working paper, axe~3 du consortium Huma-Num ARIANE, October 2024, \href{https://shs.hal.science/halshs-04756419}{\nolinkurl{halshs-04756419}}.

\end{thebibliography}
\end{document}